\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{hyperref}
\definecolor{inklink}{RGB}{13,75,91}
\hypersetup{
  pdftitle={Higher additive energy of sets sparse on arithmetic progressions},
  pdfauthor={Xidan Song},
  pdfsubject={Additive combinatorics},
  pdfkeywords={higher additive energy, arithmetic progressions, iterated sumsets, small doubling, midpoints, lattice balls},
  colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  bookmarksnumbered=true,pdfdisplaydoctitle=true}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\lspan}{\operatorname{span}_{\R}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\calC}{\mathcal C}
\newcommand{\Msum}{M_{\mathrm{sum}}}
\newcommand{\Men}{M_{\mathrm{en}}}
\newcommand{\Mloc}{M_{\mathrm{loc}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\hexid}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Higher additive energy of sets sparse\\[3pt]
on arithmetic progressions\par}
\vspace{13pt}
{\large Xidan Song\par}
\vspace{5pt}
{\small School of Computer Science, Wuhan University\par}
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}
\quad $\cdot$ \quad
\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}\par}
\vspace{7pt}
{\small 28 December 2026 \quad $\cdot$ \quad
\href{https://doi.org/10.5281/zenodo.25710979}{10.5281/zenodo.25710979}\par}
\end{center}
\begin{abstract}
Let $A$ be a set of $N$ integers meeting every $T$-term arithmetic
progression in at most $\sqrt{2T}$ points. Write $R_k(A)$ for the
reciprocal of the collision probability of a sum of $k$ independent
uniform samples from $A$. Uniformly for $2\le k\le N$, the minimum of
$\log(R_k(A)/N)$ has order $\sqrt{\log N\log k}$.
As a consequence, the minimum number of distinct midpoints determined
by $N$ points in the plane with no three collinear is
$N\exp(\Theta(\sqrt{\log N}))$. The minimum size of the sumset of
such a set with itself has the same form.
The proof finds long progressions on which averaging preserves a
large part of the squared norm of a probability mass function.
We obtain explicit lower bounds by estimating dimension and entropy
loss together. At order two a translated lattice in a thin spherical
shell gives an upper bound of
$2\sqrt{2\log(3\sqrt3/4)\log N}-\tfrac14\log\log N+O(1)$
for the minimum logarithmic cost. We prove that this leading
coefficient is optimal for subsets of thin quadratic shells in
the stated range of dimensions and cardinalities.
We also compute the energy gain at high density when the
kernel has sublinear rank. A hemisphere construction attains
the thin-shell coefficient after projection and partitions the
image into collinear triples. We also bound the energy of sets
selected by layer-dependent additive queries of limited range.
For a single height per residue we transfer the energy to a finite
field and characterize strict improvement in a low-height model
by a finite progression test and an energy inequality.
We obtain a sharp square-root gain in the dimension for
nearly complete residue layers. A weighted estimate for additive
quadruples rules out a smaller leading coefficient for residue
selections that admit dense coordinate products cut by a bounded
number of linear equations chosen separately at each point.
A second bound permits arbitrary deletions inside quadratic
level sets above a relative density threshold. At exponential
accuracy the finite test reduces to lengths four and seven.
For fixed $0<t\le 1/2$ and $2\le k\le Y^{t^2/10000}$, the largest
size of a set of even integers in $[Y,2Y]$ satisfying the progression
condition and $R_k(A)\le Y^t$ is
$Y^t\exp(-\Theta_t(\sqrt{\log Y\log k}))$.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 11B30. Secondary 11B25, 11B13.}

\section{Introduction}\label{sec:intro}

A short arithmetic progression supports many additive coincidences.
How many coincidences can remain if a set is sparse on every progression,
including those with large common difference? We study this question for
both fixed and growing orders of summation.

For a finite nonempty $A\subset\Z$ and an integer $j\ge1$, put
\[
 E_j(A)=\#\{(x_1,\ldots,x_j,y_1,\ldots,y_j)\in A^{2j}:
                 x_1+\cdots+x_j=y_1+\cdots+y_j\},
 \qquad R_j(A)=\frac{|A|^{2j}}{E_j(A)} .
\]
All tuples are ordered and repetitions are allowed. Let $jA$ denote the
$j$-fold sumset and $\mu_A=\ind_A/|A|$. With counting measure on $\Z$,
\begin{equation}\label{eq:basic}
  R_j(A)=\|\mu_A^{*j}\|_2^{-2},\qquad
  |A|=R_1(A)\le R_j(A)\le R_{j+1}(A),\qquad R_j(A)\le |jA|.
\end{equation}
These follow from counting, Young's inequality and Cauchy--Schwarz,
respectively. In particular $R_j$ measures the effective size of the sumset.
All logarithms are natural unless a base is indicated. All orders of
sums and energies are positive integers.

An arithmetic progression of length $T$ is a set
$P=\{b+ih:i\in\Z,\ 0\le i<T\}$ with $b,h\in\Z$, $h>0$ and $T$ a positive integer.
Write $\calC_N$ for the family of $N$-element subsets of $\Z$ satisfying
\begin{equation}\label{eq:sparse}
              |A\cap P|\le \sqrt{2|P|}\qquad\text{for every progression } P.
\end{equation}
The factor $\sqrt2$ in front of $\sqrt{|P|}$ is forced by a two-point
progression as soon as $N\ge2$.

\subsection{Higher energy at fixed and growing orders}

\begin{theorem}[Higher additive energy]\label{thm:energy}
Uniformly for integers $2\le k\le N$, as $N\to\infty$,
\begin{equation}\label{eq:theoremB}
       \inf_{A\in\calC_N}\log\frac{R_k(A)}{N}
             \asymp \sqrt{\log N\log k}.
\end{equation}
For fixed $C_0>0$ and $b\ge0$, the lower bound holds pointwise for
every $N$-element $A$ with $|A\cap P|\le C_0(\log N)^b\sqrt{|P|}$
for all $P$, allowing dependence on $C_0,b$ as well.
\end{theorem}

The infimum is attained since $\calC_N$ is nonempty by the construction
below and $E_k(A)$ takes only finitely many integer values for given
$N,k$. Equivalently, the largest energy in $\calC_N$ has the form
$N^{2k-1}\exp(-\Theta(\sqrt{\log N\log k}))$.
The example for the upper bound in \eqref{eq:theoremB} can depend
on $k$. There is no restriction on its diameter.
For instance, at $k=2$ the theorem gives
\[
         \max_{A\in\calC_N} E_2(A)=N^3\exp(-\Theta(\sqrt{\log N})).
\]
For $k=2$, Sections~\ref{sec:lower} and~\ref{sec:shell} give
the following more precise bounds with $L=\log N$ and $a=\log(3\sqrt3/4)$.
\[
 \left(\sqrt{\frac{\log 2}{78}}-o(1)\right)\sqrt L
 \le \min_{A\in\calC_N}\log\frac{R_2(A)}N
 \le 2\sqrt{2aL}-\tfrac14\log L+O(1).
\]
The coefficients of $\sqrt L$ are approximately $0.09427$ and
$1.44672$. The second term in the upper estimate improves by
$\tfrac12\log L$ over the paraboloid construction in
Section~\ref{sec:parabola}. Theorem~\ref{thm:sharpball} gives
an explicit constant term for this upper bound. By Theorem~\ref{thm:barrier}, the
coefficient $2\sqrt{2a}$ is sharp within a family of quadratic shells,
even allowing collinear triples. For $\log\log N=o(\log k)$ and
$\log k=o(\log N)$, the corresponding bounds as multiples of
$\sqrt{L\log k}$ are $1-o(1)$ and $2+o(1)$.
We next prescribe the length of the ambient interval.

\subsection{An extremal problem in an interval}

Let $Y$ be a positive integer, $I_Y=[Y,2Y]\cap2\Z$ and $L=\log Y$.
Fix $0<t\le1/2$. For each $k\ge2$, let $\Men(Y,t,k)$ be the maximum size of
a nonempty $A\subseteq I_Y$ satisfying
\begin{equation}\label{eq:weak}
 R_k(A)\le Y^t,\qquad
 R_2(V)\le 2\sqrt{2T}\quad
 \text{whenever }\varnothing\ne V\subseteq A\cap P,\quad T=|P|.
\end{equation}
Here and below the progression $P$ is arbitrary. Let $\Msum(Y,t,k)$ be the
largest size under the stronger conditions
\eqref{eq:strong} below, imposed for every $1\le j\le k$.
\begin{equation}\label{eq:strong}
 |jA|\le Y^t,\qquad |jV|\le\sqrt T\quad
                \text{whenever } V\subseteq A\cap P,\quad |V|\ge3.
\end{equation}
For one or two points, $|jV|\le j+1$ and $|2V|\le3$.
Thus \eqref{eq:strong} implies \eqref{eq:weak}, by \eqref{eq:basic}.
It suffices to test \eqref{eq:strong} at order $k$ on $A$ and the full
intersections. Indeed, a translate of $jV$ lies in $k(A\cap P)$
whenever $V$ is nonempty, and similarly for $jA$.
This reduction need not work for the local energy test
(see Remark~\ref{rem:full}).

\begin{theorem}[Two-sided extremal bounds]\label{thm:two}
Fix $0<t\le1/2$. Put $\eta_t=t^2/10000$.
There are constants $0<c<C$ depending only on $t$ such that
for all sufficiently large $Y$ and all integers $2\le k\le Y^{\eta_t}$,
\begin{equation}\label{eq:two}
 Y^t e^{-C\sqrt{L\log k}}
 \ \le\ \Msum(Y,t,k)\ \le\ \Men(Y,t,k)\
 \le\ Y^t e^{-c\sqrt{L\log k}} .
\end{equation}
The upper bound holds even if the local inequality in \eqref{eq:weak}
is required only for nonempty full intersections $V=A\cap P$.
\end{theorem}

In particular, when $k=\lfloor2L\rfloor$, the logarithmic loss
$\log(Y^t/M)$ has order $\sqrt{L\log L}$ for either maximum $M$.
This compares the logarithmic losses, without bounding the ratio
of the two maxima by a constant. Throughout the range of \eqref{eq:two}, the pair of conditions
in the abstract also gives logarithmic loss of order $\sqrt{L\log k}$.
Indeed, \eqref{eq:strong} implies \eqref{eq:sparse}, and the proof of the upper
bound uses only a constant multiple of the right side of \eqref{eq:sparse}
together with the global bound on $R_k$.

The construction gives an explicit constant for the lower bound.

\begin{theorem}[Simultaneous construction]\label{thm:construction}
Fix $0<t\le1/2$ and put $\eta_t=t^2/10000$. For all sufficiently
large $Y$ and each $2\le k\le Y^{\eta_t}$, there exists
$A=A(Y,t,k)\subseteq I_Y$ satisfying \eqref{eq:strong} with
\begin{equation}\label{eq:construction}
          |A|\ge Y^t\exp\big(-25\sqrt{L\log k}\big).
\end{equation}
This one set works for all progressions, subsets and orders in
\eqref{eq:strong}, even for fixed $k$.
\end{theorem}

At $t=1/2$ we can use one local order.

\begin{corollary}[One local order]\label{cor:one}
Let $\Mloc(Y,k)$ denote the largest size of a nonempty
set $A\subseteq I_Y$ for which
\begin{equation}\label{eq:one}
       R_k(A\cap P)\le\sqrt2\,k\sqrt{|P|}
       \qquad\text{whenever }A\cap P\ne\varnothing .
\end{equation}
There is an absolute $\delta>0$ such that, uniformly for $2\le k\le Y^\delta$,
\[
          \log\frac{\sqrt Y}{\Mloc(Y,k)}\asymp\sqrt{L\log k}.
\]
The same bounds hold if the inequality
$R_j(V)\le\sqrt2\,j\sqrt{|P|}$ is imposed for every $1\le j\le k$ and
every nonempty $V\subseteq A\cap P$.
\end{corollary}

\subsection{Averaging along a progression}

Our main input for the energy bound is a statement about convolution
of an arbitrary probability mass function. It uses the change in $\|f\|_2^{-2}$
when $f$ is convolved with itself.

\begin{theorem}[Averaging on a progression]\label{thm:smooth}
Let $f$ be a finitely supported nonnegative function on $\Z$ with
$\sum_x f(x)=1$. Write
\[
 R=\|f\|_2^{-2},\qquad Q=\frac{\|f*f\|_2^{-2}}{R},\qquad q=\log(3Q).
\]
There are absolute constants $c,C>0$ such that for each integer
$1\le T\le R^{c/q}$ there are $\gg\sqrt R$ distinct positive integers
$h$ for which, simultaneously for $1\le l\le T$ and $i=1,2$,
\begin{equation}\label{eq:smooth}
 P_{h,l}=\{ah:a\in\Z,\ 0\le a<l\},\qquad
           \|f^{*i}*\mu_{P_{h,l}}\|_2^2\ge e^{-Cq}/R .
\end{equation}
\end{theorem}

For example, if $f=\mu_A$ and $|A+A|\le K|A|$, then $R=|A|$ and
$Q\le K$. Since $\|f*\mu_P\|_\infty\ge\|f*\mu_P\|_2^2$, some translate
of $-P$ meets $A$ in at least $T(3K)^{-C}$ points for every integer
$1\le T\le |A|^{c/\log(3K)}$. The same steps work at every shorter length,
with the translate allowed to vary.

\subsection{Sumsets and midpoints in the plane}

Freiman asked how small $|A+A|$ can be for $N$ lattice points in the
plane with no three collinear, as recorded by Croot and Lev
\cite[Problem~4.4]{CL}. Stanchescu \cite{Stanchescu} established a
lower bound in terms of the extremal function for three-term
progressions and an upper bound of the form $N\exp(O(\sqrt{\log N}))$.
Pach \cite[Theorem~2]{Pach} obtained this upper bound for the equivalent
midpoint count in the real plane, a question of Hurtado. See also
Sanders \cite[Problem~8.3]{SandersAP} for a quantitative lower-bound
question. We determine the order of the logarithm of the doubling
ratio. The argument uses the exclusion of collinear triples with
unequal spacings, a stronger hypothesis than the one in
\cite[Problem~4.3]{CL}.

\begin{corollary}[Planar sets in general position]\label{cor:plane}
Let $\mathcal P_N$ denote the $N$-point subsets of $\R^2$ with no three
collinear, or just those contained in $\Z^2$. Uniformly for $2\le k\le N$
and $0\le j\le k$, with $0A=\{0\}$,
\[
 \min_{A\in\mathcal P_N}\log\frac{R_k(A)}N
 \ \asymp\
 \min_{A\in\mathcal P_N}\log\frac{|jA-(k-j)A|}N
 \ \asymp\ \sqrt{\log N\log k}.
\]
In particular the minimum number of distinct midpoints determined by
pairs of different points is $N\exp(\Theta(\sqrt{\log N}))$.
\end{corollary}

\begin{proof}
The group generated by $A$ is finitely generated and torsion-free.
Choose a homomorphism to $\Z$ nonzero on every nonzero difference
of two $k$-sums and on all vectors
\[
 u(y-x)-v(z-x),\qquad x,y,z\in A\ \text{distinct},\quad
 1\le v<u\le N^2.
\]
These last vectors are nonzero by noncollinearity. In a basis of the
group we need only avoid finitely many proper hyperplanes, for
example by evaluating $(1,t,t^2,\ldots)$ at a suitable integer $t$.
The image has size $N$, preserves $E_k$, and meets each progression of
length at most $N^2$ in at most two points. Hence it belongs to
$\calC_N$. Apply Theorem~\ref{thm:energy}. For the signed sumset,
Cauchy--Schwarz gives $|jA-(k-j)A|\ge R_k(A)$ since moving the negative
terms across an equality gives exactly the same collision count.

Conversely take the $N$ sphere points used in the proof of
Theorem~\ref{thm:energy} in Section~\ref{sec:collision}. The signed
sumset has at most $(km)^d$ elements by counting coordinate ranges, with
$m,d$ as there. Project to $\Z^2$ by an integer matrix keeping all
triples noncollinear. Each required two-by-two determinant is a nonzero
polynomial in the entries, as the two source differences are independent.
The product is nonzero somewhere on the integer grid, by induction on
the number of variables. The projection cannot increase the signed
sumset. Finally, if $M(A)$ is the set of midpoints of distinct pairs,
$|A+A|=N+|M(A)|$ since $A\cap M(A)=\varnothing$.
\end{proof}

The midpoint lower bound also holds if one retains only a fixed
positive fraction of the pairs. More precisely, for $F$ a family of
unordered pairs of distinct points in $A$, the number of midpoints
they determine is at least $4|F|^2/E_2(A)$. This follows by
Cauchy--Schwarz applied to both orderings of the retained pairs.

\subsection{Background and strategy}

One precedent for relating additive energy to intersections with
progressions comes from the squares. Chang \cite{Chang} and Sanders
\cite[Theorem~11.7]{Sanders} use inverse theorems for sets of small
doubling to bound the fourth moment. See also Cilleruelo and Granville
\cite{CG} on the two problems for squares.

A second motivation comes from the exceptional set in Goldbach's problem.
Under the generalized Riemann hypothesis for Dirichlet $L$-functions,
Aquila \cite[Proposition~3]{Aquila} gives a local second-energy estimate
with logarithmic losses and a restriction on the product of stride and
length. See the discussion following that proposition for the related
convolution estimates of Karalis and Cleveland \cite{KC}.
Aquila \cite[Section~5]{Aquila} counts translates of a long progression
and constructs a digit set satisfying local second-energy bounds.
Wang \cite[Theorem~1.1(ii)]{Wang} states growing-order estimates for
certain sets with few representations. In our notation their upper
bounds for $R_k$ include factors of the form $(\log Y)^{O(1+k)}$ and
apply over a specified range of orders.

Here the question is extremal. How large can an abstract set be under
the indicated collision bounds? We impose the global bound without a
loss depending on $k$, and the local bound at every stride. The proofs
use no hypothesis about primes. In particular, the construction does
not produce Goldbach exceptions.

Inverse theorems for random walks give structure from slow convolution
growth. Relevant examples include Tao \cite[Theorem~1.12]{Tao} for
symmetric measures with a fixed polynomial growth exponent and
Koenig, Nguyen and Pan \cite[Theorem~1.15]{KNP} for symmetric walks
with a large atom. In the range $k=(\log N)^{O(1)}$, every atom of
$\mu_A^{*k}$ has mass at most $1/N$, below any fixed negative power
of $k$ as $N$ grows. Our estimate tracks the dependence on
$\log(R_k(A)/N)/\log k$, which can grow with $N$.

To prove Theorem~\ref{thm:smooth} we apply the
Balog--Szemer\'edi--Gowers theorem to a large spectrum.
Gao's fixed-penalty lift \cite[Sections~42.1--42.2]{Gao} preserves
a polynomial fraction of the resulting set. As in that argument, the weak
polynomial Freiman--Ruzsa theorem of Gowers, Green, Manners and Tao
\cite[Theorem~1.3]{GGMT} then bounds the dimension of a further piece.
We can afford a loss of $\exp(O(q^{3/2}))$ in its sumset growth, whereas
the fraction retained must be at least $\exp(-O(q))$. We use the growth
bound to find a frequency set $W$ that changes little under the selected
shifts. The squared Fourier transform of its indicator supplies a
distribution on steps. A single extra frequency ensures that a good
step lifts to a short integer step. Applying this argument to a suitable
convolution power of $\mu_A$ gives Theorem~\ref{thm:energy}.

For the construction, a large-base embedding of a discrete sphere
suffices if the diameter is unrestricted. In an interval we project the
sphere by a random linear functional modulo a prime. Three points on
the sphere give two independent differences. This excludes the rank-one
case in a lattice count, which would otherwise obstruct the sum over
common differences. We combine the bounds in Section~\ref{sec:comparison}.
In Section~\ref{sec:parabola}, a local limit for squared lengths yields
precise fixed-order estimates for a different construction.
Section~\ref{sec:lower} combines entropy minimization with a second
selection after lifting. One consequence is that a finite set in
$\Z^b$ of doubling at most $K$ has a subset of relative size at least
$K^{-24/\epsilon}$ in affine dimension at most
$(2+\epsilon)\log_2 K$ for $0<\epsilon\le1$.
Section~\ref{sec:shell} uses Gaussian and spherical tests to bound
the energy from below after deleting points on lines.
In Section~\ref{sec:obstruction}, the cube inequality of Shao and Sun
\cite{SS} and a Fourier restriction estimate give an upper bound
on energy for arbitrary subsets of a quadratic shell under a size
hypothesis. A separate argument with short progressions controls
the allowable thickness at high density.
Proposition~\ref{prop:fold} gives an example in which projection
increases energy by a factor $\exp((1+o(1))L/\log L)$ and
partitions the image into triples with gap ratio $1:3$. Its cost
still has leading coefficient $2\sqrt{2a_2}$ for $k=2$.
Section~\ref{sec:projectionnew} computes this gain for a
different regime of near-maximal shell size. It connects the
problem of selecting a sparse subset of a thick shell to
projection from an exact sphere. It also excludes an improvement
by selections based on squared length and a small amount of
additive data under the rank condition of Theorem~\ref{thm:filter}.
Section~\ref{sec:correlated} uses parity and strict concavity to
test all progressions in a hemisphere projection. Its example
attains the threshold for an improvement by volume. We then allow
additive queries to change with the squared length. The energy bound uses a common contraction of
all the points in a sum relation. The same section also treats
convex graphs and exponentially large prime moduli.
Section~\ref{sec:residue} gives an asymptotic formula for the
energy when each residue specifies one height. It uses this
formula to reduce the question of a smaller coefficient within
that model to a finite extremal problem. It also compares
independent choices on many spheres with a common residue rule.
Section~\ref{sec:layers} constructs nearly complete residue layers,
bounds the number of dense layers by a comparison along random
paths, and proves a weighted bound for products cut by linear
equations chosen separately at each point. The bound applies
to entire integer fibers with multiple heights at a residue.
A separate argument based on short orthogonal frames treats
dense parts of quadratic level sets. We reduce the finite
test to two lengths at subexponential cost, and construct
examples with exponential gain for larger modulus rates.
Appendix~\ref{sec:cover} records a covering corollary of Gao's lift.

\section{A low-rank lift and two lattice estimates}\label{sec:lift}

We need two choices of parameters in the lifting argument.
The first keeps a large subset and will be used in Section~\ref{sec:collision}.
The second gives a smaller asymptotic bound on the lattice point count and
is used in Appendix~\ref{sec:cover}. A lattice is a discrete subgroup
of full rank in its real span. Convex bodies are taken in their spans
and symmetric ones are centered at zero.

\begin{lemma}[Two forms of the lift]\label{lem:lift}
Let $U\subset\Z^b$ have $n\ge1$ points and $|U+U|\le Kn$. Put
$D=\log(3K)$ and $J=D\log(2D)$. There is a subset $S\subseteq U$,
a map $\ell$ on $S$ with values in a real vector space, and a linear
projection $\pi$ onto the original coordinates with $\pi\ell(x)=x$.
Write
\[
  B=\ell(S)-\ell(S),\quad
  \Lambda=\langle B\rangle_{\Z},\quad C=\conv B.
\]
For either row of the following table one can make the choices above
so that $\Lambda$ is a lattice in $\lspan B$, $\pi$ is injective on
$2C\cap\Lambda$, and
\begin{equation}\label{eq:lift}
 |S|\ge ne^{-O(P)},\qquad
 \rank\Lambda=O(D),\qquad |C\cap\Lambda|\le ne^{O(H_*)},
 \qquad
 \begin{array}{c|cc}
       & P&H_*\\ \hline
  {\rm (i)} &D&D^{3/2}\\
  {\rm (ii)}&J&J
 \end{array}
\end{equation}
All implied constants are absolute.
\end{lemma}

Both choices follow Gao. For integer sets, the fixed penalty, the
separate rank reduction and the resulting estimates in (i) occur in
\cite[Sections~42.1--42.2, equations (42.3)--(42.5)]{Gao}, with the
stronger exponent $7/5$ in place of $3/2$. Part (ii) is
\cite[Lemma~74.2 and its proof]{Gao}. We give the details in common
notation for subsets of $\Z^b$ to specify the losses used below.
Raghavan \cite[Section~2, Propositions 2.11 and 2.13]{Raghavan}
adapted the variational method of Gowers, Green, Manners and Tao
\cite{GGMT}. We follow Gao's argument, using the entropy deficit
functional and increment bound of Lewko \cite[Section~10, equation~(35)]{Lewko}.
Lewko also uses a constant penalty in the proof of his Lemma~11.
The dimension reduction in (i) is applied to the lifted set.

\begin{proof}
We may raise $K$ to a sufficiently large absolute constant.
This changes the asserted bounds by at most absolute factors in their
exponents and rank. Write $H$ for Shannon entropy in nats. For random
variables $X,Y$, write $jX$ for a sum of $j$ independent copies and set
\[
       d(X,Y)=H(X-Y)-\tfrac12 H(X)-\tfrac12 H(Y)
\]
using independent samples. This quantity is nonnegative by conditioning.
Among pairs of probability laws supported on $U$ choose a minimizer of
\[
       d(X,Y)+\lambda(2\log n-H(X)-H(Y)),
       \qquad
       \lambda=\begin{cases}
       1/1000 & \text{in (i)},\\
       1/(100\log D)& \text{in (ii)}.
       \end{cases}
\]
Such a pair exists by compactness. Let $d_j=d(jX,jY)$ and
$G_j=H(jX)+H(jY)-H(X)-H(Y)$. Comparison with the two uniform laws,
using $|U-U|\le |U+U|^2/n$, gives
\begin{equation}\label{eq:entropy1}
       d_1\le2\log K,\qquad \log n-H(X)\le 2\lambda^{-1}\log K.
\end{equation}
The difference-set bound follows by fixing a representation $u-v$
for each difference and injecting $(u-v,w)$ into $(u+w,v+w)$.

\smallskip\noindent\emph{Growth of the sums.}
Let $X_1,\ldots,X_j,Y_1,\ldots,Y_j$ be independent copies of the respective
laws, with sums $S_j,T_j$. For $j\ge2$ put $B_1=X_1-Y_1$ and
$B_2=\sum_{i=2}^j(X_i-Y_i)$. The chain rule gives
\[
 \begin{split}
 H(B_1)+H(B_2)
 &= H(S_j-T_j)+H(B_1\mid S_j-T_j)\\
 &\ge H(S_j-T_j)+H(B_1\mid S_j,T_j).
 \end{split}
\]
Conditioned on the two totals, the first summands are independent.
Let $\overline d$ be the mean distance of these two conditional laws.
Subtracting the marginal entropy terms and using
$H(X_1\mid S_j)=H(X)+H((j-1)X)-H(jX)$ and its analogue for $Y$, we get
$d_j+\overline d\le d_1+d_{j-1}$. The two conditional laws are
supported on $U$. Their mean total entropy is
$H(X)+H(Y)-(G_j-G_{j-1})$, so the penalty in the minimization
increases on average by $\lambda(G_j-G_{j-1})$. Thus
$\overline d\ge d_1-\lambda(G_j-G_{j-1})$. Summing in $j$ yields
$d_j\le d_1+\lambda G_j$.

For independent $V,W,Z$, data processing gives
\begin{equation}\label{eq:noise}
 H(V+W+Z)-H(V+Z)\le H(V+W)-H(V).
\end{equation}
Indeed these are the mutual informations of $W$ with $V+W+Z$ and
$V+W$, respectively. Starting from $-jY$ and adding two independent
copies of $jX$ gives
$H(2jX)\le H(2jX-jY)\le 2H(jX-jY)-H(jY)$.
Interchanging the roles of $X,Y$ gives
\[
 G_{2j}\le G_j+4d_j\le (1+4\lambda)G_j+4d_1.
\]
Iteration from $G_1=0$ gives
\[
 G_{2^s}\le (d_1/\lambda)((1+4\lambda)^s-1)=O(H_*)
                  \qquad(s\le\lceil16\log_2D\rceil).
\]
In (i), $16\log_2(1+4/1000)<1/2$, while in (ii) the factor
$(1+4\lambda)^s$ is bounded. In both cases $d_1/\lambda=O(P)$.
By monotonicity under independent addition,
\begin{equation}\label{eq:entropy-many}
                 H(jX)-H(X)=O(H_*)\qquad (1\le j\le D^{16}).
\end{equation}

\smallskip\noindent\emph{Short phases.}
Take $a=\lceil D^{12}\rceil$ and $m=\lceil D^2\rceil$. Let $\nu$ be
the law of $aX$. By \eqref{eq:noise} the successive entropy increments
are nonincreasing. Hence $a[H((a+1)X)-H(aX)]\le H((a+1)X)-H(X)$.
In particular
\[
 \E_{x\sim X} D_{\rm KL}\big(\nu(\,\cdot-x)\,\big\|\,\mathcal L((a+1)X)\big)
 =H((a+1)X)-H(aX)=O(H_*/a).
\]
The equality follows by expanding the relative entropies against the
mixture of the translates. Markov's and Pinsker's inequalities give a
set $S\subseteq U$ of $X$-mass $u\ge1/2$ on which the translates have
pairwise total variation distance $O(\sqrt{H_*/a})$. By \eqref{eq:entropy1}
and $H(X)\le\log2+u\log|S|+(1-u)\log n$, we get $|S|\ge ne^{-O(P)}$ since $\lambda^{-1}\log K=O(P)$.

Write $e(s)=\exp(2\pi i s)$ and
$\widehat\nu(\theta)=\sum_x\nu(x)e(\theta\cdot x)$ for $\theta\in\T^b$,
with $\T=\R/\Z$. Equip the torus with Haar probability measure and let
$\Gamma=\{\theta:|\widehat\nu(\theta)|\ge1/2\}$. For $x,y\in S$,
comparison of the two translated Fourier transforms gives
\begin{equation}\label{eq:phase}
     \|\theta\cdot(x-y)\|_{\T}\ll\sqrt{H_*/a}\le D^{-4}
              \qquad(\theta\in\Gamma),
\end{equation}
where the final bound, including the implied constant, holds for
large $D$. Here $\|s\|_{\T}$ is the distance to the nearest integer
and $|e(s)-1|\ge4\|s\|_{\T}$.

Let $V$ be uniform on $U$, independent of the sums, and put $Z=maX+V$.
Since $ma\le D^{16}$, \eqref{eq:noise} and \eqref{eq:entropy-many} give
\[
       H(Z)\le H(X+V)+H(maX)-H(X)\le\log n+O(H_*).
\]
Jensen's inequality followed by Parseval's identity gives
\[
 n^{-1}e^{-O(H_*)}
 \le \sum_z\Prob(Z=z)^2
 =\int_{\T^b}|\widehat\nu|^{2m}|\widehat\mu_U|^2
 \le |\Gamma|+4^{-m}/n.
\]
The last term is negligible, so $|\Gamma|\ge n^{-1}e^{-O(H_*)}$.

\smallskip\noindent\emph{The lift.}
Fix $x_0\in S$ and put
\[
 \ell(x)=\big(x,(\langle\theta\cdot(x-x_0)\rangle)_{\theta\in\Gamma}\big),
\]
where $\langle s\rangle$ denotes the representative in $[-1/2,1/2)$.
An extra coordinate of a difference is bounded in absolute value
first by $2D^{-4}<1/2$, and then by $D^{-4}$ by applying
\eqref{eq:phase} directly to the difference.
Each element of $\Lambda$ has first coordinates $z\in\Z^b$ and extra
coordinates congruent to $\theta\cdot z$ modulo one. The real span is
finite-dimensional, since $B$ is finite. In the sup norm any lattice
element of norm less than one has $z=0$ and then all its extra coordinates
are zero. This proves discreteness.

On the region in $\Lambda$ where every extra coordinate has absolute
value at most $1/8$, projection is injective. For every projected $z$
in this region,
\[
              \Re\int_\Gamma e(\theta\cdot z)\,d\theta\ge|\Gamma|/\sqrt2 .
\]
The sum of the squared moduli of these integrals over all
$z\in\Z^b$ is $|\Gamma|$ by Parseval, so there are at most
$2/|\Gamma|$ such points. The region
contains $2C\cap\Lambda$, establishing the size and injectivity assertions.

\smallskip\noindent\emph{The rank in (i).}
Put $E=\ell(S)-\ell(x_0)\subseteq C\cap\Lambda$. The set $E+E$ lies
in $2C\cap\Lambda$, so $\pi$ is injective on it. Consequently
\[
       |E+E|=|S+S|\le Kn\le e^{O(D)}|E|.
\]
In lattice coordinates $E$ is a finite subset of $\Z^{\rank\Lambda}$.
By the weak polynomial Freiman--Ruzsa theorem
\cite[Theorem~1.3]{GGMT}, some $E'\subseteq E$ of size
$e^{-O(D)}|E|$ or larger has affine dimension $O(D)$. Keep just
the corresponding points of $S$ and restrict $\ell$ to them.
Their new difference set lies in the old $B$ and spans a real space
of dimension $O(D)$. Its generated lattice is a subgroup of the old
lattice, and its convex hull is contained in the old $C$. Thus the
size and injectivity bounds persist. This proves (i).

\smallskip\noindent\emph{The rank in (ii).}
Suppose the rank is at least $r=\lceil C_1D\rceil$. Choose
$v_1,\ldots,v_r$ in $B$ independent modulo $2\Lambda$, which is possible
because $B$ generates $\Lambda$. For a power of two $q\in[D,2D)$ consider
\[
          \sum_{i=1}^r c_i v_i+q(\ell(x)-\ell(x_0)),
     \qquad 0\le c_i<q,\quad c_i\in\Z,\quad x\in S .
\]
These $q^r|S|$ points are distinct. In an equality reduce modulo
$2\Lambda$, cancel equal low bits and divide by two repeatedly. This
determines every $c_i$, and the original coordinates determine $x$.
All extra coordinates have absolute value at most $q(r+1)D^{-4}<1/8$.
Thus $q^r|S|\le 2/|\Gamma|$, contradicting $r\log q\ge C_1D\log D$
for sufficiently large fixed $C_1$ and then sufficiently large $D$.
\end{proof}

\begin{lemma}[Lattice point bounds]\label{lem:lattice}
Let $C$ be a symmetric convex body in an $r$-dimensional real space with
full lattice $\Lambda$. Then
\begin{equation}\label{eq:dilate}
                 |2C\cap\Lambda|\le5^r|C\cap\Lambda|.
\end{equation}
If $C\cap\Lambda$ spans the space and $r\ge1$, choose successively a
shortest lattice vector $v_i$ outside the span of the preceding ones,
in the norm with unit ball $C$. Their lengths satisfy
\begin{equation}\label{eq:minima}
 0<\lambda_1\le\cdots\le\lambda_r\le1,\qquad
                    |C\cap\Lambda|\le\prod_{i=1}^r(4/\lambda_i).
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{eq:dilate}, partition $2C\cap\Lambda$ modulo $5\Lambda$.
In each nonempty class subtract one of its points and divide by five.
This maps that class injectively into $(4/5)C\cap\Lambda$.

For \eqref{eq:minima} we use the divisibility argument in
Henk \cite[proof of Theorem~1.5]{Henk}. Put
$W_i=\lspan\{v_1,\ldots,v_i\}$, with $W_0=\{0\}$.
Take a lattice basis adapted to the flag $W_i$. Such a basis exists
because $\Lambda\cap W_{i-1}$ is saturated in $\Lambda\cap W_i$, so
the successive quotients are infinite cyclic. Let $b_i$ be the smallest
power of two strictly exceeding $2/\lambda_i$. If two distinct points
of $C\cap\Lambda$ agree in each basis coordinate modulo the corresponding
$b_i$, let $j$ be the last nonzero coordinate of their difference.
Dividing the difference by $b_j$ gives a lattice vector since $b_j$
divides $b_i$ for $i\le j$. It is outside $W_{j-1}$ and has length at
most $2/b_j<\lambda_j$, a contradiction. Counting residue vectors gives
the result, since $b_i\le4/\lambda_i$.
\end{proof}

\section{From a collision bound to a long progression}\label{sec:collision}

For a finite nonempty set $A\subset\Z$ let
\[
       \Delta(A)=\sup_P |A\cap P|/\sqrt{|P|}.
\]
The supremum includes singletons, so $\Delta(A)\ge1$.

\begin{proposition}\label{prop:trade}
For every sufficiently large $N$, every $N$-element set $A\subset\Z$
and every integer $2\le k\le N$,
\begin{equation}\label{eq:trade}
      \log\frac{R_k(A)}{N}+\log\Delta(A)
                 \gg \sqrt{\log N\log k},
\end{equation}
with an absolute implied constant.
\end{proposition}

\subsection{Slow growth of a part of the spectrum}

We record an immediate growth consequence of Gao's integer-set
argument \cite[Section~42]{Gao}, in the form of Lemma~\ref{lem:lift}(i).
We will apply it to integer representatives of frequencies.

\begin{lemma}\label{lem:growth}
Let $U\subset\Z$ be finite and nonempty, $|U+U|\le K|U|$ and
$D=\log(3K)$. There is a subset $U'\subseteq U$ with
$|U'|\ge e^{-O(D)}|U|$ such that for all integers $m\ge1$,
\begin{equation}\label{eq:growth}
       |mU'|\le |U'|\exp\big(O(D^{3/2}+D\log(2m))\big).
\end{equation}
\end{lemma}
\begin{proof}
Take $U'=S$ in the first alternative of Lemma~\ref{lem:lift}.
After anchoring at one point the lift lies in $C\cap\Lambda$.
Thus $mU'$ is contained in a translate of $\pi(mC\cap\Lambda)$.
In each nonempty residue class of $mC\cap\Lambda$ modulo
$(2m+1)\Lambda$, subtract a fixed member and divide by $2m+1$.
This injects the class into $C\cap\Lambda$.
There are at most $(2m+1)^{\rank\Lambda}$ classes. Inserting the bounds
from the lemma proves \eqref{eq:growth}. No injectivity on $mC$ is required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:smooth}]
We use $R,Q,q$ as in the statement. Young's inequality gives $Q\ge1$.
We may assume $\log T\ge q$ and $T$ larger than an absolute constant.
In the omitted cases, the terms with equal progression indices alone
give $\|f^{*i}*\mu_{P_{h,l}}\|_2^2\ge 1/(TQR)$ for every $h>0$,
$l\le T$ and $i=1,2$. This suffices on enlarging the absolute constant.

Translate the support of $f$ into $[0,M]$ and take an integer
$p>8(M+T+1)$. We work temporarily on $G=\Z/p\Z$ with
$\chi_\gamma(x)=\exp(2\pi i\gamma x/p)$ and
$\widehat f(\gamma)=\sum_{x\in G} f(x)\chi_\gamma(x)$.
Reduction preserves the squared norms of $f$ and $f*f$.
In particular
\[
    \sum_{\gamma\in G}|\widehat f(\gamma)|^2=p/R,\qquad
    \sum_{\gamma\in G}|\widehat f(\gamma)|^4=p/(QR).
\]
Put $\eta=(2Q)^{-1/2}$ and
$B=\{\gamma:|\widehat f(\gamma)|\ge\eta\}$.
The contribution to the fourth moment outside $B$ is at most
$\eta^2p/R$. Using $|\widehat f|\le1$ for the lower bound and the
second moment for the upper bound gives
\begin{equation}\label{eq:spectrum}
             p/(2QR)\le |B|\le 2Qp/R .
\end{equation}

We use the fourth-moment case of Shkredov's spectral energy argument
in the form of Bloom \cite[Lemma~4.1]{Bloom}. Choose complex numbers $c_\gamma$ of modulus one so that
$c_\gamma\widehat f(\gamma)=|\widehat f(\gamma)|$ on $B$ and put
$F(x)=\sum_{\gamma\in B} c_\gamma\chi_\gamma(x)$.
Write $E_G(B)$ for the number of ordered quadruples in $B$ with equal
pair sums in $G$. Expanding the fourth moment and taking absolute
values gives $\sum_x|F(x)|^4\le p E_G(B)$. With counting measure,
$\|f\|_{4/3}\le\|f\|_1^{1/2}\|f\|_2^{1/2}=R^{-1/4}$.
H\"older's inequality now yields
\[
   \eta|B|\le\left|\sum_x f(x)F(x)\right|
              \le R^{-1/4}(p E_G(B))^{1/4},\qquad
   E_G(B)\ge |B|^3/(8Q^3).
\]
Here the last step uses the lower bound in \eqref{eq:spectrum}.

Take representatives $\widetilde B\subseteq\{0,\ldots,p-1\}$.
Each residue of a pair sum has at most two integer representatives,
so Cauchy--Schwarz gives $E_2(\widetilde B)\ge E_G(B)/2$.
Apply the Balog--Szemer\'edi--Gowers theorem of
Reiher and Schoen \cite[Theorem~1.2]{RS} with parameter $16Q^3$
and $\varepsilon=1/4$. It gives $U\subseteq\widetilde B$ with
$|U|\ge e^{-O(q)}|B|$ and $|U-U|\le e^{O(q)}|U|$.
The Pl\"unnecke--Ruzsa inequality \cite[Theorem~1.2]{Petridis}
with base set $-U$ and summand $U$ gives
$|U+U|\le |U-U|^2/|U|$. Apply Lemma~\ref{lem:growth} to $U$ and
reduce $U'$ modulo $p$ to obtain $B'\subseteq B$.
Since distinct representatives stay distinct and reduction can only
decrease sumset sizes,
\begin{equation}\label{eq:spectral-growth}
 |B'|\ge e^{-O(q)}|B|,\qquad
 \frac{|mB'|}{|B'|}\le\exp\big(O(q^{3/2}+q\log(2m))\big)
                 \quad(m\ge1).
\end{equation}

\smallskip\noindent\emph{Finding a small nonzero integer step.}
From now on all frequency sumsets are formed in $G$, without multiplicity.
Include both the zero and the unit frequency by putting
$D_0=B'\cup\{0,1\}$. The first makes the iterated sumsets nested.
The second will keep the step small when lifted to the integers.
For $m=T^4$ we have
\[
 |mD_0|\le(m+1)^2|mB'|.
\]
Indeed, fix the number of summands from $B'$ and the number of unit
summands. Each remaining sumset has size at most $|mB'|$ by translation,
including the singleton for zero summands from $B'$.
By \eqref{eq:spectral-growth} and $\log T\ge q$,
\begin{equation}\label{eq:two-costs}
 \log\frac{|mD_0|}{|D_0|}\ll q\log T,\qquad
 \frac{|mD_0|}{p}\le R^{-1}\exp(C_1q\log T).
\end{equation}
The second estimate uses the upper bound in \eqref{eq:spectrum}.
In particular, the dependence on the arbitrary modulus has disappeared.
Take the constant $c$ in the statement small enough that $C_1c\le1/2$
and $c\le1$. Since $T\le R^{c/q}$, the last bound is at most
$R^{-1/2}\le1/2$ in the range under consideration.

Telescope the logarithms of the successive cardinality ratios in
\eqref{eq:two-costs}. There is $1\le i<m$ such that $W=iD_0$ satisfies
\begin{equation}\label{eq:nearly}
     |W+D_0|=(1+\varepsilon)|W|,\qquad
     0\le\varepsilon\ll q\log T/T^4 .
\end{equation}
Indeed, one logarithmic increment is at most $O(q\log T/(m-1))=o(1)$,
uniformly since $q\le\log T$. Define a probability law on $G$ by
\[
          \rho(h)=\frac{1}{p|W|}
                    \left|\sum_{\xi\in W}\chi_\xi(h)\right|^2 .
\]
The triangle inequality gives $\rho(h)\le\rho(0)=|W|/p\le R^{-1/2}$.
Orthogonality gives the normalization and, for each $\gamma\in D_0$,
\begin{equation}\label{eq:rho}
 \E_{h\sim\rho}|1-\chi_\gamma(h)|^2
  =2\left(1-\frac{|W\cap(W+\gamma)|}{|W|}\right)\le2\varepsilon ,
\end{equation}
since $W$ and $W+\gamma$ both lie in $W+D_0$.
Average the sum of the error for $\gamma=1$ and the mean error on $B'$.
By Markov's inequality a set of $\rho$-mass at least $1/2$ satisfies
\[
   |1-\chi_1(h)|^2+
       |B'|^{-1}\sum_{\gamma\in B'}|1-\chi_\gamma(h)|^2
                 \le8\varepsilon .
\]
Here $R$ is large since $T$ is large. Removing zero and identifying
opposite signs leaves $\gg\sqrt R$ choices by the atom bound. For
each, choose the positive representative $h\le p/2$ by symmetry.
Since $|1-\chi_1(h)|\ge4|h|/p$ and
$T^2\varepsilon\ll(\log T)^2/T^2=o(1)$, we have $0<|h|\le p/(10T)$.
For at least half of $B'$ we have $|1-\chi_\gamma(h)|\le4\sqrt\varepsilon$.
For $1\le l\le T$ put $P=P_{h,l}$. For each such $\gamma$,
\[
      |1-\widehat\mu_P(\gamma)|
        \le l^{-1}\sum_{a=0}^{l-1}a|1-\chi_\gamma(h)|
        \le2T\sqrt\varepsilon\le1/2 .
\]
For $i=1,2$, the support of $f^{*i}*\mu_P$ has diameter at most
$2M+(T-1)h<p$, so its squared norm is the same on the integers and
on $G$. By Parseval, \eqref{eq:spectrum} and \eqref{eq:spectral-growth},
\[
      \|f^{*i}*\mu_P\|_2^2
        =\frac1p\sum_\gamma|\widehat f(\gamma)|^{2i}
                              |\widehat\mu_P(\gamma)|^2
        \ge \frac{\eta^4 |B'|}{8p}\ge \frac{e^{-O(q)}}{R}.
\]
This proves the theorem.
\end{proof}

\subsection{Returning to the original set}

\begin{proof}[Proof of Proposition~\ref{prop:trade}]
Set
\[
  L=\log N,\quad h=\log k,\quad D=\log(R_k(A)/N),\quad
  Z=D+\log\Delta(A).
\]
Let $s=\lfloor\log_2 k\rfloor$. Multiplying $R_{2j}(A)/R_j(A)$
over $j=2^i$, $0\le i<s$, gives $R_{2^s}(A)/N\le e^D$.
Choose one such $j$ with $R_{2j}(A)/R_j(A)\le e^{D/s}$.
For $f=\mu_A^{*j}$ the parameters of Theorem~\ref{thm:smooth} are
\[
 R=R_j(A)\in[N,Ne^D],\quad Q=R_{2j}(A)/R_j(A),\quad
 q=\log(3Q)\ll1+D/h .
\]
Apply that theorem with $T=\lfloor R^{c/q}\rfloor$. For the resulting
progression $P$, convolution with a probability law contracts the
supremum norm, so
\begin{equation}\label{eq:transfer}
 \frac{e^{-O(q)}}{R}
 \le\|f*\mu_P\|_2^2\le\|f*\mu_P\|_\infty
 \le\|\mu_A*\mu_P\|_\infty
 \le\frac{\Delta(A)}{N\sqrt T}.
\end{equation}
The last inequality counts $A\cap(x-P)$ for a fixed $x$.
For $k=2$ we have $j=1$ and $R=N$, so the same calculation
applies without a preliminary choice of scale.

Since $\log T\ge cL/q-\log2$, taking logarithms gives
\begin{equation}\label{eq:master}
   L\ll q(Z+q)\ll (1+Z/h)(1+Z).
\end{equation}
We used $h\ge\log2$ and $D\le Z$. In particular, for $k=2$
this reads $\log N\ll(1+\log(R_2(A)/N)+\log\Delta(A))^2$.
If $Z\le h$ then $Z\gg L$ for sufficiently large $L$, which suffices
as $h\le L$. If $Z>h$ then $L\ll Z^2/h$. This proves \eqref{eq:trade}.
\end{proof}

\subsection{A matching set without a diameter restriction}

We use the sphere construction of Behrend \cite{Behrend}.
Its use for other linear equations goes back to Ruzsa \cite{Ruzsa}.
For exclusion of triples with bounded coefficients see also
Jin and Xu \cite[Lemma~4.9]{JX} and the short-progression argument in
\cite[Theorem~III.3.1(b),(c)]{Short}.

\begin{proof}[Proof of Theorem~\ref{thm:energy}]
Put $h=\log k$ and $L=\log N$. In \eqref{eq:trade}, the allowed
$\log\Delta(A)$ is $O_{C_0,b}(1+\log L)=o(\sqrt{Lh})$
uniformly for $h\ge\log2$. This proves the lower bound.

For the reverse inequality the construction works for all $2\le k\le N$.
Put
\[
 d=3+\lceil\sqrt{L/h}\rceil,\qquad
 m=\lceil(dN)^{1/(d-2)}\rceil,\qquad H_0=(km)^d .
\]
The vectors in $\{0,\ldots,m-1\}^d$ lie on at most $dm^2$ spheres
centered at zero, by their squared norms. One sphere thus contains at
least $m^{d-2}/d\ge N$ vectors. Choose $N$ of them and encode them
as integers by $x\mapsto\sum_{i=0}^{d-1}x_i b^i$ with an integer
$b>2mH_0^2$. Denote the resulting set by $A$. Counting possible
coordinate sums gives $R_k(A)\le|kA|\le H_0$, and
\[
 \log(H_0/N)\le dh+\frac{2L}{d-2}+O(d+\log d)=O(\sqrt{Lh}).
\]

Indeed $\log m\le (L+\log d)/(d-2)+\log2$ and
$\sqrt{L/h}\le d-2\le d\le 5\sqrt{L/h}$. Here $h\ge\log 2$.

If a progression of length $T\le H_0^2$ contained three distinct
encoded points $x,y,z$ at indices $a_1<a_2<a_3$, then
\[
          (a_3-a_1)(y-x)=(a_2-a_1)(z-x).
\]
After subtraction each signed digit coefficient has absolute value
less than $2mT<b$. Repeated reduction modulo $b$ and division by $b$
make all coefficients zero. The original vectors would then be three
collinear points on a sphere. For $T\le H_0^2$ we therefore have at
most two hits, and at most one when $T=1$. For $T>H_0^2$ we have
$|A|\le H_0<\sqrt T$. This proves \eqref{eq:sparse} and the theorem.
In fact if $V\subseteq A\cap P$ has at least three points then
$T>H_0^2$, so $|jV|\le|kA|\le H_0<\sqrt T$ for every $1\le j\le k$.
\end{proof}

\section{A projection into a bounded interval}\label{sec:projection}

We prove Theorem~\ref{thm:construction}. The large base in the preceding
argument separates all short relations, at a high cost in diameter.
Here the aim is to allow relations, but to bound the number of sums
that can arise along any single progression.

\subsection{Parameters and the initial projection}

Let $L=\log Y$ and assume $L\ge64$. We use a real parameter $w$
in the range
\begin{equation}\label{eq:regime}
           \log k\le w\le t^2L/10000 .
\end{equation}
For Theorem~\ref{thm:construction} we take $w=\log k$.
Allowing larger $w$ will help explain the rank argument.
Set
\begin{equation}\label{eq:params}
 d=\lfloor\sqrt{L/w}\rfloor,\qquad
 m=\left\lfloor Y^{t/d}k^{-1}e^{-20w}\right\rfloor,\qquad M=km .
\end{equation}
Near the upper end of the range of $k$, the dimension need not tend
to infinity. For fixed $k$, the parameter $w=\log k$ stays bounded.
The estimates below hold in both cases.

Put $x=\sqrt{L/w}\ge100/t\ge200$. Then $d\ge(199/200)x$,
and $tL/d\ge t\sqrt{Lw}\ge100w$. The number being rounded down
in the definition of $m$ is at least $e^{79w}>2$. Consequently
$\log m\ge tL/d-21w-\log2$ and
\begin{equation}\label{eq:slack}
 d\ge200,\qquad 0.99L\le d^2w\le L,\qquad
 M^d\le Y^t e^{-20dw}\le\sqrt Y e^{-20dw}.
\end{equation}
Two useful bounds are $\log(d+1)\le dw/4$ and $\log(2L)\le dw$.
For the first, $\log(d+1)/d$ is decreasing and
$\log(201)/200<(\log2)/4$.
For the second, $L<(d+1)^2w$ gives
$\log(2L)<\log2+2\log(d+1)+\log w\le2w+dw/2$.

Let $\Sigma$ be a largest sphere layer of $\{0,\ldots,m-1\}^d$,
that is, a largest set of vectors of the same Euclidean norm.
Counting squared norms gives
\begin{align}
 \log|\Sigma|&\ge (d-2)\log m-\log d \notag\\
 &\ge tL-2tL/d-21dw-d\log2-\log d
       \ge tL-25\sqrt{Lw}. \label{eq:sphere}
\end{align}
Indeed $2tL/d\le(200/199)\sqrt{Lw}$, $dw\le\sqrt{Lw}$ and
$d\log2+\log d\le2dw$. The final lower bound is at least $3tL/4$.

Apply Bertrand's postulate to $\lfloor Y/4\rfloor$ to take a prime
$Y/4\le p\le Y/2$.
Choose $a$ uniformly in $\F_p^d$. Map $x\in\Sigma$ to the representative
of $a\cdot x\bmod p$ in $\{0,\ldots,p-1\}$, and let $A_0$ be the image.
Consider the event
\[
 \mathcal H=\{\text{there exists }0\ne u\in[-M,M]^d\cap\Z^d
                          \text{ with }a\cdot u=0\bmod p\}.
\]
Since $M\le M^d\le\sqrt Y<p$, each such $u$ is nonzero modulo $p$.
Each equation has probability $1/p$, so
\begin{equation}\label{eq:nokernel}
 \Prob(\mathcal H)\le(2M+1)^d/p
       \le4Y^{-1/2}e^{-18dw}.
\end{equation}
Off $\mathcal H$ the map is injective on the entire original box.
Moreover, for every $j\le k$ the vector sums have at most $(jm)^d$
possible values. An integer sum of $j$ representatives lies in
$[0,j(p-1)]$, which has at most $j$ representatives of each residue.
Using $\log j\le w$ we obtain
\begin{equation}\label{eq:integer}
             |jA_0|\le jM^d\le Y^t.
\end{equation}

\subsection{Encoding progression intersections}

Fix a progression $P$ of length $T$ and a set $V\subseteq A_0\cap P$
of size at least three. For $T>k^2M^{2d}$, \eqref{eq:integer} already gives
$|jV|<\sqrt T$. For the remaining lengths put
$U=2^{\lceil\log_2 T\rceil}$, so $T\le U<2T$.
For every such $U$,
\begin{equation}\label{eq:U}
 U\le2k^2M^{2d},\qquad kU\le2k^3Y e^{-40dw}\le Ye^{-39dw}<p .
\end{equation}
Here $2t\le1$ and $\log(2k^3)\le4w\le dw$.
Let $h$ be the common difference of $P$ reduced modulo $p$.
If $h=0$ the progression contains at most one point of $[0,p-1]$.
For $h\ne0$ define
\[
 Q_U=[-M,M]^d\times[-kU,kU],\qquad
 \Lambda_h=\{(u,s)\in\Z^d\times\Z:a\cdot u=hs\bmod p\}.
\]
Write $r$ for the dimension of the real span of $Q_U\cap\Lambda_h$.

\begin{lemma}\label{lem:encode}
Off $\mathcal H$, whenever $|V|\ge3$ as above, we have $r\ge2$ and
$|jV|\le|Q_U\cap\Lambda_h|$ for every $1\le j\le k$.
\end{lemma}

\begin{proof}
Associate to each point of $V$ its preimage on $\Sigma$ and its index
in $P$, numbering the terms from zero. Taking differences from the
first of three points gives two vectors in $Q_U\cap\Lambda_h$.
Their first $d$ coordinates are linearly independent because a line meets
a sphere in at most two points.

For each integer in $jV$, fix one representation as a sum of $j$ elements
of $V$. Record the sum of their preimages and the sum of their indices.
Subtract one fixed record from every record. Each difference belongs to
$\Lambda_h$ since the initial term of the progression cancels.
The coordinate bounds $j(m-1)\le M$ and $j(T-1)\le kU$ place it in $Q_U$.
If $P$ starts at $b$ and has integer step $H$, a sum with index
sum $s$ equals $jb+Hs$. Thus distinct integer sums have distinct
index sums, even if their residues coincide. Subtracting the same
record preserves this distinction.
\end{proof}

The lattice depends only on $a$ and $h$, and the box depends only on $U$.
There is no union bound over subsets, initial terms or representations.

\subsection{A simultaneous lattice point bound}

\begin{lemma}\label{lem:random}
Under \eqref{eq:regime}, outside an event of probability at most
\begin{equation}\label{eq:failure}
   4Y^{-1/2}e^{-18dw}+2Ld\big(e^{-24dw}+Y^{-3}\big),
\end{equation}
$\mathcal H$ does not occur and, for every
power of two $1\le U\le2k^2M^{2d}$ and every $h\in\F_p^\times$,
\begin{equation}\label{eq:ranktest}
  \dim\lspan(Q_U\cap\Lambda_h)\ge2
          \quad\Longrightarrow\quad |Q_U\cap\Lambda_h|\le\sqrt{U/2}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $U$ and $2\le r\le d+1$. We bound the probability of the intersection
of $\mathcal H^c$ with the event that \eqref{eq:ranktest} fails at rank
$r$ for some $h\ne0$. Throughout the count $a$ has its original uniform law.

\smallskip\noindent\emph{Extracting a small independent family.}
On that event let $W=\lspan(Q_U\cap\Lambda_h)$. Apply
\eqref{eq:minima} in $W$ with body $Q_U\cap W$ and lattice
$\Lambda_h\cap W$. This is a full lattice in $W$ because the intersection
contains $r$ independent lattice points. Put $b_i=2^{\lceil\log_2\lambda_i\rceil}$ for the $r$ successive
minima in this span. Thus $\lambda_i\le b_i<2\lambda_i$ and $b_i\le1$.
There are $r$ real-linearly
independent rows $(u_i,s_i)$ satisfying
\begin{equation}\label{eq:row}
 \|u_i\|_\infty\le Mb_i,\qquad |s_i|\le kUb_i,\qquad
          \prod_{i=1}^r b_i\le\frac{2\cdot8^r}{\sqrt U}.
\end{equation}
Indeed the product before rounding is at most
$4^r/|Q_U\cap\Lambda_h|$, and rounding increases it by at most $2^r$.
Every nonzero row has $s_i\ne0$ by exclusion of $\mathcal H$.
It has $u_i\ne0$ since $h\ne0$ and $kU<p$. In particular both
$Mb_i$ and $kUb_i$ are at least one.

\smallskip\noindent\emph{How many independent equations survive?}
Fix real-linearly independent integer rows satisfying \eqref{eq:row}.
Let $D_0$ be the matrix with rows $u_i$ and $s$ the column with
entries $s_i$. For fixed $h\ne0$ the equations on $a$ are $D_0a=hs$
over $\F_p$. Put $\delta_r=0$ for $r=2,3$ and $\delta_r=1$ for
$r\ge4$. We claim that
\begin{equation}\label{eq:fixedrows}
             \Prob(D_0a=hs)\le p^{-r+\delta_r}.
\end{equation}

For $r=2,3$ every $r$-rowed square minor of $[D_0\mid s]$ has
absolute value at most
\begin{equation}\label{eq:minor}
 r!M^d kU\prod_i b_i \le 2r!8^r kM^d\sqrt U
                      \le Ye^{-17dw}<p .
\end{equation}
Indeed, omitting the last column costs $M^r$ with $r\le d$, and
using it costs $M^{r-1}kU$ with $r-1\le d$, before the row factors
and the factorial. Now $2r!8^r k\le2^{13}k\le e^{14w}\le e^{3dw}$.
Use \eqref{eq:slack} and $U\le Y$ to conclude.
Some minor is nonzero over $\Z$, hence also modulo $p$.
Multiplying the last column by $h$ preserves that rank.
If $D_0$ has rank less than $r$ modulo $p$, the augmented matrix
has strictly larger rank, so the system is inconsistent.
Otherwise it has exactly $p^{d-r}$ solutions.

For $4\le r\le d+1$, discard the last column over $\R$.
The remaining matrix $D_0$ has rank at least $r-1$.
Choose a nonzero $(r-1)$-rowed square minor of $D_0$.
Its absolute value is at most
\[
      (r-1)!\,M^{r-1}\le d!M^d
               \le e^{d^2w/4}\sqrt Y\le Y^{3/4}<p ,
\]
since $\log d\le dw/4$. Thus $D_0$ has rank at least $r-1$ modulo
$p$. This proves \eqref{eq:fixedrows}, including the case $r=d+1$.
The argument for the larger ranks avoids having to absorb $d!$
in $e^{O(dw)}$ when $w$ is bounded.

\smallskip\noindent\emph{Counting the witnesses.}
The rows may depend on $a$. We take a union over possible tuples,
bounding each event by the probability of its equations under the
original uniform law. We discard $\mathcal H^c$ only after restricting
the list to scales with $Mb_i,kUb_i\ge1$.

There are at most $1+\log_2 M\le2L$ choices per scale since
$1/M\le b_i\le1$. Each row has at most $(3Mb_i)^d(3kUb_i)$
choices. This overcounts the independent tuples, and we apply
\eqref{eq:fixedrows} only to independent ones.
For fixed $U,r$, summing over the scale tuples and fewer than $p$
nonzero differences gives a probability bound of
\begin{align}
 &(2L)^r\big((3M)^d3kU\big)^r
       \left(\frac{2\cdot8^r}{\sqrt U}\right)^{d+1}p^{1-r+\delta_r}
       \notag\\[-2pt]
 &\hspace{28mm}\le
 e^{-12drw}Y^{1+\delta_r-r/2}U^{\,r-(d+1)/2}. \label{eq:prob}
\end{align}
The power $d+1$ on the product of the scales accounts for the $d$
coordinates of $u_i$ and the one index coordinate $s_i$.
Insert $M^d\le\sqrt Y e^{-20dw}$ and $p\ge Y/4$.
Besides $e^{-20drw}$ and the indicated powers of $Y,U$, the logarithm
of the remaining factor is bounded by
\[
 \begin{split}
 &r\big(\log(2L)+\log k\big)+(d+1)r\log 3
        +(d+1)(1+3r)\log2+(r-1)\log4\\
 &\qquad\le drw+3rw+\tfrac{11}{2}(d+1)rw\le 8drw .
 \end{split}
\]
Here $\log(2L)\le dw$, $\log3\le2w$, and $1+3r\le7r/2$.

For $2\le r\le(d+1)/2$ both powers of $Y,U$ in \eqref{eq:prob}
are nonpositive, so the bound is at most $e^{-24dw}$.
This is where we need $\delta_r=0$ for $r=2,3$.
For $r>(d+1)/2$, use $U\le Y$, $r\le d+1$ and $d^2w\ge0.99L$
to obtain
\[
    e^{-12drw}Y^{2+(r-d-1)/2}
        \le Y^2 e^{-6d^2w}\le Y^{-3}.
\]
There are at most $1+\log_2 Y\le2L$ dyadic scales and at most $d$
ranks. Adding \eqref{eq:nokernel} proves \eqref{eq:failure}.
This bound is less than one and tends uniformly to zero. Indeed,
$d\le2\sqrt L$, $e^{-24dw}\le(2L)^{-24}$, and $Y\ge2L$ give
an upper bound of $4e^{-L/2}+2^{-22}L^{-45/2}+\tfrac12L^{-3/2}<10^{-3}$
for $L\ge64$.
\end{proof}

\begin{remark}[An alternative with more slack]\label{rem:old}
For $2\le k\le Y^{t^2/20000}$ one can instead take $w=\log(kL)$
for sufficiently large $Y$. Indeed $\log L\le t^2L/20000$ eventually,
so \eqref{eq:regime} holds on this smaller range.
Now $\log(d+1)\le w$ and
$w\ge\log8$. For every $r\le d+1$ we have
$\log(2r!8^rk)\le(2r+2)w\le3dw$.
Thus \eqref{eq:minor} works for all ranks and we can take $\delta_r=0$
throughout. In this argument a failure of \eqref{eq:ranktest} at rank
$d+1$ off $\mathcal H$ is impossible. The loss in \eqref{eq:sphere}
then involves $\sqrt{L\log(kL)}$, which is larger for fixed $k$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:construction}]
Take $w=\log k$ in \eqref{eq:regime}, which is permitted since
$k\le Y^{t^2/10000}$.
Choose $a$ as in Lemma~\ref{lem:random}. For each progression in the
range of \eqref{eq:U}, Lemma~\ref{lem:encode} and $U<2T$ give
$|jV|\le\sqrt{U/2}<\sqrt T$ whenever $|V|\ge3$. The larger lengths have
already been covered by \eqref{eq:integer}. Finally set
\[
                     A=2\cdot A_0+2\lceil Y/2\rceil ,
\]
where the dot denotes dilation, so each element has the form
$2x+2\lceil Y/2\rceil$ with $x\in A_0$. This set lies in $I_Y$ since
$Y+1+2(p-1)\le2Y$. The preimage of a progression under this affine
map, if nonempty, is a progression of at most the same length. An even
step retains all indices when there is a hit, and an odd step retains
one parity class of indices. For each order the sumset is dilated by
two and translated, so its cardinality is preserved. The claimed size follows from \eqref{eq:sphere}
and injectivity on $\Sigma$.
\end{proof}

\section{The extremal bounds}\label{sec:comparison}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
The lower bound in \eqref{eq:two} follows directly from
\eqref{eq:construction} with $C=25$. The middle inequality follows from
\eqref{eq:basic} and the one- and two-point cases of \eqref{eq:weak}.

For the upper bound suppose that $A$ satisfies the global condition
and the full-intersection tests in \eqref{eq:weak}. Then
$|A\cap P|\le R_2(A\cap P)\le 2\sqrt{2|P|}$ for each nonempty
intersection, so $\Delta(A)\le2\sqrt2$. Put $N=|A|$. If $N<Y^{t/2}$,
then $\log(Y^t/N)\ge tL/2\gg_t\sqrt{L\log k}$.
Otherwise $tL/2\le\log N\le L$ and $2\le k\le N$,
since $\eta_t<t/2$. Theorem~\ref{thm:energy}, with $C_0=2\sqrt{2}$ and $b=0$, gives
\[
   \log(Y^t/N)\ \ge\ \log(R_k(A)/N)
            \ \gg\ \sqrt{\log N\log k}
            \ \gg_t\ \sqrt{L\log k}.
\]
This proof uses only the bound on $\Delta(A)$ and the global inequality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:one}]
We choose $0<\delta\le1/40000$ below.
Use Theorem~\ref{thm:construction} with $t=1/2$.
For $|V|\ge3$ we have $R_j(V)\le |jV|\le\sqrt T$.
If $|V|=2$ then $T\ge2$ and $|jV|=j+1\le\sqrt2\,j\sqrt T$.
Singletons also satisfy the inequality. This proves the required
existence statement even with all the local tests.

Conversely, \eqref{eq:one} and \eqref{eq:basic} give
$\Delta(A)\le\sqrt2\,k$. Taking $P=I_Y$ also gives
$R_k(A)\le k\sqrt{Y+2}$. As before we may suppose $N=|A|\ge Y^{1/4}$.
For smaller $N$ the logarithmic loss is at least $L/4$.
Since $k\le Y^\delta\le N$ in the remaining case, Proposition~\ref{prop:trade}
gives, with an absolute $c_0>0$,
\[
 \begin{split}
 \log(\sqrt Y/N)
     &\ge \log(R_k(A)/N)+\log\Delta(A)-2\log k-O(1)\\
     &\ge c_0\sqrt{L\log k}-2\log k-O(1).
 \end{split}
\]
Choosing $\delta$ so that $2\sqrt\delta\le c_0/2$ proves the result.
\end{proof}

\begin{remark}[The endpoint and the local assumptions]\label{rem:scope}
The upper limit $t=1/2$ has a simple explanation. Applying the local
second-energy test to $I_Y$ gives $|A|\le2\sqrt{Y+2}$.
For fixed $t>1/2$ this excludes sizes $Y^{t-o(1)}$.

With the constants as stated, \eqref{eq:sparse} and the local test
in \eqref{eq:weak} do not imply one another.
For instance, $V=\{0,1,4,9\}$ satisfies \eqref{eq:sparse}.
The shortest progressions containing its four triples have lengths
$5,10,10,9$, and the shortest containing $V$ has length $10$.
All six positive differences are distinct, so $E_2(V)=28$.
Consequently $R_2(V)=256/28>2\sqrt{20}$.
In the other direction, the set $\{0,1,2\}$ violates \eqref{eq:sparse}
at $T=3$ but passes the local test. Its $R_2$ is $81/19<2\sqrt6$,
and all its proper nonempty subsets pass by the two-point bound.
Both examples can be translated and dilated into $I_Y$ for large $Y$
without changing these conclusions.
\end{remark}

\begin{remark}[Full intersections and subsets]\label{rem:full}
The full-intersection version of \eqref{eq:weak} gives the same
upper bound in Theorem~\ref{thm:two}, but the tests themselves
are different. Put
\[
 W=\{0,1,11,12,13,23,24\},\qquad V=W\setminus\{12\}.
\]
At $P=\{0,\ldots,24\}$ one has $E_2(V)=90$ and hence
$R_2(V)=1296/90>2\sqrt{50}$.

We check that $W$ passes every full-intersection test. Write
$F=W\cap P$ and $n=|F|$. The cases $n=1,2$ are immediate. For
$n=3$ one has $E_2(F)\ge15$, and if $T=3$ the energy is $19$.
These suffice for $R_2(F)\le 2\sqrt{2T}$. A step of at least three
hits at most one point of each of $\{0,1\},\{11,12,13\},\{23,24\}$.
A step of two hits at most four points, and four hits require
$T\ge12$. With step one, $F$ is a consecutive block of $W$ in
increasing order. The remaining cases satisfy
\[
 \begin{array}{c|rrrr}
 n&4&5&6&7\\ \hline
 \text{lower bound on } T&12&14&24&25\\
 \text{lower bound on } E_2(F)&28&61&106&175
 \end{array}
\]
Indeed $E_2(F)\ge 2n^2-n$ by the two trivial orderings.
For $n\ge5$ the energies of consecutive blocks, from left to right,
are $(65,61,65)$, $(106,106)$ and $(175)$, by counting positive
differences with multiplicity, using $E_2(F)=n^2+2\sum_{u>0}|F\cap(F+u)|^2$.
Each column gives $n^8\le8T E_2(F)^2$. The example transfers to
$I_Y$ by the affine map of Section~\ref{sec:projection}. It also obeys
the global test for large $Y$ in the theorem's range, since
$R_k(W)\le|kW|\le24k+1\le Y^t$.
\end{remark}

\begin{remark}[A necessary spacing condition]\label{rem:spacing}
Let $B_k=\binom{k+2}{2}$. For a three-point set $V$, the local
sumset condition $|kV|\le\sqrt T$ for every progression of length
$T$ containing $V$ is equivalent to the shortest such length being
at least $B_k^2$. To see necessity, normalize $V$ by translation
and division by the gcd of its differences to $\{0,a,b\}$, with
$0<a<b$ and $\gcd(a,b)=1$. The shortest length is $b+1$. The
$2k+1$ sums obtained from $k\{0,a\}$ and $k\{a,b\}$ force
$b+1\ge(2k+1)^2$, so $b>k$. Now the $B_k$ sums $ia+jb$ with
integers $i,j\ge0$ and $i+j\le k$ are distinct, by reducing modulo $b$.
This gives $b+1\ge B_k^2$. Sufficiency follows from $|kV|\le B_k$.

Thus every $A\subseteq I_Y$ of size $N\ge3$ satisfying
\eqref{eq:strong} obeys
\[
 B_k\le Y^t,\qquad
 N\le 2+\frac{2(|I_Y|-1)}{B_k^2-1}.
\]
For the second bound, write the points in increasing order of their
indices in $I_Y$. Every two successive gaps sum to at least $B_k^2-1$,
and each gap is counted at most twice.
\end{remark}

\begin{remark}[Sensitivity to losses]\label{rem:loss}
For the range of Theorem~\ref{thm:two}, suppose we impose the global bound
$R_k(A)\le Y^t e^{u}$ and the local bound
$|A\cap P|\le e^v\sqrt{2|P|}$ for every $P$, where $u,v\ge0$ and
$u+v=o(\sqrt{L\log k})$ uniformly. The largest admissible size still has
logarithmic loss of order $\sqrt{L\log k}$. The construction is unchanged.
For the upper bound, when $N\ge Y^{t/2}$, Proposition~\ref{prop:trade} gives
\[
   \log(Y^t/N)+u+v+\tfrac12\log 2
   \ \ge\ \log(R_k(A)/N)+\log\Delta(A)
   \ \gg_t\ \sqrt{L\log k}.
\]
For example, for $k=\lfloor L^\alpha\rfloor$ with $0<\alpha<1/2$,
even $u=O(k\log L)$ and $v=O(\log L)$ are admissible.
For $k=\lfloor 2L\rfloor$ the same allowance for $u$ would be too large
for this argument.
\end{remark}

\section{Fixed-order constants for paraboloids}\label{sec:parabola}

Fix $k\ge2$ unless stated otherwise. Let $B$ consist of $N$ points of
$\Z^d$ nearest the origin in Euclidean distance, with arbitrary choices
among ties. Write
\[
 r=\max_{x\in B}|x|^2,\qquad
 \Gamma(B)=\{(x,|x|^2):x\in B\},\qquad L=\log N.
\]
We use $E_k,R_k$ in the ambient lattice as in \eqref{eq:basic}. Put
\begin{equation}\label{eq:constants}
 \begin{gathered}
 m=2k,\qquad s=m-1,\qquad
 a_k=\tfrac12\log(s^s/m^{s-1}),\qquad \lambda=s/(2m),\\
 D=2(1-s^{-2})I_m+2s^{-2}\mathbf1\mathbf1^{\mathsf T},\qquad
 J_k=\binom{s-1}{k-1}(m/s)^s,\qquad
 b_k=\frac{2^{1-m/2} J_k}{\sqrt{\pi\det D}} .
 \end{gathered}
\end{equation}
Here $\mathbf1$ denotes an all-ones column of the indicated size.
Since $(1+1/s)^s<e<m$, we have $a_k>0$.

\begin{theorem}[Paraboloids over lattice balls]\label{thm:parabola}
For $d\asymp\sqrt L$, uniformly in the choices at the boundary,
\begin{equation}\label{eq:cost}
 \log\frac{R_k(\Gamma(B))}{N}
 =a_kd+\frac{2L}{d}+\tfrac12\log d-\log(2\pi e b_k)+o(1).
\end{equation}
Minimizing over \emph{all} positive integers $d$ and all boundary
choices gives
\begin{equation}\label{eq:optimum}
 2\sqrt{2a_k L}+\tfrac14\log L+\tfrac14\log(2/a_k)
                      -\log(2\pi e b_k)+o(1).
\end{equation}
Every sequence attaining the minimum up to $o(\sqrt L)$ has
$d\sim\sqrt{2L/a_k}$. Expression \eqref{eq:optimum} is also an upper
bound for the unrestricted minimum in \eqref{eq:theoremB}.
\end{theorem}

To see the last assertion, encode the $d+1$ coordinates by successive
powers of an integer base exceeding $10(k+N^2)(1+r)$. All signed
coefficients for equality of two $k$-sums, or for three hits on a
progression of length at most $N^2$, have modulus less than the base.
As in Section~\ref{sec:collision}, the encoding is injective and
preserves and reflects the sum equalities. Three such hits would lift
to three collinear points of the graph, contrary to strict convexity.
This proves \eqref{eq:sparse}, using the trivial bounds for length one
and lengths exceeding $N^2$.

The exponential factor $e^{-a_k d}$ already occurs for a continuous
ball without the graph coordinate. The corresponding convolution
integral is the ring integral for $m$ hard spheres, studied for large
dimension by Loeser, Zhen, Kais and Herschbach
\cite[Appendix~A]{LZKH}.
For $k=2$, Mazur \cite[Section~3.1]{Mazur} obtained the continuous
rate $4/(3\sqrt3)$, and Long \cite{Long} proved the lattice-ball
limit when the radius divided by $\sqrt d$ tends to infinity. See also
Shao \cite{Shao} for the extremal role of balls in energy estimates.
Here equality of the last coordinates imposes an additional equation.
We keep its lattice parity and calculate its cost, including the
multiplicative constant. Related fixed-dimensional problems include
the resonance counts in \cite[Section~7]{BGHS} and the paraboloid
estimates in \cite{Hu}. Our dimension tends to infinity at the optimum.

\subsection{Locating the relevant dimensions}\label{sec:width}

\begin{lemma}\label{lem:width}
If $\log(R_k(\Gamma(B))/N)=O(\sqrt L)$ along a sequence with
$N\to\infty$, then $d\asymp\sqrt L$.
\end{lemma}
\begin{proof}
Write $E=E_2$. By monotonicity and projection,
\[
 N^3 e^{-O(\sqrt L)}\le E(\Gamma(B))\le E(B).
\]
First we exclude small radii. For a trigonometric polynomial
$f(t)=\sum a_n e^{2\pi i nt}$ on the circle with Haar probability measure,
\[
 \|f\|_4^2\le\sum_n16^{n^2}|a_n|^2.
\]
Indeed, put $u=|a_0|$, $v=\sum_{n\ne0}|a_n|$. The linear terms in
$f-a_0$ integrate to zero and
$\|f\|_4^4\le u^4+6u^2v^2+4uv^3+v^4\le(u^2+4v^2)^2$.
Use Cauchy--Schwarz and $4\sum_{n\ne0}16^{-n^2}<1$.
This bound tensorizes with weight $16^{|x|^2}$, by applying it in one
variable and using the $L^2$ triangle inequality on the sum of the
squared coefficient functions in the remaining variables. Applied to
the exponential sum over $B$, it gives $E(B)\le 16^{2r}N^2$.
Consequently $r\gg L$.

Write $\sigma^2=r/d$. We have $\sigma^2\gg1$, since along any
subsequence with $r/d\to0$ the interior points with $r-1$ ones give
$N\ge\binom d{r-1}\ge(d/(r-1))^{r-1}$, contradicting $r\gg L$.
To show $d=O(\sqrt L)$ we may assume $d\to\infty$. Choose the law
\[
 \Prob(X=n)=Z^{-1}e^{-\beta n^2}\quad(n\in\Z),\qquad
 \E X^2=\sigma^2(1-d^{-1/4}).
\]
The second moment decreases continuously from infinity to zero as
$\beta$ increases from zero to infinity, with derivative
$-\operatorname{Var}(X^2)$. We have $\beta\sigma^2=O(1)$ and
$\E X^4=O(\sigma^4)$. Indeed $\beta$ is bounded above, and as
$\beta\to0$ the second and fourth moments of $\sqrt\beta X$
converge by Riemann sums to those of the density $e^{-x^2}/\sqrt\pi$.
The squared norm of a vector of $d$ independent copies lies in
$[r-2\sigma^2d^{3/4},r)$ with probability $1-o(1)$ by Chebyshev.
Hence
\[
 N\ge(1-o(1))Z^d\exp(\beta r-O(d^{3/4})).
\]
For three independent such vectors $x,y,z$, the probability that
$|x+y-z|^2\le r$ is at most $e^{-cd}$ for some fixed $c>0$.
Indeed $V=(x_1+y_1-z_1)^2/\sigma^2$ has mean $3(1-d^{-1/4})$ and bounded second moment.
For a sufficiently small fixed $t>0$, $e^t\E e^{-tV}\le 1-c'$ by
$e^{-u}\le 1-u+u^2/2$ for $u\ge0$. Each triple counted by $E(B)$
has probability at least $Z^{-3d}e^{-3\beta r}$. Thus
$E(B)/N^3\le\exp(-cd+O(d^{3/4}))$, as required.

Now $\sqrt r\ge(N^{1/d}-1)/2$ implies $\sigma$ grows faster than
any power of $d$ if $d$ grows, and tends to infinity in all cases.
Let $V_j$ be the volume of the Euclidean unit ball in dimension $j$,
with $V_0=1$. Unit cubes give
\[
 V_d(\sqrt r-\sqrt d)^d\le N\le V_d(\sqrt r+\sqrt d)^d.
\]
A triple contributing to $E(\Gamma(B))$ satisfies $(x-z)\cdot(y-z)=0$.
If $x\ne z$, some coordinate of $y$ is determined by the others.
The number of choices is at most $V_{d-1}(\sqrt r+\sqrt d)^{d-1}
\ll N/\sigma$ by the cube bound and $V_{d-1}/V_d\ll\sqrt d$.
The case $x=z$ gives $N^2$ triples. Since $\sigma\ll N$ by considering
points on an axis, $E(\Gamma(B))\ll N^3/\sigma$.
Stirling's formula in the cube bounds gives
$\log\sigma=L/d+O(1)$. Thus $d\gg\sqrt L$.
\end{proof}

\subsection{A local limit for the squared lengths}

For $d\asymp\sqrt L$ the cube bounds give $\log\sigma\asymp d$ for
$\sigma^2=r/d$. To compare different selections of layers later, we
prove the local estimate under the weaker condition $\sigma/d\to\infty$.
Consider the map and probability mass function
\[
 Q(z)=\big(z_1^2,\ldots,z_s^2,(z_1+\cdots+z_s)^2\big),\qquad
 p_\sigma(z)=Z_\sigma^{-1}\exp(-\lambda|Q(z)|_1/\sigma^2)
 \quad(z\in\Z^s).
\]
Write $e(t)=\exp(2\pi i t)$ and $\phi(\theta)=\E e(\theta\cdot Q(z))$
for $z$ of law $p_\sigma$, $\theta\in\T^m$.

\begin{lemma}\label{lem:local}
Suppose $d\to\infty$ and $\sigma/d\to\infty$. Let $S$ be the sum
of $d$ independent copies of $Q(z)$. Uniformly for $n\in\Z^m$, with
$v=(n-d\sigma^2\mathbf1)/(\sigma^2\sqrt d)$,
\begin{equation}\label{eq:local}
 \Prob(S=n)=
 \frac{(1+(-1)^{\sum n_i})\exp(-v^{\mathsf T}D^{-1}v/2)+o(1)}
 {(2\pi d)^{m/2}\sigma^{2m}\sqrt{\det D}} .
\end{equation}
\end{lemma}

\begin{proof}
The limiting Gaussian for $z/\sigma$ has covariance
\[
 G=\big(2\lambda(I_s+\mathbf1\mathbf1^{\mathsf T})\big)^{-1}
   =\tfrac ms I_s-\tfrac1s\mathbf1\mathbf1^{\mathsf T},\qquad
 \det G=e^{-2a_k}.
\]
Its $s$ entries and their sum have variance one, with covariances of
absolute value $1/s$ between distinct entries of this list. For a
centered Gaussian pair of covariance $b$, the squares have covariance
$2b^2$. Thus
\begin{equation}\label{eq:moments}
 \begin{split}
 Z_\sigma&=(2\pi\sigma^2)^{s/2}e^{-a_k}(1+O(\sigma^{-1})),\\
 \E(Q/\sigma^2)&=\mathbf1+O(\sigma^{-1}),\qquad
 \operatorname{Cov}(Q/\sigma^2)=D+O(\sigma^{-1}).
 \end{split}
\end{equation}
The third absolute moments of $Q/\sigma^2$ are bounded. These Riemann
sum estimates follow by integrating over cubes of side $1/\sigma$,
since the first derivatives of each polynomial times the Gaussian
are bounded on each cube by a constant times a wider Gaussian there.

\smallskip\noindent\emph{Localization of large values.}
Fix $0<\delta<1$. For all sufficiently large $\sigma$ depending
on $\delta,k$, the set $|\phi|\ge\delta$ lies within $O_\delta(\sigma^{-2})$
of finitely many rational points with denominators $O_\delta(1)$.
All constants in this proof may depend on $k$. To prove this assertion,
put $A=\operatorname{diag}(\theta_1,\ldots,\theta_s)
+\theta_m\mathbf1\mathbf1^{\mathsf T}$ using real representatives.
Differencing the quadratic phase gives
\begin{equation}\label{eq:difference}
 |\phi(\theta)|^2\ll \sigma^{-s}\sum_{h\in\Z^s}
  \exp\big(-c|h|^2/\sigma^2-c\sigma^2\|2Ah\|_{\T^s}^2\big),
\end{equation}
where the norm denotes Euclidean distance to the nearest integer
vector. In fact, for the pair $z,z+h$, the product of the weights
before normalization is a Gaussian in $z+h/2$ times
$\exp(-\lambda|Q(h)|_1/(2\sigma^2))$. The phase in $z$ has frequency
$2Ah$. Poisson summation bounds the absolute value of the inner
Gaussian sum by
\[
 C\sigma^s\sum_{u\in\Z^s}e^{-c\sigma^2|u-2Ah|^2}
 \ll \sigma^s e^{-c'\sigma^2\|2Ah\|_{\T^s}^2}.
\]
This gives \eqref{eq:difference} after division by $Z_\sigma^2$.

If $|\phi|\ge\delta$, put $H=C/\delta$ for a large fixed $C$.
Truncating \eqref{eq:difference} gives $\gg\delta^2\sigma^s$
vectors $h$ with $|h|\le H\sigma$ and $\|2Ah\|_{\T^s}\le H/\sigma$.
Indeed the normalized contribution beyond either cutoff is
$O(\exp(-c'H^2))$. For an entry $\alpha=(2A)_{ij}$ fix the other
$s-1$ coordinates of $h$ by averaging. For some $\beta$, at least
$M\gg\delta^{s+1}\sigma$ integers $n$ in $[-H\sigma,H\sigma]$
satisfy $\|\alpha n-\beta\|_\T\le H/\sigma$.

Suppose first that $\sigma\ge C_0\delta^{-(2s+5)}$ for large $C_0$.
Two such integers differ by $1\le q\ll\delta^{-(s+2)}$, so
$q\alpha=a+\eta$ with $a\in\Z$, $|\eta|\le2H/\sigma$.
In one residue class $n=b+q\ell$ there remain at least $M/q$ such
integers. The values $\alpha b-\beta+\ell\eta$ range over an
interval of length $O(H^2)$ and are within $H/\sigma$ of integers.
Two with $\ell$ separated by $\gg M/(qH^2)$ are close to the same
integer, since $M/(qH^2)\gg\delta^{2s+5}\sigma$.
Hence $|\eta|\ll\delta^{-(2s+6)}\sigma^{-2}$.
Apply this to the off-diagonal and diagonal entries, allowing both
choices when halving modulo one. It follows that $\theta$ is within
$K/\sigma^2$ of a rational vector with common denominator at most
$K=C_1\delta^{-C_1}$ for a constant $C_1=C_1(k)$. This also holds
below the assumed threshold for $\sigma$, by increasing $C_1$ so
that $K/\sigma^2$ exceeds the diameter of the torus there. The union
of these neighborhoods has measure $O(K^{2m+1}\sigma^{-2m})$.
Integrating this distribution bound against $p\delta^{p-1}\,d\delta$
gives $\int_{\T^m}|\phi|^p\ll\sigma^{-2m}$ for a sufficiently large
fixed $p=p(k)$.

\smallskip\noindent\emph{Integration near the two periods.}
On a rational neighborhood, along any sequence
$\theta=a/q+u_\sigma/\sigma^2$ with $u_\sigma\to u$, Riemann sums on
each residue class modulo $q$ give
\[
 \phi(\theta)\longrightarrow
 \left(q^{-s}\sum_{b\in(\Z/q\Z)^s}e(a\cdot Q(b)/q)\right)
                  \E e(u\cdot Q(g)),\qquad g\sim\mathcal N(0,G).
\]
The second factor has modulus one only for $u=0$, since a continuous
quadratic phase constant on $\R^s$ and equal to one at zero has
identically zero quadratic form. The first factor has modulus one
only if all its phases are one. Testing the unit vectors and sums of
two distinct unit vectors forces $\theta_i+\theta_m=0$ and
$2\theta_m=0$ modulo one at the rational center. The two possibilities
are $0$ and $\mathbf1/2$. Both are periods since $\sum_i Q_i$ is even.
By compactness, outside the two balls of radii $\epsilon/\sigma^2$
around these points, $|\phi|\le\rho<1$ for all large $\sigma$ and
fixed $\epsilon>0$. Indeed, a sequence with modulus tending to one
would localize with $\delta=1/2$ and admit a subsequence as above,
forcing the center to be a period and $u=0$. The contribution outside
the balls is $O(\rho^{d-p}\sigma^{-2m})$ by the moment estimate.

On $|\theta|\le\epsilon/\sigma^2$ with $\epsilon$ sufficiently small,
Taylor expansion of $|\phi|^2$ using \eqref{eq:moments} and positive
definiteness of $D$ gives
$|\phi(\theta)|\le\exp(-c\sigma^4|\theta|^2)$.
Set $\theta=t/(\sigma^2\sqrt d)$. Then
\[
 e(-\sqrt d\,t\cdot\mathbf1)\phi(\theta)^d
       \longrightarrow \exp(-2\pi^2 t^{\mathsf T}Dt).
\]
Indeed the centering error is $O_t(\sqrt d/\sigma)$ and the cubic
error is $O_t(d^{-1/2})$. Extending the integrand by zero outside
$|t|\le\epsilon\sqrt d$, convergence holds in $L^1$ by the Gaussian
bound. Fourier inversion with phase $e(-t\cdot v)$ is therefore
uniform in $v$. The integral near $\mathbf1/2$ is the first integral
times $(-1)^{\sum n_i}$. Evaluating the Gaussian transform gives
\eqref{eq:local}.
\end{proof}

\subsection{From the local limit to the energy}

For a set of allowed squared lengths $\mathcal I\subseteq[0,r]\cap\Z$,
let $B_{\mathcal I}=\{x\in\Z^d:|x|^2\in\mathcal I\}$. In a $k$-sum
collision move the last vector to the other side and negate the
$k-1$ remaining vectors from its side. The last vector is the sum of
the $s$ free vectors. This change of signs preserves $B_{\mathcal I}$.
The squared lengths $n_1,\ldots,n_m$ must also satisfy
\[
 n_1+\cdots+n_k=n_{k+1}+\cdots+n_m.
\]
Thus their total is even. With $\sigma^2=r/d$ write $h_i=r-n_i$ and
$H=h_1+\cdots+h_k=h_{k+1}+\cdots+h_m$. Taking one copy of $z$ per
ambient coordinate gives the exact identity
\begin{equation}\label{eq:count}
 E_k(\Gamma(B_{\mathcal I}))=
 Z_\sigma^d e^{sd/2}\sum_{\substack{h_i\in r-\mathcal I\\
               \sum_{i\le k}h_i=\sum_{i>k}h_i}}
    e^{-2\lambda H/\sigma^2}\Prob(S=r\mathbf1-h).
\end{equation}
Indeed the probability of each matrix of free vectors is
$Z_\sigma^{-d}\exp(-\lambda\sum_i n_i/\sigma^2)$.

\begin{proof}[Proof of Theorem~\ref{thm:parabola}]
First let $d\asymp\sqrt L$. Sandwich $B$ between the open and closed
balls of squared radius $r$. In \eqref{eq:count} the weight sum
without the probability for either ball is asymptotic to
\[
 \sum_{H\ge0}\binom{H+k-1}{k-1}^2 e^{-2\lambda H/\sigma^2}
 \sim \sigma^{2s}\int_0^\infty\frac{u^{s-1}e^{-2\lambda u}}{((k-1)!)^2}\,du
 =\sigma^{2s}J_k .
\]
For the closed ball the omitted terms have $H>r$, and for the open
ball the lower bound $h_i\ge1$ amounts to an index shift by one in
each variable. More precisely, the weight in $H>M\sigma^2$, divided by
$\sigma^{2s}$, tends uniformly to zero as $M\to\infty$ by the
exponential tail. For fixed $M$, the remaining terms have
$v=O_k(M/\sqrt d)$ in Lemma~\ref{lem:local}. Its uniform upper bound
also controls the discarded tail. Consequently both balls give
\begin{equation}\label{eq:graph}
 E_k(\Gamma(B))\sim
 (2\pi e\sigma^2)^{sd/2}e^{-a_kd}
 \frac{2J_k}{(2\pi d)^{m/2}\sigma^2\sqrt{\det D}} .
\end{equation}

The unit cube bounds and Stirling's formula give
\[
 N\sim\frac{(2\pi e\sigma^2)^{d/2}}{\sqrt{\pi d}},\qquad
 \frac{E_k(\Gamma(B))}{N^s}\sim
             \frac{b_k e^{-a_kd}}{\sigma^2\sqrt d}.
\]
Taking logarithms proves \eqref{eq:cost}.
Let $d_*=\sqrt{2L/a_k}$. Rounding it to the nearest integer establishes
the upper bound in \eqref{eq:optimum}, since
\[
 a_kd+2L/d-2\sqrt{2a_kL}=a_k(d-d_*)^2/d.
\]
The minimum exists because the energies are integers in $[1,N^s]$.
For any sequence within $o(\sqrt L)$ of that minimum,
Lemma~\ref{lem:width} puts $d$ in the range of \eqref{eq:cost}, and
the identity forces $d/d_*\to1$. Hence $\log d=\log d_*+o(1)$
for minimizers. Dropping the nonnegative square gives the matching
lower bound in \eqref{eq:optimum}.
\end{proof}

\begin{remark}[The cost of the last coordinate]
For the ball itself, remove the equality of the two sums of deficits
in \eqref{eq:count} and use weight $e^{-\lambda\sum_i h_i/\sigma^2}$.
Only even total deficits contribute. Restricting to these keeps
asymptotically half the weight, since the alternating geometric sum
is bounded in each coordinate while the unsigned sum is
$\sim\sigma^2/\lambda$. The same truncation argument and parity factor
in \eqref{eq:local} give
\[
 \frac{E_k(B)}{N^s}\sim
 \frac{2^{-m/2} e^{-a_kd}}{\lambda^m\sqrt{\pi d\det D}},
 \qquad
 \frac{E_k(\Gamma(B))}{E_k(B)}
 \sim \frac{2J_k\lambda^m}{\sigma^2}.
\]
The graph therefore costs a factor asymptotic to $3/(16\sigma^2)$
at $k=2$.
\end{remark}

\subsection{A strict improvement using a thin annulus}

Let $I_k=\int_\R(\ind_{[0,1]}^{*k})^2$ with real convolution and put
$\gamma_k=2^s I_k/J_k$.

\begin{theorem}[Thin annuli]\label{thm:annulus}
For every fixed $k\ge2$ we have $\gamma_k>1$ and
\begin{equation}\label{eq:annulus}
 \min_{A\in\calC_N}\log\frac{R_k(A)}N
 \le 2\sqrt{2a_kL}+\tfrac14\log L+\tfrac14\log(2/a_k)
                        -\log(2\pi e b_k\gamma_k)+o(1).
\end{equation}
In particular, $a_2=\log(3\sqrt3/4)$, $b_2=\sqrt{3/(8\pi)}$ and
$\gamma_2=9/8$. Thus at the same cardinality the thin annulus gives
asymptotically $9/8$ times the largest second energy in the family
of Theorem~\ref{thm:parabola}.
\end{theorem}

\begin{proof}
Take $d$ nearest to $\sqrt{2L/a_k}$. Choose $\sigma_0>0$ by
\[
 \frac{(2\pi e\sigma_0^2)^{d/2}}{2d\sqrt{\pi d}}=N,
 \qquad r=\lfloor d\sigma_0^2\rfloor,\qquad \sigma^2=r/d.
\]
Then $\log\sigma\asymp d$ and
$(2\pi e\sigma^2)^{d/2}\sim 2dN\sqrt{\pi d}$.
Choose the least integer $w\ge0$ for which
$r-w\le|x|^2\le r$ contains at least $N$ lattice points. Take them
all except for any excess at the inner boundary. To justify this
choice, for any fixed $c>0$ and $w'=\lfloor c\sigma^2/d\rfloor$
the corresponding count is
\[
 V_d r^{d/2}\left(1-(1-w'/r)^{d/2}+O(d/\sigma)\right)
       \sim V_d r^{d/2}\frac{c}{2d}\sim cN.
\]
This follows by the two cube bounds at each radius, also valid with
open balls. Thus $w\sim\sigma^2/d$.

Apply \eqref{eq:count} with $0\le h_i\le w$ and with $0\le h_i<w$,
giving upper and lower bounds. In both cases the exponential weight
is uniformly $1+o(1)$ and $v=o(1)$ in \eqref{eq:local}. The number
of deficit vectors is asymptotic to $w^s I_k$. Indeed, eliminating
$h_m$ leaves a Riemann sum over the unit $s$-cube, cut out by the
condition that the signed sum of the first $s$ coordinates belongs
to $[0,1]$. Its volume is $I_k$ by convolution, and the boundaries
have measure zero. Thus in \eqref{eq:graph} we replace $J_k$ by
$(w/\sigma^2)^s I_k$. Since
$N\sim(2\pi e\sigma^2)^{d/2}/(2d\sqrt{\pi d})$, the normalized
energy is now
\[
 \frac{E_k}{N^s}\sim\frac{b_k\gamma_k e^{-a_kd}}{\sigma^2\sqrt d}.
\]
The same encoding as before and
$\log\sigma^2=2L/d-\log(2\pi e)+o(1)$ prove \eqref{eq:annulus}.

For $k=2$, $I_2=2/3$ and $J_2=128/27$. For $k\ge3$ let $f$ be the
density of a sum of $k$ independent uniforms on $[-1/2,1/2]$.
With $U^2=5k/12$ and $g(t)=(1-t^2/U^2)_+$,
$\int fg\ge1-k/(12U^2)=4/5$ and $\int g^2=16U/15$.
Hence $\sqrt m I_k\ge(3/5)\sqrt{24/5}$ by Cauchy--Schwarz.
For $j=k-1\ge2$, induction gives
$\binom{2j}j/4^j\le1/\sqrt{3j+1}$, since the successive ratio
$(2j+1)/(2j+2)$ is at most $\sqrt{(3j+1)/(3j+4)}$. Thus
\[
 \sqrt m\,J_k/2^s
 \le e\sqrt{\frac{j+1}{2(3j+1)}}\le e\sqrt{3/14}
 <(3/5)\sqrt{24/5}.
\]
This proves strict improvement for every fixed order.
\end{proof}

\begin{remark}[Signed sumsets]
For fixed $k$, choose $d$ nearest to $\sqrt{2L/\log k}$ instead and
repeat the annulus construction. For every $0\le j\le k$, the first
$d$ coordinates of $j\Gamma-(k-j)\Gamma$ lie in a ball of radius
$k\sqrt r$. The last coordinate ranges over an interval of length
$kw$ and its parity is determined by the sum of the first $d$
coordinates. With $\Gamma$ the resulting graph, the cube bound gives
\[
 |j\Gamma-(k-j)\Gamma|\le (1+o(1))k^d V_d r^{d/2}(kw/2+1).
\]
Dividing by $N$ gives at most $(1+o(1))k^{d+1}\sigma^2$.
Thus the second minimum in Corollary~\ref{cor:plane} is at most
$2\sqrt{2L\log k}+\log(k/(2\pi e))+o(1)$ by projection.
The bound on the collision cost in \eqref{eq:annulus} transfers to its first
minimum by projecting the energy construction, since existing
collisions are preserved.
\end{remark}

\begin{proposition}[Growing orders]\label{prop:growing}
If $k\to\infty$ with $\log k=o(\log N)$, then
\[
 \min_{A\in\calC_N}\log\frac{R_k(A)}N
        \le (2+o(1))\sqrt{\log N\log k}.
\]
\end{proposition}
\begin{proof}
Use the full ball construction with $d$ nearest to $2\sqrt{L/\log k}$.
Then $d\to\infty$ and $\sqrt r\ge(N^{1/d}-1)/2$, so the unit cube
bounds again give $L=\tfrac d2\log(2\pi e\sigma^2)+O(\log d)$
for $\sigma^2=r/d$. For a sum of $k$ independent uniform graph points,
write $Y$ for the first $d$ coordinates and $V$ for the last one.
Jensen's inequality and entropy subadditivity give
\[
 \log R_k(\Gamma(B))\le H(Y,V)\le H(Y)+\log(kr+1).
\]
Add independent uniform noise on $[-1/2,1/2]^d$ to $Y$. The
differential entropy of the result is $H(Y)$ by disjoint interiors,
and its covariance has trace at most $kr+d/12$. Comparing with the
isotropic Gaussian of the same mean and covariance trace by nonnegativity
of relative entropy gives
$H(Y)\le\tfrac d2\log(2\pi e(k\sigma^2+1/12))$.
Subtracting $L$ bounds the cost by
$d(\log k)/2+2L/d+O(\log k+\log d+d/\sigma^2)$.
The error is $o(\sqrt{L\log k})$. The encoding used in
Theorem~\ref{thm:parabola} finishes the proof.
\end{proof}

\subsection{Optimality among selections of complete layers}

The annulus argument used consecutive squared lengths. We next allow
gaps of arbitrary sizes within a thin annulus. In this comparison we
can vary the dimension without prescribing its relation to $N$.

\begin{theorem}[Selection of layers]\label{thm:layers}
Suppose $d\to\infty$, $\sigma^2=r/d$ with $r$ a positive integer and
$\sigma/d\to\infty$. Let $U$ be a union of $u\ge1$ complete layers
$\{x\in\Z^d: |x|^2=n\}$ at distinct integer squared lengths
$n\in\mathcal I\subseteq[r-w,r]$, where $|\mathcal I|=u$ and
$w=o(\sigma^2)$. Take any $B\subseteq U$ with $|B|\sim|U|$.
Write $N=|B|$,
$L=\log N$. Then
\[
 \log\frac{R_k(\Gamma(B))}{N}
 \ge 2\sqrt{2a_kL}+\tfrac14\log L+\tfrac14\log(2/a_k)
                     -\log(2\pi e b_k\gamma_k)+o(1).
\]
The construction in Theorem~\ref{thm:annulus} attains this bound
up to $o(1)$. Equality up to $o(1)$ requires, with $d_*=\sqrt{2L/a_k}$,
\[
 u\to\infty,\quad d-d_*=o(\sqrt d),\quad
 \log(\sigma^2/u)=o(d),\quad E_k(\mathcal I)\sim I_k u^s.
\]
For $B=U$ these conditions also suffice.
\end{theorem}

\begin{proof}
Uniformly in the indicated window each layer has size
\begin{equation}\label{eq:layer-size}
 (1+o(1))\frac{(2\pi e\sigma^2)^{d/2}}{2\sigma^2\sqrt{\pi d}} .
\end{equation}
For clarity, apply the proof of Lemma~\ref{lem:local} to the scalar
map $z\mapsto z^2$ on $\Z$ with law proportional to $e^{-z^2/(2\sigma^2)}$.
The limiting normalized mean and variance are $1$ and $2$, with errors
$O(1/\sigma)$. Differencing now gives \eqref{eq:difference} with
$s=1$, $A=(\theta)$, so the same argument for $2\theta$ gives the
moment estimate $O(\sigma^{-2})$. Testing $z=1$ leaves just the period
zero. The Gaussian integral thus gives probability
$(1+o(1))/(2\sigma^2\sqrt{\pi d})$ for the sum of $d$ squares at each
$n$ in the window. Multiplying by the $d$th power of the normalizer
$\sqrt{2\pi}\sigma(1+O(1/\sigma))$ and by
$e^{n/(2\sigma^2)}=e^{d/2+o(1)}$ gives \eqref{eq:layer-size}.
Since $|B|\sim|U|$, $N$ is asymptotic to $u$ times the main term there.

For $v$ distinct squared lengths, the number of ordered balanced
$m$-tuples is at most $E_k(\{0,\ldots,v-1\})$. Indeed, index the first
$k$ entries in increasing order of length and the other $k$ in reverse
order. Equality of the two sums defines an antichain in the product
of $m$ chains of size $v$. Its size is at most that of the middle rank
by symmetric chains \cite{BTK}. To recall the proof, a rectangle of
two chains splits into the bottom row followed by the remaining right
edge as one chain, and a smaller rectangle with the same middle rank.
Iteration and then induction on the number of factors partition the
product into saturated chains symmetric about the middle rank. Every
chain meets that rank, whose size is the stated interval energy by
reversing the last $k$ indices.

All balanced tuples from $\mathcal I$ have even total and lie in
the central window of the local limit. Using $E_k(\Gamma(B))\le
E_k(\Gamma(U))$, \eqref{eq:count} and \eqref{eq:layer-size} gives
\[
 \frac{E_k(\Gamma(B))}{N^s}
 \le(1+o(1))\frac{b_k\gamma_k e^{-a_k d}}{\sigma^2\sqrt d}
                  \frac{E_k(\mathcal I)}{I_k u^s},
\]
with asymptotic equality for $B=U$. For $u\to\infty$ the final ratio
is at most $1+o(1)$, by the antichain bound and the cube calculation
in the annulus proof. For bounded $u$ it is at most $1/I_k$ since the
first $s$ entries determine the last one. The two cases suffice by
subsequences.

By \eqref{eq:layer-size},
\[
 \log\sigma^2=\frac{2L}d-\log(2\pi e)+
       \frac2d\log\frac{2\sigma^2\sqrt{\pi d}}u+o(1/d).
\]
The third term is nonnegative eventually. In proving the claimed
lower bound we may restrict to sequences with cost at most the stated
main expression plus $O(1)$. The preceding bounds then imply
$a_kd+2L/d\le2\sqrt{2a_kL}+O(\log L)$, so $d\sim\sqrt{2L/a_k}$.
For $u\to\infty$ the result follows as in Theorem~\ref{thm:parabola}.
For bounded $u$ the third term equals $4L/d^2+o(1)=2a_k+o(1)$
by solving the same display for $\log\sigma^2$. This exceeds the
loss $\log(1/I_k)$ by a fixed amount. Indeed $I_2=2/3>16/27$, and
for $m\ge6$ the bound on $I_k$ in Theorem~\ref{thm:annulus} gives
$I_k>e/m>(1+1/s)^s/m=e^{-2a_k}$. This proves the lower bound.

Consequently equality requires $u\to\infty$. After subtracting the
claimed main expression, the lower estimate for the excess cost is
\[
 \frac{a_k(d-d_*)^2}{d}
 +\frac2d\log\frac{2\sigma^2\sqrt{\pi d}}u
 +\log\frac{I_k u^s}{E_k(\mathcal I)}+o(1).
\]
Here $\log(d/d_*)=o(1)$. Each displayed term is bounded below by
$-o(1)$, so each must tend to zero. This gives the stated conditions
and their sufficiency for full layers. The construction of
Theorem~\ref{thm:annulus} discards at most one layer's worth of
points among $w+1\to\infty$ layers of asymptotically equal size,
so it belongs to this class.
\end{proof}

\section{An explicit lower bound for the collision cost}\label{sec:lower}

We refine Section~\ref{sec:collision} by accounting jointly for
dimension and the size of the retained set. The price of a large
dimension then offsets part of the loss in size. Write
\[
 L=\log N,\qquad D_j=\log(R_j(A)/N),\qquad
 F_j(N)=\min_{A\in\calC_N}D_j.
\]

\begin{theorem}\label{thm:explicit}
For every fixed $k\ge2$,
\[
 \liminf_{N\to\infty}\frac{F_k(N)}{\sqrt L}
 \ge \sqrt{\frac{\log 2}{78}}.
\]
If $k\to\infty$ and $\log k=o(L)$, then
\[
 F_k(N)\ge(1/2-o(1))\sqrt{L\log k}.
\]
\end{theorem}

The fixed-order statement follows by monotonicity from $k=2$.
For the first minimum in Corollary~\ref{cor:plane}, the same proof
gives the respective coefficients $\sqrt{(\log 2)/39}$ and
$1/\sqrt 2$.

\subsection{An entropy penalty and the rank of its minimizers}

For independent samples from two laws $X,Y$ write
\[
 \mathcal D(X,Y)=\tfrac12\big(H(X+Y)+H(X-Y)-H(X)-H(Y)\big).
\]
This is the average of the entropic Ruzsa distances $d(X,Y)$ and
$d(X,-Y)$ of Section~\ref{sec:lift}. For two nonempty finite sets
of sizes at most $n$ in a free abelian group, minimize over laws
supported on the respective sets the functional
\begin{equation}\label{eq:potential}
 \Phi(X,Y)=\mathcal D(X,Y)+\lambda(2\log n-H(X)-H(Y)),
 \qquad 0<\lambda<1/20.
\end{equation}
A minimizer exists by compactness. We use Liao's improvement
\cite[Theorem~4]{Liao} of the entropic Marton theorem
\cite[Theorem~1.8]{GGMT}. For laws $P,Q$ on a finite vector space
over $\F_2$, some subspace $V$ satisfies
\[
 d(P,U_V)+d(Q,U_V)\le10d(P,Q),
\]
where $U_V$ is uniform on $V$. Our use of reduction modulo two
follows Green, Manners and Tao \cite[Sections~7 and~9]{GMT}.

\begin{lemma}\label{lem:penalty}
For a minimizer in \eqref{eq:potential}, write $z=\mathcal D(X,Y)$.
Let $\Lambda$ be generated by all differences within the support of
$X$ and all differences within the support of $Y$. Then
\begin{equation}\label{eq:rankcost}
 \rank\Lambda\le K_\lambda z,\qquad
 K_\lambda=\frac{2(1+20\lambda)}{(1+2\lambda)\log 2}.
\end{equation}
If $\mathcal D$ is replaced throughout by $d$, the assertion holds
with $(1+4\lambda)K_\lambda$.
\end{lemma}

\begin{proof}
Translate the two supports separately into $\Lambda$ and choose
lattice coordinates. Let $P,Q$ be the reductions modulo $2\Lambda$.
For any further quotient write $P',Q'$ for the images, including
the original images if the quotient map is the identity. Put
$S'=H(P')+H(Q')$. Conditioning on these images gives
\begin{equation}\label{eq:quotient}
                  d(P',Q')\le\lambda S'.
\end{equation}
Indeed, for either sign, the entropy of $X\pm Y$ is at least
$H(P'+Q')+H(X\pm Y\mid P',Q')$ by the chain rule. The original
distance thus dominates $d(P',Q')$ plus the mean distance of the two
independent conditional laws. Their mean penalty increases by
$\lambda S'$, so minimality proves the claim. In the original ambient
group the conditional laws are taken on subsets of the original
supports, even when the modulus was defined only after translation.

Among subspaces $V\le\Lambda/2\Lambda$ minimize
\[
 J(V)=\log|V|+H(P\bmod V)+H(Q\bmod V).
\]
The minimizing subspace must be the whole space. Otherwise in the
quotient by $V$ we have $S'>0$ since the internal differences generate
the group. Liao's theorem supplies a subspace $W$ there with
\[
 \log|W|+H(P'\bmod W)+H(Q'\bmod W)
 \le S'/2+10d(P',Q')<S',
\]
using $H(P'+U_W)=H(P'\bmod W)+\log|W|$ and \eqref{eq:quotient}.
The preimage of $W$ improves the minimum. Applying the same theorem
in the original space with $S=H(P)+H(Q)$ and $\delta=d(P,Q)$ gives
\[
 (\rank\Lambda)\log 2 \le S/2+10\delta
 \le \frac{1+20\lambda}{1+2\lambda}(S/2+\delta).
\]
In the last inequality use $0\le\delta\le\lambda S$. Now $X+Y$ and
$X-Y$ jointly determine $(X,Y)$ by torsion-freeness. They share
their parity, so
\[
  2\mathcal D(X,Y)=I(X+Y;X-Y)\ge H(P+Q)=S/2+\delta.
\]
This proves \eqref{eq:rankcost}.

For the one-sign version write $z=d(X,Y)$ and put $U=X-X'$,
$V=Y-Y'$ with independent copies. The conditional entropy calculation
in Lemma~\ref{lem:lift}, with the second pair negated, gives
\[
 d(U,V)\le z+\lambda\big(H(U)+H(V)-H(X)-H(Y)\big).
\]
Indeed $d(U,V)$ plus the mean distance of $X\mid U$ and $Y\mid V$
is at most $2z$, and the mean increase of the penalty is the term
multiplied by $\lambda$ above. The entropy increment in parentheses
is $d(X,X)+d(Y,Y)\le4z$ by the entropic triangle inequality
\cite{GMT}. For example, $H(X-X')\le 2H(X-Y)-H(Y)$ follows by
subtracting the conditional entropy of $X-Y$ given $X-X'$ from the
joint entropy of $X-Y,X'-Y$. The conditional entropy is at least
$H(Y)$ by conditioning further on $X,X'$. Since $U,V$ are symmetric,
the parity argument applied to them gives
$2d(U,V)\ge H(P+P'+Q+Q')\ge H(P+Q)$, where primes here denote
independent copies. This proves the other bound.
\end{proof}

\begin{corollary}[Dimension with polynomial retention]\label{cor:dimension}
If $A$ is a finite nonempty subset of $\Z^b$ and $|A+A|\le K|A|$,
then for $0<\epsilon\le1$ there is $A'\subseteq A$ with
\[
 |A'|\ge K^{-24/\epsilon}|A|,\qquad
 \dim_{\rm aff} A'\le(2+\epsilon)\log_2 K.
\]
\end{corollary}
\begin{proof}
Use the one-sign version with sets $A,-A$, $n=|A|$ and
$\lambda=\epsilon/48$. The uniform pair gives value at most $\log K$.
The larger support of a minimizer, reflected if needed, has logarithmic
size at least $\log n-(\log K)/(2\lambda)$. Its affine dimension is
at most the lattice rank, and
$2(1+4\lambda)(1+20\lambda)/(1+2\lambda)\le2+\epsilon$.
\end{proof}

For comparison, \cite[Theorem~1.3 and footnote~2]{GGMT} records
dimension $40\log_2 K$ with absolute polynomial retention. Green
and Tao \cite[Theorem~1.7]{GT} reach a smaller dimension with a different
dependence on $K$ in the size estimate.

\subsection{A joint estimate for size and growth}

\begin{lemma}\label{lem:energylift}
Fix $0<\lambda<1/20$. Let $U\subset\Z$ have $n\ge1$ points, and
$w=\log(n^3/E_2(U))$. For any sufficiently large real parameter $t$
with $w\le 2t$, there are $U'\subseteq U$, $b=\log(n/|U'|)$,
$z\ge0$ and an integer $r\ge0$ such that
\begin{equation}\label{eq:joint}
 z+2\lambda b\le(2+2\lambda)w+o(t),\qquad
 r\le K_\lambda z,\qquad
 |mU'|\le n(2m+1)^r\exp(o(t^2))\quad(m\ge1).
\end{equation}
All errors are uniform in $U,n,m$ for fixed $\lambda$.
\end{lemma}

\begin{proof}
\emph{Initial cost.}
Let $(a,b_0,c,d_0)$ be uniform on the solutions of $a+b_0=c+d_0$
in $U$. Put $S=a+b_0$, $T=a-c=d_0-b_0$. Given $S$, the variables
$a,c$ are independent with a common law symmetric about $S/2$.
Writing $h=H(a\mid S)$, we have
\[
 H(S)+2h=3\log n-w,\qquad H(S)+h\le2\log n,
\]
by conditioning the quadruple and the first pair, respectively.
Thus $h\ge\log n-w$. The same argument with the pairs $(a,c)$
and $(d_0,b_0)$ gives $H(T)\le\log n+w$.
For the two identical laws of $a$ given $S$, the two signs have
equal entropy by symmetry. Their mean $\mathcal D$ is
$H(T\mid S)-h\le2w$. The mean penalty is at most $2\lambda w$.
Consequently a minimizer of \eqref{eq:potential} on $U,U$ has
$\Phi(X,Y)\le(2+2\lambda)w$.

\smallskip\noindent\emph{Growth before lifting.}
Put $G_j=H(jX)+H(jY)-H(X)-H(Y)$ and $z_j=\mathcal D(jX,jY)$.
Average the two signs in the conditional calculation of
Lemma~\ref{lem:lift}. The conditional laws given the two totals
are the same for both signs, so minimality gives $z_j\le z_1+\lambda G_j$.
Applying \eqref{eq:noise} twice gives
$H(3jX)\le3H(jX\pm jY)-2H(jY)$. Average signs and add the estimate
with $X,Y$ interchanged to obtain
\[
 G_{3j}\le G_j+6z_j,\qquad
 G_j=O_\lambda(t j^\theta),\qquad
 \theta=\log(1+6\lambda)/\log3<1/4 .
\]
The growth estimate follows by iteration and monotonicity. In
particular $H(jX\pm jY)\le\log n+O_\lambda(tj^\theta)$, since
both one-sign distances are nonnegative and at most $2z_j$.

\smallskip\noindent\emph{A large region of small phases.}
Take $a_0=M=\lceil t^2\rceil$, and let $\nu$ be the law of
$a_0 X+a_0 Y$. Put $\Omega=\{|\widehat\nu|\ge1/2\}\subset\T$.
The mean relative entropy for translating $a_0 X$ by one more sample,
as in Lemma~\ref{lem:lift}, is $O_\lambda(t a_0^{\theta-1})=o(1)$.
The same holds for $Y$. By Markov and Pinsker there are sets
$S_X,S_Y$ of respective masses $1-o(1)$ on which translates of the
corresponding sum are pairwise $o(1)$ apart in total variation
within each set. On $\Omega$ both factors of $\widehat\nu$ have
modulus at least $1/2$. Hence all differences within either set have
phases $o(1)$ uniformly on $\Omega$.

To bound $|\Omega|$ independently of $n$ apart from a factor $1/n$,
let $V$ have the law of $X$ conditioned on atoms of mass at most
$e^{t^{3/2}}/n$. The discarded mass $u$ satisfies
$u t^{3/2}\le\log n-H(X)+\log2=O_\lambda(t)$ by splitting the
entropy according to the event. Write $Z$ for the sum of $M$
independent samples of $\nu$. By the growth bound with $j=Ma_0$
and $Ma_0+1$,
\[
 H(Z),H(Z+X)\le\log n+O_\lambda(t^{1+4\theta}).
\]
Here $X$ is independent, and one may add one more independent $Y$
for the second estimate. Entropy concavity gives
$(1-u)(H(Z+V)-H(Z))\le H(Z+X)-H(Z)$.
Since $H(Z)\ge H(X)\ge\log n-O_\lambda(t)$, Jensen and Parseval yield
\[
 \frac{\exp(-o(t^2))}{n}
 \le \int_\T|\widehat\nu|^{2M}|\widehat{\mu_V}|^2
 \le |\Omega|+4^{-M}\frac{e^{t^{3/2}}}{n(1-u)},
\]
where $\mu_V$ here denotes the law of $V$. Thus
$|\Omega|\ge n^{-1}\exp(-o(t^2))$.

\smallskip\noindent\emph{Retaining the cost after lifting.}
Anchor $S_X$ and $S_Y$ separately and lift each translated set by
adjoining the centered representatives of its phases on $\Omega$.
Let $C$ be the symmetric convex hull of all internal lifted differences
from the two sets, and $\Lambda_0$ their generated lattice. The proof of
Lemma~\ref{lem:lift} gives injectivity on $2C\cap\Lambda_0$ and
$|C\cap\Lambda_0|\le2/|\Omega|$. In particular both mixed sums and
mixed differences of the conditional laws have unchanged entropies.

Conditioning the two laws on membership in their good sets increases
the cost by at most $o(t)$. Indeed, average over both indicator bits.
The mean conditional entropies of the sum and difference are at most
their unconditional entropies. The marginal entropies drop in total
by at most $2\log2$. Thus the mean cost is at most $\Phi(X,Y)+O(1)$.
Each cost is nonnegative and the good pair has probability $1-o(1)$.

Minimize \eqref{eq:potential} again on the two lifted sets, still
with the original $n$. Let $z$ be the resulting distance, and $r$
the rank of the subgroup of internal differences of the two new
supports. Lemma~\ref{lem:penalty} gives the second bound in
\eqref{eq:joint}. Take $U'$ corresponding to the larger support.
Its logarithmic size dominates the mean marginal entropy, giving
the first bound. Translate this support by one of its points.
The resulting set is contained in $C$ and in the new subgroup.
The residue-class argument of Lemma~\ref{lem:growth} in that
subgroup bounds the $m$-fold sumset by
$(2m+1)^r|C\cap\Lambda_0|$. Projecting proves the last bound.
\end{proof}

\subsection{Using the spectrum at two moments}

We prove the estimates for $\calC_N$ and also track the stronger
condition on the integer images of planar sets. In both cases write
\begin{equation}\label{eq:alpha}
 |A\cap P|\le 2|P|^{1-\alpha}\quad (|P|\le N^2).
\end{equation}
Take $\alpha=1/2$ for $\calC_N$ and $\alpha=1$ for the images in
Corollary~\ref{cor:plane}.

\begin{lemma}\label{lem:block}
Suppose \eqref{eq:alpha} holds. Let $1\le j\le N$, $f=\mu_A^{*j}$, and translate $A$ into $[0,M]$.
Use the Fourier conventions of Section~\ref{sec:collision} modulo
$p>10(NM+N^2+1)$. Let $B'$ be a nonempty set of frequencies with
$|\widehat f|^2\ge v$ for some $v>0$ there. Suppose the integer $T\to\infty$, $T\le N^2$ and
\[
  v|B'|/(8p)>2/(NT^\alpha).
\]
Then with $D_0=B'\cup\{0,1\}$ and $m=T\lceil(L+1)^3\rceil$,
we have $|mD_0|>p/2$ for all sufficiently large $N$.
\end{lemma}

\begin{proof}
Suppose $|mD_0|\le p/2$. Since $v\le1$ and $|B'|\gg p/N^3$ by the
assumption, $\log(|mD_0|/|D_0|)=O(L)$. Telescope in blocks of $T$
additions starting at $TD_0$. There is $W=iTD_0$ with $1\le i<m/T$
and $|W+TD_0|/|W|=1+O(L^{-2})$. Use $\rho$ from
\eqref{eq:rho}. For each $\gamma\in D_0$ and $0\le a<T$ the same
calculation gives $\E_\rho|1-\chi_{a\gamma}(h)|^2=O(L^{-2})$.
Average in $a$, then add the error for $\gamma=1$ to the mean
over $B'$. Since $\rho(0)\le1/2$, some nonzero $h$ has combined
error $o(1)$.

Take $0<|h|\le p/2$. The unit frequency implies $T|h|/p=o(1)$.
Indeed if $|h|/p\ge1/T$ then the modulus of the mean of
$\chi_a(h)$ is at most $1/2$ by the geometric series bound. Otherwise
$|1-\chi_a(h)|\ge4a|h|/p$ for $a\le T/2$, giving the assertion after
squaring and averaging. For $P=P_{|h|,T}$, at least half of $B'$
satisfy $|\widehat\mu_P|\ge1/2$ by Cauchy--Schwarz and Markov.
There is no wraparound in the norm of $f*\mu_P$, since the support
diameter is at most $NM+T|h|<p$. Thus \eqref{eq:transfer} gives
\[
 \frac{v|B'|}{8p}\le\|f*\mu_P\|_2^2\le\frac{2}{NT^\alpha},
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
Take $D_k=O(\sqrt{L\log k})=o(L)$, as we may for a lower bound
in the two regimes. Fix $\lambda<1/20$ positive, take $2j\le k$
and set
\[
 q=D_{2j}-D_j,\qquad t=t_0+q,
\]
with $t_0$ sufficiently large in terms of $\lambda$. All little-oh
errors involving $t$ below refer to $t\to\infty$ and can be bounded
on bounded ranges of $t$. Use $f,p$ as in Lemma~\ref{lem:block}.
The fourth moment of $\widehat f$ is $p e^{-q}/R_j$.
At least half comes from $|\widehat f|^2\ge e^{-q}/2$, by the
second moment. Splitting these frequencies into $O(t)$ levels gives
a set $B$ with $e^{-x-1}\le|\widehat f|^2\le e^{-x}$ and
\begin{equation}\label{eq:level}
 0\le x\le q+1,\qquad
 \log n=\log(p/R_j)+2x-q+O(\log t),\qquad n=|B|.
\end{equation}
Take representatives $U\subseteq\{0,\ldots,p-1\}$. The spectral fourth-moment argument
of Section~\ref{sec:collision}, including the factor two for carries,
gives $E_2(U)\gg e^{-2x}n^4R_j/p$. Apply it again to $f*\widetilde f$,
where $\widetilde f(y)=f(-y)$. Its Fourier transform is
$|\widehat f|^2$ and its reciprocal squared norm is $R_{2j}$.
Thus $E_2(U)\gg e^{-4x}n^4 R_{2j}/p$ as well. It follows that
\begin{equation}\label{eq:twolevels}
 w=\log(n^3/E_2(U))\le\min(q,2x)+O(\log t).
\end{equation}

Use Lemma~\ref{lem:energylift} and let $B'$ be the reduction of $U'$.
Take the least integer $T$ at least
\[
 \exp\left((D_j+q-x+b+C\log t+\log(L+2))/\alpha\right),
\]
with a sufficiently large absolute $C$. Then $T\to\infty$,
$\log T=o(L)$ and the hypothesis of Lemma~\ref{lem:block} holds
with $v=e^{-x-1}$ by \eqref{eq:level}. Consequently
\[
 p/2<|mD_0|\le(m+1)^2|mB'|\le(m+1)^2 n(2m+1)^r\exp(o(t^2)).
\]
Since $r,b=O_\lambda(t)$, taking logarithms gives
\begin{equation}\label{eq:alpha-master}
 \alpha L\le(r+2)(D_j+q-x+b)+o(t^2)+O_\lambda(t\log L).
\end{equation}
Here we used $\log(p/n)\ge L-O(t)$.

At $j=1$, $q=D_2\asymp\sqrt L$ when $k$ is fixed, by
Proposition~\ref{prop:trade} and our assumed upper bound.
Indeed $\Delta(A)\le 2$ by \eqref{eq:alpha} and the trivial
bound for progressions longer than $N^2$.

\smallskip\noindent\emph{Varying the penalty.}
Use the same level $x$ and representatives $U$ for all parameters below, taking a common $t_0$. Write $P(u)$ for the
minimum of \eqref{eq:potential} on $U,U$ with parameter $u$,
and define
\[
 H_*(u)=\frac{P(u)+2u(q-x)}{q},\qquad
 M(u)=\frac{1+20u}{1+2u}.
\]
The initial cost estimate and \eqref{eq:twolevels} imply
$H_*(u)\le 2+3u+o(1)$, since
$2u(q-x)+(2+2u)\min(q,2x)$ is maximized at $x=q/2$.

For fixed $\lambda$ let $b_*$ be half the sum of the two entropy
deficits at the \emph{second} minimum in Lemma~\ref{lem:energylift}.
Thus $b\le b_*$ and $z+2\lambda b_*\le P(\lambda)+o(q)$.
The two final laws project back to $U$ after undoing translations.
The projection preserves the entropy of each law and of either
mixed sign by injectivity on $2C\cap\Lambda_0$ in that proof.
Consequently $P(u)\le z+2u b_*$ for every $u$, regardless of
the lift chosen at $\lambda$. With $y=2(q-x+b_*)/q$ this gives
\begin{equation}\label{eq:prices}
 H_*(u)\le z/q+uy\le H_*(\lambda)-(\lambda-u)y+o(1).
\end{equation}
Using $r\le K_\lambda z$ in \eqref{eq:alpha-master} yields
\begin{equation}\label{eq:pricequad}
 \frac{\alpha L\log2}{q^2}
 \le M(\lambda)(H_*(\lambda)-\lambda y)y+o(1).
\end{equation}
Here $y=O_\lambda(1)$ and $y\ge-2/q$, so any error from a
negative factor is $o(1)$.

Suppose the left side of \eqref{eq:pricequad} has a subsequential
limit at least $39$. The following table uses exact decimals.
\[
\begin{array}{c|c|c|c}
 \lambda & U_0\ \text{with }H_*(\lambda)\le U_0+o(1)
     &Y_0& M(\lambda)(U_0-\lambda Y_0)Y_0\\ \hline
 0.0499&2.15000&15.7&<38.98\\
 0.0450&2.07307&17.2&<38.95\\
 0.0400&1.98707&19.1&<38.94\\
 0.0350&1.89157&21.5&<38.91\\
 0.0300&1.78407&24.8&<38.94\\
 0.0250&1.66007&29.7&<38.94
\end{array}
\]
Start with $H_*(\lambda)\le2+3\lambda+o(1)$ in the first row.
In each row $2\lambda Y_0<U_0$. The quadratic with $U_0$ in place
of $H_*(\lambda)$ is increasing up to $Y_0$, so
\eqref{eq:pricequad} forces $y>Y_0$ eventually along the subsequence.
Equation~\eqref{eq:prices} gives the next bound
$U_0-(\lambda-u)Y_0$ at the next parameter $u$. The last row gives
$H_*(0.02)\le1.51157+o(1)$. At this parameter the maximum of the
quadratic is at most
\[
 M(0.02)\frac{1.51157^2}{4\cdot0.02}+o(1)<38.45+o(1),
\]
a contradiction. This proves
$\liminf D_2/\sqrt L\ge\sqrt{\alpha(\log 2)/39}$.

\smallskip\noindent\emph{Growing orders.}
Now assume $h=\log k\to\infty$. For each $\epsilon>0$ choose
$\lambda$ small enough. From \eqref{eq:joint} and
\eqref{eq:twolevels}, $r\le(4/\log 2+\epsilon)q+O_\epsilon(1)$.
By \eqref{eq:alpha-master},
\[
 \alpha L\le(4/\log2+\epsilon)q D_j+
   O_\epsilon\big(D_j+(q+1)^2+(q+1)\log L\big).
\]
Sum over $j=2^i$ for $0\le i<s=\lfloor\log_2 k\rfloor$,
omitting those with $q>D_k/\sqrt s$. At most $\sqrt s$ indices
are omitted because $\sum q\le D_k$. For the remaining indices,
$\sum q^2\le D_k^2/\sqrt s$ and $\sum qD_j\le D_k^2/2$ by
telescoping the squares. The total error is
$O_\epsilon(sD_k+D_k^2/\sqrt s+(D_k+s)\log L)=o_\epsilon(sL)$
since $D_k=O(\sqrt{Ls})$ and $s=o(L)$. Letting $\epsilon\to0$ gives
\[
 D_k\ge(\sqrt{\alpha/2}-o(1))\sqrt{Lh}.
\]
This proves both assertions, including the stronger planar estimates.
\end{proof}

\subsection{Growth through a quotient lattice}

We next use the fact that a frequency surviving many convolutions
has very small phase variation on the original set. This permits a
first dilation of the lifted spectrum without losing the large
Fourier coefficients. A second dilation has to fill a positive
fraction of the frequency group by Lemma~\ref{lem:block}.
Although the projection can identify many points at either scale,
a comparison of the two growth rates will suffice.

\begin{theorem}\label{thm:fast}
Suppose $h=\log k$ satisfies $\log L=o(h)$ and $h=o(L)$.
Under \eqref{eq:alpha}, for either choice of $\alpha$,
\[
 D_k\ge(\sqrt{2\alpha}-o(1))\sqrt{Lh}.
\]
In particular the lower-bound coefficient is $1$ for $\calC_N$ and $\sqrt2$
for the planar energy problem of Corollary~\ref{cor:plane}.
\end{theorem}

\begin{proof}
Write $M_*=\sqrt{Lh}$ and $D=D_k$. It suffices to treat $D=O(M_*)$.
Fix $0<\delta<1$. Among the powers of two $j$ in
$[k^{1-\delta},k/2]$ there is one with
$q=D_{2j}-D_j=O_\delta(M_*/h)$ by telescoping. Use the modulus $p$
of Lemma~\ref{lem:block} with $f=\mu_A^{*j}$. In particular
$|\widehat\mu_A|^{2j}\ge e^{-q}/2$ on the spectrum $B$ of
\eqref{eq:spectrum}. The argument from \eqref{eq:spectrum} up to the
application of Lemma~\ref{lem:growth} gives a set of integer
representatives $U$ of a subset of $B$, with
\[
 |U|\ge (p/N)e^{-D-O(q+1)},\qquad |U+U|\le e^{O(q+1)}|U|.
\]
Here the parameter called $q$ in Section~\ref{sec:collision}
is $q+\log3$.

Use Lemma~\ref{lem:lift}(ii) on $U$ and anchor the lifted subset at
one point, obtaining $E$ with $0\in E$, $\Lambda=\langle E-E\rangle_\Z$,
$C=\conv(E-E)$ and $r=\rank\Lambda=O(q+1)$. Let $\pi$ denote original
coordinate projection followed by reduction modulo $p$, so that
$|\pi E|=|E|$. Since $(q+1)\log(2+q)=o(M_*)$, we have
\begin{equation}\label{eq:fastlift}
 \log|E|\ge\log(p/N)-D-o(M_*),\qquad
 r\log(2+r)+\log\frac{|C\cap\Lambda|}{|E|}=o(M_*).
\end{equation}
All estimates hereafter allow dependence on $\delta$. In particular
$r\ge1$ for large $N$ by the choice of $p$.

Put $a=\lfloor c\sqrt{j/(q+1)}\rfloor$ for a sufficiently small
absolute $c>0$, and $S=\pi((a+1)(E-E))$. Then
$\log a\ge ((1-\delta)/2-o(1))h$, since $\log(q+1)=O(\log L)$.
We claim that $|\widehat\mu_A|\ge1/2$ on $S$. Indeed, if $X,X'$
are independent uniform points of $A$, the function
\[
 \gamma\longmapsto
 \|1-\chi_\gamma(X-X')\|_{L^2}
 =\sqrt{2(1-|\widehat\mu_A(\gamma)|^2)}
\]
is even and subadditive. On $B$ it is at most
$\sqrt{2(q+\log2)/j}$, and $\pi(E-E)\subseteq B-B$.
This proves the claim. Thus by Parseval and $\pi E\subseteq S$,
\[
 -\log4\le D'=\log\frac{p}{N|S|}\le D+o(M_*).
\]
Take $T=\lceil\exp((D'+\log(L+2)+10)/\alpha)\rceil$ and
$m=T\lceil(L+1)^3\rceil$. We have $T\to\infty$ and
$\log m=D'/\alpha+O(\log L)=o(L)$. Lemma~\ref{lem:block} applied
with $j=1$, $B'=S$ and $v=1/4$ gives $|m(S\cup\{1\})|>p/2$.

We compare this growth with the growth up to scale $a$. For $u\ge0$ set
\[
 g(u)=\log|\pi(e^u C\cap\Lambda)|.
\]
Uniformly in $u$, this function differs from a concave function by
$O(r\log(2+r))$. To see this, the kernel $\Lambda_0$ of $\pi$ in
$\Lambda$ has finite index. With $K=e^u C$, counting fibers and
then taking distinct coset representatives in $K$ and adding
$K\cap\Lambda_0$ gives
\[
 \frac{|K\cap\Lambda|}{|2K\cap\Lambda_0|}
 \le e^{g(u)}\le \frac{|2K\cap\Lambda|}{|K\cap\Lambda_0|}.
\]
For either lattice $H$ let $\lambda_i(H)$ denote its successive
minima for $C$. With $x_+=\max(x,0)$,
\[
 \log|e^u C\cap H|
 =\sum_{i=1}^r (u-\log\lambda_i(H))_+ +O(r\log(2+r)).
\]
The upper estimate follows from the proof of Lemma~\ref{lem:lattice}
using powers of two at least one, strictly exceeding
$2e^u/\lambda_i(H)$. For the lower estimate take integer coefficients
of absolute value at most $e^u/(r\lambda_i(H))$ on the successive
independent vectors. Doubling the radius changes the main term by
at most $r\log2$. Since $\lambda_i(\Lambda)\le1$, the desired
concave function is
\[
 ru-\sum_i\log\lambda_i(\Lambda)
    -\sum_i(u-\log\lambda_i(\Lambda_0))_+ .
\]

We have $g(0)\ge\log|E|$ and $g(\log a)\le\log|S|+o(M_*)$.
For the second inequality, write a point of $aC$ as a combination
of at most $r+1$ points of $E-E$ with nonnegative coefficients
summing to $a$, by Carath\'eodory's theorem. Rounding down and
padding with zero shows
\[
 aC\cap\Lambda\subseteq a(E-E)+((r+1)C\cap\Lambda).
\]
Choose a maximal family of disjoint translates $x+E$ for
$x\in(r+1)C\cap\Lambda$. The set $Y$ of chosen $x$ satisfies
$(r+1)C\cap\Lambda\subseteq Y+(E-E)$ and
\[
 |Y|\le |(r+2)C\cap\Lambda|/|E|=\exp(o(M_*))
\]
by the residue argument of Lemma~\ref{lem:growth} and
\eqref{eq:fastlift}. Projecting proves the inequality.

Finally $m(S\cup\{1\})$ lies in at most $m+1$ translates of
$\pi(m(a+1)C\cap\Lambda)$. Thus with $u=\log a$ and
$v=\log(m(a+1))$ we obtain
\[
 g(v)-g(u)\ge L-o(L),\qquad
 g(u)-g(0)\le D-D'+o(M_*).
\]
Comparing successive secant slopes of the concave approximation,
whose uniform error is $o(M_*)$ by \eqref{eq:fastlift}, gives
\[
 (L-o(L))\log a
 \le (D'/\alpha+O(\log L))(D-D'+o(M_*))
 \le \frac{D^2}{4\alpha}+o(M_*^2).
\]
It follows that $D^2\ge(2\alpha(1-\delta)-o(1))Lh$.
Letting $\delta$ tend to zero proves the theorem.
\end{proof}

\section{Thin shells in translated lattices}\label{sec:shell}

The extra coordinate in Section~\ref{sec:parabola} can be avoided.
We choose a lattice and translate it so that only a small fraction
of shell points occur between two other collinear shell points.
An energy estimate valid for every subset of the enclosing ball
then allows us to delete these points.

\begin{theorem}\label{thm:shell}
Let $k\ge2$ be fixed and use $a_k$ from \eqref{eq:constants}. Then
\begin{equation}\label{eq:shell}
 F_k(N)\le 2\sqrt{2a_k L}-\tfrac14\log L+
 a_k+\log(2\sqrt\pi)+\tfrac14\log(a_k/2)+o(1).
\end{equation}
For $c=\log k$ there is also an $A\in\calC_N$ satisfying,
simultaneously for $0\le j\le k$,
\begin{equation}\label{eq:signed}
 \log\frac{|jA-(k-j)A|}{N}
 \le 2\sqrt{2c L}-\tfrac12\log L+c+\tfrac12\log(2c)+o(1).
\end{equation}
Each conclusion holds also for the corresponding minimum over planar
sets with no three collinear. The two constructions use different
dimensions. Both formulas remain valid for $\log k=o(L^{1/3})$.
\end{theorem}

For example, the constant term in \eqref{eq:shell} at $k=2$ is
$1.01864$ to five decimal places, compared with $-1.38438$ in
\eqref{eq:annulus}. As $N\to\infty$ the new set therefore has
at least $0.09044\sqrt{\log N}$ times the energy of the
thin-annulus graph constructed in Theorem~\ref{thm:annulus}.

The use of a thin shell followed by deletion has precedents in
Elkin \cite{Elkin} and Green and Wolf \cite{GW} for three-term
progressions. Here all ratios of the two legs of a collinear
triple must be handled at once. We choose a random lattice from a
finite family and control both its covering radius and its dual.

\subsection{Deleting points on lines}

Let $c$ be either $a_k$ or $\log k$ and allow $\log k=o(L)$.
Choose an even integer $d$ nearest to $1+\sqrt{2L/c}$, so
$d\to\infty$. Write $V_d$ for the volume of the Euclidean unit ball.
Choose $\sigma>0$ so that the shell
\[
 \mathcal A=\{x\in\R^d:d\sigma^2-w<|x|^2\le d\sigma^2\},
 \qquad w=\frac{d}{2\pi e}\sigma^{2/(d+1)}\exp(-1/\sqrt d)
\]
has volume $(1+1/d)N$. To see this is possible with
$\log\sigma\asymp L/d$, put $B=2\pi e\sigma^2$. Uniformly for
$L/(2d)\le\log\sigma\le 2L/d$, Stirling's formula gives
\[
 \operatorname{vol}(\mathcal A)
 =(1+o(1))\frac{B^{d/2}w}{2\sigma^2\sqrt{\pi d}}
 =(1+o(1)) B^{d/2-1+1/(d+1)}\frac{\sqrt d}{2\sqrt\pi}.
\]
Here $w/\sigma^2=o(1)$ and the endpoint volumes bracket the
required value. Use continuity. Since
$d/2-1+1/(d+1)=d(d-1)/(2(d+1))$, we obtain
\begin{equation}\label{eq:volshell}
 \tfrac d2\log B-L=
 \frac{2L}{d-1}-\tfrac12\log d+\log(2\sqrt\pi)+o(1).
\end{equation}

Choose a prime $p$ between $d^4\sigma^{2/(d+1)}$ and
$3d^4\sigma^{2/(d+1)}$ by Bertrand's postulate.
Take a uniform $d/2$-dimensional linear code $C$ in $\F_p^d$ and form
the determinant-one lattice
\[
 \Lambda=p^{-1/2}\{z\in\Z^d:z\bmod p\in C\},
 \qquad \sqrt p\,\Z^d\subseteq\Lambda\subseteq p^{-1/2}\Z^d.
\]
Given $\Lambda$, take a translate uniformly modulo $\Lambda$.
Its expected number of points in any bounded measurable set equals
the volume, by integrating over a fundamental domain.

Suppose a point $x$ of the translated lattice in $\mathcal A$ lies
strictly between two others there. They are $x-lv$ and $x+nv$
with $l,n$ positive integers and $v$ primitive in $\Lambda$.
Taking the weighted average of their squared lengths gives
$|x|^2+l n|v|^2$, so $l n|v|^2<w$. Also
$\big|2l\,x\cdot v-l^2|v|^2\big|<w$. It follows that
\[
 0<|v|<R=\sqrt w,\qquad |x\cdot(v/|v|)|<w/|v|.
\]
These conditions cover all choices of $l,n$. The density of any
one-dimensional orthogonal projection of a uniform point of
$\mathcal A$ is $O(1/\sigma)$. Indeed, conditional on radius $r$,
the density is maximized at zero with value
$\Gamma(d/2)/(\sqrt\pi\,r\Gamma((d-1)/2))$ for $d\ge3$, and
$r\sim\sqrt d\,\sigma$.

For a fixed nonzero $v\in p^{-1/2}\Z^d$ with $|v|<R<\sqrt p$,
the probability of $v\in\Lambda$ is $(p^{d/2}-1)/(p^d-1)<p^{-d/2}$.
We claim that
\[
 p^{-d/2}\sum_{\substack{v\in p^{-1/2}\Z^d\\0<|v|<R}}|v|^{-1}
 \ll V_d R^{d-1}.
\]
Put $\eta=\sqrt{d/p}/2$. The number of mesh points of length at
most $s$, multiplied by $p^{-d/2}$, is at most $V_d(s+\eta)^d$
by disjoint cubes. For $s\ge d\eta$ this is at most $eV_d s^d$.
Summing in dyadic shells down to $d\eta$ gives the asserted order.
The remaining points contribute at most
$\sqrt p\, V_d((d+1)\eta)^d=o(V_d R^{d-1})$ since
$(d+1)\eta/R\ll d^{-1}\sigma^{-2/(d+1)}$ and
$\sqrt p R\ll d^{5/2}\sigma^{2/(d+1)}$.

By the union bound and integration over translates, the expected
number of middle points divided by $\operatorname{vol}(\mathcal A)$
is at most
\[
 O\left(\frac w\sigma V_d R^{d-1}\right)
 =O\left(V_d w^{(d+1)/2}/\sigma\right)
 =O(\exp(-\sqrt d/2))=o(1/d).
\]
Deleting every such point leaves at least $N$ points for some choice.
Keep any $N$ and undo the translation. We have obtained a set
$A\subset\Lambda$ with no three collinear in a ball of radius
$\sqrt d\,\sigma$ about a real center $y$.

\subsection{Energy after deletion}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:shell}]
First take $c=a_k$. With $m=2k$, $q=m/(m-1)$ and
$t=1/(2m\sigma^2)$, set
\[
 G(\xi)=(\pi/t)^{d/2} e^{-\pi^2|\xi|^2/t},\qquad
 P(\xi)=\sum_{x\in A} e^{2\pi i(x-y)\cdot\xi}.
\]
Let $F$ be a fundamental domain for the dual lattice $\Lambda^*$,
also of volume one. By periodicity of $|P|$ and orthogonality
$\int_F |P|^m=E_k(A)$. The Gaussian transform and H\"older give
\[
 Ne^{-td\sigma^2}\le\int_{\R^d} GP
 \le \int_F G_{\rm per}|P|
 \le E_k(A)^{1/m}\left(\int_F G_{\rm per}^q\right)^{1/q},
 \qquad G_{\rm per}(\xi)=\sum_{h\in\Lambda^*}G(\xi+h).
\]
The first integral is real since it equals
$\sum_{x\in A}\exp(-t|x-y|^2)$. As $q-1\le1$, subadditivity of
the power $q-1$ and unfolding one factor give
\begin{align*}
 \int_F G_{\rm per}^q
 &\le\sum_{h\in\Lambda^*}\int_{\R^d} G(\xi)G(\xi+h)^{q-1}\,d\xi\\
 &=q^{-d/2}(\pi/t)^{(q-1)d/2}
 \sum_{h\in\Lambda^*}\exp(-2\pi^2\sigma^2|h|^2).
\end{align*}
The sum is at most $(1+O(\exp(-2\pi^2\sigma^2/p)))^d$ since
$\Lambda^*\subseteq p^{-1/2}\Z^d$. Even to the power $m-1$ this
is $1+o(1)$, as $\log p+\log m+\log d=o(\log\sigma)$.
Consequently
\[
 \frac{E_k(A)}{N^m}
 \ge (1-o(1)) e^{-d/2}q^{(m-1)d/2}(2\pi m\sigma^2)^{-d/2}
 =(1-o(1)) e^{-a_k d} B^{-d/2}.
\]
This step uses just the ball constraint and the dual lattice
inclusion. It is uniform in the selection of the surviving points.

For the signed sumset bound take $c=\log k$. The covering radius of
$\Lambda$ is at most $\sqrt{dp}/2$ by the other inclusion.
The signed sums lie in a ball of radius $k\sqrt d\,\sigma$ about
$(2j-k)y$. The disjoint interiors of their Voronoi cells give
\[
 |jA-(k-j)A|\le V_d(k\sqrt d\,\sigma+\sqrt{dp}/2)^d
 =(1+o(1))k^d B^{d/2}/\sqrt{\pi d},
\]
since $d\sqrt p/\sigma=o(1)$.

Use lattice coordinates and the maps in the proof of
Corollary~\ref{cor:plane} to obtain integer and planar examples.
The integer image has at most two hits up to length $N^2$, and
the planar image has no three collinear. Under either map the
cardinality is preserved, the energy can only increase and all
signed sumsets can only shrink.

By \eqref{eq:volshell}, the two logarithmic costs are bounded above by
\[
 cd+\frac{2L}{d-1}+
 \begin{cases}
 -\tfrac12\log d+\log(2\sqrt\pi)+o(1),&c=a_k,\\
 -\log d+\log2+o(1),&c=\log k.
 \end{cases}
\]
These estimates hold throughout $\log k=o(L)$. With
$x=\sqrt{2L/c}$, the first two terms equal
$2\sqrt{2cL}+c+c(d-1-x)^2/(d-1)$. The last term is
$O(c^{3/2}/\sqrt L)=o(1)$ if $\log k=o(L^{1/3})$.
Now $\log d=\tfrac12\log(2L/c)+o(1)$ proves both formulas.
\end{proof}

\subsection{A spherical test at order two}\label{sec:test}

One can improve the constant term at order two by replacing the
Gaussian test with a function derived from surface measure.

\begin{theorem}\label{thm:sharpball}
For $a=a_2=\log(3\sqrt3/4)$ and $J_0=27\sqrt6/64$,
\begin{equation}\label{eq:sharpball}
 F_2(N)\le 2\sqrt{2aL}-\tfrac14\log L+
 a+\log(2\sqrt\pi)+\tfrac14\log(a/2)-\log J_0+o(1).
\end{equation}
The same estimate holds for the planar energy minimum in
Corollary~\ref{cor:plane}. The displayed constant term is
$0.98580422\ldots$.
\end{theorem}

\begin{proof}
Use the lattice and ball constructed above with $c=a$, center $y$
and radius $R=\sqrt d\,\sigma$. Here $p=O(d^4)$ and
$\log\sigma\asymp d$. Let $\nu$ be uniform probability measure on
the sphere of radius $R$ centered at zero. Put
\[
 S_d=\frac{2\pi^{d/2}}{\Gamma(d/2)},\qquad
 c_d=\frac{\Gamma(d/2)}{\sqrt\pi\,\Gamma((d-1)/2)}.
\]
The cosine of the angle between two independent samples has
density $c_d(1-u^2)^{(d-3)/2}$ for $-1<u<1$. Changing variables
by $r^2=2R^2(1+u)$ and dividing by $S_dr^{d-1}$ gives the
radial density with respect to Lebesgue measure
\[
 f(r)=(\nu*\nu)(x)=
 \frac{c_d}{S_dR^{d-1}r}\left(1-\frac{r^2}{4R^2}\right)_+^{(d-3)/2},
 \qquad r=|x|>0 .
\]
With $g(v)=v(1-v^2/4)$, Plancherel and polar integration give
\begin{equation}\label{eq:surface}
 J:=\int_{\R^d}|\widehat\nu|^4
 =\frac{c_d^2}{S_dR^d}\int_0^2 g(v)^{d-3}\,dv
 =(J_0+o(1))e^{-ad}B^{-d/2}.
\end{equation}
Indeed $g$ has a unique maximum $e^{-a}$ at $2/\sqrt3$ where
$(\log g)''=-9/4$. Laplace's method gives the integral as
$(1+o(1))e^{-a(d-3)}\sqrt{8\pi/(9d)}$. Use
$c_d^2\sim d/(2\pi)$ and $S_dR^d\sim\sqrt{d/\pi}\,B^{d/2}$.

We claim that
\[
  (\nu*\nu*\nu)(x)\ge(1-o(1))J\qquad (|x|\le R(1+d^{-2})).
\]
At $|x|=R$ the value is exactly $J$ by rotation and averaging
over $x$ with law $\nu$. For $\rho=|x|/R$ the integral is the mean
of $f(R\sqrt{1+\rho^2-2\rho u})$ against the cosine density above.
For $\rho=1$ the range $1/4\le u\le5/12$ contributes $(1-o(1))J$,
by the same substitution $v=\sqrt{2-2u}$ and the same maximum in
\eqref{eq:surface}. On this range of $u$, the distance is maximized
over $0\le\rho\le1+d^{-2}$ at the right endpoint by convexity of
the squared distance. It exceeds the distance for $\rho=1$ by
$O(Rd^{-2})$ there. Since $f$ is decreasing with logarithmic
derivative $O(d/R)$ on this range of boundary distances, retaining
just these angles proves the claim.

Let $\gamma_\tau$ be the centered Gaussian density of covariance
$\tau^2 I_d$ with $\tau=\sigma/d^3$. Write
$H(\xi)=\widehat\nu(\xi)^3\exp(-2\pi^2\tau^2|\xi|^2)$.
Its inverse transform $\nu^{*3}*\gamma_\tau$ is at least
$(1-o(1))J$ on the original ball about zero, since
$\gamma_\tau$ assigns mass $1-o(1)$ to $|x|\le R/d^2$ by the
second moment. Put $Q=[-1/(2\sqrt p),1/(2\sqrt p))^d$.
The translates of $Q$ by $\Lambda^*$ have disjoint interiors.
Consequently $\int_Q |P|^4\le E_2(A)$ by periodicity, with $P$
as above. Also
\[
 \int_{\R^d\setminus Q}|H|\le
 e^{-\pi^2\tau^2/(4p)}\int_{\R^d} e^{-\pi^2\tau^2|\xi|^2}\,d\xi=o(J)
\]
since $|\widehat\nu|\le1$, $\tau^2/p$ grows exponentially in $d$
and $|\log J|=O(d^2)$. Thus
\[
 (1-o(1))NJ\le\left|\int_Q HP\right|
 \le E_2(A)^{1/4}\left(\int_Q|H|^{4/3}\right)^{3/4}
 \le E_2(A)^{1/4}J^{3/4}.
\]
This gives $E_2(A)\ge(1-o(1))N^4J$ for any such selection.
Substitute \eqref{eq:surface} and repeat the optimization following
\eqref{eq:volshell} to obtain \eqref{eq:sharpball}.
\end{proof}

\section{Leading constants for subsets of quadratic shells}\label{sec:obstruction}

The construction in Section~\ref{sec:shell} excludes all collinear
triples. Could we improve its leading constant by keeping some of
the triples allowed by \eqref{eq:sparse}? We first give an energy
bound requiring no restriction on collinearities. We then use the
full progression condition to treat thicker shells.

\begin{theorem}[Quadratic shells in a cube]\label{thm:barrier}
Fix $k\ge2$. Suppose $d\to\infty$, $\log n\asymp d$,
$A\subseteq\{0,\ldots,n-1\}^d$, and
\[
 L=\log |A|=d\log n-o(d^2).
\]
Let $Q(x)=\sum_{i=1}^d b_i(x_i-c_i)^2$ with real $b_i,c_i$ and
$|b_i|\ge1$. Suppose $Q(A)$ is covered by intervals of lengths
at least one and total length $W\le n^2$. Then
\begin{equation}\label{eq:barrier}
 \log\frac{R_k(A)}{|A|}
 \ge a_k d+\log(n^2/W)-o(d).
\end{equation}
In particular, if $\log W=o(d)$, then
\[
 \log\frac{R_k(A)}{|A|}
 \ge (2\sqrt{2a_k}-o(1))\sqrt L.
\]
\end{theorem}

For a cube without the quadratic constraint, the first term in
\eqref{eq:barrier} follows from Shao and Sun
\cite[Corollary~1.1]{SS}. We use their functional form in all but
a vanishing fraction of the coordinates. A restriction estimate
in the remaining coordinates supplies the additional term. The
hypothesis on $L$ permits even a fraction $\exp(-d^{3/2})$ of the
cube.

\subsection{A restriction estimate on the fibers}

For discrete restriction on spheres in fixed dimension see,
for example, Bourgain and Demeter \cite{BD} and Mudgal
\cite{Mudgal}. Pezzi \cite{Pezzi} gives sharp estimates without
a power loss for the square torus in dimension $r\ge5$ when
$q>2r/(r-4)$, including an application to additive energy.
We need a bound with controlled dependence on $r$, for unions
of intervals of values of a diagonal form with arbitrary real
shifts. A direct $TT^*$ argument at $q=2r/(r-5)$ suffices.

Write $e(t)=\exp(2\pi i t)$. The following one-dimensional bound
will also be used for counting points. For real $s$ choose a
reduced fraction $a/b$ with $1\le b\le n$ and
$|s-a/b|\le1/(bn)$ by Dirichlet approximation. Make the choice
measurably and periodically up to integer translation. Write
\[
 J_n(s)=b(1+n^2|s-a/b|).
\]
Then uniformly in real $u,v$,
\begin{equation}\label{eq:gausssum}
 \left|\sum_{j\in\Z} e^{-(j-u)^2/n^2} e(sj^2+vj)\right|
 \ll nJ_n(s)^{-1/2},
 \qquad \int_0^1 J_n(s)^{-5/2}\,ds\ll n^{-2}.
\end{equation}
Indeed set $\theta=s-a/b$. The normalized Fourier coefficients
of $e(aj^2/b)$ modulo $b$ are at most $\sqrt{2/b}$ in absolute
value. On squaring, orthogonality allows only differences $h$
with $b\mid 2h$. After translating the real Gaussian to its center,
the remaining real-line transform is bounded in modulus by
\[
 Cn(1+n^2|\theta|)^{-1/2}
 \exp\left(-c n^2(\xi-v-2u\theta)^2/(1+n^2|\theta|)^2\right)
\]
by completing the square. Poisson summation for the $b$ Fourier
modes samples this bound on $b^{-1}\Z$. The peak has width
$O(1/b)$, giving the first claim. Integrating over all the arcs
modulo one, the second integral is at most
$O(n^{-2}\sum_{b\le n} b\cdot b^{-5/2})$.

\begin{lemma}\label{lem:restriction}
Let $r\ge11$, $\beta=5/(r-5)$, and $q=2(1+\beta)$.
Suppose $D\subseteq\{0,\ldots,n-1\}^r$ satisfies the interval
condition of Theorem~\ref{thm:barrier} for a form in $r$ variables.
For any coefficients $z_x$,
\[
 \left\|\sum_{x\in D}z_x e(x\cdot\xi)\right\|_{L^q(\T^r)}
 \le C^r(Wn^3)^{1/2}\left(\sum_{x\in D}|z_x|^2\right)^{1/2}
\]
with $C$ absolute.
\end{lemma}

\begin{proof}
Take a nonnegative integrable function $\Phi\ge1$ on $[-1,1]$
with bounded Fourier transform supported on $[-1,1]$, for instance
a suitable multiple of $(\sin(\pi x/2)/(\pi x/2))^2$.
For the given intervals of centers $v_j$ and lengths $w_j$ put
\[
 w(x)=e^{-|x|^2/n^2}\sum_j\Phi((Q(x)-v_j)/w_j),\qquad x\in\Z^r.
\]
Then $w\ge e^{-r}$ on $D$. The operator
$Tz=\sum_{x\in\Z^r} w(x)^{1/2}z_x e(x\cdot\xi)$ satisfies
$TT^*g=\widehat w*g$ with the positive-sign convention.
Since $\|T^*g\|_2^2=\langle TT^*g,g\rangle$, it suffices to bound this convolution from $L^{q'}$
to $L^q$ by $O(Wn^3)$, where $q'=q/(q-1)$.

Expand the cutoffs by Fourier inversion. At a fixed real frequency
$t$ the convolution kernel is
\[
 K_t(\xi)=\sum_{x\in\Z^r}e^{-|x|^2/n^2} e(tQ(x)+x\cdot\xi).
\]
The $L^2$ operator norm is at most one by the multiplier bound.
By \eqref{eq:gausssum} its $L^1$ to $L^\infty$ norm is at most
$(Cn)^r\prod_i J_n(b_i t)^{-1/2}$. Interpolating with weight
$1-2/q=5/r$ on this last estimate gives
\[
 \|K_t*\,\cdot\,\|_{L^{q'}\to L^q}
 \le (Cn)^5\prod_i J_n(b_i t)^{-5/(2r)} .
\]
By periodicity, $|b_i|\ge1$ and \eqref{eq:gausssum},
$\int_{-1}^1 J_n(b_i t)^{-5/2}\,dt\ll n^{-2}$ uniformly.
H\"older therefore bounds the integral of the product over
$[-1,1]$ by $O(n^{-2})$. The $j$th cutoff has a Fourier weight
bounded by $O(w_j)$ and supported on $|t|\le1/w_j\le1$.
Summing proves the required bound, since $\sum_jw_j=W$.
Finally use input $z_x/\sqrt{w(x)}$ on $D$ and zero elsewhere.
\end{proof}

\subsection{Combining the fiber and cube estimates}

\begin{proof}[Proof of Theorem~\ref{thm:barrier}]
Set $m=2k$ and $\Delta=d\log n-L$. Choose an integer $r$ tending
to infinity with $r=o(d)$ and $\Delta/r=o(d)$, for example
$r=\lceil\sqrt{d+\Delta}\rceil$. Split $x=(u,v)$ into $d-r$ and
$r$ coordinates. Write $A_u$ for the fiber in $v$, $M_u=|A_u|$
and $F_u(\xi)=\sum_{v\in A_u} e(v\cdot\xi)$. Its intervals are
translates of the original ones. By Lemma~\ref{lem:restriction}
and $|F_u|\le M_u$, as $q<m$ for large $r$,
\begin{equation}\label{eq:fibers}
 \|F_u\|_m^m\le C_k^r (W n^3)^{1+\beta} M_u^{m-1-\beta}.
\end{equation}

By Shao and Sun \cite[Theorem~1.2(i)]{SS} we can choose
$\delta=(a_k-o(1))/\log n$ so that, with $s=m/(m-1-\delta)$,
\[
 \left\|\sum_{j=0}^{n-1} z_j e(jt)\right\|_{L^m(\T)}
 \le \|(z_j)\|_{\ell^s}.
\]
Here their order is $k$ and their $\log C_k$ is our $a_k$.
The inequality extends to any product of these coordinate intervals
by induction, using Minkowski to pass from $L^m(\ell^s)$ to
$\ell^s(L^m)$ since $s\le m$. Apply it in $u$ at each fixed $\xi$
and use the same Minkowski inequality once more. We obtain
\begin{align*}
 E_k(A)
 &\le \left(\sum_u\|F_u\|_m^s\right)^{m/s}\\
 &\le C_k^r(Wn^3)^{1+\beta}
      n^{(d-r)(\beta-\delta)}|A|^{m-1-\beta}.
\end{align*}
The second step uses \eqref{eq:fibers} and the power mean inequality
on the $n^{d-r}$ fibers, since $\beta\ge\delta$ for large $d$.
Taking logarithms and using $r\beta=5(1+\beta)$ gives
\[
 \log\frac{R_k(A)}{|A|}
 \ge \delta(d-r)\log n+(1+\beta)\log(n^2/W)
       -\beta\Delta-O_k(r).
\]
This proves \eqref{eq:barrier}. If $\log W=o(d)$, use
$a_kd+2\log n\ge2\sqrt{2a_kd\log n}\ge2\sqrt{2a_kL}$.
\end{proof}

\subsection{How much can one thicken the shell?}

Consider determinant-one lattices with
\begin{equation}\label{eq:mesh}
 h\Z^d\subseteq\Lambda\subseteq h^{-1}\Z^d,\qquad
 1\le h=\exp(o(d)).
\end{equation}
For $\log\sigma\asymp d$, $B=2\pi e\sigma^2$, take any translate
$y+\Lambda$ and define
\[
 S(W)=(y+\Lambda)\cap\{x:d\sigma^2-W<|x|^2\le d\sigma^2\},
 \qquad 1\le W\le\sigma^2.
\]
Here $h$ denotes a lattice spacing parameter. A progression in the translate means $x+jv$ for $0\le j<T$
with $x\in y+\Lambda$ and $0\ne v\in\Lambda$.

\begin{corollary}\label{cor:shellbar}
For fixed $k\ge2$ let $\varnothing\ne A\subseteq S(W)$ and $L=\log |A|$.
In either of the following cases,
\begin{equation}\label{eq:optimal}
 \log\frac{R_k(A)}{|A|}\ge(2\sqrt{2a_k}-o(1))\sqrt L.
\end{equation}
\begin{enumerate}
\item[(i)] $\log W=o(d)$ and $L/(d\log\sigma)\to1$.
There is no condition on collinear points.
\item[(ii)] $A$ meets every progression of length $T$ in at most
$\sqrt{2T}$ points and
\[
 |A|\ge B^{d/2}(W/\sigma^2)\exp(-o(d)).
\]
In this case necessarily $\log W=o(d)$.
\end{enumerate}
\end{corollary}

\begin{proof}
In (i), subtract $y$, multiply by $h$ and translate by an integer
vector. The set lies in a cube of side
$n=\lceil 2h\sqrt d\,\sigma\rceil+2$ with a translated squared
length constraint of width $h^2W$. All additive energies are
unchanged. Since $\log n=\log\sigma+o(d)$, the hypotheses of
Theorem~\ref{thm:barrier} hold.

For (ii), first note the uniform upper bound
\begin{equation}\label{eq:anncount}
 \#\{x\in y+\Lambda:\big||x|^2-d\sigma^2\big|\le 3W\}
 \ll B^{d/2}(W+h^2)/\sigma^2.
\end{equation}
Split the translate into its $h^d$ cosets modulo $h\Z^d$.
Write $x=h(z+\eta)$ in one coset, with $z\in\Z^d$. Set
$S=\sigma/h$ and $U=3W/h^2$. Majorize the constraint by
$\Phi((|z+\eta|^2-dS^2)/U)$ as in Lemma~\ref{lem:restriction}
and insert the Gaussian weight $e^{-|z+\eta|^2/(2S^2)}$ at cost
at most $e^{d/2+3/2}$. After Fourier inversion, in $d-5$
coordinates the absolute Gaussian mass is $\sqrt{2\pi}S+O(1)$
by integral comparison. For the remaining five use
\eqref{eq:gausssum} with $n$ replaced by $\sqrt2 S$, rounding
down in the Dirichlet bound. The proof there is unchanged for a
real Gaussian scale, with an absolute factor in the arc widths.
These five factors are bounded together by
$O(S^5 J_{\lfloor\sqrt2 S\rfloor}(t)^{-5/2})$.
Integrating with weight $O(U)$ on $|t|\le1/U$ gives
$O(S^5(U+1)/S^2)$ by periodicity. Since $d/S=o(1)$, summing the
coset bounds proves \eqref{eq:anncount}.

Put $s=\sqrt W$. We can suppose $s>d^5$.
Partition space into half-open cubes of side $s$ using a random
shift. Some shift keeps at least $(1-2/d^2)^d|A|$ points at
distance at least $s/d^2$ from every face of their respective cubes.
For each occupied cube of center $x_0$ there is $0\ne v\in\Lambda$
such that
\[
 |v|\le d,\qquad |v\cdot x_0|\le1.
\]
Indeed some translate of a radius $d/2$ ball contains at least
$V_d(d/2)^d=\exp(\tfrac12d\log d+O(d))$ lattice points by averaging.
Their inner products with $x_0$ lie in an interval of length at most
$d|x_0|\le \exp(O(d))$ since the cube meets $S(W)$. Subtract two points in a common
unit interval.

For each retained $x$ take the $m=\lfloor s/d^4\rfloor$ images
$x+jv$, $0\le j<m$, using its cube's direction. They stay in that
cube, and the change in squared length is at most
\[
 2m(1+d^{3/2}s)+m^2d^2\le2W .
\]
Any image determines the cube, hence the direction, and has at most
$\sqrt{2m}$ preimages by the progression hypothesis. By
\eqref{eq:anncount} this proves
\begin{equation}\label{eq:thickness}
 |A|\sqrt m\ll B^{d/2}(W+h^2)/\sigma^2.
\end{equation}
Comparison with the size hypothesis gives $W^{1/4}\le\exp(o(d))$.
The upper and lower point counts now give $L/(d\log\sigma)\to1$
and (i) applies.
\end{proof}

Before encoding, the energy examples of Theorem~\ref{thm:shell}
meet (i) and (ii) at fixed $k$ by \eqref{eq:volshell} and the
absence of collinear triples. Thus \eqref{eq:optimal} is sharp in both classes.
Under an affine encoding that is injective on the point set, if
at most $M$ distinct original $k$-sums map to a single value, the
energy increases by at most $M$ by Cauchy--Schwarz in each fiber.
Hence the conclusion persists for $\log M=o(d)$. This covers the
large-base encodings used here. In (ii) the progression hypothesis
also follows from \eqref{eq:sparse} for the encoded set, as any
progression having at least two hits has nonzero image step.

Here is a quantitative necessary condition. Under the assumptions
of Theorem~\ref{thm:barrier} with $k=2$, consider such an encoding
$\pi$ of $A$ with multiplicity bound $M$. If for fixed $\epsilon>0$
\[
 \log\frac{R_2(\pi A)}{|A|}\le (2\sqrt{2a_2}-\epsilon)\sqrt L,
\]
then
\begin{equation}\label{eq:tradeoff}
 \log W+\log M\ge\epsilon\sqrt L+
  \big(\sqrt{a_2d}-\sqrt{2\log n}\big)^2-o(d).
\end{equation}
Indeed, apply \eqref{eq:barrier}, lose at most $\log M$ and use
$L\le d\log n$. In the lattice setting of \eqref{eq:mesh}, use
the cube from case (i) whenever $L/(d\log\sigma)\to1$. The extra
$2\log h$ is absorbed in $o(d)$. If $\log M=o(d)$ and the image
satisfies \eqref{eq:sparse}, then $\log W\gg d$, and
\eqref{eq:thickness} forces
\[
 \frac{|A|}{B^{d/2}W/\sigma^2}\le W^{-1/4}\exp(o(d)).
\]
Thus a thick shell in this regime would have to lose an
exponential fraction of its volume scale.

One can test \eqref{eq:tradeoff} on typical collisions instead of
the worst fiber. Let $r(s)$ count ordered pairs in $A$ with sum
$s$. Write $s\mapsto y$ if that pair sum projects to $y$, and put
\[
 R(y)=\sum_{s\mapsto y}r(s),\qquad
 m(y)=\frac{R(y)^2}{\sum_{s\mapsto y}r(s)^2}
 \quad(y\in \pi A+\pi A).
\]
Choose a uniform ordered additive quadruple in the image and let
$Y$ be its common sum. Then $\Pr(Y=y)=R(y)^2/E_2(\pi A)$, so for
$G=E_2(\pi A)/E_2(A)$ we have
\[
 \mathbb E[1/m(Y)]=1/G,\qquad
 \Pr\{m(Y)<G e^{-t}\}\le e^{-t}\quad(t>0).
\]
As the derivation of \eqref{eq:tradeoff} works with $G$ in place
of $M$, taking $t=\sqrt d$ shows that the same inequality holds
with $M$ replaced by $m(Y)$ with probability $1-o(1)$, after
adjusting the $o(d)$ term. Thus a few exceptional fibers carrying
negligible collision probability cannot suffice.

\subsection{Large collision gains with allowed collinear triples}

The multiplicity qualification after Corollary~\ref{cor:shellbar}
is significant. We give an example where a projection creates
many collisions and the image uses the freedom to have three hits
in a five-term progression.

\begin{proposition}\label{prop:fold}
There are $N$-point sets $X$ on integer spheres as in
Corollary~\ref{cor:shellbar}(i) and integer linear maps $\pi$
injective on $X$, along a sequence $N\to\infty$, such that
$A=\pi X\in\calC_N$. The set $A$ splits into disjoint triples
$\{x,x+h,x+4h\}$ with a common $h>0$. Writing $L=\log N$, we have
\[
 \log\frac{E_2(A)}{E_2(X)}=(1+o(1))\frac{L}{\log L},
 \qquad
 \log\frac{R_2(A)}N=(2\sqrt{2a_2}+o(1))\sqrt L.
\]
\end{proposition}

\begin{proof}
Let $d\to\infty$ through even integers and take
$\sigma=\exp(a_2d/2)$, $B=2\pi e\sigma^2$.
We first choose $X_0\subset\Z^d$ on one sphere with squared radius
$j\in[(d-1)\sigma^2,d\sigma^2]$ such that
\[
 \log|X_0|=\tfrac d2\log B-2\log\sigma+O(\log d),\qquad
 \log\frac{R_2(X_0)}{|X_0|}=a_2 d+2\log\sigma+o(d).
\]
Indeed the annulus contains $\gg B^{d/2}/\sqrt d$ lattice points
by the unit cube bounds and $1-(1-1/d)^{d/2}\to1-e^{-1/2}$.
Pigeonhole among its $O(\sigma^2)$ squared lengths and trim to
the indicated size. The ball energy bound in the proof of
Theorem~\ref{thm:shell}, with $\Lambda=\Z^d$ and dual mesh one,
gives the upper bound on logarithmic cost. The matching lower bound
is Theorem~\ref{thm:barrier}, with side length
$\lceil2\sqrt d\,\sigma\rceil+2$ and $W=1$, after translation.

Put $b=\lfloor d/\log d\rfloor$, $M=\lfloor\sigma\rfloor$ and
$Y=M^b$. Apply Theorem~\ref{thm:construction} with $k=2$ and
$t=1/2$, subtract $Y$, and discard the possible point $Y$.
The resulting $U\subseteq\{0,\ldots,Y-1\}$ satisfies
\[
 \log |U|=\tfrac12\log Y+O(\sqrt{\log Y}),\qquad |2U|\le Y^{1/2}
\]
and the progression condition \eqref{eq:sparse}.
Let $V\subseteq\{0,\ldots,M-1\}^b$ be the base-$M$ digit vectors
of $U$. They inherit the progression condition by evaluation at
$M$, since a progression with two hits must have nonzero evaluated
step. For a fixed sum in $2U$, each digit of its preimage in $2V$
is determined modulo $M$ once the preceding digits are chosen.
There are at most two choices per digit. Consequently
\[
 \log\frac{R_2(V)}{|V|}\le \log\frac{|2V|}{|V|}
 \le b\log 2+O(\sqrt{\log Y})=o(d).
\]

Set $T=\{0,1,4\}$. The shortest progression containing $T$ has
length five. Hence $Z=X_0\times V\times T$ satisfies the same
progression bound, by projecting any progression to a factor
with nonzero step. Encode $Z$ into $\Z$ by a linear functional
as in Corollary~\ref{cor:plane}, retaining all two-sum equalities
in both directions. More explicitly, we avoid zero on nonzero
differences of pair sums and on each nonzero vector
$u(y-x)-v(z-x)$ with $x,y,z\in Z$ and $1\le v<u\le N^2$,
where $N=|Z|$. In any progression with two or more hits of the
image and length at most $N^2$, these relations put all source
points at the same relative indices on a line. For clarity, if
the indices are $i_1<\cdots<i_s$ and $g$ is the gcd of
$i_j-i_1$, the vector step after dividing the index gaps by $g$
is integral by B\'ezout's identity. The resulting source progression
has no greater length. Longer progressions are automatic.
We can choose the coefficient of the last coordinate positive,
so the image $A$ has the stated partition. As energies multiply
on products, its cost is $a_2d+2\log\sigma+o(d)$.
Since $L\sim d\log\sigma$, this gives the asserted leading term.

Finally we realize $A$ as the image of a set on a single sphere.
Choose an odd prime $M<p<2M$ and append to each $(v,t)\in V\times T$
the $b$ least nonnegative residues $v_i^2\bmod p$. Append four
more integer coordinates so that the squared norm of this entire
block is $H=10bp^2$, using Lagrange's four-square theorem and one
fixed choice per point. Call the resulting set $Z_1$ and put
$X=X_0\times Z_1$. Dropping the added coordinates and applying
the encoding above gives the required $\pi$. In dimension
$D=d+2b+5\sim d$, put $\sigma'=\sqrt{(j+H)/D}\sim\sigma$.
Then $L/(D\log\sigma')\to1$, giving case (i) with lattice
$\Z^D$ and width one.

A pair sum of the lifted block determines the two digits at
each position up to order. Indeed their sum and sum of squares
modulo $p$ determine their product and thus their unordered pair,
since $p$ is odd and the digits are smaller than $p$. There are
at most $9\cdot 2^b$ ordered representations, so
\[
 |Z_1|^2\le E_2(Z_1)\le 9\cdot 2^b|Z_1|^2.
\]
By the product formulas, the logarithmic gain is therefore
$\log|V|+O(b+\sqrt{\log Y}+1)\sim d\log\sigma/(2\log d)
\sim L/\log L$.
\end{proof}

More generally, taking any $b\to\infty$ with $b=o(d)$ gives
logarithmic gain $(1+o(1))bL/(2d)$ by the same argument,
since $b+\sqrt{\log Y}=o(d)$. The gain removes the cost
introduced in the lifted block.
The factor $X_0$ still contributes the whole leading term after
projection.

\section{Projection and selection in thicker shells}\label{sec:projectionnew}

In the example of Proposition~\ref{prop:fold} a large gain was
offset by an equally large extra cost in the source. Here we
compute the gain for sources with nearly maximal size on the
sphere. For a projection along a single direction, the remaining
question is how many points survive the progression tests. We
relate arbitrary selection in a thick shell to projection along
two directions and prove restrictions on several selection rules.
Finally we estimate the gain in terms of the geometry of the
kernel. Throughout this section put
$D_k(U)=\log(|U|^{2k-1}/E_k(U))$.

\subsection{Projecting an integer sphere along one direction}

We now consider a source for which the logarithmic gain can be
computed to within $o(d)$ before checking sparsity. The source
has a single squared length. The projection is orthogonal along
a primitive lattice vector. The constants below use $a=a_2$.

\begin{theorem}\label{thm:oneprojection}
Let $\log\sigma\asymp d$, $B=2\pi e\sigma^2$ and
$a=\log(3\sqrt3/4)$. Let $v\in\Z^d$ be primitive with
$1\le |v|\le\sigma$, let $\pi_v$ denote orthogonal projection onto
$v^\perp$, and put
\[
 S_j=\{x\in\Z^d:|x|^2=j\},\qquad
 C_d=ad+2\log\sigma,\qquad g=\log(\sigma/|v|).
\]
For some integer $j\in[(d-1)\sigma^2,d\sigma^2]$ one can choose
$X\subseteq S_j$ on which $\pi_v$ is injective with
$|X|\gg B^{d/2}/(\sigma^2\sqrt d)$.

For any $j$ in this interval and any $X\subseteq S_j$ on which
$\pi_v$ is injective, suppose
\begin{equation}\label{eq:rankonesize}
 L=\log|X|=\tfrac d2\log B-2\log\sigma-\lambda d+o(d)
\end{equation}
for a fixed $\lambda\ge0$. With $A=\pi_v X$ we have
\begin{align}
 C_d-o(d)&\le D_2(X)\le C_d+\lambda d+o(d),
 \label{eq:rankoneorig}\\
 C_d-g-o(d)&\le D_2(A)\le C_d-g+\lambda d+o(d).
 \label{eq:rankoneimage}
\end{align}
In particular, for $\lambda=0$ the logarithmic energy gain
$\log(E_2(A)/E_2(X))$ is $g+o(d)$.

Every line meets $\pi_v S_j$ in at most $\exp(O(d/\log d))$
points. Consequently \eqref{eq:sparse} for $A$ in the lattice
$\pi_v\Z^d$ need only be checked on progressions of at most
$\exp(Cd/\log d)$ terms with arbitrary nonzero lattice step,
for some $C$
depending only on an upper bound for $(\log\sigma)/d$.
\end{theorem}

\begin{proof}
The integer points in the stated annulus number
$\gg B^{d/2}/\sqrt d$. Indeed, comparing balls with their unit
cube approximations changes their radii by at most $\sqrt d/2$,
giving relative errors $O(d/\sigma)$. The ratio of inner and outer
volumes tends to $e^{-1/2}$ and the outer volume is asymptotic to
$B^{d/2}/\sqrt{\pi d}$. Pigeonhole among $O(\sigma^2)$ squared
lengths. Every line parallel to $v$ meets a sphere in at most two
points, so one may keep at least half of the chosen layer.

The lower bound in \eqref{eq:rankoneorig} follows from
Theorem~\ref{thm:barrier} after translation into a cube of side
$\lceil2\sqrt d\,\sigma\rceil+2$, taking $W=1$. Indeed \eqref{eq:rankonesize}
gives the required logarithmic size. In a fiber of the projected
pair sums, distinct original sums are separated by at least $|v|$,
since $\Z^d\cap\R v=\Z v$. There are at most
$1+4\sqrt d\,\sigma/|v|$ of them. Cauchy--Schwarz gives
$E_2(A)\le (1+4\sqrt d\,\sigma/|v|)E_2(X)$, proving the lower bound
in \eqref{eq:rankoneimage}.

To check the upper bounds, let $U$ be either $X$ or $A$, let $r$
be the corresponding ambient dimension $d$ or $d-1$, and let
$\Gamma$ be the lattice $\Z^d$ or $\pi_v\Z^d$, respectively.
In the second case a basis of $\Z^d$ beginning with $v$ projects,
after dropping $v$, to a basis of $\Gamma$, so its covolume is
$1/|v|$. Its dual in $v^\perp$ is $\Z^d\cap v^\perp$. Thus
in both cases the dual theta sum at scale $\sigma$ is bounded by
\[
 \sum_{w\in\Z^d}\exp(-2\pi^2\sigma^2|w|^2)=1+o(1).
\]
Apply the Gaussian calculation in the proof of
Theorem~\ref{thm:shell} with $k=2$ in dimension $r$. For clarity,
orthogonality integrates the fourth power over a dual fundamental
domain to $E_2(U)/\det\Gamma$. The spatial lower bound with
$t=1/(8\sigma^2)$ is $|U|e^{-d/8}$ since $|x|^2\le d\sigma^2$
on $U$. Compared with dimension $r$ and radius $\sqrt r\,\sigma$,
this introduces the factor $e^{-(d-r)/2}$ after taking fourth
powers. Hence
\[
 E_2(U)\ge (1-o(1))(\det\Gamma)|U|^4
              e^{-(d-r)/2-ar} B^{-r/2}.
\]
Inserting \eqref{eq:rankonesize} yields the two upper bounds.

We finish with a uniform bound on the number of hits on a line.
Set $D=|v|^2$, $z=D\pi_v x=Dx-(x\cdot v)v$ and $h=x\cdot v$.
Then $z\in\Z^d$ and
\[
 |z|^2+D h^2=D^2j.
\]
If a line in the dilated image has two hits, all its integral
points are $z_0+\ell w$ with $\ell\in\Z$, one hit $z_0$, and
a primitive $w\in\Z^d$ of length at most $2D\sqrt j$. Each hit
gives
\[
 (|w|^2\ell+w\cdot z_0)^2+D|w|^2 h^2
  = |w|^2(D^2j-|z_0|^2)+(w\cdot z_0)^2=:n_0.
\]
Here $0<n_0\le4D^4j^2$ since zero allows at most one hit.
The quantity $|w|^2\ell+w\cdot z_0$ determines $\ell$.

For positive integers $m,n$, the equation $u^2+mb^2=n$ has
at most $16\tau(n)$ integer solutions, where $\tau$ is the
divisor function. To see this, absorb any square factor of $m$
into $b$ and count solutions with squarefree $m$. For a primitive
solution, $b$ is invertible modulo $n$ and $u/b$ is a square root
of $-m$ there. We may handle $n=1$ directly. Each odd prime power
dividing $n$ gives at most two roots modulo that power, since unit
roots lift uniquely and primes dividing $m$ can occur only to the
first power. A power of two gives at most four roots. Indeed for
odd roots $s,t$ one of $s-t,s+t$ has 2-adic valuation one, so
$s\equiv\pm t$ modulo half the power of two. For even $m$ there
are no roots modulo four. The Chinese remainder theorem gives at
most $4\cdot2^{\omega(n)}$ roots, where $\omega$ counts distinct
prime divisors. Two solutions giving the same root have determinant
divisible by $n$ and of absolute value at most $n/\sqrt m$ by
scaling the second coordinate by $\sqrt m$. They are parallel
unless $m=1$ and the vectors are perpendicular. Thus there are at
most four solutions per root. Summing over possible common divisors
uses $\sum_{b^2\mid n}2^{\omega(n/b^2)}=\tau(n)$, as is seen on
prime powers.

Now $\log n_0=O(d)$. In the divisor product, primes up to
$\sqrt d$ contribute at most $O(\sqrt d\log d)$ to its logarithm.
Larger primes occur with total multiplicity $O(d/\log d)$.
This proves the line bound, whose square suffices as a cutoff for
\eqref{eq:sparse}.
\end{proof}

\begin{corollary}\label{cor:rankonecriterion}
For every sufficiently large integer $d$, suppose that
$j$, $v$ and $X\subseteq S_j$ are as in Theorem~\ref{thm:oneprojection},
with $\pi_v$ injective on $X$, \eqref{eq:rankonesize} satisfied
and $\pi_v X$ passing the short progression tests there. Suppose
$\log\sigma=cd+o(d)$ and $\log|v|=bd+o(d)$ for fixed
$c>0$, $0\le b\le c$. Then
\[
 \limsup_{N\to\infty}\frac{F_2(N)}{\sqrt{\log N}}
 \le \frac{a+c+b+\lambda}{\sqrt c}.
\]
For $c=a/2$, the source has the optimal shell coefficient when
$\lambda=0$, and the projected bound beats $2\sqrt{2a}$ whenever
$b+\lambda<a/2$. In particular the conditional coefficient at $b=\lambda=0$,
$c=a/2$ is $3\sqrt{a/2}$. If one can choose $c=a+\lambda$
at $b=0$, the coefficient becomes $2\sqrt{a+\lambda}$, an
improvement for $\lambda<a$. The existence assertion of
Theorem~\ref{thm:oneprojection} alone provides no sparsity.
\end{corollary}

\begin{proof}
Write $N_d=|X|$. Encode $A$ in integer lattice coordinates and
then in $\Z$ as in Proposition~\ref{prop:fold}, preserving
\eqref{eq:sparse} and the energy. The bound for $N_d$ follows
from \eqref{eq:rankoneimage} and $\log N_d\sim cd^2$.
For general $N$, take the last $d$ with $N_d\le N$.
Then $\log(N/N_d)=o(d^2)$ since $N<N_{d+1}$.
Take the product with a set of $\lceil N/N_d\rceil$ points
satisfying \eqref{eq:sparse} and of cost $o(d)$ by
Theorem~\ref{thm:energy}, using a singleton if needed.
The product remains sparse by projection to a factor with
nonzero step, and the costs add. Encode it as before.
Its size lies between $N$ and $2N$, so a uniform $N$-point
subset retains in expectation at least a fixed positive fraction
of the energy, as each quadruple uses at most four points.
The additional cost is $O(1)$. This gives the claimed limsup.
\end{proof}

Even a projection with no three equally spaced points can fail
the short tests. For example, omitting $t$ from the integer
hemisphere $x^2+y^2+t^2=6$, $t\ge0$, gives the twelve points
with $(|x|,|y|)$ equal to $(1,1),(1,2)$ or $(2,1)$.
In each coordinate the set of possible values is
$\{-2,-1,1,2\}$, which has no nonconstant three-term progression.
But the row $y=1$ contains four hits in five consecutive positions.
The same holds for $y=-1$, so at least two points must be removed.

\subsection{Two omitted coordinates suffice for arbitrary thinning}

For comparison, consider $A\subseteq S(W)$ for the ordinary
integer lattice, with $\log\sigma=cd+o(d)$, $\log W=wd+o(d)$
and
\[
 \log|A|=\tfrac d2\log B-2\log\sigma+(w-\mu)d+o(d)
\]
for constants $c>0$, $0\le w\le 2c$ and $\mu\ge0$. By
Theorem~\ref{thm:barrier} and the Gaussian ball estimate,
\begin{equation}\label{eq:thickwindow}
 a+2c-w-o(1)\le D_2(A)/d\le a+2c-w+\mu+o(1).
\end{equation}
For $w>0$, sparsity forces $\mu\ge w/4$ by
\eqref{eq:thickness}. At $c=a/2$ it would suffice to realize
$\mu<w$ for all large $d$, using the interpolation in
Corollary~\ref{cor:rankonecriterion}. This is a sufficient
condition on size. The upper estimate need not be sharp for a
particular selection.

An arbitrary selection in a thick shell leads to a projection
problem with only two omitted coordinates. We keep both the
cardinality and the energy up to polynomial factors in $d$.

\begin{proposition}\label{prop:twosquares}
Let $\log\sigma\asymp d$, $R=\sqrt d\,\sigma$, $1\le W\le\sigma^2$,
and let $\varnothing\ne A\subset\Z^d$ lie in
$R^2-W<|x|^2\le R^2$. There are $U\subseteq A$, an integer
$J=R^2+O(W)$ and a set
\[
 X=\{(x,s_x,t_x):x\in U\}\subseteq\Z^{d+2},\qquad
 |x|^2+s_x^2+t_x^2=J,
\]
such that, with $h=1+\log W$,
\begin{align}
 |U|&\gg |A|h^{-15},\qquad E_2(U)\gg E_2(A)h^{-60},
 \label{eq:twosquares}\\
 0&\le D_2(X)-D_2(U)\le\log W+O(1).\nonumber
\end{align}
In particular $D_2(U)\le D_2(A)+O(\log d)$. Every progression
bound on $A$ passes to the projection $U$ of $X$ by inclusion.
\end{proposition}

\begin{proof}
Put $w=\lceil W\rceil$ and $j_0=\lceil R^2\rceil$. For a
uniform integer $J$ in $[j_0-w,j_0+Cw]$, with $C$ a sufficiently
large absolute integer, let $U_J$ consist of those $x\in A$
for which $J-|x|^2$ is a sum of two integer squares. We claim
that for any $x,y\in A$, including $x=y$,
\begin{equation}\label{eq:doublecover}
 \Prob(x,y\in U_J)\ge p=c h^{-15}
\end{equation}
for an absolute $c>0$.

Write $m=|y|^2-|x|^2$, so $|m|\le w$. There are $\gg w$
primitive vectors $a\in\Z^2$ with $|a|\asymp\sqrt w$ and
$|a|^2\equiv m\bmod2$. Indeed take both coordinates in
$[\sqrt w/2,\sqrt w]$, the first odd and the second of the
required parity. The proportion with a common odd prime factor
is at most
$\sum_{j\ge3}j^{-2}+O(w^{-1/2}\log(2w))$ by counting multiples
of each odd prime up to $\sqrt w$. For bounded $w$ use $(1,0)$
or $(1,1)$ and adjust constants.
Choose $b\in\Z^2$ with $a\cdot b=m$ and $b\equiv a\bmod2$.
Indeed write $b=a+2z$ and use primitivity to solve for $z$.
Adding multiples of twice the quarter turn of $a$ gives
$|b|\le |m|/|a|+|a|\ll\sqrt w$. Thus
$u=(b+a)/2$ and $v=(b-a)/2$ give $\gg w$ distinct pairs
satisfying $|u|^2-|v|^2=m$ and $|u|^2,|v|^2\ll w$.
Each pair supplies $J=|x|^2+|u|^2=|y|^2+|v|^2$ in our interval.

Let $r(t)$ count representations by two squares, with $r(0)=1$
and $r(t)=0$ for $t<0$. For $t>0$ we have $r(t)\le16\tau(t)$
by the proof of Theorem~\ref{thm:oneprojection}. Also
\[
 \sum_{0\le t\le (C+1)w}r(t)^4\ll w h^{15}.
\]
Indeed $\tau(t)^4\le\tau_{16}(t)$, where $\tau_{16}$ counts
ordered factorizations into sixteen positive integers. On prime
powers this follows by comparing the ratios of successive terms,
$(1+1/j)^4\le1+15/j$ for $j\ge1$. Sum over the first fifteen
factors using the harmonic series. Cauchy--Schwarz now bounds
the sum over $J$ of $r(J-|x|^2)^2r(J-|y|^2)^2$ by $O(wh^{15})$.
A second application to the $\gg w$ pairs proves
\eqref{eq:doublecover}.

Keep only choices with $|U_J|\ge p|A|/2$. For each $x\in A$,
\eqref{eq:doublecover} gives
$\E[\ind_{U_J}(x)|U_J|]\ge p|A|$. The discarded choices
account for at most $p|A|/2$, so the probability of keeping
$J$ and covering $x$ is at least $p/2$. The mean of the retained
indicators, setting discarded terms to zero, thus dominates
$(p/2)\ind_A$. Its fourth Fourier moment is at least
$(p/2)^4 E_2(A)$ by expanding with nonnegative coefficients.
By the triangle inequality in $L^4$ some retained $U_J$ has
at least this much energy. Choose one representation per point
of $U=U_J$. Since $|s_x|,|t_x|\ll\sqrt W$, each projected pair
sum has only $O(W)$ possible lifts. Cauchy--Schwarz gives the
remaining bound.
\end{proof}

Thus a fixed improvement of the coefficient in units of
$\sqrt{\log|A|}$, when $\log|A|\asymp d^2$, would survive passage
to such a projection. The lifted source need not have the
near-maximal size in Theorem~\ref{thm:oneprojection}.

\subsection{Selection by additive data before projection}

We give a restriction that applies simultaneously to a thick shell
and to images of individual spheres. An additive map may record,
for instance, several integer heights and residue classes. The
choice of squared lengths can depend arbitrarily on its value.

\begin{theorem}\label{thm:filter}
Fix $k\ge2$, let $n$ be a positive integer with $\log n\asymp d$,
and set $\mathcal B=[-n,n]^d\cap\Z^d$. Let $\phi:\Z^d\to G$ be a
homomorphism to an abelian group with $\log|\phi(\mathcal B)|=o(d^2)$.
For any $\mathcal F\subseteq G\times\{0,\ldots,n^2\}$ form
\[
 X=\{x\in\Z^d:(\phi(x),|x|^2)\in\mathcal F\},\qquad
 L=\log|X|=d\log n-o(d^2).
\]
Let $P:\Z^d\to\R^s$ be additive and injective on $X$, and suppose
$PX$ contains no nonconstant three-term progression. Assume that
\[
 K=\lspan\{z\in\ker P:|z|\le2kn\}
 \quad\text{has dimension } b=o(d).
\]
Then
\[
 D_k(PX)\ge a_k d+2\log n-o(d).
\]
\end{theorem}

\begin{corollary}\label{cor:filterloss}
In Theorem~\ref{thm:filter} one may use
$\phi(x)=(\phi_0(x),x\bmod q)$, where only $\phi_0$ is required
to satisfy the image size hypothesis, and $q\ge1$ is an integer
with $\log(n/q)\asymp d$. In this case
\begin{equation}\label{eq:filterloss}
 D_k(PX)\ge a_k d+2\log(n/q)-o(d).
\end{equation}
In particular, take $k=2$, $\sigma=n/\sqrt d$, $B=2\pi e\sigma^2$
and $a=a_2$.
For $P$ the identity put $g=0$. For $P=\pi_v$ as in
Theorem~\ref{thm:oneprojection} put $g=\log(\sigma/|v|)$.
In both cases
\begin{equation}\label{eq:filtersize}
 \log|X|\le\tfrac d2\log B-2\log\sigma-g+2\log q+o(d).
\end{equation}
Thus a selection of size \eqref{eq:rankonesize} in the projected
sphere problem must satisfy $2\log q\ge g-\lambda d-o(d)$.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:filter} and
Corollary~\ref{cor:filterloss}]
We prove \eqref{eq:filterloss}, taking $q=1$ and $\phi_0=\phi$
for the theorem. Write $Q$ for orthogonal projection onto $K$
and $p=I-Q$. The real linear extension of $P$ vanishes on $K$.
Conversely, any difference of two $k$-sums from $X$ killed by
$P$ belongs to $K$ by the length bound. Thus $p$ is injective
on $X$, $E_k(pX)=E_k(PX)$, and $pX$ has no nonconstant
three-term progression.

Choose a basis $v_1,\ldots,v_b$ of $K$ from its defining vectors.
Adjoin $x\cdot v_i$ for all $i$ to $\phi_0(x)$ to obtain
$\Phi_0(x)$, and put $\Phi(x)=(\Phi_0(x),x\bmod q)$ with target
group $H$. Each dot product has $O_k(n^2\sqrt d+1)$ possible
values on $\mathcal B$, so $M=|\Phi_0(\mathcal B)|=\exp(o(d^2))$.
The map
\[
 \Psi:p\Z^d\longrightarrow H/\Phi(K\cap\Z^d),\qquad
 px\longmapsto[\Phi(x)]
\]
is a well-defined homomorphism. Within a fixed $\Psi$-class
choose a reference point $px_0$. For every other $px$ in the
class, some $h\in K\cap\Z^d$ satisfies $\Phi(x_0+h)=\Phi(x)$.
The dot products force $Q(x_0+h)=Qx$. Therefore
\[
 px-px_0=x-x_0-h=qz,\qquad z\in\Z^d\cap K^\perp.
\]
Refine the class by the value $2x_0\cdot z\bmod q$, an additive
statistic in the translated and scaled coordinates $z$.
Within each refined class all squared projected lengths differ
by multiples of $q^2$, since
\[
 |px|^2-|px_0|^2=2q x_0\cdot z+q^2|z|^2.
\]

We claim that each refined class involves at most $\exp(o(d))$
distinct pairs $\alpha=(\Phi(x),|x|^2)$. For the tangent directions
needed below, let $r=4\lfloor d/4\rfloor$. On each four-coordinate
block $(u_1,u_2,u_3,u_4)$ use the columns of
\[
 \begin{pmatrix}
 u_1&-u_2&-u_3&-u_4\\
 u_2&u_1&-u_4&u_3\\
 u_3&u_4&u_1&-u_2\\
 u_4&-u_3&u_2&u_1
 \end{pmatrix}
\]
to define four maps $T_i:\Z^r\to\Z^d$, extending by zeros.
They satisfy $T_i u\cdot T_j u=\mathbf1_{i=j}|u|^2$.
Choose an integer $B_0=\exp(o(d))$, $B_0\le n$, such that
$(B_0+1)^r>M^4(2dnB_0+1)^4$. This is possible since
$\log M+\log(dn)=o(d^2)$. For a given $x$, record the four values
$\Phi_0(T_i u)$ and the four integers $x\cdot T_i u$ on
$\{0,\ldots,B_0\}^r$. Subtract two inputs with equal records.
The resulting nonzero $u$ gives four orthogonal vectors in
$\ker\Phi_0\cap x^\perp$, all of squared length
$\ell_x=|u|^2\le rB_0^2$. They lie in $K^\perp$ by construction.
By Lagrange's four-square theorem, integral combinations of these
vectors multiplied by $q$ supply a vector $w$ of every prescribed
squared length in $q^2\ell_x\Z_{>0}$, with
$w\in\ker\Phi\cap x^\perp\cap K^\perp$.

For each $\alpha$ in the refined class take a witness $x$. Fix
one squared projected length $J$ in this class and assign the label
\[
 \left(\ell_x,\ \frac{|px|^2-J}{q^2}\bmod\ell_x\right).
\]
Suppose two witnesses $x,x'$ receive the same label, with
$|px|^2\le |px'|^2$. There is $h\in K\cap\Z^d$ such that
$\Phi(x+h)=\Phi(x')$, whence $Q(x+h)=Qx'$. Thus
\[
 |x'|^2-|x+h|^2=|px'|^2-|px|^2\in q^2\ell_x\Z_{\ge0}.
\]
If the difference is zero, $x+h\in X$ by the selection rule,
so injectivity gives $x+h=x$, and the pairs $\alpha$ coincide.
Otherwise take $w$ as above with squared length equal to this
difference. Since $w$ is orthogonal to both $x$ and $h$, the two
points $x+h\pm w$ have the same $\Phi$-value and squared length
as $x'$. Both belong to $X$. Their images $px\pm w$ have midpoint
$px$, a contradiction. This proves the claim, since the number
of labels is at most $\sum_{\ell\le rB_0^2}\ell=\exp(o(d))$.

It remains to combine the energy bounds. The total number of
nonempty pieces obtained by splitting each refined class by
$\alpha$ is at most $T=Mq^{d+1}(n^2+1)$, since there are at most
$M q^d(n^2+1)$ pairs and each pair determines its $\Psi$-class.
Discard pieces of size below $|X|e^{-d^{3/2}}/T$. The total
discarded size is at most $|X|e^{-d^{3/2}}$. Every retained
piece $U$ in the image has
$\log|U|=d\log(n/q)+o(d^2)$. Indeed the lower bound follows
from the cutoff and the upper bound from the box below.
Within a piece $Qx$ is constant, all $x$ are congruent modulo
$q$, and $|x|^2$ is fixed. Thus $U$ is the translate of a subset
of one sphere of integer points. Subtract a representative of
the common residue from the original $x$ and divide by $q$.
After an integral translation these points lie in a cube of
side $O(n/q)$ on one shifted sphere. Scaling and translation
preserve energy. Theorem~\ref{thm:barrier} with $W=1$ gives
uniformly
\[
 E_k(U)\le \exp(-a_kd-2\log(n/q)+o(d))\,|U|^{2k-1}.
\]
Within a refined class the triangle inequality for the Fourier
$L^{2k}$ norm costs at most a factor $\exp(o(d))$ in this bound,
since there are at most that many pairs $\alpha$.

For the two remaining combinations, first use the additive
statistic on $z$ within each $\Psi$-class and then use $\Psi$.
In either case, for pieces $V_i$ indexed by the values of the
statistic, only tuples with equal index sums on the two sides
can contribute. By H\"older on the dual torus of the finitely
generated free abelian group of coordinates and Young's inequality
on the index group with counting measure,
\[
 E_k\Big(\bigcup_i V_i\Big)
 \le \left(\sum_i E_k(V_i)^{1/(2k-1)}\right)^{2k-1}.
\]
Indeed the mixed terms are bounded by products of the norms
$E_k(V_i)^{1/(2k)}$, and the resulting sum is the squared
$\ell^2$ norm of their $k$-fold convolution. This preserves the
bound with the total cardinality in place of $|U|$. Restore the
discarded points by the triangle inequality using the trivial
energy bound by their cardinality to the power $2k-1$. This
contribution is negligible since $\log n=O(d)$, proving
\eqref{eq:filterloss}.

Finally the Gaussian estimate in the proof of
Theorem~\ref{thm:oneprojection} used only the enclosing ball
and the ambient lattice. In the two cases of the corollary it gives
$D_2(PX)\le ad+\tfrac d2\log B-L-g+O(1)$. Compare this with
\eqref{eq:filterloss} and use $\log n=\log\sigma+o(d)$ to obtain
\eqref{eq:filtersize}.
\end{proof}

\subsection{Selection in large coordinate boxes}

\begin{proposition}\label{prop:boxes}
Let $A\subseteq[-n,n]^d\cap\Z^d$ contain no nonconstant
three-term progression, $\log n\asymp d$, and
$\Delta=d\log(2n+1)-\log|A|=o(d^2)$. Take $r\to\infty$ with
$r=o(d)$ and $\Delta=o(rd)$. For each prefix $u$ of length $d-r$,
partition the remaining coordinates into boxes by dividing each
copy of $[-n,n]\cap\Z$ into intervals of at least $n\exp(-o(d))$
integers. The partitions may depend on $u$, with uniform bounds.
Let $\phi_u:\Z^r\to G_u$ be homomorphisms to abelian groups with
$P=\max_u|\phi_u([-n,n]^r\cap\Z^r)|=\exp(o(rd))$.
Suppose that in each box membership of $(u,x)$ in $A$ is a function
of $\phi_u(x)$ and $|x|^2$. Then for each fixed $k\ge2$,
\[
 D_k(A)\ge a_k d+2\log n-o(d).
\]
\end{proposition}

\begin{proof}
Let $B$ be the minimum interval size. Take $t\to\infty$ with
$t=o(d)$ and $\Delta+d=o(rt)$, and put $b=\lfloor Be^{-t}\rfloor$.
Discard points with fewer than $r/2$ suffix coordinates at distance
at least $b$ from both interval endpoints. Their number is at most
$(2n+1)^d2^r(2b/B)^{r/2}=|A|\exp(-\omega(d))$.
Subdivide each interval into pieces with sizes between $b$ and
$2b$ by cutting off pieces of size $b$ until fewer than $2b$
integers remain.

Fix a prefix, a resulting small box and a group value.
For each surviving squared length $j$ choose a witness $x$.
Apply the four orthogonal maps in the proof of
Theorem~\ref{thm:filter} on the safe coordinates of $x$, rounding
their number down to a multiple of four. With $\phi_u$ in place
of $\Phi_0$, the same pigeonhole argument gives
$\ell_x=\exp(o(d))$ since $\log P+\log(rn)=o(rd)$.
Every positive multiple of $\ell_x$ is the squared length of
some $w\in\ker\phi_u\cap x^\perp$ supported on those coordinates.
Label $j$ by $(\lfloor j/b^2\rfloor,\ell_x,j\bmod\ell_x)$.
Equal labels for $j<j'$ give such a $w$ with $|w|^2=j'-j<b^2$.
Then $x\pm w$ stay in the original box and have the group value
and squared length of the second witness. Both were present
before discarding points, a contradiction. There are only
$\exp(o(d))$ labels since $rn^2/b^2=\exp(o(d))$.

Write $m=2k$, $\beta=5/(r-5)$, and $F_u$ for the Fourier
polynomial of a surviving fiber $A_u$. Each small box and group
value therefore admits \eqref{eq:fibers} with $W=\exp(o(d))$.
Index the small boxes by taking the floor of each left endpoint
divided by $b$, coordinatewise.
These indices distinguish boxes, and equal point sums imply
index sums differing by one of $O_k(1)^r$ vectors.
For each difference, H\"older and Young as in
Theorem~\ref{thm:filter} apply to the joint box and group indices, since
the inner product of a $k$-fold convolution with its translate
is at most its squared $\ell^2$ norm. Using the power mean on
at most $P(3n/b)^r$ pieces gives
\[
 \|F_u\|_m^m\le
 \exp(o(d)) n^{3(1+\beta)}
 [P(3n/b)^r]^\beta |A_u|^{m-1-\beta}.
\]
The bracket to the power $\beta$ is $\exp(o(d))$.
Here the constant factor in the side $2n+1$ costs $e^{O_k(1)}$
in the fiber estimate. The remaining cube estimate in the proof of
Theorem~\ref{thm:barrier} gives the result. The discarded points
are negligible by the triangle inequality and the trivial energy bound.
\end{proof}

\subsection{Independent sampling on several levels}

\begin{proposition}\label{prop:indlayers}
Suppose $\log\sigma\asymp d$. Independently keep each lattice
point of $\Z^d$ with squared norm in
$[(d-1)\sigma^2,d\sigma^2]$ with probability at least
$p=\exp(-o(d^2))$. With probability
$1-\exp(-\exp(\Omega(d^2)))$, every two distinct integer
levels in this interval together contain a retained nonconstant
three-term progression.
\end{proposition}

\begin{proof}
For $j<j'$ and each $u\in\{0,\ldots,\lfloor\sigma/2\rfloor\}^{d-8}$,
write $j-|u|^2=|c_u|^2$ and $j'-j=|v|^2$ with
$c_u,v\in\Z^4$. The triples $(u,c_u,-v),(u,c_u,0),(u,c_u,v)$
are pairwise disjoint as $u$ varies. The probability that none
survives is at most
$\exp(-p^3(\lfloor\sigma/2\rfloor+1)^{d-8})$.
A union bound over $\exp(O(d))$ pairs proves the claim.
\end{proof}

In particular, even after observing the sample, keeping all
sampled points on any two levels violates the progression
condition with the stated probability. Further pointwise
deletions are outside this assertion.

\subsection{Separated kernels of arbitrary rank}\label{sec:packing}

There is a geometric obstruction to a large energy gain even
when the kernel has high rank. A sum over possible shifts must
account for the decreasing number of quadruples at larger shifts.

\begin{theorem}\label{thm:packing}
Use the lattice, translate and shell $S(W)$ of
Corollary~\ref{cor:shellbar}, with $\log W=o(d)$.
Write $R=\sqrt d\,\sigma$, $a=a_2$,
$N_*=B^{d/2}/\sigma^2$ and $\delta_*=3\sqrt6/8$.
Let $X\subseteq S(W)$ have size $N\ge N_*\exp(-o(d))$.
Let $P$ be the sum of a constant and a homomorphism on
lattice coordinates into an abelian group, injective on $X$, and let $K\subseteq\Lambda$ be the
kernel of its linear part. Set
\[
 \delta=\min\left(1,\inf_{u\in K\setminus\{0\}}
                   \frac{|u|}{2R}\right),\qquad
 M_K=\#\{u\in K:0<|u|\le4R\}.
\]
Here the infimum of the empty set is $+\infty$. Then
\begin{equation}\label{eq:packgain}
 0\le\frac{E_2(P X)}{E_2(X)}-1
 \le \exp(o(d))\min\{M_K,(\delta_*/\delta)^d\}.
\end{equation}
Thus $\delta\ge\delta_*-o(1)$ preserves the lower bound
\eqref{eq:optimal} at order two. If $\liminf\delta>\delta_*$
the relative gain is exponentially small. No progression
hypothesis is imposed on the image.
\end{theorem}

\begin{proof}
Let $C(u)$ count ordered quadruples in $S(W)$ with
$x_1+x_2-x_3-x_4=u$, where $u\in\Lambda$, $|u|=2Rt\le4R$.
Set $c(t)=\max(1-t^2/4,1/4)$ and $s^2=4\sigma^2 c(t)/3$.
We claim uniformly that
\begin{equation}\label{eq:shiftmass}
 C(u)\ll e^{-ad} B^{3d/2}
          \frac{\max(W,h^2)^4}{\sigma^8}\, c(t)^{3d/2}.
\end{equation}
Negate the last two points, denoting the four resulting vectors
by $z_i$. Since $\sum_i z_i=u$,
\[
 \sum_i|z_i-u/4|^2\le4R^2-|u|^2/4\le 4R^2c(t).
\]
Insert the Gaussian weight
$\exp(-\sum_i|z_i-u/4|^2/(2s^2))$ at cost at most $e^{3d/2}$.
Split each of the first three translates into $h^d$ cosets of
$h\Z^d$. In each choice scale all variables by $1/h$, with
$S=s/h$. The three free vectors now range over translates of
$\Z^d$ and the fourth is determined by the sum. To majorize
each shell indicator use the function $\Phi$ from
Lemma~\ref{lem:restriction} applied to
$(|z_i/h|^2-R^2/h^2)/U$ with $U=\max(1,W/h^2)$.
Fourier inversion gives four frequencies $\theta_i\in[-1,1]$
with joint weight bounded in modulus by $O(U^4)$.

For fixed frequencies the sum factors by coordinate. By Poisson
summation the absolute Gaussian mass per coordinate is at most
\[
 M_S(1+O(e^{-c_0 S^2})),\qquad M_S=(2\pi S^2)^{3/2}/2
\]
with $c_0>0$ absolute, since the quadratic form on the three
free variables has matrix $I_3+\mathbf 1\mathbf 1^{\mathsf T}$
of determinant four. In a designated coordinate choose any
pair $i,j$ and hold the other two scalar variables fixed.
The $j$th variable is determined by the $i$th. This change of
free variables is unimodular. The two Gaussian factors in the
pair give a translated Gaussian of scale $S$ as in
\eqref{eq:gausssum} times a factor at most one, and the
quadratic frequency is $\theta_i+\theta_j$. Summing first in
the $i$th variable and then bounding the other two Gaussian
masses gives
\[
 O\big(S^3 J_{\lfloor S\rfloor}(\theta_i+\theta_j)^{-1/2}\big),
\]
with the same rounding convention as in \eqref{eq:anncount}.
Use five coordinates for each of the pairs
$(1,2),(1,3),(1,4),(2,3)$ and the absolute mass bound elsewhere.
These four pair sums define a surjective endomorphism of $\T^4$
with determinant $\pm2$. By preservation of Haar
measure and \eqref{eq:gausssum}, integration over $[-1,1]^4$
therefore gives a factor $O(S^{-8})$. As $S$ grows exponentially,
the total bound is
\[
 C(u)\ll e^{3d/2}h^{3d}M_S^d U^4 S^{-8}.
\]
Substituting $s$ gives \eqref{eq:shiftmass}.

We use the classical spherical cap argument of Rankin
\cite{Rankin}, including the details to track the exponent.
For $\delta\le t\le2$, the number of kernel vectors of length
at most $2Rt$ is at most
\[
 2\pi d^2(\sqrt2\,t/\delta)^d.
\]
Indeed append a nonnegative coordinate to put them on a sphere
of radius $2Rt$ in $\R^{d+1}$, and normalize to unit length.
Mutual distances are at least $\delta/t$. In a cap of angular
radius $\alpha=\arcsin(\delta/(\sqrt2\,t))$, projections to
the hyperplane orthogonal to its axis have pairwise nonpositive
inner products. If a projection vanishes the cap has just one
point. Otherwise normalize the projections. Their Gram matrix
$G$ satisfies $\operatorname{tr}(G^2)\le2\operatorname{tr}(G)$
by summing $G_{ij}^2\le-G_{ij}$ off the diagonal and using
$\sum_{i,j}G_{ij}\ge0$. The rank bound gives at most $2d$ points.
The normalized cap area is at least $(\sin\alpha)^d/(\pi d)$
by integrating $\sin^{d-1}$, so averaging proves the count.

Group the nonzero vectors into intervals of $t$ of length $1/d$.
Use the counting bound at the right endpoint and the weight there
up to a constant factor, since $\log c(t)$ is Lipschitz.
As $\max_{0\le t\le2}\sqrt2\,t c(t)^{3/2}=\delta_*$
at $t=1$, we obtain
\[
 \sum_{\substack{u\in K\\0<|u|\le4R}}
 c(|u|/(2R))^{3d/2}
 \ll\min\{M_K,d^3(\delta_*/\delta)^d\}.
\]
By point injectivity the energy increase is at most the sum
of \eqref{eq:shiftmass} over these vectors. The Gaussian
ball bound in Theorem~\ref{thm:shell} gives
$E_2(X)\ge(1-o(1))N^4 e^{-ad} B^{-d/2}$, using
$\Lambda^*\subseteq h^{-1}\Z^d$ after undoing the translation.
This proves \eqref{eq:packgain}. The size assumptions and
\eqref{eq:anncount} give $L=\log N=d\log\sigma+O(d)$,
so Corollary~\ref{cor:shellbar}(i) applies.
\end{proof}

In particular, suppose for some fixed $\epsilon>0$ that
$\log(R_2(P X)/N)\le(2\sqrt{2a}-\epsilon)\sqrt L$.
Applying \eqref{eq:barrier} to the scaled cube in the proof of
Corollary~\ref{cor:shellbar} gives
$\log(R_2(X)/N)\ge ad+2\log\sigma-o(d)$.
Consequently \eqref{eq:packgain} forces both conditions in
\begin{equation}\label{eq:packnecessary}
 \min\{\log M_K,d\log(\delta_*/\delta)\}
 \ge \epsilon\sqrt L+
 (\sqrt{ad}-\sqrt{2\log\sigma})^2-o(d).
\end{equation}

\subsection{Energy gain from a subgroup of small rank}

The separated-kernel estimate admits an extension in which a
subgroup may contain arbitrarily short vectors. Write $X\bmod\Gamma$
for the image of $X$ in the quotient by a subgroup $\Gamma$ of
$\Lambda$, using any origin in the lattice translate.

\begin{theorem}\label{thm:smallrankgain}
Under the hypotheses of Theorem~\ref{thm:packing}, let
$\Gamma\le K$ have rank $b=o(d)$. Put
\[
 D=\#\{w\in\Gamma:|w|\le8R\},\qquad
 \rho=\min\left(1,\inf_{u\in K\setminus\Gamma}
                     \frac{|u|}{2R}\right).
\]
Then
\begin{align}
 \log\frac{E_2(X\bmod\Gamma)}{E_2(X)}
   &=\log D+o(d),\label{eq:smallrankgain}\\
 0\le\frac{E_2(P X)}{E_2(X\bmod\Gamma)}-1
   &\le\exp(o(d))(\delta_*/\rho)^d.\label{eq:sepremainder}
\end{align}
In particular, if $\rho\ge\delta_*-o(1)$, the first formula
holds with $P X$ in place of $X\bmod\Gamma$.
\end{theorem}

\begin{proof}
Define $E_*=N^4 e^{-ad}B^{-d/2}$. By \eqref{eq:shiftmass} at zero
and the size assumption, $E_2(X)\le E_*\exp(o(d))$.
We first show
\begin{equation}\label{eq:thetagaingamma}
 E_2(X\bmod\Gamma)\ge(1-o(1))E_*\,
 \frac{\Theta(t)^4}{\Theta(t/q)^3},\qquad
 \Theta(v)=\sum_{w\in\Gamma}e^{-v|w|^2},
 \quad t=\frac{1}{8\sigma^2},\quad q=\frac43 .
\end{equation}
Let $H$ be the annihilator of $\Gamma$ in
$\R^d/\Lambda^*$, with Haar probability measure. Integration over
$H$ selects exactly the Fourier coefficients indexed by
$\Gamma$, by character orthogonality on $\Lambda/\Gamma$.
This allows torsion in the quotient.
For $X\subseteq y+\Lambda$ put
$G(\xi)=(\pi/t)^{d/2}e^{-\pi^2|\xi|^2/t}$ and use
\[
 P(\xi)=\sum_{x\in X}e((x-y)\cdot\xi),\qquad
 G_y(\xi)=\sum_{h'\in\Lambda^*}e(y\cdot(\xi+h'))G(\xi+h').
\]
Both functions are periodic. Since $\Gamma\subseteq K$, reduction
modulo $\Gamma$ is injective on $X$, and
$\int_H|P|^4=E_2(X\bmod\Gamma)$. Fourier expansion and pairing
$w$ with $-w$ give
\[
 \int_H G_y P=\sum_{x\in X,\,w\in\Gamma} e^{-t|x+w|^2}
 \ge N e^{-td\sigma^2}\Theta(t).
\]
As in the proof of Theorem~\ref{thm:shell}, $|G_y|^q$ is bounded
by the sum over $h'\in\Lambda^*$ of the periodizations of
$G(\xi)G(\xi+h')^{q-1}$. Completing the square, the absolute value
of their individual Fourier coefficients at $w$ is
\[
 q^{-d/2}(\pi/t)^{(q-1)d/2}
 \exp(-2\pi^2\sigma^2|h'|^2-t|w|^2/q).
\]
Integrate over $H$ and sum in $h'$. The dual theta sum is $1+o(1)$,
so H\"older gives \eqref{eq:thetagaingamma}.

For $0<v\le t$, Poisson summation in the span of $\Gamma$
gives $\Theta(v)\le(t/v)^{b/2}\Theta(t)$.
Thus the ratio in \eqref{eq:thetagaingamma} is at least
$q^{-3b/2}\Theta(t)$. If $b>0$, then
\[
 \Theta(t)\ge(b/d)^{b/2}\Theta(tb/d)
             \ge(b/d)^{b/2}e^{-8b}D=D\exp(-o(d)),
\]
since $b\log(d/b)=o(d)$. For $b=0$ we have $\Theta(t)=D=1$.
Hence $E_2(X\bmod\Gamma)\ge E_*D\exp(-o(d))$.
Conversely, in each fiber of the projected pair sums modulo
$\Gamma$, the original sums differ from a fixed one by vectors
of $\Gamma$ of length at most $4R$. Cauchy--Schwarz bounds the
gain by $D$, proving \eqref{eq:smallrankgain}.

For each nonzero coset of $\Gamma$ in $K$ meeting the closed
ball of radius $4R$, choose a shortest representative. It has
length at least $2R\rho$, and distinct representatives are at
least $2R\rho$ apart. Each coset contributes at most $D$
vectors in the ball, all of weight at most the weight of the
representative in \eqref{eq:shiftmass}. The cap argument of
Theorem~\ref{thm:packing} applies to these representatives.
Thus the additional energy is at most
$E_* D\exp(o(d))(\delta_*/\rho)^d$.
Dividing by the lower bound just proved gives
\eqref{eq:sepremainder}.
\end{proof}

These results combine for selections in Theorem~\ref{thm:filter}
on an integer sphere of squared radius $j\in[(d-1)\sigma^2,d\sigma^2]$.
Suppose $N\ge N_*\exp(-o(d))$ and $k=2$, with $P$ injective on
$X$ and $PX$ free of nonconstant three-term progressions.
It suffices for the lower coefficient $2\sqrt{2a}$ that the
vectors of $\ker P$ shorter than $2R\delta_*$ span a space of
dimension $o(d)$. Indeed, take $\Gamma$ to be the intersection
of that span with $\Z^d$ and project orthogonally off the span.
The kernel on $\Z^d$ of this intermediate projection is $\Gamma$.
Its image is still progression-free by the injectivity of the
final map on the points. Apply Theorem~\ref{thm:filter} to this
projection and \eqref{eq:sepremainder} to the remaining gain.
For the application of Theorem~\ref{thm:smallrankgain} use the
shell of outer squared radius $j$ and width one, replacing
$\sigma$ by $\sqrt{j/d}$. This changes $\log N_*$ by $O(1)$
and can only increase the normalized separation of the remainder.

\subsection{How many short shifts can a sparse image support?}

The progression bound gives an upper bound on the count in
\eqref{eq:smallrankgain}, without any assumption about how the
points were selected.

\begin{corollary}\label{cor:shortshifts}
Use the setting of Theorem~\ref{thm:smallrankgain}, but for the
first assertion allow any $X$ of size $N\ge2$ in the ball of
radius $R$ in $y+\Lambda$. Assume that $\pi$ maps into a free
abelian group of finite rank, is injective on $X$, and that
$\pi X$ meets every progression of $T$ terms with nonzero step
in at most $\sqrt{2T}$ points. Then
\begin{equation}\label{eq:shiftbudget}
 ND\le B^{d/2}\sigma^{-1/2}\exp(o(d)).
\end{equation}
Under the full hypotheses of Theorem~\ref{thm:smallrankgain},
if also $\rho\ge\delta_*-o(1)$, we have
\[
 D_2(\pi X)\ge ad+\tfrac12\log\sigma-o(d)
 \ge (\sqrt{2a}-o(1))\sqrt{\log N}.
\]
\end{corollary}

\begin{proof}
Put $\eta=(b+1)/d$. There are at least $D\exp(-o(d))$ elements
of $\Gamma$ in the ball of radius $\eta R$. Indeed, in the span
of $\Gamma$ average over centers in the ball of radius
$8R+\eta R/2$. A ball of radius $\eta R/2$ around some center
contains at least $D(1+16/\eta)^{-b}$ of the vectors counted by
$D$. Take differences from one of them, using
$b\log(1+16/\eta)=o(d)$. For $b=0$ use the zero vector.

Write $\ell$ for the linear part of $\pi$. Some $v=h e_j$
satisfies $\ell(v)\ne0$, as $h\Z^d$ has finite index in $\Lambda$
and the target has no torsion. Put $T=\lfloor\sigma/h\rfloor$.
Count the points
\[
 x+w+iv,\qquad x\in X,\quad w\in\Gamma,\quad |w|\le\eta R,
 \quad 0\le i<T,\quad i\in\Z.
\]
For a fixed result $z$, the images $\pi(x)$ lie in the progression
$\pi(z)-i\ell(v)$. Each such image determines $i$, then $x$
and $w$. Thus there are at most $\sqrt{2T}$ representations.
All results lie in the ball of radius $(1+\eta+d^{-1/2})R$.
Its point count in $y+\Lambda$ is at most $B^{d/2}\exp(o(d))$.
Indeed, split into $h^d$ cosets and surround each point in
a given coset by a cube of side $h$, enlarging the radius by
$h\sqrt d/2=o(R)$. The cube volume cancels the coset count.
This proves \eqref{eq:shiftbudget} since $\log T=\log\sigma+o(d)$.

In the second case, $N\ge N_*\exp(-o(d))$ gives
$\log D\le\tfrac32\log\sigma+o(d)$. Subtract the gain
\eqref{eq:smallrankgain}, including the separated remainder,
from $D_2(X)\ge ad+2\log\sigma-o(d)$ as in
\eqref{eq:packnecessary}. Use $\log N=d\log\sigma+O(d)$
and the arithmetic--geometric mean inequality.
\end{proof}

In particular, for the deletion of two coordinates in $\Z^d$
one can take $\Gamma$ generated by the two deleted unit vectors.
Then $D\gg R^2$, so \eqref{eq:shiftbudget} gives
$N\le N_*\sigma^{-1/2}\exp(o(d))$. The two-coordinate lift of
Proposition~\ref{prop:twosquares} for a sparse selection must lose
this exponential fraction relative to the sphere scale in the
\emph{lifted} dimension. For one deleted coordinate, $D\asymp R$
and \eqref{eq:shiftbudget} leaves the high-density case open.

\section{Correlated selections on a hemisphere}\label{sec:correlated}

We investigate the missing selection in
Corollary~\ref{cor:rankonecriterion} for projection onto all
but the last coordinate. In this case the points before projection
have the form
\[
 (x,t)\in\Z^{d-1}\times\Z_{\ge0},\qquad |x|^2+t^2=j .
\]
The height $t$ is determined by $x$, so projection is injective.
At $\log\sigma=cd+o(d)$ and $c=a_2/2$, retaining
$N_*\exp(-\lambda d+o(d))$ points with $\lambda<c$ would
suffice if their projections passed all the progression tests.
Here $N_*=(2\pi e\sigma^2)^{d/2}/\sigma^2$ and
$(d-1)\sigma^2\le j\le d\sigma^2$.

A single height gives $\lambda=c$ for suitable $j$ by averaging
over an annulus. We attain this threshold with exponentially
many heights, a partition into collinear triples, and logarithmic
energy gain $\log\sigma+O(\log d)$. The cost of the source
increases by the same leading amount. We show that even allowing the additive tests
to change with the height cannot improve this exponent in the
model below. The corresponding energy obstruction holds for
every fixed order. We also give a sharp count in strips around
convex graphs and a quantitative restriction on selections by
a large prime modulus. None of these hypotheses is imposed by
the original progression condition.

\subsection{The full progression test and a construction at the threshold}
\label{sec:threshold}

\begin{proposition}\label{prop:striptest}
Suppose $A$ consists of projections of integer points $(x,t)$
on $|x|^2+t^2=j$, $t\ge0$, such that
\[
 0\le t-f(x)\le w
\]
for one convex function $f$ and $0\le w<2/3$.
Every $T$-term progression of nonzero integral step meets $A$
in at most $\sqrt{2T}$ points. The threshold $2/3$ is sharp.
\end{proposition}

\begin{proof}
Let $i_0<\cdots<i_{k-1}$ be the hit indices, with corresponding
heights $t_l$. Assume $k\ge3$, since smaller counts are automatic.
The height is strictly concave along this line on its domain.
The edge vectors $e_l=(i_l-i_{l-1},t_l-t_{l-1})$ therefore have
strictly decreasing slopes. Moreover $t\equiv j-\sum x_i\bmod2$,
so the second component of each edge is congruent modulo two to
the same fixed multiple of its first component. Thus
$-\det(e_a,e_b)\ge2$ for all $a<b$.

Write $D=i_{k-1}-i_0$. At index $i_p$ the vertical gap above
the chord of the two extreme hits is
\[
 \frac1D\sum_{1\le a\le p<b\le k-1} -\det(e_a,e_b)
 \ge \frac{2p(k-1-p)}D .
\]
This identity follows by taking the determinant of the two
partial edge sums on either side of $i_p$. Convexity of $f$
bounds the gap by $w$. Hence $D>3\lfloor(k-1)^2/4\rfloor$.
For $k=3,4$ this gives $T\ge5,8$ respectively, and for $k\ge5$
it gives $T\ge k^2/2$ as well.
For sharpness let $j=17$, $x=(-1,0)+i(1,1)$ at $i=0,1,3$
and $t=4,4,2$ respectively. The affine function
$f(x)=4-2x_2/3$ gives errors $0,2/3,0$, and three hits in
four terms violate the required bound.
\end{proof}

For example, on the hemisphere of squared radius $50$ take
$(-1,0,7)$, $(0,1,7)$ and $(3,4,5)$ together with their reflections obtained by
negating both horizontal coordinates. The projection consists
of two triples on parallel lines, each with successive gaps in
ratio $1:3$. Each triple needs at least five progression terms,
and any other line meets the union in at most two points.
The energy increases from $74$ to $90$. Indeed, among unordered
pairs the three opposite pairs give the only repeated projected
sum, and they give two different sums before projection.

\begin{theorem}\label{thm:threshold}
Put $a=a_2$, $\log\sigma=ad/2$, $B=2\pi e\sigma^2$ and
$N_*=B^{d/2}/\sigma^2$. For all sufficiently large $d$ there
are an integer $j\in[(d-1)\sigma^2,d\sigma^2]$ and a subset
$X$ of the integer hemisphere of squared radius $j$ whose
projection $A$ on the first $d-1$ coordinates satisfies the
full progression bound and can be partitioned into triples
$\{x,x+v,x+4v\}$ with nonzero steps $v$ that may vary.
We have
\begin{align}
 N=|X|=|A|&\asymp N_*/(\sigma\sqrt d),\label{eq:thresholdsize}\\
 D_2(A)&=ad+2\log\sigma+O(\log d),\label{eq:thresholdcost}\\
 D_2(X)&=ad+3\log\sigma+O(\log d).\nonumber
\end{align}
In particular $\log(E_2(A)/E_2(X))=\log\sigma+O(\log d)$,
within $O(\log d)$ of the bound from the largest possible
pair-sum fiber. The projected cost is
$(2\sqrt{2a}+o(1))\sqrt{\log N}$. In the notation of
Corollary~\ref{cor:rankonecriterion}, the limiting loss exponent
is $\lambda=a/2$.
\end{theorem}

\begin{proof}
Write $n=d-2$ and $x=(u,y)\in\Z\times\Z^n$. Consider the
function $f(x)=u^2/\sigma+\theta$, with $\theta$ uniform on $[0,6]$.
There is a choice for which $\gg\sigma$ integers
$0.249\sigma\le u\le0.251\sigma$ admit an integer $t\equiv3\bmod6$
with
\[
 0.02\le t-u^2/\sigma-\theta\le0.04 .
\]
Indeed each $u$ has probability $0.02/6$. Fix such a $\theta$,
and use the unique $t$ for each such $u$. At $u,u+1,u+4$ take
heights $t,t+1,t+2$. All three errors above $f$ are in $[0,0.6]$:
the changes from the initial error are $1-(2u+1)/\sigma$ and
$2-(8u+16)/\sigma$. This will ensure sparsity by
Proposition~\ref{prop:striptest}.

Put
\[
 M=t/3-1,\qquad K=-(7t/3+1)/2-u.
\]
Here $M\asymp\sigma$, $K=O(\sigma)$ and both are integral.
For every $w\in\Z^n$ with $|w|^2=M$ and $y\cdot w=K$, the points
\[
 ((u,y),t),\qquad ((u+1,y+w),t+1),\qquad
 ((u+4,y+4w),t+2)
\]
have the same squared norm. In fact the change in projected
squared norm at index $i$ is $-(7t/3+1)i+(t/3)i^2$.
We will find many disjoint triples of this type before fixing $j$.

\smallskip
\noindent\textit{Directions.}
Let $h=\lfloor(n-5)/2\rfloor$ and $b=\lfloor h/2\rfloor$.
Choose binary vectors $\xi$ of length $h$, weight $b$ and pairwise
Hamming distance at least $0.02h$. Greedy deletion gives at least
\[
 \binom hb\Big/\sum_{l\le0.02h}\binom hl
  =\exp\big((\tfrac12(\log2-H(0.02))+o(1))d\big)
\]
choices, where $H(s)=-s\log s-(1-s)\log(1-s)$.
Since $(\log2-H(0.02))/2>0.29>3a/4$, fix
$P=\lceil\sigma^{3/2}\rceil$ such vectors.
Put $L=\lfloor\sqrt{M/(2b)}\rfloor$ and take $z\in\Z^4$
with $|z|^2=M-1-(1+L^2)b$, possible by four squares for large $d$.
Use the $P$ directions
\[
 w=(1,\xi,L\xi,z)
\]
with zero padding. For distinct directions $w,w'$,
$w\cdot w'\ge0$ and
$|w-w'|^2\ge0.02h(1+L^2)\gg M$. Thus the parallelogram
area is $\gg M$. Their two-row matrix has a minor of absolute
value one, using the first coordinate and a differing bit.

\smallskip
\noindent\textit{Counting disjoint triples.}
For fixed $u$ use all the triples above with squared norm in
$[(d-1)\sigma^2,d\sigma^2]$. Write $V=B^{n/2}/\sqrt d$.
In role $i\in\{0,1,4\}$ the vector $y'=y+iw$ satisfies
\[
 y'\cdot w=K+iM,\qquad
 (d-1)\sigma^2-(u+i)^2-t_i^2\le |y'|^2
 \le d\sigma^2-(u+i)^2-t_i^2,
\]
where $(t_0,t_1,t_4)=(t,t+1,t+2)$. These conditions also suffice
for the triple in direction $w$. For one direction the number
of such $y'$ is $\asymp V/\sigma^{3/2}$. For two distinct
directions imposed at once it is $O(V/\sigma^3)$.

To verify the counts, let $D$ denote the matrix of $l=1,2$
constraints. Both eigenvalues in the two-row case, and the
single eigenvalue otherwise, of $DD^{\mathsf T}$ are
$\asymp\sigma$. The distance from the origin to the affine
space of solutions is $O(\sqrt\sigma)$ since the right-hand
side has norm $O(\sigma)$. Write $D=(D_0,D_1)$ after permuting
columns so that $D_0$ is the unimodular minor above. The free
integer coordinates parametrize all integer solutions. The
kernel lattice has as basis the columns of the matrix formed by stacking
$-D_0^{-1}D_1$ above the identity. Its covolume is
$\sqrt{\det(DD^{\mathsf T})}\asymp\sigma^{l/2}$ by the
determinant identity $\det(I+UV)=\det(I+VU)$.
Each basis vector has length $O(\sqrt\sigma)$ because $D_0^{-1}$
has bounded entries. The diameter of a fundamental parallelepiped
is therefore $O(d\sqrt\sigma)=o(\sigma/\sqrt d)$.
In the affine space the outer squared radius of the section
is $(d+O(1))\sigma^2$ and the squared width is $\sigma^2$.
By Stirling the outer volume in dimension $n-l$ is
$\asymp B^{(n-l)/2}/\sqrt d$, with inner to outer ratio tending
uniformly to $e^{-1/2}$. Changing either radius by the cell
diameter gives a relative volume error $o(1)$. Division by the
covolume proves the two counts.

The triples for a fixed $u$ form the edges of a three-partite
hypergraph. The first count gives $\asymp PV/\sigma^{3/2}
\asymp V$ edges. In each part the sum of squared degrees is
$O(V)$, by adding the first count for equal directions and
the second count for the $P(P-1)$ ordered distinct pairs.
A maximal matching of size $s$ covers all edges by its $3s$
vertices. Cauchy--Schwarz gives $V^2\ll 3sV$, hence $s\gg V$.

Keep a common residue of $u$ modulo five with $\gg\sigma$
starting values, so their three first-coordinate sets are
disjoint. Combine the matchings and pigeonhole over the
$O(\sigma^2)$ possible squared norms. Some $j$ supports
$\gg V/\sigma$ disjoint triples. Keep a number of them comparable
to $V/\sigma$ and let $X$ be their union before projection.
This gives \eqref{eq:thresholdsize}. All projected points
satisfy Proposition~\ref{prop:striptest} for the same $f$,
including points belonging to different triples.

\smallskip
\noindent\textit{Energy.}
For fixed first coordinate $u$ the height $t$ is unique.
The corresponding $y$-fiber lies on one sphere of squared
radius $j-u^2-t^2=(n+O(1))\sigma^2$. Its energy is
\[
 \ll e^{-an}B^{3n/2}\sigma^{-8}
\]
by the zero-shift bound \eqref{eq:shiftmass} in dimension $n$,
with width one and scale $\sqrt{(j-u^2-t^2)/n}$.
The change of scale contributes a bounded factor since its ratio
to $\sigma$ is $1+O(1/n)$. By \eqref{eq:anncount}, the size
of each fiber is $O(B^{n/2}/\sigma^2)$. Each height can occur
for at most two first coordinates, since $u^2/\sigma$ increases
by at least $0.498$ per step here. Thus the construction uses
$\gg\sigma/\sqrt d$ distinct heights.
By H\"older the same upper bound
holds for the mixed count from any four such fibers.
There are $O(\sigma^3)$ choices of first coordinates with
$u_1+u_2=u_3+u_4$. For the lifted energy, equality of height
sums further gives
\[
 |(u_1-u_2)^2-(u_3-u_4)^2|\ll\sigma
\]
since $t=u^2/\sigma+\theta+O(1)$. For fixed common sum
there are $O(\sigma\log\sigma)$ choices of the two differences.
Indeed their sum and difference have product $O(\sigma)$ in
absolute value and are themselves $O(\sigma)$. Separate the
zero factors and sum the harmonic series. Thus
\[
 E_2(A)\ll e^{-an} B^{3n/2}\sigma^{-5},\qquad
 E_2(X)\ll e^{-an} B^{3n/2}\sigma^{-6}\log\sigma .
\]
For the reverse estimates apply the Gaussian ball bound from
Theorem~\ref{thm:oneprojection} in dimensions $d-1,d$ respectively.
It gives $E_2(A)\gg e^{-an}B^{3n/2}\sigma^{-5}/d^2$ and
$E_2(X)\gg e^{-an}B^{3n/2}\sigma^{-6}/d^2$ by
\eqref{eq:thresholdsize}. Substitution proves the remaining
claims since $\log\log\sigma=O(\log d)$.
\end{proof}

\subsection{Different additive tests on every layer}

Here is a cardinality obstruction in which even the homomorphisms
used to select points may change with the layer. It applies to
arbitrary integer squared lengths in a ball. In particular it
does not use the form $j-t^2$ of the levels of a projected hemisphere.

\begin{theorem}\label{thm:changing}
Let $m\to\infty$, $R=\sqrt m\,\sigma$, $\log\sigma\asymp m$,
$n=\lceil R\rceil$ and $B=2\pi e\sigma^2$. For each integer
$0\le r\le R^2$, take a collection $\mathcal C_r$ of pairwise
disjoint cosets $C=a+H$ of subgroups $H\le\Z^m$.
Suppose that uniformly in $r$ and $C$,
\[
 \#\{x+H:x\in[-n,n]^m\cap\Z^m\}\le M,\qquad
 \log M=o(m^2).
\]
Put
\[
 A=\bigcup_{0\le r\le R^2}\left[
 \left(\bigcup_{C\in\mathcal C_r}C\right)
 \cap\{x\in\Z^m: |x|^2=r\}\right].
\]
If $A$ contains no nonconstant three-term progression whose
endpoints have equal squared length, then
\[
 |A|\le B^{m/2}\sigma^{-2}\exp(o(m)).
\]
\end{theorem}

In particular we may use one homomorphism per level and any menu
of allowed values. The theorem also permits successive additive
queries chosen from previous answers, provided the joint map along
each branch satisfies the displayed size condition. The sets taking
prescribed paths are disjoint cosets. For the hemisphere in
dimension $d$, take $m=d-1$ and $R=\sqrt d\,\sigma$ in this result,
replacing its scale by $\sqrt{d/(d-1)}\,\sigma$. The bound on the
image is $N_*\sigma^{-1}\exp(o(d))$ in the notation of Section~\ref{sec:projectionnew}.
Thus these rules cannot give $\lambda<c$.

\begin{proof}
All bounds below are uniform under the displayed hypotheses.
Use the four signed permutations $T_1,\ldots,T_4$ from the
proof of Theorem~\ref{thm:filter}, with $s=4\lfloor m/4\rfloor$
input coordinates and zero padding to $m$. For $H$ put
\[
 H^\square=\{u\in\Z^s:T_j u\in H\ (1\le j\le4)\}.
\]
We first associate to each such $H$ an integer $q_H=\exp(o(m))$
with the following property. If $q_{H_1}=q_{H_2}=q$ and
$z\in\Z^m$, $|z|\le R$, then every multiple of $2q^2$
above a uniform threshold $\exp(o(m))$ is $|w|^2$ for some
\[
 w\in H_1\cap H_2\cap z^\perp.
\]
We allow $H_1=H_2$.

Choose $\eta\to0$ sufficiently slowly that
$\log M+m\log m=o(\eta m^2)$. Write
$D_0=\lceil\exp(\eta m)\rceil$ and
$D_1=\lceil\exp(\sqrt\eta\,m)\rceil$, both less than $n$ eventually.
Let $L$ be the intersection of two groups $H_i^\square$
with the solutions of $l$ homogeneous integral linear equations
with coefficients of absolute value at most $n$.
The vectors in $L\cap[-D,D]^s$ span a space of dimension $s-o(m)$
for $D=D_0$ and $l=O(1)$, or $D=D_1$ and $l=O(\eta m)$.
Indeed the possible records on $\{0,\ldots,D\}^s$ number at most
$M^8(2smnD+1)^l$. Subtracting a fixed point of a largest common
fiber gives at least $(D+1)^s/[M^8(2smnD+1)^l]$ distinct
vectors in the group and box. At most $(2D+1)^j$ such vectors
can lie in any $j$-dimensional subspace, by projection to $j$
suitable coordinates. This proves the assertion in both cases.

Taking the two groups equal and imposing no equations, select
$r'=s-o(m)$ independent vectors in $H^\square$ with coordinates
bounded by $D_0$. Let $k=\lfloor9s/10\rfloor$ and let $q_H$ be
the $k$th Smith invariant factor of $H^\square\subseteq\Z^s$,
in increasing divisibility order. The product of the first $r'$
invariant factors divides every $r'$-rowed minor of the selected
vectors, by the Smith normal form and Cauchy--Binet. Hence
\[
 q_H^{r'-k+1}\le(\sqrt{s}D_0)^{r'},\qquad
 \log q_H=O(\eta m).
\]
The first $k$ ambient Smith basis vectors span a rational
space $V_H$ with $q_H(V_H\cap\Z^s)\subseteq H^\square$.

To prove the property of $q$, first impose $z\cdot T_j u=0$
for $1\le j\le4$. Choose a nonzero $u_0\in L$ with coordinates
bounded by $D_0$. The four vectors $qT_j u_0$ are orthogonal and
belong to $H_1\cap H_2\cap z^\perp$. For each of the
$O(\eta m)$ distinct prime divisors $p$ of $|u_0|^2$, in succession,
choose another block of four vectors $qT_j u_p$ orthogonal to all
earlier blocks, with
\[
 p\nmid |u_p|^2\text{ for odd }p,\qquad
 4\nmid |u_p|^2\text{ for }p=2.
\]
For this, include in the equations for $L$ the orthogonality
of $T_j u$ to all earlier vectors. There are $O(\eta m)$
equations. All vectors constructed will have length
$\exp(O(\sqrt\eta\,m))<n$, as the following argument verifies
at every step.

Let $W$ be the span of $L\cap[-D_1,D_1]^s$. The rational space
$V=W\cap V_{H_1}\cap V_{H_2}$ has dimension at least
$2k-s-o(m)>s/2$. As $V\cap\Z^s$ is saturated, its reduction
modulo $p$ has that same dimension. Thus some $x\in V\cap\Z^s$
has the required squared norm residue. Otherwise polarization
would make this reduced space orthogonal to itself for the
nondegenerate dot product over $\Z/p\Z$. For $p=2$ this uses
divisibility of all squared lengths by four before reducing.
We have $qx\in L$. Subtract from $x$ integral multiples of
$p^2$ times the elements of a real basis of $W$ chosen in
$L\cap[-D_1,D_1]^s$, reducing each real basis coefficient to
$[0,p^2)$. The result $u_p$ keeps $qu_p\in L$, preserves the
residue property, and has length at most $p^2s^{3/2}D_1$.
Since $p\le sD_0^2$, this proves the asserted uniform bound.

The squared lengths $|u_0|^2,|u_p|^2$ have greatest common
divisor one or two. If positive integers at most $U$ have greatest
common divisor $g$, every multiple of $g$ above $U^2$ is a
nonnegative integer combination of them. After dividing by $g$,
residues modulo the smallest generator are all reachable by
paths without repeated vertices, and additional copies of the
smallest generator suffice. Apply this observation with
$U=\exp(O(\sqrt\eta\,m))$. Lagrange's four-square theorem
realizes each nonnegative coefficient in its orthogonal block,
so the squared length of the resulting vector is the desired
multiple of $2q^2$. This establishes the stated property.

We now count points using displacements into the ball. There are
at most $M5^m$ cosets in each $\mathcal C_r$ meeting the ball:
each contains at least $(n+1)^m/M$ points in $[-2n,2n]^m$
by translating the differences from one fixed point of a largest
fiber in $\{0,\ldots,n\}^m$ to a hit. The disjointness within
each level proves the count. Thus there are $\exp(o(m^2))$
relevant pairs $(r,C)$.

For each pair use the $r'=s-o(m)$ short independent vectors
selected above for $H^\square$. Taking the first two columns
gives a list $(v_i,w_i)$ of orthogonal pairs in $H$ with
$|v_i|=|w_i|\le\sqrt s D_0$, the $v_i$ independent.
Take $\rho\to0$ sufficiently slowly that
$\sqrt\eta=o(\rho)$ and $\log m=o(\rho m)$.
Except for a negligible number of points $x$ in $A$ we may
choose an $i$ with $|x\cdot v_i|\ge R e^{-\rho m}$.
Indeed, fixing all inner products and $m-r'$ suitable coordinates
determines $x$. The number of exceptions per pair is at most
\[
 (2Re^{-\rho m}+1)^{r'}(2n+1)^{m-r'}.
\]
Summed over all pairs, this is at most
$R^m\exp(-\rho m^2/2)=o(B^{m/2}\sigma^{-2})$.

For each remaining $x$ fix such an $i$, write $q=q_H$ and put
$T=\lfloor R e^{-3\rho m}\rfloor$. Form all
\[
 z=x+2q^2(a v_i+b w_i)
\]
with $T\le |a|,|b|\le2T$, choosing signs to make both linear
terms nonpositive. There are at least $T^2$ distinct results.
Each $z$ is in $C$ and
\[
 r-|z|^2\in 2q^2\Z,\qquad
 r-|z|^2\ge R^2e^{-5\rho m}.
\]
Indeed the linear decrease is at least
$4q^2TR e^{-\rho m}$, and the quadratic error
$O(q^4T^2sD_0^2)$ is smaller by a factor tending to zero.

Fix $z$ and $q$. If two contributing levels $r<r'$ are separated
by more than the uniform threshold, apply the property proved
above to their two subgroups and $z$. There is
$u\in H_1\cap H_2\cap z^\perp$ with $|u|^2=r-|z|^2$.
Then $y=z+u$ is in both cosets and is selected at level $r$.
Apply the property again with $H_2$ twice and center $y$ to
represent $r'-r$ by $|w|^2$ with $w\in H_2\cap y^\perp$.
The points $y\pm w$ are both selected at level $r'$, which is
impossible. Consequently each $z$ comes from only $\exp(o(m))$
levels, since there are that many possible $q$ and the levels
are integers.

For given $z$ and level $r$ the coset is unique. For each $i$,
possible $x$ on the corresponding plane are determined by the
two integers $(x\cdot v_i,x\cdot w_i)$. Their sum of squares is
\[
 |v_i|^2(r-|z|^2)+(z\cdot v_i)^2+(z\cdot w_i)^2,
\]
which is positive and at most $\exp(O(m))$. The divisor estimate
of Theorem~\ref{thm:oneprojection} gives $\exp(o(m))$ possibilities.
There are at most $m$ possible indices $i$. Each $z$ thus
has $\exp(o(m))$ preimages. The ball contains at most
$B^{m/2}\exp(o(m))$ lattice points by the unit cube bound.
Since $T^2=\sigma^2\exp(-o(m))$, the conclusion follows.
\end{proof}

\subsection{Energy with a different selection rule on each layer}

Theorem~\ref{thm:changing} excludes an improvement based on the
number of points alone. A selection with fewer points might still
have unusually large energy. We now exclude this possibility in
the same model. We use $D_k(A)=\log(|A|^{2k-1}/E_k(A))$.

\begin{theorem}\label{thm:adaptiveenergy}
Under the hypotheses of Theorem~\ref{thm:changing}, assume
$\log|A|=m\log\sigma+o(m^2)$. For every fixed integer $k\ge2$,
\begin{equation}\label{eq:adaptiveenergy}
 D_k(A)\ge a_k m+2\log\sigma-o(m)
 \ge (2\sqrt{2a_k}-o(1))\sqrt{\log|A|}.
\end{equation}
Both Theorems~\ref{thm:changing} and~\ref{thm:adaptiveenergy}
require only the exclusion of nonconstant three-term progressions
whose two endpoints have equal squared length.
\end{theorem}

To see the idea, enlarge each piece of the selection towards
the center of the ball. The enlarged set has at most
$\sigma^{2+o(1)}$ times as many points. We will move every
term of an energy tuple in a common subspace so that the sum
relation survives. For all but a negligible number of tuples
this gives an energy increase of at least
$\sigma^{4k-o(1)}$. The two exponents give the term
$2\log\sigma$ in \eqref{eq:adaptiveenergy}.

We first give a uniform representation estimate used to bound the
size of the enlarged set.

\begin{lemma}\label{lem:inwarddiagonal}
Put $s=32$, and let $\log\sigma\asymp d$.
Suppose $L\ge1$ is an integer with $\log L=o(d)$,
$M$ is a positive multiple of $16L$ with
$M=\sigma^{2+o(1)}$, and $B_1,\ldots,B_s$ are integers of
absolute value at most $\sigma^{1+o(1)}$. Then
\[
 \#\left\{v\in\Z^s:
    \sum_{i=1}^s (L v_i^2+B_i v_i)=M\right\}
 \ge \sigma^{s-2-o(1)} .
\]
\end{lemma}

\begin{proof}
Divide by $h=\gcd(L,B_1,\ldots,B_s)$ and write
$a=L/h$, $b_i=B_i/h$, $N=M/h$. Put
$F_i(t)=a t^2+b_i t$, $\beta_i=b_i/(2a)$, and
\[
 X^2=N+a\sum_i\beta_i^2=\sigma^{2+o(1)} .
\]
Thus $a=X^{o(1)}$ and $16a\mid N$. Write $\mathcal R$ for
the count in the statement. The Gaussian weight below is constant
on the desired solutions, giving
\[
 e^{-1}\mathcal R=\int_{\T} e(-N\alpha)\prod_i S_i(\alpha)\,d\alpha,
 \qquad
 S_i(\alpha)=\sum_{t\in\Z}e^{-a(t+\beta_i)^2/X^2}e(\alpha F_i(t)).
\]
For $(l,r)=1$, write $\alpha=l/r+\theta$ and
$\lambda=X^{-2}-2\pi i\theta$. Put
\[
 G_i(l,r,j)=\sum_{t\bmod r} e((lF_i(t)+jt)/r).
\]
Splitting into residue classes and applying Poisson summation
gives
\[
 S_i(\alpha)=
 \frac{\sqrt\pi\,e(-\theta a\beta_i^2)}{r\sqrt{a\lambda}}
 \sum_{j\in\Z}G_i(l,r,j)e(j\beta_i/r)
 \exp\left(-\frac{\pi^2 j^2}{r^2 a\lambda}\right).
\]
Squaring the complete sum in absolute value and summing first
at fixed difference $t-t'$ leaves only differences annihilated
by $2a$ modulo $r$. Hence
$|G_i(l,r,j)|\le\sqrt{r\gcd(2a,r)}$.
For $r\le X$, $|\theta|\le 2/(rX)$ the sum of the absolute
Gaussian factors alone is
$O(1+r\sqrt a\,(1+X^2|\theta|)/X)=O(1+\sqrt a)$.
Consequently
\[
 |S_i(\alpha)|\le
 X^{1+o(1)}[r(1+X^2|\theta|)]^{-1/2}.
\]

Set $Q=X^{1/4}$. The arcs $r\le Q$, $|\theta|\le Q/X^2$
around reduced fractions are disjoint on the circle for large $X$.
Off these arcs, Dirichlet approximation with denominator bound
$\lfloor X\rfloor$ and the last estimate bound the integral in
absolute value by $X^{s-s/8+o(1)}$. On the arcs, the terms with
$j\ne0$ are exponentially small since
$\operatorname{Re}(1/(r^2 a\lambda))\gg X^{1-o(1)}$.
The terms $j=0$ give
\[
 \frac{\pi^{s/2} X^{s-2}}{a^{s/2}}
 \left(\sum_{r\le Q} c_r\right)
 \int_{-Q}^{Q}e(-u)(1-2\pi i u)^{-s/2}\,du,
 \qquad
 c_r=r^{-s}\sum_{\substack{l\bmod r\\(l,r)=1}}
 e(-Nl/r)\prod_i G_i(l,r,0).
\]
Here $u=X^2\theta$ and the phase uses
$N+a\sum_i\beta_i^2=X^2$. Since
$|c_r|\le (2a)^{s/2}r^{1-s/2}$, the series and integral
may both be extended to infinity with total error
$O(X^{s-2+o(1)}Q^{2-s/2})$ in the display.
The integral on the real line equals $e^{-1}/\Gamma(s/2)$
by Fourier inversion of $x^{s/2-1}e^{-x}\ind_{x>0}/\Gamma(s/2)$
at $x=1$.

It remains to bound the series from below. The Chinese remainder
theorem makes $c_r$ multiplicative, and orthogonality, grouping
characters by exact denominator, gives
\[
 \sum_{r\ge1}c_r=\prod_p\gamma_p,\qquad
 \gamma_p=\sum_{j\ge0}c_{p^j}
 =\lim_{j\to\infty}p^{-j(s-1)}
 \#\{v\bmod p^j:\textstyle\sum_i F_i(v_i)\equiv N\pmod{p^j}\}.
\]
For $p\nmid2a$ the complete sum bound gives
$|\gamma_p-1|\le\sum_{j\ge1}p^{j(1-s/2)}$, so these factors
have product bounded below by a positive absolute constant.
For $p\mid a$, one $b_i$ is a unit by primitivity. The zero
vector solves the congruence modulo $p$ and is nonsingular.
The same holds for $p=2$ if some $b_i$ is odd. Thus each such
factor is at least $p^{-(s-1)}$ by lifting one digit at a time.

In the remaining case $a$ is odd and all $b_i$ are even.
Completing squares and dividing by $a$ modulo each $2^j$
reduces the congruence to a sum of $s$ squares equal to
a prescribed residue. Modulo eight any residue is represented
using between one and eight entries equal to one and the rest
zero, with first entry one. For any lifts of the other $s-1$
entries the required first square is congruent to one modulo
eight. Every such residue has an odd square root modulo $2^j$
for $j\ge3$, by adjusting the root by $2^{t-1}$ if necessary
when lifting from $2^t$ to $2^{t+1}$. Hence
$\gamma_2\ge8^{-(s-1)}$ in this case.
The product is at least a constant times
$(2a)^{-(s-1)}=X^{-o(1)}$. The main term dominates the errors,
proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:adaptiveenergy}]
Write $p=2k$ and $N=|A|$. A label is a pair $i=(r,C)$
appearing in Theorem~\ref{thm:changing} with
$A_i=C\cap\{x:|x|^2=r\}$ nonempty. Write $C=a+H_i$ and
$q_i=q_{H_i}$. There are $\exp(o(m^2))$ labels, and every
point of $A$ has exactly one label.

\smallskip
\noindent\textit{Short orthogonal vectors.}
In the intersection of at most $p$ of the groups $H_i$
there are $m-o(m)$ independent vectors of lengths $\exp(o(m))$,
uniformly for every choice of labels. Indeed the proof by
counting records in Theorem~\ref{thm:changing} applies with
$M^p$ in place of $M^8$ on the full set of $m$ coordinates,
where $M$ is its bound on the number of cosets. We may also
use the four signed permutations there, at a cost of $M^{4p}$,
and impose any fixed number of orthogonality conditions with
coefficients of size at most $n=\lceil R\rceil$.

For each label $i$ choose 32 mutually orthogonal vectors
$v_1,\ldots,v_{32}$ in $H_i$ of a common positive squared
length $L_i=\exp(o(m))$. To do this construct 32 orthogonal
blocks of four vectors each by the four permutations, requiring
each new vector to be perpendicular to the earlier blocks.
In block $j$ let the common squared length be $b_j$.
With $L_i=\prod_j b_j$, take a combination in block $j$ whose
four coefficients have squares summing to $L_i/b_j$.
This is possible by the four-square theorem. All choices are
fixed for each label. Put $P_i=16 L_i q_i^2$.

\smallskip
\noindent\textit{Enlarging the pieces.}
Take $\rho>0$ tending to zero sufficiently slowly, as specified
below. Define
\[
 Z_i=\{z\in C:r-|z|^2\ge R^2 e^{-6\rho m},
                    \quad P_i\mid r-|z|^2\},
 \qquad Z=\bigcup_i Z_i.
\]
Each $z$ belongs to at most $\exp(o(m))$ such sets. Indeed,
for a fixed value of $q_i$, the two applications of the
representation property in the proof of
Theorem~\ref{thm:changing} again forbid two levels more than
$\exp(o(m))$ apart, since $2q_i^2\mid P_i$. At a fixed level
the cosets are disjoint.

For fixed $i$ partition $C$ by the subgroup generated by its
32 chosen vectors. In any part containing $z\in Z_i$, every
point $z+\sum_j u_j v_j$ on the sphere of squared radius $r$
belongs to $A_i$. Its equation is
\[
 \sum_{j=1}^{32}(L_i u_j^2+2(z\cdot v_j)u_j)=r-|z|^2.
\]
Lemma~\ref{lem:inwarddiagonal} applies with $d=m$, giving
at least $\sigma^{30-o(1)}$ such points. There are at most
$(4R+1)^{32}$ points of the part in the ball, by orthogonality
and $L_i\ge1$. Summing over parts and labels gives
\begin{equation}\label{eq:shadowvolume}
 |Z|\le\sum_i|Z_i|\le \sigma^{2+o(1)}N.
\end{equation}

\smallskip
\noindent\textit{Choosing a common subspace.}
Fix a tuple of $p$ labels. Choose a list of $m-o(m)$ independent
short vectors in the intersection of their groups, once for this
tuple of labels. Call a point exceptional for the list if all its
inner products with the list have absolute value less than
$R e^{-\rho m}$. As in the proof of Theorem~\ref{thm:changing},
for a list of size $u$ the number of exceptional points in the
ball is at most
\[
 (2Re^{-\rho m}+1)^u(2n+1)^{m-u}.
\]
Choose $\rho\to0$ so slowly that $\log m$, the logarithms of
all the short lengths and $P_i$, and $m^{-1}$ times both
$|\log N-m\log\sigma|$ and the logarithm of the number of label
tuples are $o(\rho m)$. Thus even summed over label tuples the
last bound is $N\exp(-\Omega(\rho m^2))$. Discard the energy
tuples with an exceptional entry for their list. They number at
most $N^{p-1}\exp(-\Omega(\rho m^2))$, since one entry of a sum
relation is determined by the others.

Fix a remaining tuple $(x_1,\ldots,x_p)$, writing its relation
as $\sum_i\epsilon_i x_i=0$, with the first $k$ signs positive
and the others negative. In the rest of this proof write
$i_1,\ldots,i_p$ for the corresponding labels. For each entry
pick a list vector witnessing nonexceptionality. Extract an
independent sublist spanning these vectors and extend it from
the list to length $s=5p$. Orthogonalize by Gram--Schmidt and
clear denominators, always taking integer combinations of the
original vectors. Each resulting vector has length
$\exp(o(\rho m))$, since for fixed $s$ the required multipliers
are bounded by fixed powers of the largest initial length, as
is seen by solving the Gram systems by determinants. Multiply
all vectors by $\prod_{j=1}^p P_{i_j}$, and call the resulting
orthogonal vectors $w_1,\ldots,w_s$. There are only $m^{O_k(1)}$
possible lists for fixed labels, using deterministic choices
after selecting the original list indices. Let $Q$ be orthogonal
projection onto their span. Then $|Qx_j|\ge R e^{-2\rho m}$ for
every $j$, by the inner product test.

\smallskip
\noindent\textit{Moving a tuple inwards.}
For $1\le j<p$ choose $u_j\in\Z^s$ by rounding each coefficient
of $-Qx_j/2$ in the $w_l$ basis and then varying it by any integer
of absolute value at most $\lfloor R e^{-4\rho m}\rfloor$.
Choose $u_p$ to make $\sum_j\epsilon_j u_j=0$.
By linearity of $Q$ the rounding and variation error for the last
point is bounded by the sum of those for the preceding points.
For every $j$ the resulting point
\[
 z_j=x_j+\sum_l u_{jl} w_l
\]
has $Q$-projection within $R e^{-3\rho m}$ of $Qx_j/2$, while
its perpendicular component is unchanged. Thus
$|x_j|^2-|z_j|^2\ge R^2e^{-6\rho m}$ for all large $m$.
The difference is divisible by $P_{i_j}$ and $z_j$ is in the
same coset as $x_j$. We have produced at least
$\sigma^{s(p-1)-o(1)}$ distinct energy tuples of $Z$ per
retained tuple of $A$.

\smallskip
\noindent\textit{Counting preimages.}
Fix a resulting tuple, its labels and its orthogonal list.
There are $\exp(o(m))$ choices of these last two data given
the tuple. We count the integer arrays $u_{jl}$ satisfying
$\sum_j\epsilon_j u_{jl}=0$ for each $l$ and
\[
 \left|z_j-\sum_{l=1}^s u_{jl}w_l\right|^2=r_{i_j},
 \qquad 1\le j\le p,
\]
where $r_i$ is the squared radius in label $i$.
All $u_{jl}$ have absolute value at most $2R$.
Insert the weight $\exp(-\sum_{j,l}u_{jl}^2/n^2)$ at a cost
bounded in terms of $k$, and use orthogonality on $\T^p$
to impose the $p$ radius equations. Owing to orthogonality of
the $w_l$ the sum factors over $l$.

Use the $p$ pairs $(1,j)$ for $2\le j\le p$ and $(2,3)$.
Allocate five coordinates $l$ to each pair $(i,j)$.
Hold the other $p-2$ variables in that coordinate fixed and
eliminate $u_{jl}$ by the signed relation. Its coefficient on
$u_{il}$ is $\pm1$. The quadratic frequency in the remaining
variable is $|w_l|^2(\theta_i+\theta_j)$. The two Gaussian
factors give a translated Gaussian of scale $n/\sqrt2$
times a factor at most one. Summing the other Gaussian factors
by absolute values, \eqref{eq:gausssum} bounds this coordinate
by
\[
 O_k\big(n^{p-1}
 J_{\lfloor n/\sqrt2\rfloor}(|w_l|^2(\theta_i+\theta_j))^{-1/2}\big).
\]
The $p$ pair sums of frequencies define a surjective endomorphism
of $\T^p$, of determinant $\pm2$. Each nonzero integer multiplier
$|w_l|^2$ preserves Haar probability on the circle.
For each pair, H\"older with five factors and
\eqref{eq:gausssum} therefore give a factor $O(n^{-2})$ upon integration.
It follows that there are at most
$O_k(n^{s(p-1)-2p})$ preimages for fixed data.

Double counting and restoring the exceptional tuples gives
\[
 E_k(A)\le \sigma^{-2p+o(1)} E_k(Z)
       + N^{p-1}\exp(-\Omega(\rho m^2)).
\]
Since $Z$ lies in a cube of side $2n+1$, the tensorized
inequality of Shao and Sun used in the proof of
Theorem~\ref{thm:barrier} gives
$E_k(Z)\le |Z|^{p-1-\delta}$ with
$\delta=(a_k-o(1))/\log(2n+1)$. By \eqref{eq:shadowvolume}
the first term is at most
$N^{p-1}\exp(-a_km-2\log\sigma+o(m))$.
The second is negligible since $\rho m\to\infty$.
This proves the first inequality in \eqref{eq:adaptiveenergy}.
The second follows by the arithmetic--geometric mean inequality
and the assumption on $\log N$.
\end{proof}

\subsection{Correlations specified by convex functions}

Write $m=d-1$, $R=\sqrt d\,\sigma$, $B=2\pi e\sigma^2$, where
$\log\sigma\asymp d$. On the upper hemisphere, the height
$t=\sqrt{j-|x|^2}$ is strictly concave in $x$. If $t$ is integral
and $|t-f(x)|<1/4$ for a convex function $f$, then the projection
onto $x$ has no nonconstant three-term progression. Indeed, at a
midpoint the height would exceed the mean of the other heights
by at least $1/2$, contradicting convexity of $f$ and the error
bound. We estimate the size of much wider strips without assuming
any progression bound.

\begin{theorem}\label{thm:convexstrip}
Let $A\ge1$ and let $f:\R^m\to\R$ be convex and
$A$-Lipschitz in Euclidean distance. For an integer
$(d-1)\sigma^2\le j\le d\sigma^2$, put
\[
 X_f=\{(x,t)\in\Z^m\times\Z_{\ge0}:
          |x|^2+t^2=j,\ |t-f(x)|\le A\}.
\]
Then
\begin{equation}\label{eq:convexstrip}
 |X_f|\ll A\,\frac{B^{m/2}}{\sigma^2\sqrt d}.
\end{equation}
The implicit constant depends only on bounds for $(\log\sigma)/d$
away from zero and infinity. For $A\le\sigma$ this order is
attained for some $j$ by taking $f=0$. For bounded $A$, even
the single layer $t=0$ can attain this order.
\end{theorem}

Consequently, a union of $\exp(o(d))$ such strips with
$A=\exp(o(d))$ cannot have $\lambda<c$ in the single-coordinate
case of Corollary~\ref{cor:rankonecriterion} when
$\log\sigma=cd+o(d)$. This holds even with arbitrary additional
deletions. The estimate uses two facts. On almost all translates
of a sufficiently large but fixed cube, squared length has small
point masses. Also, the error in a supporting hyperplane
approximation, summed over cube centers, is bounded by a
contribution from the boundary of a ball.

\begin{lemma}\label{lem:cubemass}
For each fixed $K>0$ there is an integer $M\ge2$ with the following
property. Let $z$ be uniform on $([-M,M]\cap\Z)^m$, and fix a block
$I$ of at least $d/3$ coordinates. For all $u\in\Z^m$ with
$|u|\le H=R+M\sqrt d$, apart from at most $B^{m/2}e^{-Kd}$
exceptions, one has
\[
 \sup_{n\in\Z}\Prob\left(\sum_{i\in I}(u_i+z_i)^2=n\right)
       \ll_K \frac{1}{R}.
\]
\end{lemma}

\begin{proof}
Give the $u_i$ independent discrete Gaussian laws proportional to
$\exp(-u_i^2/(2\sigma^2))$. By the Gaussian integral comparison
each $u$ in the ball has probability at least a constant times
$B^{-m/2}$, since $H^2/(2\sigma^2)=d/2+o(1)$. We may therefore
work with exceptional probability $O(e^{-(K+1)d})$.

Write $e(s)=\exp(2\pi i s)$ and
\[
 F(b,\alpha)=(2M+1)^{-1}\sum_{z=-M}^M e(\alpha(b+z)^2).
\]
By Fourier inversion the supremum is at most
$\int_{\T}\prod_{i\in I}|F(u_i,\alpha)|\,d\alpha$.
Off the arcs $\|2r\alpha\|_{\R/\Z}\le C/\sigma$,
$1\le r\le2M$, one has
\[
 \E |F(u_i,\alpha)|^2\le (2M+1)^{-1}+O(e^{-c_0 C^2})
\]
for an absolute $c_0>0$. Indeed, expand the square and use Poisson
summation on the Gaussian for each nonzero difference of summation
indices. The normalized characteristic function at frequency
$\xi$ is bounded by $O(\exp(-c_0\sigma^2\|\xi\|_{\R/\Z}^2))$.
Independence and Cauchy--Schwarz give an expected integral off these
arcs at most the displayed bound to the power $d/6$. Take $M,C$
large enough that this is at most $R^{-1}e^{-(K+1)d}$ and
apply Markov's inequality.

Each remaining arc lies within $C/\sigma$ of a reduced fraction
$a/q$ of denominator at most $4M$. For $q\ge3$ we have
$|F(b,\alpha)|\le1-\epsilon_M$ uniformly for large $d$. Indeed,
after removing the constant phase and allowing an arbitrary linear
phase, equality in modulus one at $a/q$ would imply $2a/q\in\Z$
by taking second differences. Compactness gives the stated bound.
For $q=1,2$ write $\alpha=a/q+\beta$. The terms with $z=0,1$
give
\[
 |F(b,\alpha)|\le
 \exp(-c_M\|(2b+1)\alpha\|_{\R/\Z}^2).
\]
Outside an exceptional event of probability $O(e^{-(K+1)d})$,
at least half the coordinates in $I$ have
$\epsilon\sigma\le |u_i|\le D\sigma$. Here $D$ is a sufficiently
large constant and $\epsilon>0$ is sufficiently small. In fact
one can make the failure probability $p$ in one coordinate as
small as desired, and the probability of at least half failing
is at most $2^{|I|}p^{|I|/2}$. Thus for
$|\beta|\le c_1/\sigma$ with $c_1=1/(20D)$ the product is bounded
by $\exp(-c_2 d\sigma^2\beta^2)$ for $q=1$, and by
$\exp(-c_2 d)$ for $q=2$.

For $c_1/\sigma\le|\beta|\le C/\sigma$, fix a small $\eta>0$
and use a net within these intervals of mesh at most $\eta/(10H)$.
At each net point, the probability that
$\|(2u_i+1)\alpha\|_{\R/\Z}\le2\eta$ can be made arbitrarily
small uniformly for large $d$. In the range $|u_i|\le D\sigma$
this condition is a union of $O_{C,D}(1)$ intervals of lengths
$O(\eta\sigma/c_1)$, since $(2u_i+1)a/q$ is constant modulo one.
Each atom has mass $O(1/\sigma)$, and the remaining Gaussian tail
is small by choice of $D$. The preceding binomial bound absorbs
the $O(\sqrt d)$ net points after choosing $D$ large and $\eta$
small. On $|u|\le H$ the distance changes by at most $\eta$
between a frequency and its nearest net point. Thus the product
is $O(e^{-c_3 d})$ on these ranges apart from the stated exceptions.
Integrating all the arc bounds gives $O(1/R)$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:convexstrip}]
Use Lemma~\ref{lem:cubemass} for a partition into two blocks
of nearly equal size, with $K>2\limsup_{d\to\infty}((\log\sigma)/d)+1$. Denote the two parts of
$z$, extended by zeros, by $z_1,z_2$. Write
$\mathcal U=\{u\in\Z^m:|u|\le H\}$. We will use the following
volume estimates, where $V_m$ denotes the unit ball volume.
\[
 V_m R^m\asymp B^{m/2}/\sqrt d,\qquad
 m V_m R^{m-1}\asymp B^{m/2}/\sigma .
\]
These follow from Stirling's formula and $m=d-1$. Both hold with
the same orders at radii $R+O(\sqrt d)$ since $d/\sigma=o(1)$.
In particular $|\mathcal U|\ll B^{m/2}/\sqrt d$ by unit cubes.

For each $u\in\Z^m$ choose a subgradient $p(u)$ of $f$ at $u$,
so $|p(u)|\le A$. Put
\[
 G(u,h)=f(u+h)-f(u)-p(u)\cdot h\ge0 .
\]
For any random integral $h$ with independent centered coordinates
of absolute value at most $2M$, we have
\begin{equation}\label{eq:supporterror}
 \sum_{u\in\mathcal U}\E G(u,h)\ll A B^{m/2}/\sigma .
\end{equation}
Indeed the supporting inequality at $u+h$ gives
$G(u,h)\le h\cdot(p(u+h)-p(u))$. After a change of variables
the sum is at most
\[
 \sum_{v\in\Z^m}\E\left[
 (\ind_{\mathcal U}(v-h)-\ind_{\mathcal U}(v))h\cdot p(v)\right].
\]
The summands vanish unless $\big||v|-H\big|\le2M\sqrt d$.
Each has absolute value $O(A\exp(-c_M(|v|-H)^2))$. To see this, use
Cauchy--Schwarz and $\E|h\cdot p(v)|^2\ll_M A^2$.
When the indicators differ,
$\big||v|^2-H^2\big|\le2|v\cdot h|+4M^2 d$, and
$\Prob(|v\cdot h|\ge s|v|)\le2e^{-c_M s^2}$ by the elementary
exponential moment bound for independent bounded variables
(apply convexity of the exponential on $[-2M,2M]$ to each
coordinate and use $\cosh x\le e^{x^2/2}$).
The term $4M^2 d=o(R)$ is harmless.

Every annulus of width one in this range contains
$O_M(B^{m/2}/\sigma)$ integer points. Indeed for $y$ uniform
in $[-1/2,1/2]^m$, one has $|v\cdot y|\le 2|v|$ with probability
at least $3/4$ by the second moment. Thus at least this fraction
of each disjoint unit cube, up to boundary overlaps, lies in a
concentric annulus of width $O(1)$, since $|y|^2\le m/4=o(R)$.
The surface area bound above applies. Summing the Gaussian
decay now proves \eqref{eq:supporterror}.

We also need \eqref{eq:supporterror} for $h=y$. Conditionally
on $y$ take independent signs with means $y_i$. Their joint law
after averaging in $y$ is uniform on the discrete sign cube.
Jensen's inequality in the second argument of $G$ proves the
extension.

We also use a volume bound. For any convex function
$g:\R^m\to\R$, put $Q(x)=|x|^2+\max(g(x),0)^2$. For
$1\le T\le d$,
\begin{equation}\label{eq:convexannulus}
 \operatorname{vol}\{x\in\R^m:|Q(x)-j|\le TR\}
       \ll T B^{m/2}/\sigma .
\end{equation}
Let $x_*$ minimize $Q$,
and write $V=j+TR-Q(x_*)$. The sublevel $Q\le j+TR$ has zero
volume if $V\le0$. Otherwise it lies in the ball of radius
$\sqrt V$ about $x_*$, since $Q-|x|^2$ is convex and
$Q(x)\ge Q(x_*)+|x-x_*|^2$ by the minimizing property and
convexity along segments. If $V>2TR$, a homothety about $x_*$
of ratio $1-2TR/V$ sends the upper sublevel into $Q\le j-TR$
by convexity. Level sets have measure zero by strict convexity
along rays from $x_*$. Hence the volume in question is at most
\[
 V_m V^{m/2}\min(1,2mTR/V)
 \le 2mTR V_m(j+TR)^{m/2-1}\ll T B^{m/2}/\sigma ,
\]
using $md/R=o(1)$.

We now count $X_f$ by the exact identity
\[
 |X_f|=\sum_{u\in\mathcal U}\sum_{0\le t\le R,\ t\in\Z}
          \Prob((u+z,t)\in X_f).
\]
Indeed, for each fixed $z$ the allowed centers include every
$x-z$ that occurs. Exceptional centers of Lemma~\ref{lem:cubemass}
cost at most one each, since $x$ determines $t$, and contribute
$o(B^{m/2}/(\sigma^2\sqrt d))$ in total.

Fix a remaining center and write $\Delta=t-f(u)$ and
$D=|u|^2+t^2-j$. First count outcomes for which
$|\Delta|>2A$ and $G(u,z)\ge|\Delta|/4$.
Convexity gives
$2G(u,z)\le G(u,2z_1)+G(u,2z_2)$.
Thus on one block $G(u,2z_i)\ge|\Delta|/4$.
For each realization of that block there are $O(G(u,2z_i))$
possible $t$ with $2A<|\Delta|\le4G(u,2z_i)$, since $A\ge1$.
For each such $t$ the other block supplies the required squared
length with probability $O(1/R)$ by Lemma~\ref{lem:cubemass}.
Summing \eqref{eq:supporterror} over the two choices of block
bounds this contribution by $O(A B^{m/2}/(\sigma R))$.

For all remaining outcomes with $|\Delta|>2A$,
$|p(u)\cdot z|\ge|\Delta|/4$ by the strip condition.
On at least one block this forces
$|p(u)\cdot z_i|\ge|\Delta|/8$. Use the exponential moment
bound on this block and Lemma~\ref{lem:cubemass} on the other.
This gives an upper bound $O(R^{-1}\exp(-c_M\Delta^2/A^2))$
for the remaining probability, also valid for $|\Delta|\le2A$
by increasing the constant. Equally,
$|D|\le2|u\cdot z|+M^2d$ gives $O(R^{-1}\exp(-c_M D^2/R^2))$
by the same argument. Taking the geometric mean, it remains to
prove, for a fixed $c_4>0$,
\begin{gather}\label{eq:convexweight}
 \sum_{u\in\mathcal U}\sum_{0\le t\le R,\ t\in\Z}
  W_{c_4}(u,t)\ll A B^{m/2}/\sigma,
\\
 W_b(v,t)=\exp\!\left(-b\left[
  \frac{(|v|^2+t^2-j)^2}{R^2}+\frac{(t-f(v))^2}{A^2}
 \right]\right).\notag
\end{gather}

For each $u$ the sum over $t$ is $O(A)$ by the second term
alone. By \eqref{eq:supporterror} we may therefore discard the
$O(B^{m/2}/\sigma)$ centers where $\Prob(G(u,y)>A)>1/4$.
The displacement $y$ satisfies $|u\cdot y|\le2|u|$ and
$|p(u)\cdot y|\le2A$ simultaneously with probability at least
$3/4$ by the second moment. Thus in at least half of each remaining
cube, $v=u+y$ satisfies
$\big||v|^2-|u|^2\big|\ll R$ and $|f(v)-f(u)|\le3A$.
There $W_{c_4}(u,t)\ll W_{c_4/2}(v,t)$ for every $t$.
The cubes have disjoint interiors, so it suffices to bound the
corresponding integral over $|v|\le H+\sqrt d$.

At each $v$ group the summands by $k=\lfloor t-f(v)\rfloor$.
For a fixed integer $k$ there is at most one such $t$.
The value $\max(f(v)+k,0)$ differs from $t$ by at most one
and lies in $[0,t]$. Consequently, writing
$Q_k(v)=|v|^2+\max(f(v)+k,0)^2$, the summand is at most
\[
 C\exp(-c_5 k^2/A^2)
    \exp\!\left(-c_5 (Q_k(v)-j)^2/R^2\right)
\]
for constants $C,c_5>0$. Integrate the second exponential by
\eqref{eq:convexannulus}, with $g=f+k$ and $T=1,\ldots,d$,
using the ball volume for the tail beyond $dR$.
This gives $O(B^{m/2}/\sigma)$ uniformly in $k$.
Summing the first exponential over $k$ costs $O(A)$, proving
\eqref{eq:convexweight} and then \eqref{eq:convexstrip}, since
$\sigma R=\sigma^2\sqrt d$.

For $A\le\sigma$ and each integer $0\le t\le A$, the
$m$-dimensional annulus with squared lengths between
$(d-1)\sigma^2-t^2$ and $d\sigma^2-t^2$ has
$\gg B^{m/2}/\sqrt d$ lattice points by unit cube comparison.
Indeed the ratio of its outer volume to $V_mR^m$ is bounded
below, the inner to outer volume ratio tends uniformly to
$e^{-1/2}$, and the relative errors from changing the radii by
$\sqrt m/2$ are $O(d/\sigma)$. Sum over $t$ and pigeonhole
among $O(\sigma^2)$ possible values of $j=|x|^2+t^2$.
Using just $t=0$ proves the assertion for a single layer.
\end{proof}

\subsection{Selection by an exponential prime modulus}\label{sec:primefilter}

We next allow the height set to depend arbitrarily on the entire
residue vector of the projected point, with a prime modulus which
grows exponentially in $d$. The proof lifts some progressions of
residues to progressions of points with prescribed heights. The
residues supporting many heights must then satisfy a strict convexity
condition on a typical affine subspace over the finite field.

\begin{theorem}\label{thm:primefilter}
Let $m=d-1$, $\log\sigma=cd+o(d)$, $B=2\pi e\sigma^2$,
$(d-1)\sigma^2\le j\le d\sigma^2$ with $j$ integral, and
$q$ prime with $\log q=\beta d+o(d)$, where $0<\beta<c$ are fixed.
For each $r\in\F_q^m$ choose any set $T_r$ of nonnegative integers.
Suppose that the projection onto $x$ of
\[
 X=\{(x,t)\in\Z^m\times\Z_{\ge0}:
          |x|^2+t^2=j,\ t\in T_{x\bmod q}\}
\]
has no nonconstant three-term progression. Put $\kappa=0.17$ and
$\mu=\min(\beta,c-\beta)$. Then
\begin{equation}\label{eq:primefilter}
 |X|\le\frac{B^{m/2}}{\sigma^2}
       \exp\big((\beta+\mu\max(0,1-\kappa/\beta))d+o(d)\big).
\end{equation}
\end{theorem}

In \eqref{eq:rankonesize} this gives
$\lambda\ge c-\beta$ whenever $\beta\le\kappa$. This includes
the entire range $0<\beta<c$ at the scale $c=a_2/2$.
More generally the lower bound on $\lambda$ is strictly larger
than both zero and $c-2\beta$, the latter obtained from
Corollary~\ref{cor:filterloss}. It still leaves a gap to $\lambda=c$. The hypothesis concerns whole
residue classes within the chosen levels. Further pointwise
deletions need not preserve the form of the selection.

\begin{lemma}\label{lem:primecount}
With the parameters of Theorem~\ref{thm:primefilter}, outside a
fraction $\exp(-\Omega(d^2))$ of the residues $r$, uniformly in $t$,
\[
 \#\{x\equiv r\bmod q: |x|^2=j-t^2\}
 \ll \frac{B^{m/2}}{q^m}\frac{q}{\sigma^2}.
\]
For all $r$, the entire ball $|x|\le\sqrt j$ in that residue
class contains $O(B^{m/2}/q^m)$ points.
\end{lemma}

\begin{proof}
Use representatives in $\{0,\ldots,q-1\}$, set $S=\sigma/q$,
and let $z_i$ be independent integers with masses proportional to
$\exp(-(z_i+r_i/q)^2/(2S^2))$. Each $x=r+qz$ in the ball has
probability $\gg q^m/B^{m/2}$ by the Gaussian integral comparison,
since $m/S=o(1)$ and $d=m+1$. It suffices to bound the atom
probabilities of $q|z|^2+2r\cdot z$ by $O(1/(qS^2))$.

Reserve five coordinates and split the rest into two blocks of
nearly equal sizes. For either block $I$, with probability
$1-\exp(-\Omega(d^2))$ over uniform $r$ we have
\[
 \max_{a\in\F_q}\Prob_z(2r_I\cdot z_I\equiv a\bmod q)\le 2/q.
\]
Indeed, for fixed $s\in\F_q^\times$ the absolute value of the
normalized characteristic function in each coordinate at $2sr_i/q$
is $\ll\exp(-c_1 S^2\|2sr_i/q\|_{\R/\Z}^2)$ by Poisson summation,
uniformly in the center, with $c_1>0$ absolute. Its average over
$r_i$ is $O(1/S+1/q)$, as $q$ is odd for large $d$. The expected
sum over $s\ne0$ of products of these bounds is
$\exp(-\Omega(d^2))$. Apply Markov's inequality and Fourier inversion.

For fixed such $r$, invert the characteristic function of
$q|z|^2+2r\cdot z$ at frequencies $(s+\nu)/q$,
$0\le s<q$, $0\le\nu<1$. The factor on $I$ has the form
$g_s=\E_z[H_\nu(z_I)e(2s r_I\cdot z_I/q)]$ with $|H_\nu|=1$
independent of $s$. Thus
\[
 \sum_s |g_s|^2\le q\sum_a\Prob_z(2r_I\cdot z_I\equiv a\bmod q)^2
 \le 2 .
\]
The two blocks together cost at most $2$ on summing absolute
products over $s$, by Cauchy--Schwarz. The reserved coordinates
contribute $\ll J_{\lfloor\sqrt2 S\rfloor}(\nu)^{-5/2}$ by
\eqref{eq:gausssum}, with the rounding convention of
\eqref{eq:anncount}, uniformly in $s$. Integration gives
$O(S^{-2})$ and the frequency subdivision supplies $1/q$.
\end{proof}

We record a finite-field estimate. If $A\subseteq\F_q^k$ admits
a real function $f$ such that every nonconstant progression
$a,b,c'\in A$ in that order satisfies
$2f(b)<f(a)+f(c')$, then, for all sufficiently large primes $q$,
\begin{equation}\label{eq:primejensen}
 |A|\le(qe^{-\kappa})^k .
\end{equation}
Indeed the largest class of $A^h$ with fixed multiplicities of
its symbols contains at least $|A|^h/(h+1)^{|A|}$ words. It has
no nonconstant three-term progression by summing the inequalities
on the coordinates. Apply the polynomial method of Ellenberg and
Gijswijt \cite{EG} in dimension $l=kh$. To recall the bound,
the diagonal tensor on such a progression-free set is represented by
\[
 \prod_{i=1}^l\big(1-(x_i-2y_i+z_i)^{q-1}\big).
\]
In each monomial at least one of the three groups of variables
has total degree at most $l(q-1)/3$. Grouping by that monomial
factor expresses the tensor as at most $3M$ terms, each factoring
one variable group from the other two, where $M$ counts monomials
of the indicated degree bound and individual degrees at most $q-1$.
The number of terms is at least the size of the diagonal. In fact,
contract the first group against a vector orthogonal to all its
single-group factors, with support at least the dimension of that
orthogonal space, obtained by setting the free coordinates to one.
The resulting diagonal matrix has rank at least the diagonal size
minus the number of first-group terms, and each remaining term
has rank at most one. Finally, with $z=e^{-2/q}$,
\[
 M\le \left(z^{-(q-1)/3}\frac{1-z^q}{1-z}\right)^l
 \le(qe^{-\kappa})^l ,
\]
since $e^{2/3}(1-e^{-2})/2<e^{-0.17}$. Take $h$th roots and
let $h\to\infty$ with $q,k$ fixed to obtain \eqref{eq:primejensen}.

\begin{lemma}\label{lem:primeplane}
Fix $0<\alpha<1$. Let $n=d-o(d)$, $k=\lfloor\alpha d\rfloor$, 
$K=\lceil\exp((\alpha\beta+\epsilon)d)\rceil$ for fixed
$\epsilon>0$. Choose $v_0,\ldots,v_k$ independently and uniformly
in $\F_q^n$ and let $V$ be the span of $v_1,\ldots,v_k$.
With probability $1-\exp(-\Omega(d^2))$ these $k+1$ vectors are
independent and, for every $u\in v_0+V$, $0\ne w\in V$, the map
\[
 (Y,Z)\longmapsto (u\cdot Y,w\cdot Z,u\cdot Z+w\cdot Y)
\]
takes all values in $\F_q^3$ on integral vectors with all
coordinates in $[-K,K]$.
\end{lemma}

\begin{proof}
Let $\nu$ be the law modulo $q$ of the difference of two independent
uniform integers in $[0,K]$. Its Fourier transform lies in $[0,1]$
and its mean is $\nu(0)\le 1/(K+1)+1/q$. For
$a\in\F_q^n$ write $P(a)=\prod_i\widehat\nu(a_i)$.
The expected sum of $P$ over all nonzero coefficient vectors
in linear combinations of $v_0,\ldots,v_k$ is at most
\[
 q^{k+1}(1/(K+1)+1/q)^n=\exp(-\Omega(d^2))
\]
since $\alpha<1$. Outside the exceptional event that this sum
exceeds $q^{-4}$, independence follows from $P(0)=1$.
Take all coordinates of $Y,Z$ independently with this law.
At a nonzero frequency $(a,b,h)\in\F_q^3$ the transform of
the image law is $P(au+hw)P(bw+hu)$. At least one argument
is nonzero, so this is at most $q^{-4}$. Fourier inversion gives
strictly positive mass at every target.
\end{proof}

Write $s=4\lfloor\sqrt d/4\rfloor$ and $n=m-3s-12$. Fix a
residue $r_*$ in the first $3s+12$ coordinates. For an ordered
pair of vectors $y,z$ let $\operatorname{Gram}(y,z)$ be their
two-by-two Gram matrix, in that order.

\begin{lemma}\label{lem:primelift}
Use a choice satisfying Lemma~\ref{lem:primeplane}, with $u,w$
as there. Suppose an integral symmetric matrix $G$ satisfies
\[
 G\equiv\operatorname{Gram}((r_*,u),(0,w))\pmod q,\qquad
 \lambda_{\min}(G)\ge q^2 K^2\exp(\epsilon d).
\]
For all sufficiently large $d$ there exist $y,z\in\Z^m$ with
$y\equiv(r_*,u)$, $z\equiv(0,w)$ modulo $q$ and
$\operatorname{Gram}(y,z)=G$.
\end{lemma}

\begin{proof}
Start on the first three blocks of $s$ coordinates each, using
the prescribed representatives for $y$ and zero for $z$.
On block $i$ choose four nonzero integral orthogonal vectors
perpendicular to its part of $y$ and of common squared length
$\ell_i=\exp(o(d))$. Indeed apply the four maps used in the
proof of Theorem~\ref{thm:filter} to inputs in $\{0,\ldots,H\}^s$
and record the four inner products with $y$. Subtract inputs with
equal records, choosing $H=\lceil\exp(C\sqrt d)\rceil$ so that
$(H+1)^s>(2sqH+1)^4$ for a sufficiently large fixed $C$.

Put $L_0=\ell_1\ell_2\ell_3=\exp(o(d))$, coprime to $q$.
Use the next twelve coordinates to achieve the target Gram matrix
modulo $L_0$, taking the last $n$ coordinates zero modulo $L_0$.
This is possible because every symmetric two-by-two matrix is an
integral linear combination modulo $L_0$ of $aa^{\mathsf T}$ for
$a=(1,0)^{\mathsf T},(0,1)^{\mathsf T},(1,1)^{\mathsf T}$.
For each coefficient use four squares representing its nonnegative
residue, giving four coordinate pairs proportional to $a$.
By the Chinese remainder theorem we may impose all the prescribed
residues modulo $q$ as well, with entries bounded by $qL_0$.

Add $qL_0Y,qL_0Z$ in the last $n$ coordinates of $y,z$
respectively. Modulo $q^2$ the two diagonal Gram entries change by
$2qL_0u\cdot Y,2qL_0w\cdot Z$ and the off-diagonal entry by
$qL_0(u\cdot Z+w\cdot Y)$. By Lemma~\ref{lem:primeplane} we can
therefore match $G$ modulo $q^2L_0$. The Gram matrix obtained
has norm $O(dq^2 L_0^2 K^2)$, so
\[
 H_0=\frac{G-\operatorname{Gram}(y,z)}{q^2L_0}
\]
is positive definite, integral and symmetric.

Write $H_0=\sum_{i=1}^3 b_i a_i a_i^{\mathsf T}$ with
$b_i\in\Z_{\ge0}$ and $a_i\in\Z^2$. For instance, in the
binary form given by $H_0$ choose a shortest nonzero integral
vector, which is primitive, and complete it to a unimodular basis.
Reduce the second vector by the first and adjust the sign so
that the new matrix has entries $0\le h_{12}\le h_{11}/2$,
$h_{22}\ge h_{11}$. Use the preceding three directions with
coefficients $h_{11}-h_{12},h_{22}-h_{12},h_{12}$ and undo
the basis change. On block $i$ form a combination $p_i$ of the
four orthogonal vectors with coefficients whose squared sum is
$b_i L_0/\ell_i$, using four squares. Add $q(a_i)_1 p_i$
to $y$ and $q(a_i)_2 p_i$ to $z$ on that block.
This realizes the missing Gram matrix exactly, since all cross
terms with the initial vectors vanish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:primefilter}]
Discard from $T_r$ any heights that are not attained. We first have
the uniform bound
\begin{equation}\label{eq:primeheight}
 |T_r|\le \exp\big(\min(\beta,c-\beta)d+o(d)\big).
\end{equation}
Indeed $t^2\equiv j-|r|^2\bmod q$ gives at most two residues
for $t$ and hence $O(1+\sqrt j/q)$ choices. For the other bound,
fix a value of $t^2\bmod q^2$ and take a witness $x$ for
each such $t$. As in Lemma~\ref{lem:primelift}, using
$4\lfloor m/4\rfloor$ coordinates, obtain four nonzero integral
orthogonal vectors perpendicular to $x$ with common squared
length $\ell_x=\exp(o(d))$, uniformly in $x$. For instance in the
pigeonhole estimate replace $q$ by $\lceil\sqrt j\rceil$ and keep
$H=\lceil\exp(C\sqrt d)\rceil$. Label the witness by $\ell_x$
and $t^2\bmod q^2\ell_x$. There are $\exp(o(d))$ labels for
the fixed residue modulo $q^2$. If $t>t'$ shared a label,
four squares would give $v\in q\Z^m$ perpendicular to $x$
with $|v|^2=t^2-(t')^2$. Then both $x\pm v$ would be selected
at height $t'$, contradicting the progression hypothesis.
There are at most $q$ possibilities for $t^2\bmod q^2$.

Put $R=\sqrt d\,\sigma$ and $l(t)=\sqrt{j-t^2}$.
Remove points with $l(t)<\tau R$, where $\tau=e^{-2c-1}$.
By unit cube comparison, Stirling's formula and uniqueness of
the height, their number is at most $B^{m/2}\tau^m\exp(o(d))$,
negligible in \eqref{eq:primefilter}. Partition the remaining
heights by parity and by intervals $[A,3A/2)$ for $l(t)$,
starting at $\tau R$. Only a bounded number of classes are
needed. Work within one class, writing $T_r$ now for its heights.

Fix $0<\alpha<1$, take a sufficiently small $\epsilon>0$
and put $K=\lceil\exp((\alpha\beta+\epsilon)d)\rceil$ as before.
Call a residue rich if $|T_r|\ge\exp((\alpha\beta+2\epsilon)d)$.
For a rich residue, its extreme heights $t_-(r),t_+(r)$ satisfy
\[
 t_+(r)^2-t_-(r)^2\gg q^2|T_r|^2
\]
by the spacing in the two possible residues modulo $q$.
Fix $r_*$ arbitrarily and choose an affine subspace as in
Lemma~\ref{lem:primeplane} in the remaining $n$ coordinates.
On the rich residues of this slice put $f(r)=-l(t_-(r))$.

Suppose $r_1,r_2,r_3$ are a nonconstant progression of rich
residues in the slice with $2f(r_2)\ge f(r_1)+f(r_3)$.
Take heights $t_1=t_-(r_1)$, $t_2=t_+(r_2)$, $t_3=t_-(r_3)$,
and set $a=l(t_1)$, $b=l(t_3)$, $a_0=l(t_2)$.
The required Gram matrix for a center $y$ and step $z$
with lengths $|y-z|=a$, $|y|=a_0$, $|y+z|=b$ is
\[
 G=\begin{pmatrix}
 a_0^2 & (b^2-a^2)/4\\
 (b^2-a^2)/4 & (a^2+b^2)/2-a_0^2
 \end{pmatrix}.
\]
It is integral by the parity condition and has the indicated
residues in Lemma~\ref{lem:primelift} for center $r_2=(r_*,u)$
and step $r_3-r_2=(0,w)$, since $q$ is odd.
Furthermore,
\[
 16\det G=((a+b)^2-4a_0^2)(4a_0^2-(a-b)^2).
\]
The second factor is $\gg R^2$ by the common interval. Since
$a+b\ge2l(t_-(r_2))$, the first factor is at least
$4(t_+(r_2)^2-t_-(r_2)^2)$. The trace is at most $R^2$, so
$\lambda_{\min}(G)\gg q^2|T_{r_2}|^2\ge q^2 K^2 e^{\epsilon d}$
for large $d$, absorbing the fixed implicit constant.
Lemma~\ref{lem:primelift} produces a forbidden progression,
as membership is determined by the residue and the height.

Thus \eqref{eq:primejensen} bounds the fraction of rich residues
in every good slice by $e^{-\kappa k}$. Averaging over the random
vectors in Lemma~\ref{lem:primeplane} gives the same bound up to
$\exp(-\Omega(d^2))$ for each fixed $r_*$, since each sampled
point is uniform.
It is important here that we may vary $\alpha$ with the number
of heights being tested. For every fixed $0<\gamma\le\mu$, take
$\alpha<\gamma/\beta$ and $2\epsilon<\gamma-\alpha\beta$.
Letting $\alpha$ tend to $\gamma/\beta$ from below gives
\begin{equation}\label{eq:residuetail}
 \limsup_{d\to\infty}\frac1d\log
 \frac{\#\{r:|T_r|\ge e^{\gamma d}\}}{q^m}
 \le -\kappa\gamma/\beta ,
\end{equation}
where the logarithm of zero is $-\infty$. For a fixed integer
$J\ge2$ apply this at $\gamma=i\mu/J$ for $1\le i<J$.
On the range $e^{i\mu d/J}\le |T_r|<e^{(i+1)\mu d/J}$
the contribution to $q^{-m}\sum_r|T_r|$ is at most
\[
 \exp\left(\left[\frac{\mu}{J}
      +\frac{i\mu}{J}(1-\kappa/\beta)\right]d+o(d)\right).
\]
The initial range costs at most $e^{\mu d/J}$, and in the
last range we use \eqref{eq:primeheight} in place of the strict
upper cutoff. Let $J$ tend to infinity after taking the upper
limit in $d$. We obtain
\[
 q^{-m}\sum_r |T_r|
 \le\exp\big(\mu\max(0,1-\kappa/\beta)d+o(d)\big).
\]
Apply Lemma~\ref{lem:primecount} with its ball bound on
exceptional residues, and sum over the bounded number of classes.
This proves \eqref{eq:primefilter}.
\end{proof}

\section{A single height per residue}\label{sec:residue}

Take an exponentially large prime $q$ as in
Theorem~\ref{thm:primefilter}. For the order-two problem at
$c=a_2/2$, the preceding bound on the size allows a factor as
large as $q$ over the threshold. We give a finite criterion for a
strict improvement by selections with a single height at most $q$
per residue and residue density at least $\exp(-O(d))$.
The energy cost of the residue set must fall below $\log q$ by
a positive multiple of $d$. We do not know if this is possible
subject to the progression test.

Theorem~\ref{thm:primeenergy} gives the transfer formula, including
the parity correction. Theorem~\ref{thm:pattern} and
Corollary~\ref{cor:finitecost} give the criterion for $2\beta<c$.
Theorems~\ref{thm:localmask} and~\ref{thm:localenergy} rule out
selections allowing sufficiently many local coordinate changes.
Theorem~\ref{thm:gluing} combines many spheres into one residue
rule. Finally, Theorem~\ref{thm:stronglift} gives a converse
throughout $0<\beta<c$, preserving the dimension.

\subsection{Energy transfer for a single height per residue}
\label{sec:transferprime}

For one height per residue the energy cost has an asymptotic
formula involving the additive energy of the occupied residues.
No progression hypothesis is needed in this calculation. Use the
parameters $m,d,q,j,\sigma,B,c,\beta$ of Theorem~\ref{thm:primefilter}.
Fix $k\ge2$, put $p=2k$, and use the matrix $D$ of
\eqref{eq:constants} at order $k$, thus of size $p$.
For a real function $f$ on $\F_q^m$ write
\[
 \mathcal E_k(f)=\sum_{\sum_i\epsilon_i r_i=0}\prod_{i=1}^p f(r_i),
 \qquad \epsilon_i=
 \begin{cases}1&i\le k,\\-1&i>k.\end{cases}
\]
This is nonnegative by grouping the two $k$-fold sums.
For $M\subseteq\F_q^m$, $E_k(M)=\mathcal E_k(\ind_M)$
and $D_k(M)=\log(|M|^{p-1}/E_k(M))$ use addition in that group.

\begin{theorem}\label{thm:primeenergy}
Suppose $|M|\ge q^m e^{-C d}$ for a fixed $C$. For $r\in M$
choose a nonnegative integer $t_r$ with
$t_r^2+|r|^2\equiv j\bmod q$. Set $J_r=j-t_r^2$ and
\[
 A=\bigcup_{r\in M}\{x\in\Z^m:x\equiv r\bmod q,\ |x|^2=J_r\}.
\]
Suppose $J_r=(m+\Delta_r)s^2$ with $|\Delta_r|=O(1)$ uniformly
and $s\asymp\sigma$. Set
\[
 V=(2\pi e s^2)^{m/2}q^{-m},\qquad
 w_r=\exp((p-1)\Delta_r/(2p)),\qquad v_r=(-1)^{t_r}w_r
\]
on $M$, extending both functions by zero. Then
\begin{align}
 |A|&\sim \frac{Vq}{s^2\sqrt{4\pi m}}\sum_{r\in M} e^{\Delta_r/2},
 \label{eq:primesize}\\
 E_k(A)&\sim e^{-a_km}V^{p-1}
 \left(\frac{q}{s^2\sqrt{2\pi m}}\right)^p
 \frac{\mathcal E_k(w)+\mathcal E_k(v)}{\sqrt{\det D}} .
 \label{eq:primeenergy}
\end{align}
In particular,
\begin{equation}\label{eq:primecost}
 D_k(A)=a_k m+2\log\sigma-\log q+\tfrac12\log m
                 +D_k(M)+O(1).
\end{equation}
If $\max_{r\in M} t_r=o(\sigma)$, in particular if all $t_r\le q$,
take $s^2=j/m$. Then
\[
 \frac{E_k(A)}{|A|^{p-1}}\sim
 \frac{2^{p/2-1}(1+\eta)q}{\sigma^2\sqrt{\pi m\det D}}\,
 e^{-a_km-D_k(M)},\qquad
 \eta=\frac{\mathcal E_k(v_0)}{E_k(M)}
 \in[0,1],
\]
where $v_0(r)=(-1)^{t_r}$ on $M$ and zero elsewhere.
\end{theorem}

\begin{proof}
We count a single point and a signed additive tuple together.
Use $h=1$ or $h=p$ respectively, with $l=1$ or $l=p-1$ free points.
Let $L$ be the $h$-by-$l$ matrix with first $l$ rows the identity
and, when $h=p$, last row $(-\epsilon_p\epsilon_i)_{i=1}^l$.
Choose free residues $r_1,\ldots,r_l\in\F_q^m$ and in the tuple
case determine $r_p$ by the signed sum. Use representatives
in $[0,q-1]$. Put $S=s/q$, and write $x_i=qz_i+r_i$ with
$z_i\in\Z^m$. The first $l$ points are free in their classes,
and the last, if present, is determined by the signed sum.
Thus in each coordinate the column of scaled entries $x_i/q$
is $L(z+u)$, with $z$ the free integer column and $u$ the free
residue column divided by $q$.

Give these columns independent probability weights proportional to
$\exp(-l|L(z+u)|^2/(2h S^2))$. Poisson summation gives the
normalizing sum per column as
\[
 (1+O_k(e^{-\Omega_k(S^2)}))
 (2\pi h S^2/l)^{l/2}/\sqrt{\det(L^{\mathsf T}L)} .
\]
We claim that except for a fraction $\exp(-\Omega(d^2))$
of the $q^{ml}$ possible lists of free residues, the probability
of the prescribed lengths $J_i=J_{r_i}$, if specified, is
\begin{equation}\label{eq:primeatoms}
 \left(\frac{1}{q S^2\sqrt{2\pi m}}\right)^h
 \frac{\gamma_h+o(1)}{\sqrt{\det D_h}},
 \quad
 (D_1,\gamma_1)=((2),1),\qquad
 (D_p,\gamma_p)=(D,1+(-1)^{\sum_i J_i}).
\end{equation}
The error is uniform for bounded $\Delta_{r_i}$.
Here $D_1$ is the one-by-one matrix with entry two.

\smallskip
\noindent\textit{Frequency localization.}
Use Fourier inversion on $\T^h$ for the integer variables
\[
 Q_i=q|z_i|^2+2r_i\cdot z_i=(|x_i|^2-|r_i|^2)/q
\]
at $(J_i-|r_i|^2)/q$, with frequencies $\theta_i$.
Fix a large constant $H$ depending on $c,\beta,k$. For $h=1$, use the Gaussian scale $\sqrt2 S$. Outside the arcs
$|q\theta_1-a/b|\le H/S^2$, $1\le b\le H$, the absolute
characteristic function on one coordinate is $O_k(H^{-1/2})$
by \eqref{eq:gausssum}. For $h=p$, use the same arcs for each
$q(\theta_i+\theta_j)$ with $(i,j)$ among the pairs $(1,i')$,
$2\le i'\le p$, and $(2,3)$. Indeed, conditioning on the other
$p-2$ entries leaves one free integer with a translated Gaussian
of scale $\sqrt{p/(p-1)}S$, and quadratic coefficient
$q(\theta_i+\theta_j)$. The bound holds if any one of these
frequencies is outside the arcs. In both applications rounding the
Gaussian scale down changes a normalized sum by $O_k(1/S)$
uniformly in the center, by differentiating its weights.
Multiplication over the $m$ coordinates makes the discarded
integral $o((qS^2\sqrt m)^{-h})$ for sufficiently large $H$.

As the pair-sum matrix has determinant $\pm2$, we may therefore
integrate over the union of boxes
\[
 q\theta_i=A_i/b+\delta_i,\qquad b\le K,\qquad
 |\delta_i|\le K/S^2,\qquad \gcd(A_1,\ldots,A_h,b)=1 ,
\]
where $K$ is a sufficiently large fixed constant depending on
$H,k$, and the centers are taken modulo $q$.
The boxes are disjoint for large $d$. The union contains the
retained region by inverting the pair-sum matrix and clearing
bounded denominators. For $h=1$ this inclusion is immediate.

\smallskip
\noindent\textit{Eliminating extraneous boxes.}
On one coordinate, apart from constant phases, the rational
quadratic part is periodic modulo $b$ in $z$, and the rational
linear frequency from the residue terms is
\[
 \xi=\frac{2}{bq} L^{\mathsf T}(A_i r_{i,\mathrm{coord}})_{i=1}^h .
\]
Indeed the dependent integer entry, if present, is an integral
linear form in the free entries plus a fixed integral carry.
Its square contributes a periodic phase modulo $b$.
The perturbation is $\sum_i\delta_i(L(z+u))_i^2$ up to a constant.
Expand the periodic part in Fourier modes modulo $b$ and apply
Poisson summation. The samples are on $\xi+b^{-1}\Z^l$ up to overall sign.
The transform of the perturbed Gaussian, divided by the unperturbed
normalizing sum, is bounded at frequency $\omega$ by
$O_K(\exp(-c_K S^2|\omega|^2))$ for some $c_K>0$.
In fact, after shifting and scaling by $S$, the real part
of its precision matrix is fixed positive definite and the imaginary
part is bounded. The real part of the inverse is uniformly positive
definite by completing the square. At zero the normalized transform
has modulus at most $1+O_k(e^{-\Omega_k(S^2)})$.

Suppose some $A_i$ is nonzero modulo $q$. At least one component
of $2L^{\mathsf T}(A_i r_{i,\mathrm{coord}})_i$ modulo $q$ is
then a nonzero linear form in the free residue entries. For $h=p$
its $j$th entry is
$2(A_j r_{j,\mathrm{coord}}-\epsilon_j\epsilon_p A_p
r_{p,\mathrm{coord}})$, and $r_p$ depends on all $l\ge3$ free
residues. For independent uniform free residues this component is
uniform and independent across coordinates. The probability that
its distance to $q\Z$ is below $q S^{-1/2}$ in every coordinate
is at most $(2S^{-1/2}+1/q)^m$. Even summing over the $O_K(q^h)$
boxes leaves an exceptional fraction $\exp(-\Omega(d^2))$.
Outside this exceptional set, one coordinate has all sample
distances at least $S^{-1/2}/b$. Its bound $O_K(e^{-c'_K S})$
suffices for the entire contribution from these boxes.

We remain with rational centers $\theta_i^0=a_i/b$ since
$q\mid A_i$ for all $i$. The entire rational phase is now
periodic modulo $b$. Only its constant Fourier coefficient
contributes up to an exponentially small error per coordinate.
Unless the rational phase is constant in $z$, this coefficient
has modulus at most $1-\epsilon_K$ for some $\epsilon_K>0$,
since $b$ is bounded. Constancy requires each $\theta_i^0$
to be zero for $h=1$, and either all zero or all $1/2$ modulo
one for $h=p$. Indeed in the latter case mixed second differences
force $2q\theta_p^0$ integral, and pure second differences then
give $2q\theta_i^0$ integral for every $i$. The same conclusion
for $h=1$ follows by pure second differences. As $q$ is odd
and coprime to $b$, the only possibilities are $0,1/2$.
Modulo two $Q_i$ is the sum of the entries of $z_i$, so first
differences force all choices to agree in the tuple case and
force zero in the single-point case. Hence other rational boxes
give $o((q S^2\sqrt m)^{-h})$ after multiplication and integration.
For the common half frequency the inversion phase combined with
the characteristic function gives the constant sign
$(-1)^{\sum_i J_i}$, since the signed relation makes
$\sum_i|x_i|^2$ even.

\smallskip
\noindent\textit{Main integral.}
Let $Y=LZ$ for a centered real Gaussian $Z$ with covariance
$(h/l)(L^{\mathsf T}L)^{-1}$. Each $Y_i$ has variance one,
and for $h=p$ the covariance of $Y$ is
$(pI-\epsilon\epsilon^{\mathsf T})/(p-1)$.
Thus $(Y_i^2)_i$ has covariance $D_h$ by the Gaussian moment
formula. With $y_i=S^2\delta_i$ put
$\chi(y)=\E e(\sum_i y_i(Y_i^2-1))$.
The zero-frequency sample in Poisson summation now gives, on
the box about zero, the integral
\[
 (qS^2)^{-h}\int_{[-K,K]^h}
 \chi(y)^m e\left(-\sum_i y_i\Delta_{r_i}\right)\,dy
 +o((qS^2\sqrt m)^{-h}).
\]
Indeed the inversion phases center the squared lengths at
$J_i/s^2=m+\Delta_{r_i}$, and all nonzero samples have total
error $O_K(m e^{-c_K S^2})$ in the integrand.
Since $D_h$ is positive definite, for $y\ne0$ the quadratic form
$\sum_i y_iY_i^2$ is nonconstant on a connected Gaussian support,
so $|\chi(y)|<1$. Near zero,
$\chi(y)=1-2\pi^2 y^{\mathsf T}D_h y+O_k(|y|^3)$.
Scaling by $m^{-1/2}$ and using Gaussian domination near zero
and compactness elsewhere evaluates the integral without its
prefactor as $(1+o(1))(2\pi m)^{-h/2}/\sqrt{\det D_h}$.
This proves \eqref{eq:primeatoms}.

Undo the weights. The product of normalizing sums times the
reciprocal weight at the prescribed lengths is, up to $1+o(1)$,
\[
 \begin{cases}
 V e^{\Delta_{r_1}/2},& h=1,\\
 e^{-a_k m}V^{p-1}\prod_i w_{r_i},& h=p ,
 \end{cases}
\]
using $\det(L^{\mathsf T}L)=p$ in the second case.
Exceptional lists contribute negligibly. Each permits at most
$O_k(V^l)$ choices by the same Gaussian comparison on the free
points separately in the enclosing ball. Their fraction over all
free residues is $\exp(-\Omega(d^2))$, whereas
$|M|\ge q^m e^{-Cd}$ and $E_k(M)\ge |M|^p/q^m$.
Summation yields \eqref{eq:primesize} and \eqref{eq:primeenergy},
since $(-1)^{\sum_i J_i}=\prod_i(-1)^{t_{r_i}}$ in a tuple and
$0\le\mathcal E_k(v)\le\mathcal E_k(w)\asymp E_k(M)$.
The remaining assertions follow by division.
\end{proof}

\subsection{Which residue patterns are forbidden?}\label{sec:pattern}

Let $0\le t_r\le H\le q$ with the congruence in
Theorem~\ref{thm:primeenergy}. Use indices
$0=i_0<i_1<\cdots<i_{b-1}=D$ with $b^2>2(D+1)$, $b\ge3$.
A pattern consists of $r\in M$, $0\ne z\in\Z^m$ and $a\in\Z$
such that, for each displayed index $i$,
\begin{equation}\label{eq:pattern}
 r_i=r+iz\bmod q\ \in M,\qquad
 t_{r_i}^2=t_r^2-2ia-i^2|z|^2 .
\end{equation}
Put $g=\gcd(z_1,\ldots,z_m)>0$ and $u=z/g$. We require
\begin{equation}\label{eq:patterncompat}
 g\mid a,\qquad r\cdot u\equiv a/g\pmod q,\qquad
 a/g\equiv j-t_r^2\pmod2\quad\text{if every $u_i$ is odd}.
\end{equation}
This is a finite test. At an interior hit $i$ the height square
exceeds the interpolation of the endpoint squares by $i(D-i)|z|^2$.
Hence $(D-1)|z|^2\le H^2$, $|z|\le H$ and $|a|\le 2H^2$,
the last by using the endpoint $D$. It tests, for example, three
hits at positions $0,1,3$ as well as the equally spaced triple.

\begin{theorem}\label{thm:pattern}
If $M$ has no pattern then $A$ passes the full progression test.
Conversely if $2\beta<c$, there is a set of at most
\[
 q^m\exp(-\tfrac12 m\log m+O(d))
\]
exceptional residues, independent of $j,M$ and the chosen heights,
such that every pattern starting at a nonexceptional residue lifts
to a violating progression in $A$. For $|M|\ge q^m e^{-Cd}$,
deleting the exceptional residues changes both $|M|$ and
$E_k(M)$ by relative $o(1)$ for fixed $k$.
\end{theorem}

\begin{proof}
Take the first and last hits of a violating progression as endpoints.
If $y$ is the first point and $z$ the step, then $a=y\cdot z$
gives \eqref{eq:pattern} and \eqref{eq:patterncompat}. Indeed
$y\cdot u\equiv |y|^2\bmod2$ when every $u_i$ is odd.

We recall a fact proved in Theorem~\ref{thm:changing}. Given two
integral vectors $y,z$ with entries bounded by $\exp(O(d))$,
every even integer above a uniform threshold $\exp(o(d))$
is $|v|^2$ for some $v\in\Z^m$ perpendicular to both.
In the common representation property take both subgroups equal
to the kernel of the dot product with $z$ and impose orthogonality
to $y$. Enlarge the radius by a fixed exponential factor if needed.
The dot product has only $\exp(O(d))$ outputs on the box. The
fourfold preimage of its kernel is the kernel of at most four
integral linear forms, hence is saturated and all its nonzero
Smith factors are one. The modulus in that property is therefore one.

Fix $0<\eta<\min(\beta,c-2\beta)$ and $T=\lfloor e^{\eta d}\rfloor$.
For each primitive $u$ with $0<|u|\le q$ the reductions of
\[
 \{v\in[-T,T]^m\cap\Z^m:v\cdot u=0\}
\]
span a space over $\F_q$ of codimension $O(1)$. Indeed subtract
one element of a largest fiber of $x\mapsto x\cdot u$
on $\{0,\ldots,T\}^m$. This gives at least
$(T+1)^m/(2mqT+1)$ vectors. Projection to suitable coordinates
is injective on the reduced space. Hence if its dimension is $l$,
there are at most $(2T+1)^l$ such vectors since $2T<q$.
Taking logarithms gives $m-l=O(1)$.

For this $u$, exclude the $q^{O(1)}$ residues $r$ orthogonal to
the entire reduced space. The number of possible $u$ is at most
$(C_1 q/\sqrt m)^m$ by surrounding the lattice points with unit
cubes and applying the ball volume formula. Taking the union gives
the exceptional bound. The factor $m^{-m/2}$ here is essential
to this argument.

For a nonexceptional starting residue choose a lift $y\equiv r$
with $y\cdot u=a/g$ and $|y|=O(m^{3/2}q^2)$.
Start with a representative $r'$ having entries of absolute
value at most $q$. We need $y=r'+qv$ with
$v\cdot u=b_0=(a/g-r'\cdot u)/q$, an integer of size $O(mq)$.
Use a coordinate $u_j$ of maximum absolute value $U$. The other
coordinates generate $\Z/U\Z$, by primitivity. Choose all
$v_i$, $i\ne j$, between $0$ and $U-1$ to give the required sum
modulo $U$, then solve for $v_j$. Its absolute value is at most
$|b_0|/U+mU$. If $|y|^2$ has the wrong parity, $u$ must have
an even and an odd coordinate by \eqref{eq:patterncompat}.
Add $q$ times a vector perpendicular to $u$ with odd coordinate
sum, obtained by quarter-turning these two entries and setting
the rest to zero.

Now there is a $v\perp u$ with $|v|_\infty\le T$ and
$r\cdot v\ne0\bmod q$ by nonexceptionality. Add $2qhv$ with
$0\le h<q$ to $y$. This preserves the dot product and parity.
The change of squared length modulo $q^2$ is $4qh\,r\cdot v$,
so we can arrange $|y|^2\equiv j-t_r^2\bmod 2q^2$.
We have $|y|\le q^2\exp(\eta d+o(d))=o(\sigma)$.
The even integer $(j-t_r^2-|y|^2)/q^2$ is exponentially large.
By the representation property take a vector of this squared
length perpendicular to $y,z$ and add $q$ times it to $y$.
This gives the exact required norm without changing the other
conditions. Now $y+iz$ at all the specified indices lies in $A$.

Finally the excluded fraction of $M$ is at most
$\exp(-\tfrac12m\log m+O(d))$. Each removed residue costs at
most $2k|M|^{2k-2}$ energy tuples, and
$E_k(M)\ge |M|^{2k}/q^m$. This proves the last assertion.
\end{proof}

For $2\beta\ge c$ one can still use a two-sided test.
For each pattern put
\[
 R_{\min}=\min\{|y|^2:y\in\Z^m,\ y\equiv r\bmod q,\
 y\cdot z=a,\ |y|^2\equiv j-t_r^2\bmod 2q^2\},
\]
with minimum $+\infty$ for an empty set. A lift implies
$R_{\min}\le j-t_r^2$. Conversely a lift is guaranteed when
$j-t_r^2-R_{\min}\ge q^2 U_d$, with $U_d=\exp(o(d))$
the uniform threshold in the representation property above.
Only the intervening interval requires further testing. Both
implications follow without any exceptional residues.

\begin{corollary}\label{cor:finitecost}
At $c=a_2/2$ and $0<\beta<c/2$, consider projections as in
Theorem~\ref{thm:pattern} with $|M|\ge q^m e^{-Cd}$ for fixed $C$.
Up to deletion of the exceptional residues, a family passing all
tests with $D_2(A)\le(2\sqrt{2a_2}-\delta)\sqrt{\log |A|}$
for a fixed $\delta>0$ exists if and only if one can choose pattern-free
sets $M$ in the same dimensions with
\[
 D_2(M)\le \log q-\epsilon d
\]
for some fixed $\epsilon>0$ eventually. Sufficiency holds for all
$0<\beta<c$. If such pattern-free sets exist in every sufficiently
large dimension, then
\[
 \limsup_{N\to\infty} F_2(N)/\sqrt{\log N}
 \le 2\sqrt{2a_2}-\epsilon/\sqrt c .
\]
\end{corollary}

\begin{proof}
We have $\log |A|=cd^2+o(d^2)$ by
\eqref{eq:primesize}. Use \eqref{eq:primecost}, noting
$a_2+2c=2\sqrt{2a_2 c}$, and Theorem~\ref{thm:pattern}
to pass between the two models. The integer encoding in the proof of
Proposition~\ref{prop:fold} preserves both the test and the energy.

For the last assertion put $d=\lfloor\sqrt{\log N/c}\rfloor$.
Keep $q,M,t_r$ and the class of $j$ modulo $2q$ fixed.
The pattern test is unchanged. With $\sigma^2=j/m$, the main term
for cardinality in \eqref{eq:primesize} is
\[
 C_m(j)=\frac{(2\pi e j/m)^{m/2}q^{1-m}}{(j/m)\sqrt{4\pi m}}
   \sum_{r\in M}\exp(-m t_r^2/(2j)).
\]
It is increasing and solves $C_m(j)=2N$ at
$\log\sqrt{j/m}=cd+o(d)$, as is seen by bracketing $cd$
by $(c\pm\delta)d$ for arbitrarily small fixed $\delta>0$.
Rounding up within the specified class changes $C_m$ by
a factor $1+o(1)$, since $mq/j=o(1)$ and $mq^2/j=o(1)$.
Thus $|A|\sim2N$. A uniform $N$-subset retains in expectation
at least a fixed fraction of the energy, by considering the at
most four distinct entries in each tuple. This costs $O(1)$
in $D_2$. The assertion follows from \eqref{eq:primecost}.
\end{proof}

In particular $|M|\ge q^{m-1}e^{\epsilon d}$ suffices for the
energy inequality by Cauchy--Schwarz.

\begin{proposition}\label{prop:periodic}
For every $0<\beta<c$ as above, there exist pattern-free sets
with $t_r\le q/12$ such that
\[
 |M|\asymp q^{m-1},\qquad D_2(M)=\log q+O(1).
\]
For $X=\{(x,t_{x\bmod q}):x\in A\}$ these give
\[
 D_2(A)=a_2m+2\log\sigma+\tfrac12\log m+O(1),\qquad
 \log\frac{E_2(A)}{E_2(X)}=\log q+O(\log d).
\]
\end{proposition}

\begin{proof}
Write $r=(u,v)$ with $u$ represented in $[q/5,q/4]$.
For a common $\theta\in[0,1]$ keep all such integers $u$
for which an integer $t(u)$ satisfies
\[
 0\le t(u)-u^2/q-\theta\le 3/5.
\]
Averaging gives a choice with $\gg q$ values, and $t(u)\le q/12$
for large $q$. For each retained $u$ use all $v\in\F_q^{m-1}$
with $|v|^2=j-t(u)^2-u^2$ and set $t_r=t(u)$.

Suppose there were a pattern. At its hits the nonnegative height
is strictly concave in the index. Also $t_{r_i}\equiv t_r+i|z|^2\bmod2$
by \eqref{eq:pattern}. If the selected representatives $u_i$
lie on an affine function of $i$, the determinant proof of
Proposition~\ref{prop:striptest} applies to the convex function
$u_i^2/q+\theta$ of the index and gives a contradiction.
Otherwise $D|z|\ge 3q/4$, since some $u_i-u_0-iz_1$ is a
nonzero multiple of $q$. Thus $D\ge9$. At each hit,
\[
 \min(i,D-i)\le 2(q/12)^2/(D|z|^2)\le 2D/81 .
\]
Within either end interval of length $2D/81$ in the index,
the representatives are affine. Indeed each hit satisfies
$\min(i,D-i)|z|\le 2(q/12)^2/(D|z|)<q/4$, precluding
a wrap relative to that end. The determinant argument on each
end separately bounds the total number of hits by
$2\sqrt{2(1+2D/81)}\le\sqrt{2(D+1)}$. This also contradicts
the definition of a pattern.

Put $n=m-1$. A sphere in $\F_q^n$ has cardinality
$q^{n-1}+O(q^{n/2})$ and every nonzero unnormalized Fourier
coefficient has modulus at most $q^{n/2}$. Both estimates follow
by expressing the sphere equation by additive orthogonality and
completing each quadratic sum. Parseval thus gives second energy
$O(q^{3n-4})$, also an upper bound for the mixed count of four
fibers by H\"older. There are $O(q^3)$ quadruples of $u$ with equal
pair sums, which here agree as integers. Thus $|M|\asymp q^{m-1}$
and $E_2(M)\ll q^{3m-4}$, with matching lower bound by
Cauchy--Schwarz. The projected cost follows from \eqref{eq:primecost}.

For the source energy one also needs equal sums of the $t(u)$.
As in Theorem~\ref{thm:threshold}, there are $O(q^2\log q)$ such
quadruples of first coordinates, by factoring the difference of
the squared differences. They contribute $O((\log q)/q)$ of
$E_2(M)$ at most. In the proof of Theorem~\ref{thm:primeenergy},
all nonexceptional residue tuples have the same uniform counting
upper bound at these heights, within a constant factor of the mean
over additive tuples, by \eqref{eq:primeatoms}. The exceptional
contribution is $\exp(-\Omega(d^2))$ relative to $E_2(A)$.
It follows that $E_2(X)\ll E_2(A)(\log q)/q$.
Conversely every projected pair sum has at most $1+q$ possible
height sums, so Cauchy--Schwarz finishes the proof.
\end{proof}

\subsection{Local changes of the residue vector}
\label{sec:localmask}

A different bound is available even when a residue vector admits just
one height. It concerns the freedom to change a few of the residues
while preserving membership on the same sphere. Throughout this
subsection $m,d,j,q,B,\sigma,c,\beta$ are as in
Theorem~\ref{thm:primefilter}. A cyclic interval is a string of
consecutive elements of $\F_q$.

\begin{theorem}\label{thm:localmask}
Let $A$ be a subset of the projection of the integer hemisphere
$|x|^2+t^2=j$, $t\ge0$. Suppose $A$ contains no nonconstant
three-term progression whose endpoints have the same squared length.
Let $K\le m$ and $h\le q/10$ be positive integers with
\[
 K\to\infty,\qquad \log(q/h)=o(K).
\]
Count the points $x\in A$ with the following property. There are $K$
coordinates and, on each of them, a cyclic interval of length $6h+1$
containing the residue of $x$ such that $A$ contains every $y\in\Z^m$
satisfying
\[
 |y|^2=|x|^2,\qquad y_i\bmod q\ \text{in the indicated intervals},
 \qquad y_i\equiv x_i\pmod q\ \text{elsewhere}.
\]
The number of points counted is at most
\begin{equation}\label{eq:localmask}
 B^{m/2}\sigma^{-2}\exp(o(d)).
\end{equation}
\end{theorem}

In particular, on each level one can use an arbitrary union of
products of cyclic intervals, provided each product has at least
$K$ sides of length at least $6h+1$. The other sides may be
singletons. The products need not be disjoint, and the free
coordinates may vary with the point. When the whole selection has
this form the loss exponent satisfies $\lambda\ge c$. This covers,
for instance, $K=\lceil\sqrt d\rceil$ and $h=\lfloor q/d\rfloor$.
The ordinary coordinate boxes of Proposition~\ref{prop:boxes} have a
different scale, as $q$ here is exponentially smaller than $\sigma$.

\begin{proof}
Choose an integer $k\to\infty$ so slowly that
$k^2\log(10q/h)=o(K)$. Put
\[
 n=\lceil (2k+11)\log_2(10q/h)\rceil+1,\quad
 p=(2k+11)n+7,\ M=\lceil q^{1/k}\rceil,\ 
 \Lambda=\lceil\exp(10(\beta+1)d/k)\rceil .
\]
Then $p=o(K)$, $M^{k-1}=o(h)$ and $d^5 M^2=o(\Lambda)$.
Indeed $k=o(\sqrt d)$, $\log(q/h)=o(d/k)$ and
$M^k\le q\exp(kq^{-1/k})$. Also $\log\Lambda=o(d)$.
We may drop the points with $j-t^2<q^2\Lambda$. There are at most
$(2q\sqrt\Lambda+1)^m$ such points, negligible since $\beta<c$.

Use the following elementary observation. Given any three intervals
of length $h$ modulo $q$, we can represent any residue by a sum
of the squares of three entries, one from each interval. Indeed,
for a nonzero frequency each quadratic sum over an interval is
$O(\sqrt q\log q)$, by completion. The complete quadratic sums
with an added linear term have modulus $\sqrt q$ by squaring and
summing at fixed difference, and the sum of the absolute values
of the normalized Fourier coefficients of an interval is
$O(\log q)$ by the geometric series. Orthogonality gives
$h^3/q+O(q^{3/2}\log^3 q)>0$ representations, since
$h=q^{1-o(1)}$.

\smallskip
\noindent\textit{Heights and residues.}
For each height $t$ and residue $r$ occurring among the points counted,
fix $p$ of the allowed coordinates and corresponding intervals.
Group the pairs $(t,r)$ by this coordinate set and by the values
\[
 t\bmod \operatorname{lcm}(1,\ldots,n),\qquad
 \left\lfloor t^2/h^2\right\rfloor\bmod
 \left(\lceil q^2\Lambda/h^2\rceil+2\right).
\]
There are $\exp(o(d))$ groups as $p=o(d)$, $\log(q/h)=o(d)$ and
$\log\operatorname{lcm}(1,\ldots,n)=O(n)$. For the latter,
when the upper limit doubles from $a$ to $2a$, the ratio of the
two least common multiples divides $\binom{2a}{a}$, as is seen
prime by prime. Iterate at powers of two.

Mark the middle $2h+1$ values of each chosen interval, marking a
product of $(2h+1)^p$ cells in $\F_q^m$ with the remaining
coordinates fixed at $r$. We claim that in any one group marked
cells belonging to different heights cannot coincide. Suppose they
did, at heights $t>s$, and write $b$ for a common cell. On each
of the $p$ coordinates any residue at distance at most $2h$ from
$b_i$ belongs to both intervals. Outside those coordinates the
residues are identical. Set $\Delta=t^2-s^2$. The grouping gives
\[
 \operatorname{lcm}(1,\ldots,n)\mid\Delta,\qquad
 \Delta\le h^2\quad\text{or}\quad \Delta\ge q^2\Lambda .
\]

\smallskip
\noindent\textit{Constructing a step.}
In increasing coordinate order form $2k+11$ disjoint rows of $n$ chosen coordinates, reserving
the last seven. Write $b_\nu$ for the row vectors of $b$.
There exists a nonzero $u\in\{-1,0,1\}^n$ such that each
$b_\nu\cdot u$ is within $h/4$ of zero modulo $q$.
Indeed, take the difference of two binary vectors whose
lists of inner products lie in the same boxes, partitioning
each copy of $\F_q$ into at most $10q/h$ intervals of diameter
at most $h/4$. Put $\ell=|u|^2$, so $1\le\ell\le n$.

We need $k+7$ integers $w_\nu$ such that
\[
 \sum_\nu w_\nu^2=\Delta/\ell,\qquad
 \operatorname{dist}(w_\nu,q\Z)\le h.
\]
If $\Delta\le h^2$, four squares suffice. Otherwise start with
$k$ entries $M^i$ for $0\le i<k$, four zeros and three entries in
$[0,h-1]$ chosen by the observation above to give the prescribed
sum modulo $q$. Replace $M^i$ by $M^i+q a_i$ with
$0\le a_i<M$. This changes the sum of squares modulo $q^2$ by
$2q\sum_i a_i M^i$. We can therefore attain the required sum
modulo $q^2$, since $q$ is odd and $M^k\ge q$. The current sum
is $O(dq^2M^2)=o(q^2\Lambda/n)$. Represent the positive remaining
difference divided by $q^2$ by four squares, and fill the four
zero positions with $q$ times the resulting entries.

Use $z_\nu=w_\nu u$ on the first $k+7$ rows and zero elsewhere.
This gives $|z|^2=\Delta$ and all residues of $z$ have distance
at most $h$ from zero.

\smallskip
\noindent\textit{Constructing the center.}
We will choose $y$ within distance $h$ of $b$ modulo $q$ on
each chosen coordinate and with the prescribed residue elsewhere.
Take representatives of absolute value at most $q$ initially.
In the $2k+11$ rows prescribe the exact inner products $y_\nu\cdot u$
to be zero in the first $k+7$ rows, then $M^i$ in the next $k$
rows indexed by $0\le i<k$, and zero in the last four rows.
This is possible by changing a single entry in each row at a
position where $u$ is $\pm1$. The change is $O(nq)$ and is
within $h$ of zero modulo $q$ by the choice of $u$ and $M$.
In particular $y\cdot z=0$.

First impose residue zero modulo $\ell$ on the last three
reserved coordinates. In the other four reserved coordinates
arrange $|y|^2\equiv j-t^2\bmod\ell$ by four squares, using
entries within $h$ of their centers, since each interval
permits every class modulo $\ell$. In the last three, take entries of the form $\ell v$,
where $v$ ranges over consecutive integers for which $\ell v$
is within $h$ of the center. These intervals of values of $v$
have length at least $\lfloor h/\ell\rfloor=q^{1-o(1)}$.
The same completed-sum argument, with the invertible coefficient
$\ell^2$ modulo $q$, arranges $|y|^2\equiv j-t^2\bmod q$ as well.

Next add $q\ell a_i u$ on the rows of inner product $M^i$.
As before $0\le a_i<M$ can be chosen to correct the sum modulo
$q^2$, since the change is $2q\ell\sum_i a_i M^i\bmod q^2$.
The congruence modulo $\ell$ is unchanged. At this stage
$|y|^2=O(d^3 q^2 M^2)=o(q^2\Lambda)$. Now
$(j-t^2-|y|^2)/(q^2\ell)$ is a nonnegative integer. Write it as
a sum of four squares and add the corresponding multiples of
$qu$ on the last four rows. The zero inner products give
$|y|^2=j-t^2$ exactly, and $y\cdot z=0$ still holds.

We have $|y\pm z|^2=j-s^2$. The residue restrictions put
$y$ at the higher selected height and $y\pm z$ at the lower one,
producing the forbidden progression. This proves the claim.

\smallskip
\noindent\textit{Counting.}
For a fixed height and a marked cell, every marking residue $r$
is within $4h$ in each chosen coordinate and fixed elsewhere.
Once all but one coordinate are specified, $|r|^2\equiv j-t^2\bmod q$
leaves at most two choices. Thus the number of pairs $(t,r)$
in a group is at most
\[
 q^m\,\frac{2(8h+1)^{p-1}}{(2h+1)^p}
 \le q^{m-1}\exp(o(d)).
\]
Apply Lemma~\ref{lem:primecount} and sum over the groups.
Exceptional residues contribute negligibly by the ball bound in
that lemma and uniqueness of height at each projected point.
This proves \eqref{eq:localmask}.
\end{proof}

\begin{theorem}\label{thm:localenergy}
Let $A_0$ be the set of points counted in Theorem~\ref{thm:localmask}.
If $|A_0|\ge B^{m/2}e^{-Cd}$ for a fixed $C$, then for each fixed
$k\ge2$,
\[
 D_k(A_0)\ge a_km+2\log\sigma-o(d).
\]
\end{theorem}

\begin{proof}
We first record a finite-field estimate. Partition each of $b$
coordinates of $\F_q^m$ into cyclic intervals of lengths in
$[h,2h]$, keeping the other $m-b$ coordinates fixed in each cell.
Suppose $b\to\infty$, $b=o(d)$, $\log(q/h)=o(d)$,
$|M|\ge q^m e^{-C'd}$, and within each cell $M$ has at most
$e^{o(d)}$ values of the squared norm modulo $q$, uniformly. Then
\begin{equation}\label{eq:cellenergy}
 D_k(M)\ge\log q-o(d).
\end{equation}
In fact, draw $2k-1$ independent uniform elements of $M$ and ask
whether their signed sum, with the signs determining the final
point of an energy tuple, lies in $M$. The probability is
$\exp(-D_k(M))$. With probability $1-o(1/q)$ the first two draws
are in cells each containing at least $h^b e^{-C''d}$ elements
of $M$, since there are at most $q^m h^{-b}$ cells and we can
take $C''>C'+\beta+1$.

Fix these two cells and the remaining draws. The sum lies in
$O(1)^b$ possible cells, so its squared norm must lie in a list
of size $\exp(o(d))$. In the varying coordinates let $U,V$ be
the two sets in the cells, incorporating signs. For independent
uniform $x\in U$, $y\in V$ and fixed $v\in\F_q^b$, each atom of
$|x+y+v|^2$ is at most
\[
 1/q+q^{b/2}/\sqrt{|U||V|}.
\]
Indeed, at each nonzero frequency the pure phases can be absorbed
into the two indicator functions. The remaining bilinear Fourier
matrix has operator norm $q^{b/2}$ by orthogonality, since $q$
is odd. Invert the characteristic function to obtain the bound.
The second term is $o(1/q)$ because $b\to\infty$ and
$\log h=\beta d+o(d)$. This proves \eqref{eq:cellenergy}.

Return to the groups in Theorem~\ref{thm:localmask}, taking $b=p$
there, and choose such a cell partition on their varying axes.
For all pairs $(t,r)$ in one group and cell the marked products
lie in a common enlarged cell of side lengths at most $12h+1$
in those axes. Products from different heights are disjoint,
and each has volume $(2h+1)^b$ in counting measure. Hence the cell
supports at most $7^b$ heights, so also at most $7^b$ norm residues.
Split the group into $7^b$ pieces by ordering these heights within
each cell. Each piece uses at most one height per residue.

Each counted pair includes its entire fiber in $A_0$, since the
local condition depends only on the height and residue. Retain
only $j-t^2\ge\tau^2 m\sigma^2$, for a sufficiently small fixed
$\tau>0$. Indeed the ball bound by unit cubes and Stirling permits
the omitted size to be at most $B^{m/2}e^{-C_0d}$ with any chosen
$C_0$, by taking $\tau$ small. As in the preceding proof we may
discard $j-t^2<q^2\Lambda$. Split the retained pieces into
$O_\tau(m)$ bands $m s^2\le j-t^2\le(m+1)s^2$ with $s\asymp\sigma$,
using consecutive endpoints in ratio $1+1/m$ for the squared
radius. The total number of pieces is $\exp(o(d))$.

On a piece of size at least $B^{m/2}e^{-C_0d}$ the ball bound of
Lemma~\ref{lem:primecount} ensures that its residue set $M$ has
$|M|\ge q^m e^{-O(d)}$. Equations \eqref{eq:cellenergy} and
\eqref{eq:primecost} give the required energy bound for the piece.
Use the triangle inequality for the Fourier $L^{2k}$ norm to combine
all pieces, losing $\exp(o(d))$ in energy. For the dropped pieces
the trivial bound $E_k(U)\le |U|^{2k-1}$ suffices, taking
$(2k-1)(C_0-C)>a_k+2c+1$. This proves the assertion.
\end{proof}

\subsection{Combining independently chosen spheres}
\label{sec:gluing}

A single function of the residue vector can encode sparse subsets
chosen independently on many different spheres. The construction
applies to the full progression condition. Its cost in the logarithm
of the cardinality is $O(d/\sqrt{\log d})$.

Write $m=d-1$, $B_s=2\pi e s^2$, and
$I_s=[(d-1)s^2,ds^2]\cap\Z$. For $j\in I_s$ let $M_j(H)$ be the
maximum size of a set of integer points on $|x|^2+t^2=j$,
$0\le t\le H$, whose projection to $x\in\Z^m$ satisfies the full
progression condition. Write $M_j=M_j(\infty)$.
Fix an odd prime $q$ with $\log q\asymp d$ and $J\in\F_q$.
A selection consists of $S\subseteq\F_q^m$ with one integer
$t_r\in[0,H]$ at each $r\in S$, satisfying
$|r|^2+t_r^2\equiv J\pmod q$. Impose the following test. For every
$r_0\in\F_q^m$, $0\ne w\in\Z^m$, $a,b\in\R$ and positive integer $T$,
require, with $r_i=r_0+iw$,
\begin{equation}\label{eq:residuetest}
 \#\{0\le i<T:r_i\in S,\quad
      t_{r_i}^2=a+bi-i^2|w|^2\}\le\sqrt{2T}.
\end{equation}
Here the indices are integral and $r_i$ is computed modulo $q$ but
$|w|^2$ is computed over the integers. For any $j\equiv J\pmod q$,
the set of all $x$ with $x\bmod q=r\in S$ and $|x|^2+t_r^2=j$
then satisfies the progression condition. Indeed the required
height squared on an integer progression is of the indicated form.

Put
\[
 n_s(r,t)=\#\{x\in\Z^m:x\equiv r\pmod q,\ |x|^2+t^2\in I_s\},
 \qquad
 U_J(s,H)=\sum_{\substack{j\in I_s\\ j\equiv J\bmod q}}M_j(H).
\]
Let $G_J(H)$ be the largest $|S|$ passing \eqref{eq:residuetest}
and $K_J(s,H)$ the largest $\sum_{r\in S}n_s(r,t_r)$ under the same
test. In both maxima we further require all heights to lie in one
of the intervals $[kq/2,(k+1)q/2)$, $k\in\Z_{\ge0}$, chosen as
part of the selection.

\begin{theorem}\label{thm:gluing}
Take $q d^3\le s\le q d^C$ for a fixed $C\ge3$ and
$0\le H\le\sqrt d\,s$. Uniformly in $J,H$,
\begin{equation}\label{eq:glueweighted}
 e^{-O(d/\sqrt{\log d})} U_J(s,H)\le K_J(s,H)\le U_J(s,H).
\end{equation}
If $H\le s$, then
\begin{equation}\label{eq:glueplain}
 \log\frac{qG_J(H)}{q^m}=
 \log\left(\frac{s^2\sqrt d}{B_s^{m/2}}
 \frac{U_J(s,H)}{\#\{j\in I_s:j\equiv J\bmod q\}}\right)
 +O(d/\sqrt{\log d}).
\end{equation}
In particular these comparisons hold for the maxima over $J$.
For arbitrary $H\le\sqrt d\,s$ we also have
\begin{equation}\label{eq:gluelower}
 G_J(H)\gg e^{-O(d/\sqrt{\log d})}
                 \frac{q^m\sqrt d}{B_s^{m/2}} U_J(s,H).
\end{equation}
\end{theorem}

\begin{proof}
The upper bound in \eqref{eq:glueweighted} follows by applying the
test at each $j$. For the lower bound we give a construction.

\smallskip
\noindent\textit{Length cutoff.}
There is a $P=\lceil\exp(C_1 d/\log d)\rceil$ such that any failure
of \eqref{eq:residuetest} has $T\le P$, with $C_1$ sufficiently
large. To see this, translate the first hit to index zero and let
$D$ be the span of the hits. There must be at least three. At any
interior hit $i$ the squared height exceeds the chord between the
two extreme squared heights by $i(D-i)|w|^2$. Thus
$(D-1)|w|^2\le H^2$, and in the translated polynomial $a+bi-i^2|w|^2$
the number $Db$ is integral. At each hit,
\[
 (2D|w|^2 i-Db)^2+|w|^2(2D t_{r_i})^2
  =(Db)^2+4D^2|w|^2a .
\]
The right side is a positive integer of size $\exp(O(d))$,
by using both endpoints to bound $Db$. The divisor estimate in
Theorem~\ref{thm:oneprojection} gives at most $\exp(O(d/\log d))$
hits, since the first coordinate distinguishes the indices. This
proves the cutoff, including progressions with repeated residues.

\smallskip
\noindent\textit{Selecting the levels.}
For each $j\equiv J$ in $I_s$ take an optimizing set independently.
For any interval of $L=\exp(\Theta(d))$ consecutive integer labels
we can retain an $\exp(-O(d/\sqrt{\log d}))$ fraction of any
nonnegative weight so that no three retained labels occur at three
distinct indices in $\{0,\ldots,P\}$ of any nonconstant affine
function. Indeed put $h=\lceil\sqrt{\log d}\rceil$ and
$M=\lfloor L^{1/h}\rfloor$. Use $h$ digits in base $M$, each from
$0$ to $\lfloor M/(4P)\rfloor$, and keep a most numerous level
of the sum of the squared digits. There are at most $1+hM^2$
levels, so at least $L\exp(-O(d/\sqrt{\log d}))$ numbers remain.
A relation $(v-u)y_1-vy_2+uy_3=0$ with $0<u<v\le P$ holds
digitwise, since each combined digit has absolute value less
than $M$. Strict convexity forces all three digit vectors to
coincide. Translating this set and averaging over at most $2L$
relevant shifts proves the weighted assertion. Apply it to the
consecutive labels $(j-J)/q$, using a fixed integral representative
of $J$, with the numbers of selected points as weights.

Next retain a common half-$q$ interval for the heights and one
common interval of length $q^2/P^4$ for their squares, keeping
the largest joint class. There are only $d^{O(1)}P^4$ classes.
Within the retained half-period a height is determined by its square
modulo $q$, by primality and the separation of opposite residues
into the two halves of each period. Write $U'$ for the number of
surviving points, counted with their levels. So far
$U'\ge U_J(s,H)\exp(-O(d/\sqrt{\log d}))$.

\smallskip
\noindent\textit{A common cube.}
For the weighted conclusion we keep track of horizontal radii.
We discard the surviving points with
$\ell(t)=\sqrt{ds^2-t^2}<\tau\sqrt d\,s$, for a sufficiently
small fixed $\tau>0$. This loses at most half the surviving weight.
Indeed the level $t=0$ alone gives
$U_J(s,H)\gg B_s^{m/2}/(q\sqrt d)$. To verify this, the number
of $r$ with $|r|^2=J$ in $\F_q$ is
$q^{m-1}+O(q^{m/2})$ by additive orthogonality and the complete
quadratic sum of modulus $\sqrt q$. For each such $r$,
$n_s(r,0)\asymp B_s^{m/2}/(q^m\sqrt d)$ by the cube estimate
below, and an entire sphere in $x$ is sparse. On the other hand
the discarded weight is at most
$(1+s^2/q)B_s^{m/2}(2\tau)^m$ times an absolute constant, by the
unit cube bound and uniqueness of the height at each $x,j$.
This is $o(U')$ for sufficiently small $\tau$ since $\log s=O(d)$.

Let $R$ be the largest remaining $\ell(t)$ and let $V$ be the
volume of the $m$-ball of radius $R$. For every retained height,
uniformly in $r$,
\begin{equation}\label{eq:glueannuli}
 n_s(r,t)\asymp V/q^m.
\end{equation}
Indeed the outer squared radius differs from $R^2$ by at most
$q^2/P^4$, and the difference between outer and inner squared radii
is $s^2$. The ratio of the inner volume to the outer is at most
$(1-1/d)^{m/2}$. Changing either radius by $q\sqrt m$ in the
comparison with lattice cubes changes either volume by a relative
$O_\tau(dq/s)=o(1)$. For $t\le s$ the same argument and Stirling's
formula give $n_s(r,t)\asymp B_s^{m/2}/(q^m\sqrt d)$ without any
selection of heights. For arbitrary $t$ the corresponding upper
bound always holds by comparison with the whole ball.

Use all integer translates of the cube
$\{0,\ldots,b_0-1\}^m$, where $b_0=q-2\lceil q/P\rceil$.
Each remaining point occurs in $b_0^m$ cubes and at most $O_\tau(V)$
origins are possible, by expanding the ball by $(q+1)\sqrt m$.
One cube therefore contains $\gg_\tau U'q^m/V$ points, since
$b_0^m\sim q^m$. They correspond to distinct residues. In fact
the cube determines $x$ from its residue, the chosen half-period
determines $t$, and these determine $j$. Use these residues and
heights as the selection.

\smallskip
\noindent\textit{Verification.}
Suppose the selection fails \eqref{eq:residuetest}. By the cutoff
we can take $T\le P$. The chord calculation using the short interval
for squared heights now yields $|w|\le q/P^2$.
With the first hit at zero, the representatives at every hit
satisfy $x_i=x_0+iw$ over the integers. Indeed the two sides
are congruent and their difference in each coordinate has absolute
value at most $b_0-1+P|w|<q$. Consequently
$j_i=|x_i|^2+t_{r_i}^2$ is affine in $i$ on the hits.
The choice of levels makes it constant since there are at least
three hits. This gives a failure on one original sphere, a
contradiction.

By \eqref{eq:glueannuli} the selection has weight $\gg_\tau U'$.
This proves \eqref{eq:glueweighted}. The uniform upper estimate
for $n_s$ gives \eqref{eq:gluelower}. For $H\le s$ the two-sided
estimate and $\#\{j\in I_s:j\equiv J\bmod q\}\sim s^2/q$ give
\eqref{eq:glueplain}.
\end{proof}

\begin{corollary}\label{cor:scaletransfer}
Put $W_d(s)=B_s^{-m/2}\sum_{j\in I_s}M_j$.
For $\log s\asymp d$ and every $\sigma\ge s$,
\[
 W_d(\sigma)\ge W_d(s)\exp(-O(d/\sqrt{\log d})).
\]
In particular, if for all large $d$ there is a scale
$\log s=\beta d+o(d)$ with $W_d(s)\ge e^{\epsilon d}$ for some
fixed $\epsilon>0$, then for every fixed $c>\beta$ at
$\log\sigma=cd$ one can achieve loss exponent at most
$c-\epsilon$ by choosing a single height per residue.
\end{corollary}

\begin{proof}
Take a prime $q\in[s/(2d^3),s/d^3]$ by Bertrand's postulate. For each $J$ separately use
the selection in the proof of Theorem~\ref{thm:gluing} at
$H=\sqrt d\,s$. Its points have $t^2\le(1-\tau^2)ds^2$.
For these heights
\[
 \frac{n_\sigma(r,t)}{B_\sigma^{m/2}}\gg_\tau
 \frac{n_s(r,t)}{B_s^{m/2}},
\]
because the annular counts are comparable to the outer ball
volumes divided by $q^m$ and
$\sqrt{d-t^2/\sigma^2}\ge\sqrt{d-t^2/s^2}$.
The same selection passes the test for every $j\in I_\sigma$
congruent to $J$. Sum over $J$ to obtain the first assertion.
For the second choose a most numerous projected set among the
$O(\sigma^2)$ target spheres. Its size is at least
$B_\sigma^{m/2}\sigma^{-2}\exp(\epsilon d-o(d))$, as required.
\end{proof}

\begin{corollary}\label{cor:strongpattern}
Suppose $M$ is nonempty and has no pattern in the sense of
\eqref{eq:pattern}--\eqref{eq:patterncompat} for a fixed $j_0$
with $|r|^2+t_r^2\equiv j_0\bmod q$ and $0\le t_r\le q$ for all $r\in M$. Then it is the disjoint union of
$\exp(O(d/\sqrt{\log d}))$ sets passing \eqref{eq:residuetest},
with the original heights, each contained in a single half-period
of heights. For every fixed $k\ge2$ one part $S$ satisfies
\[
 D_k(S)\le D_k(M)+O_k(d/\sqrt{\log d}).
\]
If $D_k(M)=O(d)$, this part can be chosen to have
$|S|\ge |M|e^{-O_k(d)}$.
\end{corollary}

\begin{proof}
Retain a common half-period and a common interval of length
$q^2/P^4$ for the squared heights, as above. Take a uniformly
shifted integer cube of side $q$, with origin uniform on
$\{0,\ldots,q-1\}^m$, and choose the corresponding representative
$x_r$ of each residue. A fraction $1-o(1)$ of the residues can be
kept at distance at least $\lceil q/P\rceil$ from every face by
averaging. Translating the entire cube and its points by $q$
in the first coordinate if needed, at least half the survivors
have $j_r=|x_r|^2+t_r^2\equiv j_0\bmod 2q$, since the translation
reverses parity. Keep them. The labels $(j_r-J)/q$ with
$J\in[0,q)$ representing $j_0$ lie in an interval of $O(dq)$
integers. Apply the same selection of labels as before.
Any failure of \eqref{eq:residuetest} would again give an integer
progression of the representatives at the hit indices, all at
one $j_r$. Its initial point and step furnish
\eqref{eq:pattern}--\eqref{eq:patterncompat} for $j_0$, a contradiction.
This gives a subset of $M$ of relative size at least
$\delta=\exp(-O(d/\sqrt{\log d}))$ passing \eqref{eq:residuetest}.
Repeat on the remainder. At most $1+\delta^{-1}\log(2q^m)$ parts
are needed.

Writing $p=2k$ and $L$ for the number of nonempty parts,
the Fourier $L^p$ triangle inequality gives
$E_k(M)^{1/p}\le\sum_S E_k(S)^{1/p}$. Some part therefore has
$E_k(S)\ge L^{-p}E_k(M)$. Use $|S|\le|M|$ for the cost bound and
$|S|^{p-1}\ge E_k(S)$ for the size bound.
\end{proof}

The distinction between the two pattern conditions can occur even
on three residues. Take $q=1009$ and first coordinates
$393,398,403$, padding by zeros, with heights $12,15,16$ respectively.
The three squared radii are $154593,158629,162665$, in progression
of step $4q$. Thus \eqref{eq:residuetest} fails along the first
axis with step five. Yet \eqref{eq:pattern}--\eqref{eq:patterncompat}
has no solution here. Indeed $(D-1)|z|^2\le256$ implies $D\le257$
and $D|z|\le257$, so the representatives at the hits lie on the
actual integer progression of step $z$. There can only be three
hits, in forward or reverse order, and $D\le3$ forces $D=2$ by
equal spacing. Then $g=5$ while $a=-53$ or $3$, respectively.

\subsection{A converse for all exponential rates below the radius}
\label{sec:converse}

\begin{theorem}\label{thm:stronglift}
For every $0<\beta<c$, suppose $M$ and $A$ are as in
Theorem~\ref{thm:primeenergy}, with $t_r\le q$, $|M|\ge q^m e^{-Cd}$
and $A$ satisfying the full progression condition. Outside a set of at most
$q^m\exp(-\Omega(d^2))$ exceptional residues independent of $M$
and $j$, the remainder can be partitioned into
$\exp(O(d/\sqrt{\log d}))$ sets passing \eqref{eq:residuetest}
with the same heights in the same dimension. For each fixed $k$
one part $S$ has $D_k(S)\le D_k(M)+O_k(d/\sqrt{\log d})$
and $|S|\ge q^m e^{-O_k(d)}$.
\end{theorem}

\begin{proof}
Fix $0<\eta<\min(\beta,c-\beta)$, $L=\lfloor e^{\eta d}\rfloor$,
and a constant positive integer $h$ such that $h\eta>\beta+1$.
Call a suffix $v\in\F_q^h$ good if the values of $v\cdot z$
for $z\in\Z^h\cap[-L,L]^h$ cover $\F_q$. The fraction of bad
suffixes is at most $(q-1)/(L+1)^h$. Indeed take independent
coordinates of $z$ with law $\nu$ given by the difference of two
independent uniform draws from $\{0,\ldots,L\}$. Its Fourier
transform is nonnegative with mean $\nu(0)=1/(L+1)$.
For uniform $v$ the expected sum of the nonzero frequency
coefficients of $v\cdot z$ is $(q-1)/(L+1)^h$. If the sum
is less than one, Fourier inversion gives full support.
Use $\lfloor m/h\rfloor$ disjoint coordinate blocks of length $h$.
The fraction of residue vectors for which no block is good is at
most $((q-1)/(L+1)^h)^{\lfloor m/h\rfloor}=\exp(-\Omega(d^2))$
by independence. Delete these exceptional residues. The relative
energy loss is $o(1)$ by $E_k(M)\ge |M|^{2k}/q^m$ and the bound
$2k|M|^{2k-2}$ per residue. Partition the rest according to a
first good block and permute coordinates within each part to put
this block last. Undo these permutations before combining the
partitions. The test is invariant under coordinate permutations.

Take any nonempty subset of one part. Carry out the
selection in Corollary~\ref{cor:strongpattern}, omitting the parity
translation. In addition, apply the short affine label selection
of Theorem~\ref{thm:gluing} separately to each of the last $h$
coordinates of the representatives, with the number of remaining
points as weights. These $h$ steps still retain a fraction
$\exp(-O(d/\sqrt{\log d}))$ since $h$ is fixed.

A failure of \eqref{eq:residuetest} now gives, as before,
$x_i=x_0+iw$ on the hits and $|x_i|^2+t_{r_i}^2$ constant.
Each of the last $h$ coordinates of $x_i$ must also be constant,
by its own label selection and the presence of at least three hits.
Thus $x_i=(u_0+iw',v')$ with $w'\ne0$, and $v'$ represents a
good suffix $v$. Write $j'=|u_0+iw'|^2+t_{r_i}^2$ on the hits.
We have $j-j'\equiv |v|^2\bmod q$ and $j'=O(dq^2)$.

Take $y=v'$ or $v'+qe_1$ to obtain $|y|^2\equiv j-j'\bmod2$.
Add $2qz$ to $y$ for a suitable $z\in[-L,L]^h\cap\Z^h$.
The change of squared norm modulo $q^2$ is $4qv\cdot z$.
By goodness we may therefore arrange
$|y|^2\equiv j-j'\bmod 2q^2$, still with $|y|=o(\sigma)$.
The even integer $(j-j'-|y|^2)/q^2$ is exponentially large.
By the common orthogonal representation property used in
Theorem~\ref{thm:pattern}, it equals $|Q|^2$ for some
$Q\in\Z^m$ perpendicular to both $(u_0,y)$ and $(w',0)$.
The points
\[
 (u_0+iw',y)+qQ
\]
at the prescribed hits have the original residues and squared
norms $j-t_{r_i}^2$. They contradict the hypothesis on $A$.

Repeat this selection on the remainder and apply the Fourier
triangle inequality as in Corollary~\ref{cor:strongpattern}.
Here $D_k(M)\le\log(q^m/|M|)\le Cd$, giving the size assertion.
\end{proof}

\begin{corollary}\label{cor:allmoduli}
At $c=a_2/2$ the equivalence of Corollary~\ref{cor:finitecost}
holds throughout $0<\beta<c$ if we allow passage to a subset
of residue density $\exp(-O(d))$ and use \eqref{eq:residuetest}
in place of pattern avoidance. More precisely, to improve the
coefficient by a fixed amount using the specified low-height
selections in every sufficiently large dimension, it is necessary
and sufficient to have, in every such dimension, a set
$S\subseteq\F_q^m$ with $|S|\ge q^m e^{-O(d)}$, one height
$t_r\le q$ per residue, common $|r|^2+t_r^2$ modulo $q$,
satisfying \eqref{eq:residuetest} and
\[
 E_2(S)\ge q^{-1}e^{\epsilon d}|S|^3
\]
for some fixed $\epsilon>0$. The latter hypotheses give the
all-size upper bound in Corollary~\ref{cor:finitecost}.
\end{corollary}

\begin{proof}
Necessity follows by \eqref{eq:primecost} and
Theorem~\ref{thm:stronglift}, decreasing the positive saving
by an arbitrarily small fixed amount to absorb $o(d)$.
The stronger test implies pattern avoidance, giving sufficiency.
\end{proof}

For the cardinality criterion alone use a largest part in
Theorem~\ref{thm:stronglift}. Its size is at least
$|M|\exp(-O(d/\sqrt{\log d}))$. Thus any fixed exponential
improvement by cardinality in the same model can also be realized
with the stronger test. The parts witnessing the size and energy
bounds need not be the same.

\section{Energy and density of the residue layers}\label{sec:layers}

Corollary~\ref{cor:allmoduli} asks for exponential growth of
$qE_2(M)/|M|^3$ with $d$. We first obtain unbounded growth and
determine its precise order when almost all of each norm level
is retained on average. We then give several restrictions on possible
improvements. One uses only layer densities. Another applies to
arbitrarily sparse layers with a specified product structure.
In that case Theorem~\ref{thm:allradii} rules out an improvement
directly on integer hemispheres, allowing multiple heights.
Throughout this section we impose \eqref{eq:residuetest} directly
when indicated. Passing to a part in Theorem~\ref{thm:stronglift}
need not preserve either density within layers or product structure.

\subsection{A sharp threshold for nearly complete residue layers}
\label{sec:entropymenu}

Here we use many heights, retaining almost every residue permitted
by the norm congruence inside a common linear subspace. In this model the optimal
gain in the normalized residue energy over $1/q$ is of order
$\sqrt m$. This improves the cost in Proposition~\ref{prop:periodic}
by $\tfrac12\log m+O(1)$. It does not improve the global estimate
in Theorem~\ref{thm:sharpball}.

Let $\log q=\beta d+o(d)$, $\beta>0$, $m=d-1$, $J\in\F_q$ and
$\beta_m=(\log q)/m$. Fix an integer $r\ge0$ and let
$P$ be an $r$-by-$(m-4)$ matrix of independent uniform field
elements. Put
\[
 W=\ker P\times\F_q^4,\qquad l=m-r,\qquad
 \lambda_m=(r+1)\beta_m,\qquad \lambda=(r+1)\beta.
\]
For $r=0$ this gives the entire ambient space.
For each $t$ in a nonempty set
$T\subseteq\{0,\ldots,q\}$ choose
\[
 M_t\subseteq Q_t=\{x\in W: |x|^2=J-t^2\},\qquad
 \rho_t=|M_t|/|Q_t|.
\]
Require the $M_t$ to be disjoint, assign height $t$ to $M_t$ and
write $M=\bigcup_t M_t$. The selection is nearly complete if
$\sum_{t\in T}(1-\rho_t)=o(|T|)$.
Define
\[
 \Theta(s)=\sum_{z\in\Z}e^{-sz^2},\qquad
 G(v)=\min_{s>0}\{sv+\log\Theta(s)\}\quad(v>0),\qquad
 G(h_b^2)=b\quad(b>0).
\]
To see that these quantities are well defined, give $Z\in\Z$ mass
$e^{-sz^2}/\Theta(s)$ at $z$. The derivative of $\E Z^2$ in $s$
is $-\operatorname{Var}(Z^2)<0$. The mean runs from infinity to
zero as $s$ increases, by Riemann sums at zero and the defining
series at infinity. Thus $\E Z^2=v$ at the unique minimizer.
The minimum is continuous and strictly increasing from zero to
infinity, as follows also by letting $s\to\infty$ for the lower
endpoint and considering bounded and unbounded $s$ for the upper
endpoint.

\begin{theorem}\label{thm:entropymenu}
Set $R_m=h_{\lambda_m}\sqrt m$. With probability $1-o(1)$ over
$P$ the following assertions hold simultaneously for every $J$.
\begin{enumerate}
\item For $T=\{0,\ldots,\lfloor R_m\rfloor-1\}$ there are
selections satisfying \eqref{eq:residuetest} with
$\rho_t\ge1-e^{-\Omega(\sqrt m)}$ uniformly in $t$.
\item For any selection satisfying \eqref{eq:residuetest},
there is a constant $C_1$ depending only on $\beta,r$ such that
\[
 \rho_t+2\rho_u\le 2+o(1)\qquad
 \text{if }t,u\in T,\quad t^2-u^2\ge R_m^2+C_1\log m,
\]
with uniform error. In particular, the heights with
$\rho_t\ge2/3+\delta$, for any fixed $\delta>0$, lie in an
interval of length at most $R_m+o(1)$.
\item Every nearly complete selection passing \eqref{eq:residuetest}
satisfies
\[
 |M|\le(h_\lambda+o(1))\sqrt m\,q^{l-1},\qquad
 \frac{q E_2(M)}{|M|^3}\le(h_\lambda+o(1))\sqrt m.
\]
Both bounds are attained asymptotically by the selections in part 1.
\end{enumerate}
\end{theorem}

\begin{proof}
With probability $1-O_r(q^{-1})$, $PP^{\mathsf T}$ is
invertible, since its determinant is a nonzero polynomial of
degree $2r$ (use $r$ distinct coordinate rows). The zero
probability bound follows by induction on the number of variables,
conditioning on the leading coefficient in the last variable.
Then $\dim W=l$ and the dot product restricted to $W$ is
nondegenerate, since the row space has trivial intersection with
the kernel. We use a uniform count. Intersect $Q_t$ with any fixed number $a$ of
independent affine linear equations on $W$.
The number of points is
\begin{equation}\label{eq:menulinear}
 q^{l-a-1}+O(q^{l/2}).
\end{equation}
Indeed expand the equations by additive orthogonality.
With zero frequency for the squared norm, independence leaves
only the all-zero frequency. Otherwise diagonalize the quadratic form on $W$. Each coordinate sum has
modulus $\sqrt q$ by the quadratic Gauss sum identity.

Let $s_m$ be the minimizer at $v=R_m^2/m$, so $s_m$ converges
to a positive finite constant. For $H=\lfloor R_m\rfloor-1$,
\[
 \#\{w\in\Z^m: |w|\le H\}
 \le e^{s_m H^2}\Theta(s_m)^m
 =q^{r+1}e^{-s_m(R_m^2-H^2)}.
\]
An integer vector here with nonzero prefix of length $m-4$
belongs modulo $q$ to $W$ with probability $q^{-r}$. There are
only $O(m^2)$ vectors with zero prefix. By linearity of expectation
and Markov's inequality, with probability $1-o(1)$ there are at
most $qe^{-\Omega(\sqrt m)}$ vectors in this ball reducing into
$W$, since $R_m^2-H^2\gg\sqrt m$.

Start with the full $Q_t$ for $0\le t\le H$, disjoint since
$2H<q$. For each $t$, delete every $r\in Q_t$ for which
$r+iw\in Q_u$ for some $0\le u\le H$, $1\le i\le H^2+1$
and $0<|w|\le H$. Such a step reduces to a nonzero element of $W$ as $i<q$.
The extra restriction imposes the nontrivial
linear equation $2i r\cdot w=t^2-u^2-i^2|w|^2$ modulo $q$.
By \eqref{eq:menulinear} and the step count, at most a fraction
$e^{-\Omega(\sqrt m)}$ of each $Q_t$ is deleted. Any failure
of \eqref{eq:residuetest} would have at least three hits with
span $D$ and $(D-1)|w|^2\le H^2$ by the chord calculation in
Theorem~\ref{thm:gluing}. Its first hit would have been deleted.

For part 2 put $n=m-4$,
$L=\lceil R_m^2+C_1\log m\rceil$. We need $N\gg q m^2$
steps of squared length $\Delta=t^2-u^2\ge L$ whose residues
belong to $W$ and are pairwise linearly independent. To construct them, consider
the number of $z\in\Z^n$ of squared length $L$. It is
\[
 \gg m^{-1/2}e^{s_m L}\Theta(s_m)^n
 \gg q^{r+1} m^{C_1 s_m-1/2}.
\]
Indeed under the law above at $s_m$ the required sum of $n$
independent squares is within $O(\log m)$ of its mean. Its
probability is asymptotic to
$(2\pi n\operatorname{Var}(Z^2))^{-1/2}$. To verify this by
Fourier inversion, the centered characteristic function at
frequency $\theta$ has expansion
$1-2\pi^2\operatorname{Var}(Z^2)\theta^2+O(|\theta|^3)$
with uniform error. Its modulus is uniformly below one
outside a fixed neighborhood of zero on $[-1/2,1/2]$
since the support of $Z^2$ contains zero and one with masses
bounded below. On a sufficiently small neighborhood, scaling by
$n^{-1/2}$ gives the asserted Gaussian integral by domination,
as the displacement $O(\log m)/\sqrt n$ tends to zero.
Choose $C_1$ sufficiently large. Take one of each pair $z,-z$
as candidate prefixes. They are pairwise independent over
$\F_q$ in the linear algebra sense, by the minor bound below.
Each survives the test $Pz=0$ with probability $q^{-r}$, and
these events are pairwise independent. Thus, with probability
$1-o(1)$, at least $q m^2$ survive, by Chebyshev's inequality
with $C_1s_m>4$. This one event works for all gaps. To each
surviving prefix append the same four coordinates of squared
norm $\Delta-L$
by four squares. These steps have the desired independence
because the two-by-two minors in the first $n$ positions have
absolute value at most $2L<q$, and proportional real prefixes of
equal length differ at most by sign.

For each step $w$ use all centers $r\in Q_t$ with $r\cdot w=0$
in $\F_q$. The points $r-w,r+w$ belong to $Q_u$, and the three
heights $u,t,u$ give a failure of \eqref{eq:residuetest} if all
three points are retained. At the two endpoints the corresponding
linear conditions are $x\cdot w=-\Delta$ and $x\cdot w=\Delta$
respectively. For any one of these three roles, on its uniform
sphere let $D(x)$ count the steps satisfying its linear condition.
By \eqref{eq:menulinear} and pairwise independence of the step
vectors in the linear algebra sense,
\[
 \E D=(1+o(1))N/q,\qquad
 \E D^2=(1+o(1))(N/q)^2,
\]
since $N/q\to\infty$. Thus the fraction of incidences at retained
points is $\rho_t+o(1)$ for the center and $\rho_u+o(1)$ for
each endpoint, by Cauchy--Schwarz. At most two roles can be
retained per triple. This proves part 2, using
$(t-u)^2\le t^2-u^2$ for $t>u$.

For part 3 all but $o(|T|)$ heights have $\rho_t\ge3/4$.
Hence $|T|\le R_m+o(\sqrt m)$, proving the size bound.
For four specified heights, the number of additive tuples from
the four full spheres is $(1+o(1))q^{3l-4}$, uniformly.
Indeed the zero frequency gives the main term. At nonzero
frequencies the unnormalized Fourier coefficients are at most
$q^{l/2}$ as in \eqref{eq:menulinear}, giving error at most
$q^{2l}$ by Fourier inversion. This yields
$E_2(M)\le(1+o(1))|T|^4 q^{3l-4}$, while
$|M|\sim |T|q^{l-1}$. Cauchy--Schwarz gives the reverse bound
$E_2(M)\ge |M|^4/q^l$, proving both the assertion and sharpness.
\end{proof}

\begin{corollary}\label{cor:entropyconstant}
On the same event as in Theorem~\ref{thm:entropymenu},
suppose $0<\beta<c$, $J=j\bmod q$, $|M|\ge q^m e^{-Cd}$ with $C$
fixed, and $A$ is as in Theorem~\ref{thm:primeenergy}. Assume that
all but $o(\sqrt m)$ of the heights in $T$ lie in some interval
of length $R_m+o(\sqrt m)$. This includes nearly complete selections
satisfying \eqref{eq:residuetest} and also those passing this test
with all $\rho_t\ge2/3+\delta$ for a fixed $\delta>0$.
For fixed $k\ge2$, with $D$ as in \eqref{eq:constants}, we have
\begin{equation}\label{eq:entropyconstant}
 D_k(A)\ge a_k m+2\log\sigma+
        \log\frac{\sqrt{\pi\det D}}{2^{k-1} h_\lambda}-o(1).
\end{equation}
Equality up to $o(1)$ holds in part 1 of
Theorem~\ref{thm:entropymenu}. For those selections, writing
$X=\{(x,t_{x\bmod q}):x\in A\}$, we have
\[
 \frac{E_k(A)}{E_k(X)}\sim \frac{h_\lambda}{2\mathcal{J}_k}\sqrt m,
 \qquad
 \mathcal{J}_k=\frac{1}{(2k-1)!}
 \sum_{i=0}^{k-1}(-1)^i\binom{2k}i(k-i)^{2k-1}.
\]
In particular $E_2(A)/E_2(X)\sim(3h_\lambda/4)\sqrt m$.
\end{corollary}

\begin{proof}
Write $b=|T|$, $p=2k$, $b_i=\#\{t\in T:t\equiv i\bmod2\}$
for $i=0,1$. For the signed function $v_0$ of
Theorem~\ref{thm:primeenergy} we claim that
\[
 E_k(M)+\mathcal E_k(v_0)
 \le \frac{2\max(b_0,b_1)+o(1)}{q}|M|^{p-1}.
\]
The left side counts twice the tuples in $M$ whose heights
sum to an even integer. Split the first $p-1$ entries by height
parity. Their signed sum must lie in one of at most $\max(b_0,b_1)$
prescribed spheres. For any fixed choices of the third through
$(p-1)$st entries and any parity classes $U,V$ for the first two,
the count landing on each sphere is at most
$|U||V|/q+q^{l/2}\sqrt{|U||V|}$, by bilinear orthogonality on $W$ as in
Theorem~\ref{thm:localenergy}. Summing, the error divided by
$|M|^{p-1}$ is $O_k(b q^{l/2}/|M|)=o(1/q)$, proving the claim.
Now $2\max(b_0,b_1)\le R_m+o(\sqrt m)$ and
Theorem~\ref{thm:primeenergy} gives \eqref{eq:entropyconstant}.

In the construction of part 1, the residue count for each prescribed
height tuple is $(1+o(1))q^{l(p-1)-p}$ uniformly. Indeed before
deletion this is the zero frequency contribution up to relative
$o(1)$, with nonzero frequencies contributing $O_k(q^{lp/2})$
by the Gauss bound. Given any one removed residue, the number
of completions is $O_k(q^{l(p-2)-(p-1)})$ by the same calculation
for $p-1$ spheres. Thus the deletion costs relative $o(1)$ even
for each tuple of heights separately. Since the two parity classes
of consecutive heights differ in size by at most one,
$E_k(M)+\mathcal E_k(v_0)\sim b^p q^{l(p-1)-p}$, proving equality.

For the source $X$, sum \eqref{eq:primeatoms} with the same weights
over tuples also satisfying $\sum_i\epsilon_i t_i=0$. The parity
factor is then two, and all the radial offsets are $o(1)$ at
$s^2=j/m$. Exceptional tuples remain negligible since their
relative contribution before imposing this extra condition is
$\exp(-\Omega(d^2))$ and $b=O(\sqrt m)$. Thus, with energy of
$T$ computed in $\Z$,
\[
 \frac{E_k(X)}{E_k(A)}
 \sim\frac{2E_k(T)}{b^p}\sim\frac{2\mathcal{J}_k}{b}.
\]
Indeed $E_k(T)$ is the coefficient of $x^{k(b-1)}$ in
$(1-x^b)^{2k}(1-x)^{-2k}$, giving the stated leading coefficient
by expansion. It is positive by $E_k(T)\ge b^{2k}/|kT|$.
\end{proof}

For $k=2$, $a=a_2$, $\log\sigma=ad/2$ and $N=|A|$ in the
consecutive-height construction, \eqref{eq:primesize} gives
$\log N=m\log\sigma+\tfrac12m\log(2\pi e)-2\log\sigma-r\log q+O(1)$.
Consequently
\[
 D_2(A)=2\sqrt{2a\log N}+2a+2r\beta-\log(2\pi e)
       +\log\frac{\sqrt{\pi\det D}}{2h_\lambda}+o(1).
\]
The logarithmic correction in Theorem~\ref{thm:sharpball} is
still stronger. On the residue side, however, $h_{(r+1)\beta}$
grows without bound as the fixed codimension $r$ increases.
Thus no bound $C_\beta\sqrt m$ on $qE_2(M)/|M|^3$ can hold
uniformly in the constant implicit in the density
$\exp(-O(d))$.

\begin{remark}\label{rem:detgap}
For a deterministic $P$ of rank $r$ with $W$ nondegenerate,
part 2 still holds with $2R_m^2+C_2\log m$ in the gap condition.
Indeed take all the prefixes $z$ of norm squared $L$ in the proof,
increasing $C_1$ so that their number $S$ exceeds $q^{r+1}m^6$.
Group them by $Pz$. In each group the mean squared distance of
two independent uniform members is $2L$ minus twice the squared
length of their real mean. Hence at least a fraction $1/(2L+1)$
of the ordered pairs in that group have squared distance at most
$2L$. There are altogether at least $S^2/q^r$ within-group pairs.
A difference occurs at most $S$ times. After discarding zero,
fixing a common squared length in $[1,2L]$ and keeping one sign,
there remain at least $qm^2$ distinct kernel prefixes. The same
minor argument, padding by four squares and incidence count
apply to every gap at least $2L$.
\end{remark}

\subsection{Paths through layers of positive relative density}
\label{sec:signpaths}

We use the notation of Theorem~\ref{thm:entropymenu}
with $r=0$, so densities are relative to the full quadrics in
$\F_q^m$.
A path of orthogonal increments lets us compare nonconsecutive
heights on the same probability space. We record seven membership bits at three
heights. Two positive semidefinite constraints on their limiting
law give a density bound by a short integer calculation.

\begin{theorem}\label{thm:signpath}
Let $\log q=\beta m+o(m)$ with $\beta>0$, and put
$\theta_*=106/299$. For each fixed $\delta>0$, every
selection satisfying \eqref{eq:residuetest} for $T=3$ has
\[
 \#\{t\in T:\rho_t\ge\theta_*+\delta\}
       =O_{\beta,\delta}(\sqrt m).
\]
\end{theorem}

\begin{proof}
Fix integers $n\ge3$ and $N\ge3$. Suppose that
$t_0>\cdots>t_{n-1}$ are heights of the same parity with
$\Delta_i=t_{i-1}^2-t_i^2\ge C m$ for $1\le i<n$,
where $C$ is sufficiently large in terms of $\beta,n,N$.
All error estimates as $m\to\infty$ below are uniform in these
heights for fixed $n,N$.

\smallskip
\noindent\textit{Sampling.}
Use $(n-1)N$ disjoint blocks of
$\lfloor m/((n-1)N)\rfloor$ coordinates, in $n-1$ groups of $N$.
For each block in group $i$ take a list of $L\gg_{n,N} q m^2$ integer
vectors of squared length $\Delta_i/2$, supported on that block,
with nonzero pairwise nonproportional reductions modulo $q$.
Such lists exist by the step construction in the proof of
Theorem~\ref{thm:entropymenu}, applied in the block dimension,
since the logarithm of $q$ divided by that dimension tends to
$\beta(n-1)N$ and $\Delta_i/2$ is an integer. We use a common
list size by truncation.

Choose uniformly among tuples consisting of one vector $v_{ia}$
from each list and $y\in\F_q^m$ with
\[
 y\cdot v_{ia}=0\quad\text{for all }i,a,\qquad
 |y|^2=J-t_0^2-(N-2)\sum_{i=1}^{n-1}\Delta_i/2 .
\]
Such tuples exist by \eqref{eq:menulinear}, whose proof applies
unchanged to any fixed number of independent equations and any
right-hand side of the norm equation. Independently for each group
choose a uniform two-element subset of its blocks, called its pair.
Choose independent uniform signs $\epsilon_{ia}$ on all blocks,
independently of the previous data. Let $X_j$ be $y$ plus the sum
of $\epsilon_{ia}v_{ia}$ on all blocks except the pairs in groups
$i>j$. By orthogonality $X_j\in Q_{t_j}$.

For each $j$, write $B_j=\ind_{M_{t_j}}(X_j)$ and
$r_j=\E B_j$. We claim that $r_j=\rho_{t_j}+o(1)$.
Fix the pairs and signs. At $x\in Q_{t_j}$, in each block
the equation on a possible step $v$ is
$x\cdot v=b_{ia}$, where $b_{ia}$ is zero on omitted blocks and
$\epsilon_{ia}\Delta_i/2$ otherwise. These conditions suffice,
since subtraction of the active increments then recovers an
admissible $y$. Consequently the number $D(x)$ of possible
tuples over $x$ is the product of the block counts. On the
uniform sphere, writing $a_0=(n-1)N$, we have
\[
 \E D=(1+o(1))(L/q)^{a_0},\qquad
 \E D^2=(1+o(1))(L/q)^{2a_0}.
\]
Indeed, in the second moment two choices in any block impose one
equation if equal and two independent equations otherwise.
All different blocks use disjoint coordinates. The count
\eqref{eq:menulinear} thus gives a factor
$L/q+L(L-1)/q^2$ per block up to a uniform relative $o(1)$,
and $L/q\to\infty$. Cauchy--Schwarz gives the claim by weighting
the uniform sphere by $D/\E D$.

\smallskip
\noindent\textit{Reversing signs.}
For $i<j$ let $F_{ij}$ flip the signs of the pairs of groups
$i+1,\ldots,j$. This preserves the law, fixes $X_i$, and changes
$X_j$ to the opposite endpoint around $X_i$. The integer step
has squared length $t_i^2-t_j^2>0$. Thus \eqref{eq:residuetest}
gives
\[
 B_i=1\quad\Longrightarrow\quad B_j+B_j\circ F_{ij}\le1 .
\]
Indeed these three heights squared are the values of
$t_i^2-(h-1)^2(t_i^2-t_j^2)$ at $h=0,1,2$.

We also have the following observation. For $i<j<k$, write
$U=F_{ik}$, $V=F_{jk}$ and $T=UV=F_{ij}$, sample at $\omega$,
and put
\[
 (a,b,c,u,v,w,z)=
 (B_i,B_j,B_j\circ T,B_k,B_k\circ U,B_k\circ V,B_k\circ T).
\]
For every fixed real function $g$ on three bits,
\begin{equation}\label{eq:flipbound}
 \E[g(b,u,w)g(c,z,v)]\ge -\frac{\|g\|_\infty^2}{N-1}.
\end{equation}
Indeed the second factor is the first composed with $T$.
Condition on everything except the signs and choices of pairs
in groups $i+1,\ldots,j$. The first factor as a function of signs
does not depend on the chosen pairs in these groups, since all
their blocks are active at both $j$ and $k$, and $V$ acts on
later groups. On one group the averaging operator for flipping
two random signs has the products of signs as an orthonormal
eigenbasis. A product of $h$ signs has eigenvalue
\[
 \frac{(N-2h)^2-N}{N(N-1)}\in[-1/(N-1),1],
\]
by averaging the product of two distinct entries in a list with
$h$ minus signs and $N-h$ plus signs. Across groups the
eigenvalues multiply and stay in this interval. Taking the
inner product with the first factor proves \eqref{eq:flipbound}.

\smallskip
\noindent\textit{A limiting law on seven bits.}
Suppose that for every fixed $n,N$ there are such lists with
all $\rho_{t_j}\ge\theta_*+\delta$ for arbitrarily large $m$,
using the separation constant chosen for $n,N$. For each
$h\ge3$ take $N=h$, then $n$ sufficiently large in terms of $h$,
and $m$ large enough that all marginal errors are at most $1/h$.
Color each triple of indices in increasing order by its law of
the seven bits above, rounding each atom down to a multiple
of $1/h$. The finite Ramsey theorem gives a sublist of length
$h$ with one color. By compactness, along a subsequence as
$h\to\infty$ these laws tend uniformly on the sublist to one law.
We now take expectations in this limit. In particular
$r=\E a\ge\theta_*+\delta$. The three ordered pair laws
$(a,b,c),(a,u,v),(b,u,w)$ coincide, since any two interior
indices sufficiently far apart can occupy any two specified
positions in a triple. The limit is invariant under
\[
 U:(a,b,c,u,v,w,z)\mapsto(a,c,b,v,u,z,w),\qquad
 V:(a,b,c,u,v,w,z)\mapsto(a,b,c,w,z,u,v),
\]
and supported on
\begin{equation}\label{eq:flipconstraints}
 a(bc+uv+wz)+buw+cvz=0.
\end{equation}
The invariance and support conditions hold before taking limits by the commuting
sign changes and the forbidden triples already proved.

There is another positivity constraint. For any real function
$f$ on three bits,
\begin{equation}\label{eq:flipgram}
 \E[f(u,a,v)f(u,b,w)]\ge0.
\end{equation}
Moreover the law of $((a,v),(b,w),u)$ is invariant under
exchanging the first two pairs. To see both statements take
$k$ last on the sublist and, for each earlier $i$, form the
eight-dimensional indicator vector of $(B_k,B_i,B_k\circ F_{ik})$.
The expected outer product for two distinct indices in increasing
order tends uniformly to a matrix $D$. Split the earlier indices
into two consecutive parts of nearly equal length and let $X,Y$
be the two vector averages. The expected outer products of each
average with itself tend to $(D+D^{\mathsf T})/2$, while
$\E[XY^{\mathsf T}]\to D$. Thus $\E|X-Y|^2\to0$ by taking traces.
It follows that $D$ is symmetric and positive semidefinite,
proving both assertions.

\smallskip
\noindent\textit{An integer certificate.}
Use the row vector
\[
 \begin{aligned}
 L=(&a-b,\ a-u,\ ab-au,\ ab-bu,\ bc-uv,\ bc-uw,\\
    &aw-bv,\ ab(w-v),\ vw(b-a),\ u(aw-bv)).
 \end{aligned}
\]
Its expectation vanishes by the three pair laws and the exchange
symmetry above. Define the three-component columns
\[
 f(x,y)=\begin{pmatrix}
 2-9x-y+8xy\\ -1-2y+9xy\\ -3+6x-3y+10xy
 \end{pmatrix},\qquad
 g(x,y,t)=\begin{pmatrix}
 1-3x+(1-2x)(y+t)-2yt\\
 2-6x+(1-x)(y+t)-3yt\\
 (1-5x)(y-t)
 \end{pmatrix}.
\]
Let $[v,w]_s=\sum_{i=1}^3 s_i v_iw_i$ for three-component
vectors. Put
\[
 \begin{aligned}
 C={}&106-299a+L(381,-240,226,224,86,247,27,-192,115,154)^{\mathsf T}\\
 &-(1-u)[f(a,v),f(b,w)]_{(3,3,6)}
   -[g(b,u,w),g(c,z,v)]_{(5,8,9)} .
 \end{aligned}
\]
On every orbit satisfying \eqref{eq:flipconstraints} the sum
$C+C\circ U+C\circ V+C\circ UV$ is nonnegative.
For a short reproducible check, run through all seven-bit words
in lexicographic order, skipping those that violate
\eqref{eq:flipconstraints} or are not lexicographically least
among their four transforms. The sums, retaining all four
terms even when transformations coincide, are
\[
 \begin{gathered}
 0,117,154,80,8,96,0,6,0,429,0,822,2,1,\\
 12,0,10,0,16,12,0,68,4,0,354,0,0.
 \end{gathered}
\]
By invariance $\E C\ge0$. Each subtracted expression has
nonnegative expectation by \eqref{eq:flipgram} applied to the
components of $(1-u)f(a,v)$, using $(1-u)^2=1-u$, or by
\eqref{eq:flipbound} in the limit. Hence $299r\le106$, a
contradiction. This rules out such a list for some fixed
$n,N$ and all sufficiently large $m$.

Finally within each parity class take heights in decreasing order,
greedily keeping the next one whose square differs from the last
kept square by at least $Cm$. Each kept height covers at most
$1+\sqrt{Cm}$ integer heights by $(t-u)^2\le t^2-u^2$ for
$t\ge u\ge0$. Fewer than $n$ are kept in each parity class,
which proves the result.
\end{proof}

If every nonempty layer satisfies the density hypothesis, then
$qE_k(M)/|M|^{2k-1}=O_{\beta,\delta,k}(\sqrt m)$ for every
fixed $k\ge2$, by the bilinear estimate in the proof of
Corollary~\ref{cor:entropyconstant}. This statement also holds
for any nonempty restriction to such layers. The argument gives
no corresponding bound on the contribution from sparser layers.

\subsection{Linear equations chosen separately at each point}
\label{sec:syndrome}

The next obstruction allows nonlinear decisions. A selected point
must belong to a product of dense coordinate sets, intersected with
a norm level and a bounded number of linear equations. All these
data, including the equations and the coordinates used, can depend
on the point. We first formulate the result for residues and then
apply it directly to integer hemispheres of unrestricted height.

Let $\mathcal P$ be a finite set of pairs $(r,t)$ with
$r\in\F_q^m$, $t$ a nonnegative integer, and
$|r|^2+t^2=J$ in $\F_q$. Write
\[
 \nu_f(r)=\sum_{t:(r,t)\in\mathcal P}f(t),\qquad
 \nu=\nu_1,\qquad
 \|\nu\|_1=|\mathcal P|.
\]
A witness for $(r,t)$ consists of a set $I$ of at least $K$
coordinates, sets $U_i\subseteq\F_q$ with $r_i\in U_i$ and
$|U_i|\ge\delta q$ for $i\in I$, and a linear map
$L:\F_q^m\to\F_q^k$. We require $(x,t)\in\mathcal P$ for every
$x$ satisfying
\begin{equation}\label{eq:pointwitness}
 x_{I^c}=r_{I^c},\qquad x_i\in U_i\ (i\in I),\qquad
 Lx=Lr,\qquad |x|^2=|r|^2 .
\end{equation}
Here $k$ counts equations. We use $l$ for the order of energy.

\begin{theorem}\label{thm:syndrome}
Let $m=d-1$, $q$ prime, $\log q=\beta d+o(d)$ for fixed
$\beta>0$. Suppose every pair in $\mathcal P$ has a witness
with fixed $0<\delta\le1$, fixed integer $k\ge0$ and
integers $K=K(d)\to\infty$. Assume one of the following.
\begin{enumerate}
\item There is at most one height at each residue and the
selection satisfies \eqref{eq:residuetest} for $T=3$.
\item For some $j\equiv J\bmod q$ and constants $c>\beta$ and
$C>0$ we have $j\le e^{Cd}$ and $j-t^2\ge e^{2cd-o(d)}$
uniformly on $\mathcal P$. The set
\begin{equation}\label{eq:allpairs}
 A(\mathcal P)=\{x\in\Z^m:(x\bmod q,t)\in\mathcal P
                  \text{ for some }t\text{ with } |x|^2+t^2=j\}
\end{equation}
has no nonconstant three-term progression.
\end{enumerate}
For any nonnegative function $f$ of the height, uniformly for
all integers $l\ge2$ and $p=2l$, we have
\begin{equation}\label{eq:pointbound}
 \mathcal E_l(\nu_{f^{1-1/p}})\le
 q^{-1}\exp(o(d))\|\nu_f\|_1^{p-1},\qquad
 |\mathcal P|\le q^{m-1}\exp(o(d)).
\end{equation}
If $k=0$ and $K\ge\gamma m$ for some fixed $\gamma>0$, the
factors $\exp(o(d))$ can be replaced by constants.
\end{theorem}

In particular the estimate applies to the original progression
condition on the entire integer fibers. There is no lower bound
on the residue density. The main difficulty is that two points
with the same height can have unrelated equations. We work with
additive quadruples, making changes to all four entries at once.
We will keep the first three norm equations while dropping the
fourth. This gains a factor of order $q$ in counting triples.

For context, Iosevich, Koh and Lewko \cite{IKL} use energy
bounds for subsets of a finite-field paraboloid to study
restriction. Here energy is measured after forgetting the height.
There is also a geometric parallel with the finite-field Kakeya
estimate of Ellenberg, Oberlin and Tao \cite[Theorem~1.6]{EOT},
which tests curves through points of a variety. In
Lemma~\ref{lem:threequadexpansion} the auxiliary sets through
the points are affine sections of three simultaneous quadrics.
We give a direct proof using the eight sign changes in their
coordinate rings.

\begin{lemma}\label{lem:dilate}
For each fixed $\tau>0$ there are $R\ge1$ and $\gamma>0$ with
the following property. For a set $U\subseteq\F_q^b$ of density at
least $\tau$ and any $v\in\F_q^b$, some $1\le a\le R$ has at least
$\gamma q^b$ centers $x$ with $x,x-av,x+av\in U$.
\end{lemma}

\begin{proof}
Choose $R$ by Roth's theorem (see e.g.\ \cite{Bloom}) so that
any subset of $[1,R]$ of density at least $\tau/2$ contains a
nonconstant three-term progression. For at least a $\tau/2$
fraction of $y$, the indices $i$ for which $y+iv\in U$ have this
density, by averaging. For at least a $\tau/(2R^2)$ fraction of
$y$ we may use the same center index $i$ and step $a$. Translation
by $iv$ is injective.
\end{proof}

Two further facts will be useful. First, given a fixed $0<\xi<1$ and $k$,
there is a constant block length $B=B(k,\xi)$ such that for all sufficiently large primes $q$ and every
$k$-by-$B$ matrix $A$ over $\F_q$ there is a $v\in\Z^B$ with
\begin{equation}\label{eq:commonstep}
 Av=0\pmod q,\qquad |v|^2=N,\qquad N=2\lceil q^\xi\rceil .
\end{equation}
The choice of $N$ is independent of $A$. To see this, put
$\eta=\xi/100$, take $B=2b$ with $b$ a sufficiently large multiple
of four, and work separately on the two $b$-column halves $A'$.
Use the four signed permutations $T_j$ from
Theorem~\ref{thm:filter} on $b$ coordinates. In each half consider
\[
 H=\{u\in\Z^b:A'T_j u=0\pmod q\ (1\le j\le4)\}.
\]
For $D=\lfloor q^\eta\rfloor$, the span $W$ of $H\cap[-D,D]^b$
has dimension greater than $b/2$. Indeed the differences from
one point of a largest fiber on $\{0,\ldots,D\}^b$ give at least
$(D+1)^b/q^{4k}$ elements. Coordinate projection bounds their number
by $(2D+1)^{\dim W}$, so it suffices that $b\eta/2>4k$.

Take a nonzero such vector $u_0$ in the first half,
$a_0=|u_0|^2\le bD^2$. In the second half we want $u_1\in H$
with $\gcd(a_0,|u_1|^2)\le2$ and $u_1\ne0$. If $a_0=1$, use any
nonzero short vector there. Otherwise, for each prime $p\mid a_0$
there is a vector in $W\cap\Z^b$ whose squared length is not divisible
by $p$ for odd $p$, or not divisible by four for $p=2$.
Indeed the saturated lattice reduces to a space of dimension
$\dim W>b/2$ modulo $p$. Polarization would otherwise make that
space orthogonal to itself. Combine these witnesses by the Chinese
remainder theorem modulo the $p^2$ in this lattice and multiply by $q$.
This gives a vector of $H\cap W$ with all the required properties
modulo the prime powers, since $q>a_0$. Reduce its real coefficients
in a basis of $W$ drawn from $H\cap[-D,D]^b$ modulo $a_0^2$,
subtracting integer multiples of $a_0^2$ times the basis vectors.
The resulting $u_1$ still has all the prescribed nondivisibility
properties, and $a_1=|u_1|^2=O_b(D^{10})$.
Now $N>a_0a_1$ and $\gcd(a_0,a_1)\mid N$. Thus
$N=c_0a_0+c_1a_1$ with $c_i\ge0$ integral, by first solving for
$c_1$ modulo $a_0/\gcd(a_0,a_1)$. Represent each $c_i$ by four
squares, using the corresponding coefficients on the orthogonal
vectors $T_j u_i$ in that half. This proves \eqref{eq:commonstep}.

Second, for any fixed rank bound $k$, let $F$ be a rank-$j$ matrix of size $j$ by $n$ over $\F_q$,
$j\le k+1$, with every nonzero row combination having at least
$n/8$ nonzero entries. Suppose $V_i\subseteq\F_q$ have sizes
at least $\alpha q$ for fixed $\alpha>0$. For $n$ larger than a
constant depending only on $k,\alpha$, and $q$ sufficiently large,
the product $\prod V_i$ attains every pair of values
\begin{equation}\label{eq:robustvalues}
 (Fx,|x|^2)\in\F_q^j\times\F_q .
\end{equation}
Indeed take independent uniform $x_i\in V_i$. For every nonzero
frequency $(a,b)\in\F_q^2$ the one-coordinate average of
$\exp(2\pi i(ax_i^2+bx_i)/q)$ has modulus at most
$\rho_\alpha<1$. An arc of length $\alpha/8$ of a full turn
contains at most $2(1+\alpha q/8)$ terms, by the degree bound,
so take that arc centered at the argument of the average.
Choose two disjoint groups of $2j+1$ columns each of rank $j$.
This is possible by the row support assumption for large $n$.
For either group the corresponding law of the pair in
\eqref{eq:robustvalues} has point masses at most
$2\alpha^{-(2j+1)}q^{-j-1}$. Indeed the kernel of its linear map
has dimension $j+1>(2j+1)/2$ and contains a vector of nonzero
squared length. On lines in that direction in each affine fiber
the squared length takes each value at most twice.
Thus the sum of squares of the absolute Fourier coefficients of
each group law is at most $2\alpha^{-(2j+1)}$ by Parseval.
At each nonzero frequency the remaining coordinates supply a factor
at most $\rho_\alpha^{n/8-4j-2}$. Cauchy--Schwarz on the two groups
bounds the sum of absolute nonzero coefficients by
$2\alpha^{-(2j+1)}\rho_\alpha^{n/8-4j-2}<1$ for large $n$.
Fourier inversion proves \eqref{eq:robustvalues}.

\begin{lemma}\label{lem:regioncount}
Assume the hypotheses of Theorem~\ref{thm:syndrome}. Fix
$0<\xi<1$, small enough that $\beta(1+\xi/2)<c$ in case 2.
Choose a sufficiently large constant $b$ depending only on the
fixed parameters. Take any $b$ coordinates and fix the others.
For each pair in this fiber with a witness allowing changes in
all $b$ coordinates, let its \emph{region} be the set of points
in the fiber satisfying \eqref{eq:pointwitness} without the
norm equation, using that witness. A point belongs to regions of
$O_b(q^\xi)$ different heights, uniformly over all such choices.
For $k=0$ this is $O_b(1)$, with $b$ then independent of $\xi$.
\end{lemma}

\begin{proof}
Use $B,N$ from \eqref{eq:commonstep} for rank bound $2k$.
When $k=0$, use $B=N=1$ and the one-entry vector $(1)$.
Put $\alpha=\delta^{12}/256$. Apply Lemma~\ref{lem:dilate}
to density $\alpha^B$ to obtain $R$ and $\gamma>0$.
Take $P$ divisible by $1,\ldots,R$ and large enough that
$(P/R)^2$ exceeds the threshold in \eqref{eq:robustvalues} for
one row at density $\gamma$. Take $b$ sufficiently large after
all these choices.

If the number of heights at a point $y$ exceeds
$2NP^2\delta^{-2b}$, take one region per height and a class
modulo $NP^2$ containing more than $2\delta^{-2b}$ of them.
For two independent uniform height labels in the class the
expected density of intersection of their underlying products
on the $b$ axes is at least $\delta^{2b}$ by Cauchy--Schwarz.
The diagonal contributes less than half this much. Thus there
are two heights $t>s$ with intersection density at least
$\delta^{2b}/2$. Write $V_i$ for the coordinate intersections.
All contain $y_i$. More than $3b/4$ have size at least
$\alpha q$, since $\alpha^{b/4}<\delta^{2b}/2$. Call them good.

Stack the two linear maps into one matrix $L$. Starting with the
good axes, whenever a hyperplane of the span of the retained
columns contains more than half the columns, retain only those in
the hyperplane. Each step lowers the rank. On the remaining
$b'\ge2^{-2k}(3b/4)$ axes, each nonzero vector in the restricted
row space has support at least $b'/2$. Freeze all other axes at $y$.

Write
\[
 (t^2-s^2)/(NP^2)=a_1^2+\cdots+a_4^2
\]
by four squares. For each $a_i\ne0$ allocate $RP^2$ disjoint
blocks of $B$ of the remaining axes, disjoint also across
allocations. Use \eqref{eq:commonstep} on each block for the
corresponding columns of $L$. On this block, Lemma~\ref{lem:dilate}
in direction $a_i v$ gives a multiplier $1\le a\le R$ and
a set of centers of density at least $\gamma$ for which the
center and both translates by $\pm aa_i v$ lie in the product
of the $V_j$. This includes the case of zero direction modulo $q$.
At least $P^2$ blocks of the allocation give the same multiplier
$a$. Use exactly $(P/a)^2$ of them. Write $w_i$ for the
concatenation of their vectors $v$, extended by zero elsewhere,
and $a(i)$ for this common multiplier. Then
\[
 z=\sum_{i:a_i\ne0} a(i)a_i w_i\in\Z^m,\qquad
 Lz=0\bmod q,\qquad |z|^2=t^2-s^2.
\]
The $w_i$ have disjoint supports and $|w_i|\le P\sqrt N$.

On each used block the allowed centers form a product of
density at least $\gamma$, so each coordinate has density at
least $\gamma$. Choose their entries to satisfy, separately,
\[
 x\cdot w_i=0\bmod q\qquad(a_i\ne0).
\]
Indeed choose one nonzero coefficient modulo $q$ from each
used block of that allocation, which exists since $N<q$.
Fix the other entries there arbitrarily among the allowed
centers, and apply \eqref{eq:robustvalues} with one row to
the chosen entries. There are at least $(P/R)^2$ of them.
It is important here to impose orthogonality before multiplication
by the possibly large $a_i$.

In case 2 reserve an additional constant number $h$ of unused
axes among the $b'$ axes. Choose
$0<\eta<\min(\beta,c-\beta)$ and $h$ with $h\eta>\beta+1$.
On these axes choose entries from the $V_j$ giving a good
suffix as in the proof of Theorem~\ref{thm:stronglift}.
This is possible because their product has density at least
$\alpha^h$ and the bad fraction is at most
$(q-1)/(\lfloor e^{\eta d}\rfloor+1)^h=o(1)$.

Only a bounded number of axes have been used or reserved.
On the rest of the $b'$ axes every nonzero vector of the row
space on those $b'$ axes still has at least $b'/2-O(1)$
entries in its support. In particular the rank has not decreased.
Use \eqref{eq:robustvalues} with a row basis and the sets $V_j$
to complete $x$ with $Lx=Ly$ and $|x|^2=J-t^2\bmod q$.
The linear target is attainable because the remaining columns
still span the original column space on the $b'$ axes.
Then $(x,t),(x-z,s),(x+z,s)$ are selected by the two witnesses,
since $|x\pm z|^2=J-s^2\bmod q$. In case 1 this contradicts
\eqref{eq:residuetest} at $T=3$ with height squares
$t^2-(i-1)^2|z|^2$ at $i=0,1,2$.

For case 2 we lift the center to an integer vector perpendicular
to $z$. Begin with a representative $x'$ of $x$ with entries of
absolute value at most $q$. On each allocation let $u_i$ be
$w_i$ divided by its positive content, which is less than $q$.
Then $x'\cdot u_i\equiv0\bmod q$. Correct $x'$ on this support
by adding $qv'$ with
\[
 v'\cdot u_i=-x'\cdot u_i/q,\qquad
 |v'|_\infty=O_b(\sqrt N).
\]
In fact use the other coefficients to solve the congruence
modulo a largest absolute coefficient $U$ of $u_i$, with entries
between $0$ and $U-1$, then solve for the last entry exactly.
Primitivity gives solvability and the target is $O_b(U)$.
The supports are disjoint, and these corrections give a lift
of length $O_b(q(\sqrt m+\sqrt N))=o(e^{cd-\varepsilon d})$
for some $\varepsilon>0$.

On the reserved axes, disjoint from $z$, adjust parity by
adding $q$ to one entry if necessary, and then add $2qv$
with $|v|_\infty\le e^{\eta d}$, as in
Theorem~\ref{thm:stronglift}. Goodness makes the norm change
$4q x\cdot v$ modulo $q^2$ take all multiples of $q$.
The resulting lift $Y$ satisfies
\[
 Y\cdot z=0,\quad |Y|^2\equiv j-t^2\bmod 2q^2,\quad
 |Y|^2=o(j-t^2).
\]
The positive even integer $(j-t^2-|Y|^2)/q^2$ grows at least
exponentially in $d$. By the common representation property
recalled in the proof of Theorem~\ref{thm:pattern}, it is the
squared length of an integral vector perpendicular to $Y$ and
$z$, whose entries are bounded by $\exp(O(d))$ since $j\le e^{Cd}$.
Add $q$ times this vector to $Y$. This gives an exact center
of squared length $j-t^2$ and its two translates by $\pm z$
have squared length $j-s^2$. All three lie in $A(\mathcal P)$,
again a contradiction.
\end{proof}

\begin{lemma}\label{lem:blocknorm}
Fix $0<\alpha\le1$ and $k\ge0$. There exists
$T=T(k,\alpha)$ with the following property for sufficiently large
primes $q$. Let $D_i\subseteq\F_q^3$ have size at least $\alpha q^3$
for $1\le i\le N$, and let $A$ be a rank-$j$ matrix with $j\le4k$
rows and $3N$ columns grouped into $N$ triples. Assume $N\ge T$
and that each nonzero row combination is nonzero on at least $T$
triples. For $z=(z_i)_{i=1}^N$, with $z_i=(z_{i1},z_{i2},z_{i3})$,
write
\[
 Q_h(z)=\sum_{i=1}^N z_{ih}^2+\ell_h(z)\qquad(1\le h\le3)
\]
with arbitrary affine functions $\ell_h$. Every prescribed value of
$(Az,Q_1(z),Q_2(z),Q_3(z))$ occurs on $\prod_i D_i$ at least
\[
 \tfrac12 q^{-j-3}\prod_i |D_i|
\]
times. The same assertion holds with a fourth constraint
$Q_4(z)=\sum_i(z_{i1}+z_{i2}-z_{i3})^2+\ell_4(z)$ and exponent
$-j-4$.
\end{lemma}

\begin{proof}
Let $p=3$ or $4$ be the number of quadratics. Ignore their constant
terms by adjusting the target. For independent uniform $z_i\in D_i$,
the Fourier coefficient of the output law at a character $(a,b)$
is the product of the corresponding one-triple averages. If
$b\ne0$, every triple carries a nonconstant phase polynomial,
since the indicated quadratic parts in three variables are linearly
independent in odd characteristic. If $b=0$ and $a\ne0$, this holds
on at least $T$ triples. Each such average has modulus at most a
constant $\rho_\alpha<1$. Indeed any one value of a nonconstant
phase polynomial occurs at most $2q^2$ times. An arc of length
$\alpha/8$ of a full turn thus contains at most
$2q^2(1+\alpha q/8)\le |D_i|/2$ terms for large $q$. Center the
arc at the argument of the average.

Put $L=2(4k+5)$. Choose two disjoint groups of $L$ triples,
each supporting rank $j$ of $A$. For $T>2L$ this is possible by
choosing triples containing a column basis and padding to length
$L$, twice. On either group, first allow all $3L$ entries to be
uniform and unrestricted. At a frequency with $b=0$ and $a\ne0$
the Fourier coefficient vanishes. For $b\ne0$ its modulus is at
most $q^{-L/2}$ by diagonalization and the quadratic Gauss sum,
since each of the $L$ quadratic blocks has rank at least one.
Hence each output point has probability at most
$q^{-j-p}+q^{-L/2}\le2q^{-j-p}$. Conditioning on the $D_i$ in
the group costs at most $\alpha^{-L}$. By Parseval the sum of
squared absolute Fourier coefficients of this restricted group law
is therefore at most $2\alpha^{-L}$.

At every nonzero frequency the remaining triples contribute at
most $\rho_\alpha^{T-2L}$ in modulus. Cauchy--Schwarz on the two
group laws bounds the sum of absolute nonzero Fourier coefficients
of the full law by $2\alpha^{-L}\rho_\alpha^{T-2L}$. Choose $T$ so
large that this is below $1/2$. Fourier inversion gives the claim.
\end{proof}

\begin{lemma}\label{lem:threequadexpansion}
Fix integers $c\ge0$ and $n\ge2c+5$. In $(\F_q^n)^3$, for an
odd prime $q$, put
\[
 F_i(x)=|x_i|^2\ (1\le i\le3),\qquad
 F_4(x)=|x_1+x_2-x_3|^2,\qquad
 Z=\{x:F_i(x)=j_i,\ 1\le i\le3\}.
\]
Let $S\subseteq Z$ and $Y\subseteq Z\cap\{F_4=j_4\}$. Suppose
that for every $y\in Y$ there is an affine subspace $H_y$ through
$y$ of codimension at most $c$ with
\[
 |S\cap H_y|\ge\tau q^{\dim H_y-3},\qquad 0<\tau\le1.
\]
If $\tau q$ is sufficiently large in terms of $n$, then
\[
 |S|\gg_n q\tau^{3n+1}|Y|.
\]
\end{lemma}

\begin{proof}
Fix one such $H=H_y$ of dimension $h$ and let $K$ be its direction.
For $1\le i\le3$ let $K_i\subseteq\F_q^n$ be the vectors whose
insertion in block $i$, with zeros elsewhere, lies in $K$.
Then $\dim K_i\ge n-c$. The squared norm has rank at least
$n-2c$ on $K_i$, since restricting a quadratic form to a space
of codimension $c$ decreases its rank by at most $2c$.

Choose $v_i\in K_i$ with $|v_i|^2\ne0$ and $v_1\cdot v_2\ne0$.
Indeed $K_1$ is not contained in $K_2^\perp$, so on $K_1$ we
can avoid both this proper subspace and the zeros of the squared
norm by the polynomial zero bound, for large $q$. On $K_2$ we
can similarly avoid $v_1^\perp$ and the zeros of the squared norm.
Choose any vector of nonzero squared norm on $K_3$.

Let $H'$ be the slice of $H$ on which each block is orthogonal
to the corresponding $v_i$. Each point of $H$ has a unique
expression $x_i=w_i+z_i v_i$, with $w\in H'$ and $z\in\F_q^3$,
by subtracting the three pure directions. In particular $H'$
is an affine space of dimension $h-3$. In affine coordinates
on $H'$ the equations defining $Z$ become
\[
 z_i^2=G_i(w),\qquad G_i(w)=\frac{j_i-|w_i|^2}{|v_i|^2}.
\]
The quadratic part of $G_i$ has rank at least $n-2c-2\ge3$,
already on the pure directions $K_i\cap v_i^\perp$. Hence
$G_i$ is irreducible, since a product of two affine linear
polynomials has quadratic part of rank at most two. The $G_i$
are pairwise nonassociate, as the other two are constant along
these pure directions.

Write $B$ for the polynomial ring on $H'$ and $L$ for its
fraction field. Unique factorization shows that the three $G_i$
have independent square classes in $L^\times/(L^\times)^2$.
Consequently
\[
 \mathcal R=B[z_1,z_2,z_3]/(z_i^2-G_i:1\le i\le3)
\]
is a domain. Indeed it is free over $B$ on the eight squarefree
monomials, by monic division, so it embeds into its scalar
extension to $L$. The latter is a field of degree eight over
$L$. To see this, adjoin the roots successively. A square root
of the next $G_i$ in the preceding field would have to be a
simultaneous eigenvector of all sign changes of the earlier
roots. The squarefree monomials have distinct sign characters,
so this square root would be an $L$-multiple of one monomial,
contradicting independence of the square classes.
In $\mathcal R$ the class of $F_4-j_4$ is nonzero, since the
coefficient of $z_1z_2$ is $2v_1\cdot v_2\ne0$.

Suppose a polynomial $P$ of degree at most $D$ has nonzero
class in $\mathcal R$. Multiply its eight sign changes in the
$z_i$ and replace $z_i^2$ by $G_i$. The result is a nonzero
polynomial in $B$ of degree at most $8D$, since the product is
invariant under the sign changes and $\mathcal R$ is a domain.
Every zero of $P$ on $H\cap Z$ projects to a zero of this
polynomial, with at most eight points over each base point.
Thus $P$ has at most $64Dq^{h-4}$ zeros on $H\cap Z$.

Set $D=\lfloor\tau q/128\rfloor$. A polynomial of degree at
most $D$ vanishing on $S$ must therefore have zero class in
the corresponding ring for every $H_y$. Let $P_1,\ldots,P_a$
represent a basis for the image on $Y$ of evaluation in degree
at most $\lfloor D/3\rfloor$. Put $s=\lfloor D/(9n)\rfloor$.
A random Cartesian box of side $s$ in the $3n$ coordinates
meets $Y$ in expectation in $(s/q)^{3n}|Y|$ points. Tensor
interpolation in degree $3n(s-1)$ on such a box shows that
$a\ge(s/q)^{3n}|Y|$.

The polynomials $P_i(F_4-j_4)^u$ for $1\le i\le a$ and
$0\le u\le\lfloor D/3\rfloor$ are independent on $S$.
Any relation would have degree at most $D$, hence would
hold in the ring of each $H_y$. In each domain cancel the
smallest power of $F_4-j_4$ occurring with nonzero coefficient.
Evaluation at $y$, where $F_4=j_4$, would give a nontrivial
relation on $Y$ among the $P_i$. This proves
$|S|\ge a(1+\lfloor D/3\rfloor)\gg_n q\tau^{3n+1}|Y|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:syndrome}]
The empty case is immediate. Choose one witness per pair. Fix $\xi$ as in
Lemma~\ref{lem:regioncount}. Take a sufficiently large fixed
integer $b$ for that lemma, increasing it below as necessary,
and put $n=2b$. In particular $K\ge n$ eventually. For a fixed
$n$-set $I$ of coordinates take the family $\mathcal P_I$ of
all pairs whose chosen witness allows changes on $I$, and denote
its weight with height function $f^{3/4}$ by $\nu_I$. We claim
\begin{equation}\label{eq:quadweight}
 \mathcal E_2(\nu_I)\ll_b q^{-1+\xi}\|\nu_f\|_1^3 .
\end{equation}
In this proof the factor $q^\xi$ may be dropped throughout when
$k=0$. Constants may depend on all the fixed parameters.

\smallskip
\noindent\textit{Common changes.}
For $p=(r,t)\in\mathcal P_I$ put
$V_p=\prod_{i\in I}(U_i-r_i)$ using its witness.
Given uniform $z\in\F_q^I$, let $\mu_z(r)$ count, with weights $f(t)^{3/4}$, those pairs
at $r$ with $z\in V_p$. Then $\E_z\mu_z\ge\delta^n\nu_I$
pointwise. Since $\mathcal E_2$ is proportional to a fourth
power of a Fourier norm, it is convex. On nonnegative weights
it is also monotone by its defining sum. Hence
\[
 \E_z\mathcal E_2(\mu_z)\ge
 \mathcal E_2(\E_z\mu_z)\ge\delta^{4n}\mathcal E_2(\nu_I).
\]
This is a comparison of weights, with no requirement that one
common shift preserve the norm equations.

Consequently at least a fraction $\delta^{4n}/2$ of the total weight of labeled
additive quadruples $p_a=(r_a,t_a)$, $r_1+r_2=r_3+r_4$, have
$\bigcap_{a=1}^4V_{p_a}$ of density at least $\delta^{4n}/2$.
For each such quadruple at least $b$ coordinates have intersection
$C_i=\bigcap_a(U_{a,i}-r_{a,i})$ of size at least $\eta q$,
where $\eta=\delta^8/4$. Indeed $\eta^b<\delta^{4n}/2$.
It suffices to upper bound, for each fixed $b$-subset $I'$ of
$I$, the weight of quadruples satisfying this last coordinate
condition throughout $I'$. There are only $\binom nb$ choices.

\smallskip
\noindent\textit{Dropping the fourth equation.}
By symmetry of the sum equation we may put a least-weight
entry last, at a cost of at most four. In fact, exchanges within
either pair and exchange of the two sides act transitively on
the four positions. We then have
\begin{equation}\label{eq:leastweight}
 \prod_{a=1}^4 f(t_a)^{3/4}\le f(t_1)f(t_2)f(t_3).
\end{equation}
Fix the four heights and all coordinates outside $I'$, denoting
the outside vectors by $u_a$. We may assume $u_1+u_2=u_3+u_4$.
Let $Y$ be the set of triples of inside vectors of the first
three entries of quadruples under consideration with these data.
The fourth inside vector is determined by the signed sum.
Let $S$ consist of triples whose first three entries with these
outside vectors and heights belong to $\mathcal P$, requiring
only that the fourth entry lie in a region at height $t_4$
as defined in Lemma~\ref{lem:regioncount} on $I'$, with
outside vector $u_4$. In particular the first three entries
need not belong to $\mathcal P_I$. With $j_a=J-t_a^2-|u_a|^2$
these sets obey the norm conditions of
Lemma~\ref{lem:threequadexpansion}.

For each $y\in Y$ use the four original witnesses. On $I'$
change the first three entries by $z_1,z_2,z_3$, and the last
by $z_1+z_2-z_3$. In coordinate $i$ allow triples in
\[
 D_i=\{(a,b',c')\in C_i^3:a+b'-c'\in C_i\}.
\]
These contain zero and have size at least
$|C_i|^4/q\ge\eta^4 q^3$ by Cauchy--Schwarz.
Impose also the homogeneous equations preserving the four
linear outputs, at most $4k$ rows in the $3b$ variables.

Take $T$ from Lemma~\ref{lem:blocknorm} at density $\eta^4$.
While a nonzero vector in the current row space has support
in fewer than $T$ coordinate triples, freeze all those triples
to zero and restrict the equations to the remaining columns.
Every step decreases rank. Thus at most $4kT$ triples are
frozen. The changes satisfying the linear equations and the
freezing conditions define, by translation by $y$, an affine
space $H_y$ of codimension at most $c_0=4k+12kT$.
Choose $b\ge 2c_0+5$ large enough to leave at least $T$ triples.
This choice is independent of $q$.

Apply Lemma~\ref{lem:blocknorm} on the remaining triples with a
row basis and the three squared norm equations for the first
three entries. Translation by $y$ supplies only affine terms in
these quadratics. The resulting points belong to $S$ by
\eqref{eq:pointwitness}, the fourth entry still being in the
region of its witness. Thus
\[
 |S\cap H_y|\ge\tfrac12\eta^{4b}q^{\dim H_y-3}.
\]
Lemma~\ref{lem:threequadexpansion} now gives $|Y|\ll_b |S|/q$.

\smallskip
\noindent\textit{Summation.}
Use \eqref{eq:leastweight} and sum over the fixed data with
weight $f(t_1)f(t_2)f(t_3)$. An ordered triple of pairs in
$\mathcal P$ fixes the first three heights and all four outside
vectors, as well as the entire fourth residue. This residue is
in regions of only $O_b(q^\xi)$ heights by
Lemma~\ref{lem:regioncount}. Regions for a single height are
counted by their union, regardless of how many maps occur.
It follows that $\sum f(t_1)f(t_2)f(t_3)|S|\ll_b q^\xi\|\nu_f\|_1^3$, which
proves \eqref{eq:quadweight}.

Finally take $I$ uniformly among the $n$-subsets. We have
$\E_I\nu_I\ge \pi\nu_{f^{3/4}}$ with
$\pi=\binom Kn/\binom mn$. The same convexity argument gives
\[
 \pi^4\mathcal E_2(\nu_{f^{3/4}})\le\E_I\mathcal E_2(\nu_I)
      \ll_b q^{-1+\xi}\|\nu_f\|_1^3 .
\]
For fixed $n$, $\pi^{-1}\le m^n$ and $\pi$ is bounded below by a
positive constant when $K\ge\gamma m$. Letting $\xi$ tend to
zero proves the order-two estimate, with the stronger constant
bound in the indicated case.

For $p=2l$ choose any four of the $p$ slots in an additive tuple
of pairs and give them exponent $3/4$ on $f$, giving all other
slots exponent one. The sum of these products is at most
$\mathcal E_2(\nu_{f^{3/4}})\|\nu_f\|_1^{p-4}$.
Indeed, fixing the other entries leaves a prescribed signed sum
of four residues. Its weighted count is bounded by the fourth
Fourier moment, whatever the signs and target, by taking absolute
values in Fourier inversion. The geometric mean of the products
over all choices puts exponent $1-1/p$ on every slot. Applying
H\"older to their sum proves the general bound, with no new
constant. Take $f=1$ and use
$\mathcal E_2(\nu)\ge|\mathcal P|^4/q^m$ for the size bound.
\end{proof}

\subsection{Consequences for integer hemispheres}
\label{sec:allradii}

\begin{theorem}\label{thm:allradii}
Take $m,d,\sigma,c,q,\beta,j,B$ as in
Theorem~\ref{thm:primefilter}. Let $\mathcal P$ consist of any
distinct pairs $(r,t)$ with $0\le t\le\sqrt j$ integral and
$|r|^2+t^2=j\bmod q$. Suppose every pair has a witness
\eqref{eq:pointwitness} as in Theorem~\ref{thm:syndrome} and
$A=A(\mathcal P)$ has no nonconstant three-term progression.
Then
\begin{equation}\label{eq:allradii}
 |A|\le \frac{B^{m/2}}{\sigma^2\sqrt m}\exp(o(d)).
\end{equation}
If $\log|A|\sim m\log\sigma$, then for each fixed $l\ge2$,
\begin{equation}\label{eq:allcost}
 D_l(A)\ge a_lm+\frac{2\log |A|}{m}+\tfrac12\log m-o(d).
\end{equation}
If $k=0$ and $K\ge\gamma m$ for a fixed $\gamma>0$, the factor
$\exp(o(d))$ in \eqref{eq:allradii} can be replaced by a constant.
In that case, under the same logarithmic size hypothesis,
the loss $o(d)$ in \eqref{eq:allcost} can be replaced by $O(1)$.
\end{theorem}

The estimates with constant losses are sharp up to those
constants. Take all residues at height zero satisfying the norm
congruence. The projected sphere has no three collinear points.
By \eqref{eq:menulinear} the number of residues is asymptotic to
$q^{m-1}$, and their normalized energy $E_l(M)/|M|^{2l-1}$
is asymptotic to $1/q$ by the full-sphere Fourier estimate in
Corollary~\ref{cor:entropyconstant}. Theorem~\ref{thm:primeenergy}
then gives the two matching estimates.

\begin{proof}
All constants here may depend on the fixed scale and witness
parameters as well as on $l$. Write $W=B^{m/2}$ and $s_t=\sqrt{(j-t^2)/m}$. Start with a
band $s\le s_t<2s$, where $\log s=cd+o(d)$. Use $\mathcal P_s$
for its pairs and $A_s$ for the projected set. The witnesses
stay valid since each has constant height. Theorem~\ref{thm:syndrome}
applies in case 2. Write
\[
 V_t=(2\pi e s_t^2)^{m/2}q^{-m},\qquad
 U_s=\frac{q}{s^2\sqrt m},\qquad
 H_s=\sum_{(r,t)\in\mathcal P_s} V_t,\qquad p=2l.
\]
For the weight $f(t)=V_t$ and the functions $\nu_f$ formed on
$\mathcal P_s$, we claim
\begin{align}
 |A_s|&\ll U_s H_s+W e^{-\Omega(d^2)},&
 U_s H_s&\ll |A_s|+W e^{-\Omega(d^2)},\label{eq:mixedsize}\\
 E_l(A_s)&\ll e^{-a_lm}U_s^p
   \mathcal E_l(\nu_{f^{1-1/p}})+W^{p-1} e^{-\Omega(d^2)} .
 \label{eq:mixedcount}
\end{align}

\smallskip
\noindent\textit{Different radii in one tuple.}
For \eqref{eq:mixedsize} use the one-point estimate in the
proof of \eqref{eq:primeatoms} at scale $s_t$, with zero radial
offset. A point determines its nonnegative height uniquely.
For \eqref{eq:mixedcount} we give the modifications for unequal
scales, to avoid a loss from adding separate estimates for many
thin layers.

For a signed additive list of residues with prescribed heights
write $s_i=s_{t_i}$, $S=s/q$ and $S_i=s_i/q$. With $L,z,u$
as in Theorem~\ref{thm:primeenergy} take the column weight
\[
 \exp\left(-\frac{p-1}{2p}
             \sum_{i=1}^p\frac{(L(z+u))_i^2}{S_i^2}\right).
\]
Outside an exceptional fraction $\exp(-\Omega(d^2))$ of the
free residue lists, the probability of all the prescribed norms
is $O_l(U_s^p)$, uniformly in the heights in the band.
Here are details of the uniformity.

In the localization proof the conditional Gaussian width on
each tested pair is comparable to $S$, uniformly for
$1\le S_i/S\le2$. The same arcs with enlarged fixed constants
therefore suffice, by \eqref{eq:gausssum}. After scaling, the
real precision matrices range in a compact subset of the
positive definite matrices, so the Poisson bounds there hold
uniformly. The rational phases and the linear forms in the
residues are unchanged. In particular the fraction of exceptional free residue lists is
at most $O_l(q^p)(2S^{-1/2}+1/q)^m$, and the same set works
throughout the band. These arguments use only
$\log S=(c-\beta)d+o(d)$ and $\log s=cd+o(d)$.

On each surviving box take absolute values after applying
Poisson summation. The continuous characteristic function for
the vector of squared entries of a scaled Gaussian column has
modulus at most $\exp(-c_l|y|^2)$ for small frequency $y$,
uniformly in the ratios $S_i/S$. Indeed the quadratic forms
$(Lz)_i^2$ are linearly independent, by inspecting mixed terms
from the last row and then the diagonal entries. Thus every
nontrivial combination has positive variance, uniformly on the
compact parameter space for unit combinations, and the third
moments are bounded. Off this neighborhood in the fixed box
the modulus is uniformly less than one by continuity and the
connected support argument in \eqref{eq:primeatoms}.
Integration costs $O_l((qS^2)^{-p}m^{-p/2})=O_l(U_s^p)$,
irrespective of the centering phases. For the one-point formula
the same proof at the exact scale $s_t$ gives its asymptotic,
using the smallest scale in the band to define the exceptional set.

The determinant of $L^{\mathsf T}\operatorname{diag}(S_i^{-2})L$
is $(\prod_i S_i^{-2})\sum_i S_i^2$ by the maximal minors of $L$.
When undoing the weights, the product of column normalizers
times the reciprocal weight at the prescribed norms is therefore
\[
 (1+o(1))
 \left[
 \left(\frac{2\pi e p}{p-1}\right)^{(p-1)/2}
 \frac{\prod_i S_i}{\sqrt{\sum_i S_i^2}}
 \right]^m
 \le(1+o(1))e^{-a_lm}\prod_i V_{t_i}^{1-1/p},
\]
by the arithmetic-geometric mean inequality. This gives exactly
the weights in \eqref{eq:mixedcount}.
Each exceptional list has at most $\exp(O_l(d))$ choices of
heights. For each free residue there are $O(Wq^{-m})$ points
in its class in the entire ball of radius $\sqrt j$, by the
Gaussian majorant at scale $\sqrt{j/m}$ and Poisson summation,
since $j/m=\sigma^2(1+O(1/m))$. The same bound applies to $V_t$.
The exceptional lists therefore give the indicated absolute
errors, proving both claims.

\smallskip
\noindent\textit{Combining the bands.}
By \eqref{eq:pointbound} and \eqref{eq:mixedsize}--\eqref{eq:mixedcount},
\begin{equation}\label{eq:mixedband}
 E_l(A_s)\le
 \frac{\exp(-a_lm+o(d))}{s^2\sqrt m}|A_s|^{p-1}
     +W^{p-1}e^{-\Omega(d^2)} .
\end{equation}
The factor $\exp(o(d))$ here can be replaced by $O_l(1)$ under
the constant-loss hypotheses on the witnesses.

For size alone, use a fixed $R>2c+3$.
The points with $s_t<\sigma e^{-R}$ lie in a ball containing
at most $O(W e^{-mR})$ integer points by a Gaussian majorant.
The remainder needs only $O_R(1)$ disjoint bands of ratio two.
On each, $H_s\ll W q^{-m}|\mathcal P_s|$.
Apply \eqref{eq:pointbound} and \eqref{eq:mixedsize}. This proves
\eqref{eq:allradii}, including its constant-loss version.

For energy suppose $\log |A|\sim m\log\sigma$. Take
$s_*=e^{-R}|A|^{1/m}$ with $R$ sufficiently large and fixed.
The ball below this scale contains at most
$O(|A|e^{-(R-\log(2\pi e)/2)m})$ points. By the trivial
energy bound, its contribution to the Fourier $L^p$ norm
is negligible if $(p-1)(R-\log(2\pi e)/2)>a_l+2c+1$.
Use consecutive bands with lower endpoints $s_i=2^i s_*$,
$i\ge0$, until all remaining radii are covered. There are
$O(d)$ bands, and all estimates hold uniformly since every
sequence of their scales has $\log s_i=cd+o(d)$.
The absolute errors are negligible as $\log(W/|A|)=o(d^2)$.
Sum the $p$th roots of \eqref{eq:mixedband} by the Fourier
triangle inequality and use
\[
 \sum_i s_i^{-2/p}|A_{s_i}|^{1-1/p}
 \le\left(\sum_i s_i^{-2}\right)^{1/p}|A|^{1-1/p}
 \ll s_*^{-2/p}|A|^{1-1/p}.
\]
Thus $E_l(A)/|A|^{p-1}\le
e^{-a_lm+o(d)}m^{-1/2}|A|^{-2/m}$, with a bounded factor
in place of $e^{o(d)}$ in the indicated case. This proves
\eqref{eq:allcost}.
\end{proof}

In \eqref{eq:rankonesize}, \eqref{eq:allradii} forces
$\lambda\ge c$. At order two, \eqref{eq:allcost} gives
\[
 \frac{D_2(A)}{\sqrt{\log|A|}}\ge
 \frac{a_2+2c}{\sqrt c}-o(1)\ge 2\sqrt{2a_2}-o(1)
\]
when $\log |A|\sim m\log\sigma$. If $k=0$ and $K\ge\gamma m$,
then for every fixed $l\ge2$ the arithmetic-geometric mean
inequality and $\log |A|\sim cm^2$ give
\[
 D_l(A)\ge 2\sqrt{2a_l\log |A|}+
                  \tfrac14\log\log |A|-O_l(1).
\]
The hypotheses concern entire residue fibers with the stated
witnesses. Further arbitrary deletions need not preserve those
hypotheses.

\begin{corollary}\label{cor:localrules}
Suppose the hypotheses on $\mathcal P$ and $A$ at the start of
Theorem~\ref{thm:allradii} hold, replacing the witness assumption
by the following condition. At each height, inside the required
norm level modulo $q$, membership is a union of at most
$\exp(C_1d)$ rules. Each rule uses its own linear map to
$\F_q^k$ and, for each output, has a set of at least $\gamma m$
coordinates on which it imposes separate restrictions once
the other coordinates are fixed. Here $C_1,k,\gamma>0$ are
fixed, and zero rows are allowed.
Then \eqref{eq:allradii} holds, and \eqref{eq:allcost} holds
if $|A|\ge B^{m/2}e^{-Cd}$ for fixed $C$.
\end{corollary}

\begin{proof}
Fix a height, a rule, its output and the complementary coordinates.
If fewer than $\gamma m/2$ of the separate restrictions allow
at least $\delta q$ values, the product occupies a fraction at
most $\delta^{\gamma m/2}$ before imposing the linear and norm
equations. Summation over complementary values, all $q^k$
outputs, rules and heights gives at most
\[
 (1+\sqrt j)e^{C_1d}q^k\delta^{\gamma m/2}q^m
\]
such pairs, counting repetitions. Every pair contributes
$O(B^{m/2}q^{-m})$ points by the ball bound above. The total
can be made at most $B^{m/2}e^{-D_0d}$ for any prescribed fixed
$D_0$ by taking $\delta>0$ sufficiently small and fixed.
The union of all the other products with their equations
imposed still has witnesses, since we keep each such product
in full. Apply Theorem~\ref{thm:allradii} to this union.
For size choose $D_0>2c+1$. For energy take also
$(2l-1)(D_0-C)>a_l+2c+1$, and use the trivial energy bound
on the discarded points with the Fourier triangle inequality.
\end{proof}

For example, for each linear output the rule can impose a
conjunction of predicates whose graph of co-occurrence of
coordinates has bounded maximum degree. A greedy independent
set supplies the separately restricted coordinates.
The same counting argument for the single-height residue model
in case 1 of Theorem~\ref{thm:syndrome} gives its unweighted
size and energy bounds for these rules when $0\le t\le q$
and $|\mathcal P|\ge q^m e^{-Cd}$. In this case the discarded
pairs are at most $q^m e^{-D_0d}$ and it suffices to take
$D_0>C+2\beta+1$ for order two, then use convolution for the
higher orders.

\subsection{Why one linear equation changes the error term}

\begin{proposition}\label{prop:onecheck}
Fix $\beta>0$ and $\log q=\beta d+o(d)$. Even with
$k=1$, $\delta=1$ and $K=m/2$ in
Theorem~\ref{thm:syndrome} along even $m$, there are selections
passing the full test \eqref{eq:residuetest} for which
\[
 |M|\asymp\sqrt m\,q^{m-3},\qquad
 qE_l(M)/|M|^{2l-1}\asymp\sqrt m
\]
for every fixed $l\ge2$. If $\beta<c$, the corresponding
integer sets have
\[
 D_l(A)=a_lm+2\log\sigma+O_l(1),\qquad
 \log |A|=m\log\sigma+O(d).
\]
Thus one cannot in general retain the bounded loss in
\eqref{eq:allcost} with a single linear equation per witness.
\end{proposition}

\begin{proof}
Divide $m$ coordinates into two blocks of length $K=m/2$.
Set $H=\lfloor \alpha\sqrt K\rfloor$ for a fixed $\alpha>0$
with $G(\alpha^2)<2\beta$, using the function of
Theorem~\ref{thm:entropymenu}. On one block choose a row over
$\F_q$ of nonzero squared norm whose kernel contains no reduction
of a nonzero integer vector of length at most $H$.
Indeed the latter vectors number at most $\exp(KG(\alpha^2))=o(q)$.
Each is killed by a random row with probability $1/q$, and the
squared norm vanishes with probability at most $2/q$.

Let $W$ be the product of two copies of this kernel, and take
all of $W$ at each norm level $J-t^2$ for $0\le t\le H$.
These levels are distinct, and each selected point has the
first block as a witness with one equation, keeping the second
block fixed. Any failure of \eqref{eq:residuetest} would have a
nonzero step of length at most $H$ by the chord inequality.
The distance in indices between two hits is at most $H^2+1<q$,
so this step would reduce into $W$, a contradiction.

The form on $W$ is nondegenerate. The full-sphere counts of
Section~\ref{sec:entropymenu} in dimension $m-2$ give
$|M|\sim(H+1)q^{m-3}$ and $E_l(M)\sim |M|^{2l}/q^{m-2}$.
Take $J=j\bmod q$ and apply Theorem~\ref{thm:primeenergy}
for the integer assertions.
\end{proof}

Without a lower bound on the residue density, even a polynomial
loss in $d$ in \eqref{eq:pointbound} can fail when $K$ grows
slowly. For instance take $m=K^2$ and use $K$ copies of a
single kernel on $K$ coordinates, with
$H=\lfloor q^{1/(2K)}/4\rfloor$. The cube bound
$(2H+1)^K=o(q)$ suffices for the same choice of row, and
$H^2+1<q$. Again one block is a witness. The same counts give
$qE_l(M)/|M|^{2l-1}\sim H+1=\exp(\Theta(\sqrt d))$.
Here $|M|/q^m\sim(H+1)q^{-K-1}$, below the density required
by Corollary~\ref{cor:allmoduli}.

\subsection{Dense parts of arbitrary quadratic level sets}
\label{sec:quadraticparts}

We next give an estimate for a part of \emph{any} selection.
We drop all conditions on coordinate products. We impose a
density cutoff inside a partition, whose cells can themselves
be very sparse.

\begin{theorem}\label{thm:quadraticparts}
Let $q$ be prime with $\log q=\beta d+o(d)$ for fixed $\beta>0$, $m=d-1$.
Let $M$ have a single height $0\le t\le q$ at each residue,
with $|x|^2+t^2=J\bmod q$, and satisfy \eqref{eq:residuetest}
at $T=3$. Fix $\delta>0$ and an integer $k\ge0$.
Take any $k$ polynomials $F=(F_1,\ldots,F_k)$ of degree at
most two over $\F_q$ on $\F_q^m$. For $a\in\F_q^k$ put
\[
 C(t,a)=\{x:|x|^2=J-t^2,\ F(x)=a\}.
\]
Call a nonempty cell rich if its fraction occupied at height $t$
is at least $\theta_*+\delta$, with $\theta_*$ from
Theorem~\ref{thm:signpath}. Write $U$ for the part of $M$ in
the rich cells, counting each point at its assigned height only.
Then
\begin{equation}\label{eq:quadparts}
 |U|\le q^{m-1+o(1)},\qquad E_2(U)\le q^{-1+o(1)}|U|^3 .
\end{equation}
All errors are uniform in the coefficients, $M$ and $J$.
There is no rank or independence assumption on the polynomials.
\end{theorem}

Thus any rule depending on the height and a bounded number of
quadratic values, followed by arbitrary deletions that leave the
indicated fraction in each used cell, cannot improve the coefficient
in Corollary~\ref{cor:allmoduli}. More generally, suppose
$E_2(M)\ge q^{-1}e^{\epsilon d}|M|^3$ with fixed $\epsilon>0$.
Even after removing the rich parts for $\exp(o(d))$ different
lists $F$, the remainder carries a fraction $1-o(1)$ of the energy.
Indeed split the union into disjoint pieces according to the first
list covering each point. Bound each fourth root of energy by
that of the original rich part. Their sum is at most
$e^{-\epsilon d/4+o(d)}E_2(M)^{1/4}$, so the assertion follows
by the Fourier triangle inequality. This allows overlapping rich
parts without requiring the pieces after splitting to remain rich.

\begin{lemma}\label{lem:shortframe}
Fix $k,b\ge1$ and $0<\eta<1$. For all sufficiently large
$m$ and primes $q$, given symmetric $m$-by-$m$ matrices
$A_1,\ldots,A_k$ over $\F_q$, there
is an integral $m$-by-$b$ matrix $V$ with
\[
 V^{\mathsf T}V=N I_b,\qquad 1\le N\le q^\eta,\qquad
 V^{\mathsf T} A_j V=\lambda_j N I_b\pmod q\quad(1\le j\le k)
\]
with some $\lambda_j\in\F_q$. The columns can have disjoint
supports.
\end{lemma}

\begin{proof}
Use the theorem of W.~M. Schmidt \cite[Theorem, p.~220]{Schmidt}.
For any $\epsilon'>0$, given sufficiently many integer coefficients
$a_i$ there are signs $\epsilon_i$ and integers $c_i$, not all
zero, with $\sum_i\epsilon_i a_i c_i^2=0$ and
$|c_i|\le\max(1,\max_j |a_j|)^{\epsilon'}$.
The freedom to choose the signs is important.

Choose $h$ with $2^h\ge b$ and $\tau>0$ so small that
$3(h+1)\tau<\eta$. Start with a sufficiently large fixed number
of single columns of positive squared length at most $q^\tau$,
on disjoint blocks and mutually orthogonal for all $A_j$.
Indeed, for each new block impose the bounded number of linear
congruences against earlier columns. The difference of two
distinct points with equal outputs in
$\{0,\ldots,\lfloor q^{\tau/3}\rfloor\}^D$ suffices by pigeonholing,
taking the fixed block length $D$ large after the number of
columns is fixed. The ordinary orthogonality is exact.

At each of $h$ stages group the current frames into disjoint
batches of a sufficiently large fixed size $s$. Within frame $i$
the common squared length is $N_i$, and its Gram matrix for
$A_j$ is $a_{ij}I$ modulo $q$, with $0\le a_{ij}<q$.
All cross terms between frames are zero for all these forms.
Apply Schmidt's theorem to
\[
 a_i=N_i+\sum_{j=1}^k q^{2j}a_{ij},
 \qquad \epsilon'=\tau/(2k+1).
\]
Here $N_i\le q^\eta$ throughout, so $|c_i|\le q^\tau$.
Each combined digit of the signed sum has absolute value at
most $s q^{1+2\tau}<q^2$. Thus every digit separately has
signed sum zero, including the digit of lengths. On each side
of the sign partition, scale the old frames by $c_i$ and sum
them column by column in their original disjoint supports.
The two resulting frames have equal positive squared lengths
and equal scalar Gram entries. Placing their columns side by
side doubles the number of columns. All the required
orthogonalities and disjoint supports persist, and the length
squared increases from the previous maximum by a factor of at most
$s q^{2\tau}\le q^{3\tau}$. This proves the bound by induction,
starting with $s^h$ columns and dropping any surplus at the end.
Since $N$ is invertible modulo $q$, divide the final scalar
entries by $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quadraticparts}]
Fix $0<\eta<1/10$. All the block dimensions used below are
large constants depending only on $k,\delta,\eta$. Use
Lemma~\ref{lem:shortframe} with the quadratic parts of $F_j$ and
$b$ sufficiently large as specified below. For $k=0$ take $b$
coordinate vectors and $N=1$. Define
\[
 R(x)=F(x)-\lambda |x|^2,\qquad \lambda=(\lambda_1,\ldots,\lambda_k).
\]
On each coset $z+\operatorname{im}V$ this map is affine in
$y$ where $x=z+Vy$. For each $t$ it merely relabels the
cells on the sphere. This relabeling is done before comparing
different heights.

\smallskip
\noindent\textit{How many heights can use one label?}
Fix a nonempty region $R(x)=u$. In a coset where it occurs it
is an affine flat in the $y$ variables of codimension at most
$k$. Take disjoint blocks of $B$ coordinates and use
\eqref{eq:commonstep} with exponent $\eta$ on each block to
find a vector of the same squared length $N'=2\lceil q^\eta\rceil$
killed by the linear part of $R$ there. Choose $b$ large enough
to have $b'$ such blocks. Returning by $V$ to the original
space gives an integral frame $W$ with
\[
 W^{\mathsf T}W=L I_{b'},\qquad L=NN'<q .
\]
It may depend on the coset, but $L$ does not. Partition the
flat further into translates of the span of this frame.
On each such piece the norm equation has the form
\[
 |p+Wv|^2=|p|^2+L|v|^2=J-t^2,\qquad p\perp\operatorname{im} W,
\]
after choosing the unique perpendicular origin in the translate.
The number of solutions is $(1+o(1))q^{b'-1}$ uniformly in the
piece and $t$ by the Gauss sum estimate.

In each piece only $O_{\eta,\delta,k}(q^{3\eta})$ heights can
have density at least $\theta_*+\delta/2$. Here are the details
needed to use the path argument in constant dimension. Group
heights modulo $2L\lceil q^\eta\rceil$. In one group take a
decreasing list of $n$ distinct heights. Then
\[
 D_i=(t_{i-1}^2-t_i^2)/(2L)\ge q^\eta
\]
is integral. Choose the list length $n$ and number of blocks
per group using the seven-bit contradiction of
Theorem~\ref{thm:signpath} with a smaller positive margin.
These two parameters are fixed before choosing $b'$ sufficiently
large and then letting $q$ tend to infinity.
In each block in the $v$ coordinates there are at least $q^2$
pairwise nonproportional directions modulo $q$ of integer squared
length $D_i$. Fix the first entry to one, choose
$\lceil12/\eta\rceil$ entries independently between zero and
$\lfloor q^{\eta/4}\rfloor$, and use four more entries to
represent the positive remainder by four squares. The fixed first
entry distinguishes projective classes. The estimates for the two
moments of $D(x)$ in that proof apply with $q\to\infty$.
Imposing at most twice the total number of blocks in independent
linear equations leaves a quadratic form of rank at least $b'$
minus twice the number of equations. Indeed restriction to a
codimension-$j$ subspace costs at most $2j$ in rank.
Thus the relative error in the single norm count tends to zero
by the Gauss bound, taking $b'$ sufficiently large. The prescribed
squared norms in these coordinates are $(J-|p|^2-t_i^2)/L$.
A pair of active blocks adds $2D_i$ to the norm, and each
reflection step transported by $W$ has the exact integer squared
length $t_i^2-t_j^2$ for the two heights concerned.
The same bit comparisons are therefore valid. The path bound
excludes a list of $n$ dense heights, giving the claimed estimate
after summing over the groups.

Since the piece sizes on the sphere are uniformly asymptotic,
a rich cell at height $t$ must have density at least
$\theta_*+\delta/2$ on a positive fraction (depending on $\delta$)
of the pieces for its label $u$. This follows by averaging, with
the assertion vacuous if $\theta_*+\delta>1$. Counting incidences
between pieces and heights proves
\begin{equation}\label{eq:labelcount}
 \#\{t:\text{the cell with label $u$ at $t$ is rich}\}
       \ll_{\eta,\delta,k} q^{3\eta}.
\end{equation}
In particular, by summing over the regions, $|U|\ll q^{m-1+3\eta}$.

\smallskip
\noindent\textit{Counting additive quadruples.}
Fill the rich cells, retaining their height labels. Their total
size with multiplicity is at most $|U|/(\theta_*+\delta)$.
Fix the four cosets of $\operatorname{im} V$, the four labels
$u_i$ and the four heights of a tuple of such cells.
In the first three cosets use coordinates $y_1,y_2,y_3$, with
$y_4=y_1+y_2-y_3+w$ for a fixed shift $w$ in the fourth
coset coordinates. Incompatible cosets give no tuples. All four
conditions on $R$ define together an affine subspace of
codimension at most $4k$, if consistent. On this subspace the
four prescribed norm equations hold with relative frequency
$(1+o(1))q^{-4}$. Indeed the quadratic parts, after division by
$N$, are
\[
 |y_1|^2,\quad |y_2|^2,\quad |y_3|^2,\quad
 |y_1+y_2-y_3|^2.
\]
Every nontrivial combination has rank at least $b$ by the mixed
term or a diagonal coefficient, hence rank at least $b-8k$
on the subspace. Orthogonality of characters and completion of
squares bound the absolute error in the frequency by
$q^{-(b-8k)/2}$. Choose $b>8k+10$. The same argument gives
relative frequency $(1+o(1))q^{-3}$ for the first three
equations alone.

Thus dropping the fourth norm equation gives an upper bound
for the tuple count after multiplication by $2/q$.
In the enlarged count the first three filled entries with their
heights determine the fourth point and hence its label.
By \eqref{eq:labelcount} there are at most $O(q^{3\eta})$
choices of the fourth height. Summing gives
$E_2(U)\ll_{\eta,\delta,k}q^{-1+3\eta}|U|^3$.
Letting $\eta$ be arbitrarily small proves \eqref{eq:quadparts}.
\end{proof}

\begin{corollary}\label{cor:quadraticfibers}
In Theorem~\ref{thm:quadraticparts} fix a common set of
$K=K(d)\to\infty$ coordinates. In every fiber obtained by
fixing the other coordinates, choose an arbitrary list of
$k$ quadratic polynomials on the $K$ coordinates and use
richness relative to that fiber. The union of the resulting
parts satisfies \eqref{eq:quadparts}. The list can be chosen
independently in every fiber.
\end{corollary}

\begin{proof}
The proof of Theorem~\ref{thm:quadraticparts} requires only that
the number of available coordinates and the prime both tend to
infinity. The block sizes and the path parameters are fixed
before either limit. Each fiber inherits the three-term test
by using steps supported there, and has its own norm target
after subtracting the fixed coordinates. Thus for each outside
vector $v$ the corresponding part $U_v$ satisfies
$E_2(U_v)\le q^{-1+o(1)}|U_v|^3$ and $|U_v|\le q^{K-1+o(1)}$
uniformly. Sum the latter bound. For energy, fix an additive
quadruple of outside vectors. By Fourier inversion and
H\"older, its contribution is at most the product of the
four fourth roots of the fiber energies. Writing
$g(v)=|U_v|^{3/4}$ gives
\[
 E_2(U)\le q^{-1+o(1)}\|g*g\|_2^2
 \le q^{-1+o(1)}\|g\|_{4/3}^4=q^{-1+o(1)}|U|^3
\]
by Young's inequality with counting measure.
\end{proof}

For example, the condition allows a completely different quadratic
form on the first $\lceil\sqrt m\rceil$ coordinates for every
assignment of the others. The number of lists used in this
corollary need not be subexponential. As before one can remove
rich parts for $\exp(o(d))$ such partitions, even with different
choices of the coordinate set, from a proposed example with
exponential gain, losing only a vanishing fraction of its energy.

\subsection{Reduction to two lengths}
\label{sec:largemodulus}

The witness assumption in Theorem~\ref{thm:syndrome} cannot be
removed throughout the range of fixed $\beta$. We first reduce
the full test to two lengths at a subexponential cost by
applying the digit argument to squared heights.

\begin{lemma}\label{lem:thinheights}
Suppose $\log q=\beta d+o(d)$ for primes $q$ and fixed $\beta>0$.
For any nonnegative weights on $[0,q]\cap\Z$, there is a subset
of heights carrying at least an $\exp(-O(\sqrt d))$
fraction of the total weight such that every failure of
\eqref{eq:residuetest} using heights in this subset has at most
four hits and length at most seven. Moreover the entire set of
heights can be partitioned into $\exp(O(\sqrt d))$
parts with this property.
\end{lemma}

\begin{proof}
We first limit the length to $d^2$ at polynomial cost.
A violation with first and last hits separated by $D$ has
$D-1\le q^2$ by the chord bound, hence $T<(q^2+2)^2$.
There are only $\exp(O(d))$ possible pairs of $T$ and the
polynomial of squared heights, by specifying $T$ and three
hit indices with their heights. Multiplying such a polynomial
by the square of a common denominator gives an integral
quadratic $P$ with coefficients of size $\exp(O(d))$ by
interpolation. Its leading coefficient $A$ is negative and
its discriminant $\Delta$ is positive since $P$ is nonnegative
at three distinct arguments.

For each such pair the number $s$ of indices in $[0,T)$
where $P$ is an integer square satisfies $s\le d^C\sqrt T$
for a fixed $C$. Here is the larger sieve argument
\cite{Gallagher}. At a prime $p\nmid 2A\Delta$ these
indices occupy at most $(p+3)/2$ residue classes. Indeed
the quadratic character sum is $-(A/p)$, by completing
the square and counting the $p-1$ solutions to
$x^2-y^2=c$ for nonzero $c$, and there are at most two roots.
Counting ordered pairs of distinct equal residues and using
Cauchy--Schwarz gives
\[
 s^2\left(\sum_{\substack{p\le Y\\p\nmid2A\Delta}}
                 \frac{2\log p}{p+3}-\log T\right)
 \le s\sum_{p\le Y}\log p.
\]
In fact the sum of $\log p$ over prime divisors of each nonzero
difference of indices is at most $\log T$.
The elementary prime estimates $\sum_{p\le Y}\log p=O(Y)$
and $\sum_{p\le Y}(\log p)/p=\log Y+O(1)$ show that the prime
sum inside parentheses is at least $2\log Y-O(\log d)$.
For the excluded primes sum up to $d$ using the same
estimate, and beyond $d$ use $\log|2A\Delta|/d=O(1)$.
Taking $Y=\sqrt T\,d^{C-1}$ for $C$ large proves the bound.

Color the heights independently and uniformly with
$\lceil d^{C+5}\rceil$ colors. A monochromatic violation at
$T\ge d^2$ needs at least $l=\lceil\sqrt{T/2}\rceil$ distinct
heights of that color, as each occurs at most twice.
For any fixed candidate pair and color its probability is
at most $\binom{s}{l}d^{-(C+5)l}\le (4d^{-5})^l$.
The union bound tends to zero. Keep a heaviest color in
a successful coloring.

\smallskip
\noindent\textit{Shorter lengths.}
We use a digit construction iterated in the manner of Rankin
\cite{RankinAP}. Suppose the current integer labels belong
to $[0,L)$, and on the hit indices of interest in $[0,P_0)$
they agree with a polynomial of degree at most $e$, with
$e=2$ or $4$. Choose $h$ digits and put
\[
 B=\lfloor L^{1/h}\rfloor,\qquad
 D_0=\left\lfloor\frac{B}{2(e+2)P_0^{e(e+1)/2}}\right\rfloor .
\]
In each use below the unfloored quantity tends to infinity.
Retain labels which after a common integer translation by
$|u|<L$ have an $h$-digit base-$B$ representation with all
digits in $[0,D_0)$. Averaging over shifts retains a fraction
at least $D_0^h/(2L-1)=\exp(-O(h\log(2P_0)))$ of any total
weight, including repeated labels.

On at least $e+2$ hits, the digit vectors also agree with
a vector polynomial of degree at most $e$. Indeed the signed
maximal minors of the matrix with rows $(1,i,\ldots,i^e)$
at any $e+2$ indices give a relation between the translated
labels. The minors have absolute value at most
$P_0^{e(e+1)/2}$ by the Vandermonde formula. The combined
digit in the relation has absolute value less than $B$, so
the relation holds digit by digit. Interpolate through the
first $e+1$ indices. The squared digit norm is therefore a
new label in $[0,1+hD_0^2)$ of polynomial degree at most $2e$
on the hits. If this norm is fixed on more than $2e$ hits,
the vector polynomial is constant, by the leading coefficient
of its squared norm. The input labels are then constant there.

Start at $L=q^2+1$ with labels $t^2$, and take $P_0=d^2$,
$h=\lceil d^{1/3}\rceil$. Apply the construction twice, first
with $e=2$, then to the squared digit norms with $e=4$.
The logarithms of the two successive new ranges have orders
$d^{2/3}$ and $d^{1/3}$, respectively. Keep a heaviest final
label. This costs altogether a factor $\exp(O(d^{1/3}\log d))$.
Nine hits would force constancy back through both stages,
impossible for the squared heights. A remaining violation thus
has $T<8^2/2=32$.

Finally start afresh with $t^2$ on the survivors, $P_0=32$,
$e=2$, $h=\lceil\sqrt d\rceil$. Keep a heaviest squared digit
norm, at total additional cost $\exp(O(\sqrt d))$. Five hits
would force constant squared heights. Hence a violation on
this part has at most four hits and $T<8$. Iterating on the
remaining heights with unit weights gives a partition with
$\exp(O(\sqrt d))$ parts by geometric decay.
\end{proof}

Consequently, for the existence criterion in
Corollary~\ref{cor:allmoduli} it suffices to impose
\eqref{eq:residuetest} at $T=4,7$. A violation at length three still
violates the bound at length four since $3>\sqrt8$. A violation of
length five or six also violates the test after extension to
seven terms, and the tests at lengths one and two are automatic.
Apply Lemma~\ref{lem:thinheights} and partition the selection by
height part. Every part passes the full test. With $R$ parts the
Fourier triangle inequality gives a part $S$ with
\[
 E_2(S)\ge (2R)^{-4}E_2(M),\qquad
 \frac{E_2(S)}{|S|^3}\ge\frac{1}{16R}\frac{E_2(M)}{|M|^3}.
\]
Indeed the parts failing the first inequality contribute at most
half the required sum of fourth roots. On the rest use
$\sum_S |S|^{3/4}\le R^{1/4}|M|^{3/4}$.
For $|M|\ge q^{m-O(1)}$ the first inequality,
$E_2(M)\ge |M|^4/q^m$ and $|S|^3\ge E_2(S)$ give the required
density, and the second preserves any fixed exponential gain
up to a subexponential factor.

There are only four index patterns to check up to translation,
reversal and replacing the step by a positive integer multiple:
\[
 \{0,1,2\},\quad \{0,1,3\},\quad
 \{0,1,4,5\},\quad \{0,1,5,6\}.
\]
Indeed length four gives the first two. In a four-subset of
$\{0,\ldots,6\}$ with least entry zero, discard the subset
if some triple $a<b<c$ satisfies
$c-a\le3\gcd(b-a,c-a)$. The step can be multiplied by this
gcd, which also scales the quadratic coefficient correctly.
Checking the $\binom63$ choices leaves just the last two
subsets displayed.

For the direct tests neither length subsumes the other. Use
one coordinate, padding by zeros, with $q>31$. On
$x=-1,0,1$ put heights $0,1,0$. This violates length four
with $J=1$ but passes length seven. Indeed a violation would
have step of length at most one by the chord bound, and
hence distinct hits. Conversely, on $x=-3,-2,2,3$ put
heights $2,3,3,2$. Here $J=13$ and step one starting at
$-3$ gives the last pattern. In a length-four violation
the step would have length at most three. All hit differences
would then be equalities between the indicated integer
representatives, since the possible discrepancies are less
than $q$. But none of their four triples has span at most
three times the gcd of its gaps. These examples concern
the original selection. The reduction of longer tests allows
passing to a part.

\subsection{A sufficient condition with no height variable}

We give a sufficient condition involving only two lengths
in a vector space, with no norm equation or height function.
We then give an obstruction and a construction in different
ranges of the modulus rate.

\begin{proposition}\label{prop:shortquotient}
Take $m=d-1$, $\log q=\beta d+o(d)$ with $q$ prime and fixed $\beta>0$,
and $r\to\infty$, $r\le m-5$. Fix $0<\eta<1/\sqrt{2\pi e}$ and put
\[
 H=\left\lfloor\min(q/3,\eta\sqrt m\,q^{r/m})\right\rfloor .
\]
Let $B\subseteq\F_q^r$ be nonempty and suppose
\[
 \#\{0\le i<T:\ x+iv\in B\}\le\sqrt{2T}
 \quad(x\in\F_q^r,\ 0\ne v\in\F_q^r,\ T\in\{4,7\}).
\]
There is a set $T_0$ of $h\ge(H+1)\exp(-O(\sqrt d))$ heights
in $[0,H]$ such that for every $J\in\F_q$ there is a selection $M$ with heights
in $T_0$, satisfying \eqref{eq:residuetest}, with
\[
 \frac{|M|}{q^m}\sim\frac{h}{q}\frac{|B|}{q^r},
 \qquad
 \frac{qE_l(M)}{|M|^{2l-1}}
 \sim h\frac{E_l(B)}{|B|^{2l-1}}
\]
for each fixed $l\ge2$. Both estimates are uniform in $B,J$.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:thinheights} with weights $\ind_{[0,H]}$
and keep the resulting set $T_0$ within this interval.
Take a uniform $r$-by-$m$ matrix $L$ over $\F_q$. With
probability $1-o(1)$ the matrix $LL^{\mathsf T}$ is invertible,
by the polynomial zero bound applied to a nonzero determinant
of degree $2r$. Also, with probability $1-o(1)$ there is no
nonzero $w\in\Z^m$ of length at most $H$ killed modulo $q$.
Indeed $H<q$, and each such vector is killed with probability
$q^{-r}$. The number of candidates is at most
\[
 \left(\sqrt{2\pi e}\left(\frac{H}{\sqrt m}+\frac12\right)\right)^m
 =o(q^r)
\]
by enclosing their unit cubes in the ball of radius
$H+\sqrt m/2$, and taking $\eta<1/\sqrt{2\pi e}$. Here $q^{r/m}\to\infty$.

Fix such a matrix and take
\[
 M=\{x\in\F_q^m:Lx\in B,\quad |x|^2+t^2=J
                       \text{ for some }t\in T_0\}.
\]
The height is unique since $2H<q$. Any failure of
\eqref{eq:residuetest} can be trimmed to start and end at hits.
The chord bound implies $0<|w|\le H$. The original
violation has length at most seven by Lemma~\ref{lem:thinheights}.
At the hit indices the images under $L$ therefore violate one
of the tests on $B$ with step $Lw\ne0$.

Write $W=\ker L$ and $n=m-r$. The form on $W$ is nondegenerate.
The map $b\mapsto L^{\mathsf T}(LL^{\mathsf T})^{-1}b$ is
a linear section of $L$ into $W^\perp$. In this splitting, each
choice of $b\in B$ and height gives a full quadric in $W$.
Each has size $(1+o(1))q^{n-1}$. For any additive tuple of
$2l$ images and any choice of heights, the number of completions
is $(1+o(1))q^{(2l-1)n-2l}$. In fact the nonzero unnormalized
Fourier coefficients of each quadric have modulus at most
$q^{n/2}$ by the Gauss sum, so the nonzero-frequency contribution
is at most $q^{ln}$, negligible since $(l-1)n>2l$ for $n\ge5$. The estimates follow on summing.
\end{proof}

For $r=\lfloor\alpha m\rfloor$, $0<\alpha<1$, we have
$\log h=\beta r+o(r)$. Thus for $\beta<a_2/2$ a sufficient
condition for Corollary~\ref{cor:allmoduli} is
\[
 |B|\ge q^r e^{-O(r)},\qquad
 E_2(B)/|B|^3\ge \exp(-(\beta-\epsilon)r)
\]
with fixed $\epsilon>0$ and the two tests in the proposition.
The next estimate limits this approach using only the
absence of three-term progressions implied by the first test.

\begin{proposition}\label{prop:capenergycompression}
Let $q$ be an odd prime and put
\[
 J_q=\inf_{0<z<1}z^{-(q-1)/3}(1+z+\cdots+z^{q-1}),
 \qquad \theta_q=1-\frac{\log J_q}{\log q}.
\]
For every nonempty $B\subseteq\F_q^r$ without a nonconstant
three-term progression,
\[
 |B|\le |B+B|^{1-\theta_q},\qquad
 \frac{E_2(B)}{|B|^3}\le |B|^{-\theta_q/(4-3\theta_q)}.
\]
\end{proposition}

\begin{proof}
The polynomial argument for \eqref{eq:primejensen} with $z$
optimized bounds the size of a progression-free subset of
$\F_q^t$ by $J_q^t$. Put $A=B^h$ and
$t=\lceil\log_q(2|A+A|)\rceil$. Choose a uniform linear map
$L:\F_q^{rh}\to\F_q^t$. For $x\in A$ discard $x$ if some
$s\in A+A$ distinct from $2x$ has $Ls=2Lx$. Each point is
discarded with probability at most $|A+A|q^{-t}\le1/2$.
On the remaining points $L$ is injective and its image is
progression-free. Indeed a projected relation with middle
point $Lx$ forces the original endpoints to sum to $2x$, so
all three original points agree. Some choice of $L$ therefore
gives $|B|^h/2\le J_q^t$. Take $h$th roots and let $h\to\infty$.

For the second inequality we give a symmetric version of the
popular-difference argument (compare \cite{RS} for a larger
subset with controlled difference set). Write $N=|B|$ and $E_2(B)=N^3/K$.
Put $r(d)=|B\cap(B+d)|$ and
$D=\{d:r(d)\ge N/(100K)\}$. Then $|D|\le100KN$. For
$F_s=B\cap(s-B)$,
\[
 \sum_s |F_s|^2=N^3/K,\qquad
 \sum_s\#\{(x,y)\in F_s^2:x-y\notin D\}
 =\sum_{d\notin D}r(d)^2\le N^3/(100K).
\]
Indeed a pair $x,y\in B$ occurs together in $r(x-y)$ fibers.
Those fibers with $|F_s|<N/(2K)$ contribute at most
$N^3/(2K)$ to the first sum since $\sum_s|F_s|=N^2$. Hence
there is a fiber $F=F_s$ of size at least $N/(2K)$ in which
the proportion of pairs with difference outside $D$ is at most
$1/50$. Keep the vertices $x\in F$ for which at most $|F|/4$
of the differences $x-y$, $y\in F$, lie outside $D$. The
remaining set $U$ has size at least $|F|/2$. Moreover $U=s-U$
because $F=s-F$ and $D=-D$. Each $x,y\in U$ has at least
$|F|/2$ common neighbors $z\in F$ with $x-z,y-z\in D$.
Thus every difference from $U-U$ occurs at least $|F|/2$
times in $D-D$, giving
\[
 |U+U|=|U-U|\le 2|D|^2/|F|\ll K^4 |U|.
\]
By the first assertion applied to $U$,
$|U|^{\theta_q}\le (C K^4)^{1-\theta_q}$ for an absolute
constant $C$. Using $|U|\ge N/(4K)$ gives
$N^{\theta_q}\ll K^{4-3\theta_q}$. Apply this last estimate
to $B^h$, for which $N$ and $K$ are raised to the $h$th
power, to remove the absolute factor.
\end{proof}

For $q,r\to\infty$ and $|B|\ge q^{r-O(1)}$ this implies
\[
 \frac{E_2(B)}{|B|^3}\le
 \exp\big(-(\kappa_0/4-o(1))r\big),\qquad
 \kappa_0=\sup_{u>0}\left(\log\frac{u}{1-e^{-u}}-\frac u3\right)
 >0.1726.
\]
Indeed take $z=e^{-u/q}$ and then optimize, or take $u=2.15$
for the numerical inequality. Thus Proposition~\ref{prop:shortquotient}
cannot give an exponential improvement for $\beta\le\kappa_0/4$
using quotients of proportional dimension and the stated density.

\begin{theorem}\label{thm:largemodulus}
Let $m=d-1$ and $q$ be prime with $\log q=\beta d+o(d)$
for fixed $\beta>8a_2$. For all sufficiently large $d$,
for every $J\in\F_q$ there exists a selection $M\subseteq\F_q^m$ with
one height $t_r\in[0,q/3]$ per residue, $|r|^2+t_r^2=J$ in
$\F_q$, satisfying the full test \eqref{eq:residuetest}, with
\[
 |M|\ge q^{m-O(1)},\qquad
 \frac{qE_2(M)}{|M|^3}\ge q^{1-2\sqrt{2a_2/\beta}-o(1)}.
\]
\end{theorem}

\begin{proof}
Take $r=m-5$ in Proposition~\ref{prop:shortquotient}.
Then $H=\lfloor q/3\rfloor$ eventually, since
$q^{5/m}$ stays bounded. Fix $s>1$, put $K=7$,
$n=\lfloor sr\rfloor$, $\sigma=q^{r/n}/(100K)$.
Take the lattice sphere
\[
 X=\{x\in\Z^n:|x|^2=\lceil n\sigma^2\rceil\}.
\]
We have
\begin{equation}\label{eq:largesphere}
 |X|=q^{r-O(1)},\qquad
 \frac{E_2(X)}{|X|^3}\gg\frac{e^{-a_2n}}{\sigma^2\sqrt n}.
\end{equation}
Indeed apply Theorem~\ref{thm:primeenergy} in horizontal dimension $n$
at scale $\sigma$ (so the dimension parameter is $n+1$ and $\log\sigma\sim(\beta/s^2)n$) with an auxiliary prime $p$ satisfying
$\log p\sim (\log\sigma)/2$. Use height zero on the entire
prescribed norm level modulo $p$, whose size is
$(1+o(1))p^{n-1}$ by \eqref{eq:menulinear}. This gives the first
estimate by \eqref{eq:primesize}, since $n\log\sigma=r\log q-O(n)$,
and the second by \eqref{eq:primecost} and Cauchy--Schwarz on
the residue level.

There is a linear map $L:\F_q^n\to\F_q^r$ killing no reduction
of a nonzero integer vector of length at most $4K\sqrt n\,\sigma$.
Indeed this radius is less than $q$ for large $d$, since $s>1$.
The number of vectors in the ball is at most
\[
 \big(\sqrt{2\pi e}\,(4K\sigma+1)\big)^n<q^r
\]
by comparison with unit cubes and the Gaussian upper bound for ball
volume. A uniform random matrix kills each nonzero reduction with
probability $q^{-r}$, so the union bound suffices.
In particular $x\mapsto L(x\bmod q)$ maps $X$ injectively
onto a set $B$ with $E_2(B)\ge E_2(X)$.

In fact no three distinct points of $B$ lie at indices
$i<i+u<i+v$ with $0<u<v<K$ on a nonconstant progression.
Their preimages $x_1,x_2,x_3$ in $X$ have
\[
 L((v-u)x_1-vx_2+ux_3)=0
\]
over the field, with reduction understood. The argument of $L$
is an integer vector of length at most $2v\sqrt{\lceil n\sigma^2\rceil}
<4K\sqrt n\,\sigma$. Hence the relation holds over the integers,
contradicting noncollinearity on the sphere.

Apply Proposition~\ref{prop:shortquotient} to $B$.
Since $\log h=\log q-o(d)$, we get $|M|\ge q^{m-O(1)}$ and
\[
 \frac{\log(q E_2(M)/|M|^3)}{\log q}
 \ge 1-\frac2s-\frac{a_2s}{\beta}-o(1).
\]
Take $s=\sqrt{2\beta/a_2}$ to obtain the claim.
\end{proof}

The required rate $8a_2$ is much larger than $a_2/2$, so this
example does not decide the criterion in
Corollary~\ref{cor:allmoduli}.

\subsection{A finite comparison at modulus eleven}

For $m=2$, $q=11$ and $0\le t\le5$ each available residue
has a unique height. The table reports the results of a finite
enumeration. The columns $S,C,P$ give maximum sizes for
\eqref{eq:residuetest}, for avoidance of
\eqref{eq:pattern}--\eqref{eq:patterncompat} with $j=J$, and
for \eqref{eq:residuetest} restricted to $T=3$, respectively.
The last two columns count the labeled size optimizers for $S$
and give the largest $E_2$ among those optimizers.
\[
\begin{array}{c|rrr|rr}
 J&S&C&P&\text{count}&\max E_2\\ \hline
 0&43&51&53&1372&30631\\
 1&35&35&40&4&13643\\
 2&42&44&50&188&27838\\
 3&36&38&46&672&15452\\
 4&34&35&40&80&12718\\
 5&41&41&44&64&26237\\
 6&43&48&50&32&30479\\
 7&44&46&53&64&33844\\
 8&44&45&52&34&33436\\
 9&41&42&48&64&24965\\
 10&44&46&51&92&35388
\end{array}
\]
To reproduce the enumeration, trim a failure to its first and
last hits, at $0,D$. The chord inequality gives
$(D-1)|w|^2\le25$. For each possible step and endpoints,
interpolate the linear term in the height square and enumerate
$\lfloor\sqrt{2(D+1)}\rfloor-1$ additional interior hits.
Collapse repeated residues only after counting the hit indices.
The resulting sets are forbidden edges. Branch on keeping or
deleting a vertex, pruning by a packing of disjoint edges as a
lower bound on further deletions. Keep all ties. A second
enumeration groups hits by rational slope and branches on the
first deletion in an uncovered edge. The accompanying programs
use pair sums and differences, respectively, to compute energies.
The largest $qE_2/|M|^3$ among the size optimizers for $S$ is
$8847/1936$, at $J=10$. For smaller prescribed sizes the table makes
no comparison. At size one the ratio is trivially $q$, illustrating
the need for a density condition in the asymptotic question.

\subsection*{Further questions}
For fixed $k\ge2$, does $F_k(N)/\sqrt{\log N}$ converge as
$N\to\infty$? Even for $k=2$ a gap remains between the leading
coefficients in Theorems~\ref{thm:explicit} and~\ref{thm:sharpball}.
For instance, can one select points on the hemisphere with
$|x|^2+t^2=j$, $t\ge0$, so that deleting $t$ meets the criterion
of Corollary~\ref{cor:rankonecriterion} with $b=0$ and
$\lambda<a/2$ at $c=a/2$? In the residue formulation, can one achieve the energy
inequality in Corollary~\ref{cor:allmoduli} under the finite test?
In the target range $0<\beta<a_2/2$, even a gain growing faster
than $\sqrt m$ at a \emph{fixed} density exponent would go beyond the constructions
of Section~\ref{sec:layers}. Does the unweighted bound in
\eqref{eq:pointbound} at order two hold without
\eqref{eq:pointwitness} for $0<\beta<a_2/2$ at the required
density? Theorem~\ref{thm:largemodulus} rules out such a bound
for every $\beta>8a_2$. For the quotient construction of
Proposition~\ref{prop:shortquotient}, can the exponent
$\kappa_0/4$ in the obstruction be increased to $a_2/2$?
For growing orders, does the
lower bound of Theorem~\ref{thm:fast} extend to all $k\to\infty$
with $\log k=o(\log N)$? It would also be interesting to determine
how far one can extend the range of $k$ in Theorem~\ref{thm:two},
in view of the spacing constraint in Remark~\ref{rem:spacing}.

\appendix
\section{A covering consequence of the lift}\label{sec:cover}

A generalized arithmetic progression (GAP) of rank $r$ is the image
of an integer box $\prod_{i=1}^r\{0,\ldots,l_i-1\}$ under an affine
map with values in the ambient group. The volume is $\prod_i l_i$.
The progression is proper if this parametrization is injective.
The rank-zero case is a singleton.

The next corollary makes explicit a consequence of Gao's lift.
Green and Tao \cite[Theorem~1.7 and Remark~1.10]{GT} give a more precise
rank bound with a larger covering cost. Raghavan
\cite[Theorem~1.4]{Raghavan} obtains a common logarithmic parameter of
order $\log(3K)\log\log(3K)$ for convex coset progressions.
For related arguments passing from Bohr sets to progressions see
Sanders \cite[Proposition~9.2]{Sanders}. For approximation of a convex
progression by a box see van Hintum and Keevash \cite{vHK}.
Here we use the injectivity on the doubled body in
Lemma~\ref{lem:lift} to control properness under differencing.

\begin{corollary}\label{cor:cover}
Let $A$ be a finite nonempty subset of a torsion-free abelian group,
with $|A+A|\le K|A|$. There are a proper GAP $P$ and a finite set $X$
such that
\[
 A\subseteq X+P,\qquad
 \rank P=O(\log(2K)),\quad |P|\le |A|,\quad
 |X|\le\exp\big(O(\log(3K)\log\log(3K))\big).
\]
\end{corollary}

\begin{proof}
The subgroup generated by $A$ is isomorphic to some $\Z^b$.
Apply part (ii) of Lemma~\ref{lem:lift} with $U=A$ and keep its notation.
Put $r=\rank\Lambda$, $n=|A|$, $M=|C\cap\Lambda|$ and
$B'=\pi(C\cap\Lambda)$. Anchoring the lift at one point gives
$M\ge|S|$. If $r=0$, then $|S|=1$ and $n\le e^{O(J)}$, so a singleton
suffices. Otherwise use the vectors of Lemma~\ref{lem:lattice} and put
\[
         P_0=\left\{\sum_{i=1}^r z_iv_i:
           z_i\in\Z,\ |z_i|\le\left\lfloor\frac{1}{r\lambda_i}\right\rfloor
                       \right\}.
\]
By the triangle inequality $P_0\subseteq C\cap\Lambda$.
Linear independence and \eqref{eq:minima} imply
\[
             |P_0|\ge\prod_i\frac{1}{r\lambda_i}
                      \ge(4r)^{-r}M .
\]
The map $\pi$ is injective on $2C\cap\Lambda$, so
$P_1=\pi(P_0-P_0)$ is proper in its difference box.
Also $|P_1|\le5^r M$ by \eqref{eq:dilate}.

Recall that $E$ is covered by at most $|E+F|/|F|$ translates of $F-F$
for finite nonempty $E,F$. To see this, take a maximal disjoint family of translates
$e+F$ with $e\in E$. First apply this to $A,S$, using $S-S\subseteq B'$.
Then apply it to $B',\pi(P_0)$, using $|B'+\pi(P_0)|\le5^rM$.
The number of translates of $P_1$ is at most
\[
                  \frac{Kn}{|S|}(20r)^r=e^{O(J)}.
\]

If $|P_1|>n$, shorten sides in its parameter box, one at a time,
replacing a length $l>1$ by $\lceil l/2\rceil$ until the volume first
falls to at most $n$. The resulting box gives a proper $P$ with
$|P|>n/2$. Cover the old box by translates of the new one in each
coordinate. The cost is at most $2^r|P_1|/|P|\le e^{O(J)}$, which
proves the claim.
\end{proof}

\begin{remark}[Scope of the covering bound]
The matching obstruction comes from Lovett and Regev
\cite[Theorem~1.4]{LR}. For a fixed rank coefficient $C_0$ and large
$K$, take $b=2\lfloor\log K/(2\log5)\rfloor$. Their lattice example
in $\R^b$ has doubling at most $5^b$. Each GAP of volume at most $|A|$
and rank at most $cb$ meets it in at most $b^{-b/(25c)}|A|$ points,
where $c\ge1$ is fixed and can be chosen so that $C_0\log(2K)\le cb$.
Thus in the worst case at least
$\exp(\Omega_{C_0}(\log K\log\log K))$ translates are necessary.
The lower bound holds for every fixed $C_0>0$. It matches the order
of the logarithm of the covering number in Corollary~\ref{cor:cover}
when $C_0$ is at least the absolute rank constant in that corollary.

One cannot prescribe an arbitrarily small coefficient in the upper
bound. If $0<C_0<1/\log 2$, fix $d$ large enough that
$r=\lfloor C_0\log(2K)\rfloor<d$ for $K=2^d$.
The box $\{1,\ldots,m\}^d$ has doubling at most $K$.
A translate of a GAP of rank at most $r$ lies in an affine subspace
of dimension at most $r$. Some projection onto at most $r$ coordinates
is injective there, so each translate hits at most $m^r$ points of the
box. The number of translates needed is unbounded as $m$ grows,
even with this $K$ fixed.
\end{remark}

The Lovett--Regev obstruction also passes to $\Z$. Use lattice coordinates to put the
example in $\Z^b$. There are finitely many subsets of $A$ and assignments
of their points to parameter vectors in boxes of the allowed ranks and
volumes. For each assignment form the real column space generated by
the constant column and the parameter columns. If an original coordinate
column lies outside this space, the linear functionals for which the
projected column lies in it form a proper subspace of the dual.
Choose an integral functional avoiding all these subspaces and the
collision hyperplanes for $A+A$. Such a choice exists, for instance
by testing $(1,s,\ldots,s^{b-1})$ at integers $s$.
This preserves the doubling constant. For an intersection with any GAP in $\Z$ of the allowed rank and volume, let $T$ have the constant
and parameter columns of the assignment, and let $Z$ contain its
original coordinate columns. If $u$ is the chosen functional then
$Zu\in\operatorname{col}(T)$. By the choice of $u$ this implies
$Z=TH$ for a real matrix $H$. Thus there is a real GAP with the
same parameter box containing all the original points in the assignment. Lovett and Regev count the volume of the parameter
box and allow repeated values, so their intersection bound applies.

\clearpage
\section*{Research materials and use of AI}
The accompanying materials (\doiurl{10.5281/zenodo.25710979}) include
the source and finite checks illustrating the spectral argument, the local tests, the modular rank estimates,
the lattice count, the planar projection, the paraboloid identities,
the entropy estimates, the shell construction, its energy bounds, the
projection estimates and the tests for correlated selections, including weighted energy and polynomial identities.
The programs also enumerate the examples at
modulus eleven and reproduce the seven-bit certificate in
Theorem~\ref{thm:signpath}. The proof displays the full
integer check for this certificate and does not require the programs.
\par OpenAI ChatGPT (Codex) assisted substantially with the formulation
of the extremal problems, the development and checking of the proofs,
and the search for counterexamples and references. It proposed the
paraboloid, entropy, translated-lattice, quadratic shell, projection, selection and polynomial arguments
and generated the verification
code and most of the manuscript text.

\end{document}